\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[T1]{fontenc}
\usepackage{fancyhdr,xcolor,booktabs,array}
\definecolor{ink}{RGB}{20,46,72}
\definecolor{teal}{RGB}{18,92,87}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=teal,urlcolor=teal,
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,
  bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={Nondegeneracy of Schneider's cyclotomic height at primes of good ordinary reduction},
  pdfauthor={Yangyu Fan and Xin Wan},
  pdflang={en},
  pdfsubject={Cyclotomic p-adic heights on elliptic curves and abelian varieties},
  pdfkeywords={Schneider's conjecture, p-adic regulators, ordinary reduction, arithmetic tensor geometry},
  pdfdisplaydoctitle=true}
\usepackage{bookmark}
\usepackage[shortlabels]{enumitem}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\Ga}{\mathbf G_a}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\calP}{\mathcal P}
\newcommand{\calR}{\mathcal R}
\newcommand{\calY}{\mathcal Y}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\bmat}[1]{\begin{pmatrix}#1\end{pmatrix}}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diag}{diag}

\newcommand{\fs}{\mathrm{F}}

\theoremstyle{plain}
\newtheorem{major}{Theorem}

\newcommand{\MT}{\mathrm{MT}}
\newcommand{\MW}{\mathrm{MW}}
\newcommand{\hcyc}{h^{\mathrm{cyc}}}
\newcommand{\pgrp}[1]{\addtocontents{toc}{\protect\vspace{6pt}\protect\noindent{\protect\bfseries\protect\color{teal}#1}\protect\par\protect\nobreak}}
\title{Nondegeneracy of Schneider's cyclotomic height at primes of good ordinary reduction}
\author{Yangyu Fan \and Xin Wan}
\date{13 December 2026}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\bfseries\color{ink}\fontsize{18}{22}\selectfont
Nondegeneracy of Schneider's cyclotomic\\
height at primes of good ordinary reduction\par}
\vspace{10pt}
{\large Yangyu Fan and Xin Wan\par}
\vspace{5pt}
{\small\color{teal}13 December 2026\par}
\end{center}
\begin{abstract}
Let $E$ be an elliptic curve over a number field $K$ with good
ordinary reduction at every place above $p$. We give an argument
for the nondegeneracy of Schneider's cyclotomic $p$-adic height
on every rational subspace of $E(K)\otimes_\Z\Q$ after extension
of scalars to $\Q_p$. We express the height in terms of logarithms
on a Poincar\'e extension and a bilinear correction, then apply an
arithmetic tensor bound of OpenAI to grids of division points.
For abelian varieties of arbitrary dimension we obtain the analogous
result under the connected Mumford--Tate conjecture.
\end{abstract}

\section{Main results}\label{sec:intro}
Let $K$ be a number field and $p$ a rational prime.
For an abelian variety $A/K$ with good ordinary reduction at all
$v\mid p$, write $\MW(A/K)=A(K)/A(K)_{\rm tors}$. Let
\[
  \hcyc_{A,K}\colon \MW(A/K)\times\MW(A^\vee/K)\longrightarrow\Q_p
\]
be Schneider's norm-adapted pairing for the cyclotomic logarithm.
At $v\mid p$ the local character is $\log_p\circ N_{K_v/\Q_p}$
with $\log_p p=0$. At a finite $v\nmid p$ it is
$-(\log_p\mathrm Nv)\ord_v$, and it is zero at infinity. We use the unnormalized sum over the
places. The good ordinary comparison identifies this height with
the unit-root pairing \cite[1.11.6]{MT}, \cite[Theorem~3.6]{IW}.

\begin{major}[Elliptic curves]\label{thm:nf-global}
Let $E/K$ have good ordinary reduction at every $v\mid p$.
Use its canonical principal polarization to identify $E$ and
$E^\vee$. For every $r\ge1$ and every $P_1,\ldots,P_r\in E(K)$
independent modulo torsion,
\[
  \boxed{\displaystyle
  \det\bigl(\hcyc_{E,K}(P_i,P_j)\bigr)_{1\le i,j\le r}\ne0 .}
\]
In particular $\hcyc_{E,K}$ is nondegenerate on $E(K)\otimes_\Z\Q_p$.
\end{major}

\begin{major}[Abelian varieties]\label{thm:av}
Let $A/K$ have good ordinary reduction at every $v\mid p$.
Assume that for each prime $\ell$ the connected algebraic
monodromy group on $V_\ell A$ is $\MT(A)_{\Q_\ell}$.
For every polarization $\lambda\colon A\to A^\vee$ over $K$ and
every list $P_1,\ldots,P_r\in A(K)$ independent modulo torsion,
\[
  \det\bigl(\hcyc_{A,K}(P_i,\lambda P_j)\bigr)_{1\le i,j\le r}\ne0 .
\]
Consequently the pairing of $A(K)\otimes\Q_p$ with
$A^\vee(K)\otimes\Q_p$ is perfect.
\end{major}

The assertions concern points. They make no assumption on the
analytic rank or the Tate--Shafarevich group. The empty determinant
is one. A fixed nonzero rescaling, including a common change of
sign, does not affect either conclusion.

\clearpage
\subsection{Scope and external results}

The full-rank assertion of Theorem~\ref{thm:nf-global} over $\Q$
is Schneider's nondegeneracy conjecture \cite{Sch},
\cite[Conjecture~4.1]{SW}, \cite[Conjecture~1.1]{MST}.
The assertion for shorter lists means precisely that the pairing
is nondegenerate on $W\otimes_\Q\Q_p$ for every rational subspace
$W\subset A(K)\otimes\Q$. It is stronger than nondegeneracy on
the full space. It makes no assertion about an arbitrary
$\Q_p$-subspace without a rational structure. In
Theorem~\ref{thm:av}, any polarization induces an isomorphism on
the two rationalized groups of points, by an inverse up to isogeny.

\paragraph{The arithmetic input.}
We use a bound of OpenAI for products of indices shared by two or
three sites. Theorem~\ref{inp:planar} states the version from
\cite{Robust}. Appendix~\ref{sec:planarcheck} deduces the finite-scale
estimate by two successive tensor powers and gives a second
derivation from \cite[Theorem~1.1]{ATG}.
We adapt the argument of \cite[Sections~5--11]{LGK} for the intermediate complex and
finite-place operations. The division fields, polar divisors,
Galois action and moving tangent coordinates require separate
proofs here. The original theorem on logarithms of algebraic
numbers does not by itself decide whether a $p$-adic sigma value
at an algebraic point is algebraic. The stronger exponential
statement in \cite{PS} is not needed either.

\paragraph{The additional hypothesis in Theorem~\ref{thm:av}.}
Fix $K\hookrightarrow\C$ and identify
$H_1(A(\C),\Q)\otimes\Q_\ell$ with $V_\ell A$ by comparison.
The hypothesis is
\begin{equation}\label{eq:MTintro}
 \left(\overline{\rho_{A,\ell}(\Gal(\overline K/K))}^{\,\mathrm{Zar}}\right)^\circ
                   =\MT\bigl(H_1(A(\C),\Q)\bigr)_{\Q_\ell}.
\end{equation}
The proof uses the bounded local indices of
\cite[Theorem~A(i)]{CadM}. Section~\ref{sec:cdk-mt} explains why
\eqref{eq:MTintro} is needed only for the original $A$.
Taking \cite[Theorem~1.1]{OAMT} as an additional external theorem
gives the assertion in all dimensions. We keep this dependency
explicit. Neither the elliptic argument nor the following cases
require the general statement of \cite{OAMT}.

\begin{corollary}\label{cor:ordinary-cases}
The conclusion of Theorem~\ref{thm:av} holds without an extra
monodromy hypothesis in each of the following cases.
\begin{enumerate}
\item Every absolutely simple isogeny factor is of CM type, is
elliptic, or has prime dimension. In particular this covers
$\dim A\le3$.
\item $\End^0_{\Qbar}(A)$ contains a field of degree $\dim A$
over $\Q$ as a unital subalgebra.
\end{enumerate}
\end{corollary}
\begin{proof}
For the first assertion apply the product theorem and the
classical cases recorded in Section~\ref{sec:cdk-mt}.
For the second use Proposition~\ref{prop:gltwo}.
\end{proof}

\paragraph{Scope of the formalization.}
The Lean source cited in \cite{Robust} supplies the tensor
obstruction in Theorem~\ref{inp:planar}. The construction on division
points and its application to heights are arguments of this paper.
Theorems~\ref{thm:nf-global} and~\ref{thm:av} have not been formalized here.

\clearpage
\subsection{How the height enters the argument}
We first treat $E/\Q$. Put $q_i=\log_E P_i$ after multiplying the
points into a small disk. Let $t_i$ be the other logarithm coordinate
of a lift to $E^\natural$, the universal vector extension. Use one
multiplicative coordinate for each $i\le j$ on the extension of
$E^r$ with classes $e_iP_j$. Write $g_{ij}$ for the additive
coordinate in an analytic splitting. In the sign convention of
Section~\ref{sec:height} the height matrix satisfies
\begin{equation}\label{eq:overview}
                  \mathcal H_{ij}=-g_{ij}+(t_i+cq_i)q_j .
\end{equation}
The parameter $c$ specifies the unit-root line. The marked point
on the extension is algebraic. Its splitting and $c$ need not be.

\paragraph{From a zero determinant to a rational hyperplane.}
Move to the canonical lift of the reduction, which has CM. In an
eigenbasis the two coordinates of each elliptic factor have distinct
weights. Write $B_p$ for inverse parallel transport and $R_0$ for
the change of basis at the lift. In the non-CM case use one further
copy of $E^\natural$ to carry the vector $e_t$. With $n_0$ a fixed
multiplier and $[v,w]$ the two-by-two determinant, one has
\[
 v_i=-n_0R_0B_p(q_i,t_i)^{\rm tr},\quad
 w=R_0B_pe_t,\quad [v_j,w]=-n_0q_j,\quad Z_{ij}=-n_0g_{ij}.
\]
The wedge recovers the original logarithm even when transport
moves the Hodge filtration. Consequently the determinant of
\[
         n_0 xZ_{ij}w_2+v_{i,2}[v_j,w]\qquad(i\le j)
\]
after symmetric completion is a nonzero homogeneous polynomial
in formal variables. At $x=1$ and the displayed values it equals
$n_0^{2r}w_2^r\det\mathcal H$. A norm in the quadratic CM field
then gives a rational linear form on a symmetric power. For a CM
curve the transport can be taken to be the identity and the
extra copy is unnecessary. Section~\ref{sec:weights} gives both
polynomials and the correction of the de Rham tensor.

\paragraph{Why the same polynomial must work at both places.}
At the chosen $p$-adic value the correction is zero if the
regulator vanishes. At every complex sample it puts the transported
tensor in a rational hyperplane. These two conditions contradict
Proposition~\ref{prop:transfer}. Its proof uses a common family of
polynomial samples, first truncating functions and only then taking
the jets in the moving frame. After forming a tensor power the
samples can be interpolated exactly. The proof never bounds the
absolute values of the local interpolation coefficients.

\paragraph{From $\Q$ to $K$.}
Individual nonzero local values could cancel in the sum over
embeddings. Section~\ref{sec:number-fields} puts all the conjugates
and the required algebraic logarithms on one division grid.
The determinant is a nonzero polynomial by a real positive
definite specialization. Joint independence on the common grid
then proves Theorem~\ref{thm:nf-global}.

\clearpage
\setcounter{tocdepth}{1}
\begingroup
\small
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand{\l@section}[2]{\addpenalty\@secpenalty
\vskip .14em \@dottedtocline{1}{0em}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\endgroup

\subsection*{Order of proof}
\begin{itemize}[leftmargin=1.35em,itemsep=3pt]
\item Theorem~\ref{inp:planar} and Appendix~\ref{sec:planarcheck}
give Lemma~\ref{lem:tp-finite}. The trace and operator arguments
then yield Propositions~\ref{inp:obs} and~\ref{inp:operators}.
\item The original complex grid in Sections~\ref{sec:complex-ell}
and~\ref{sec:crt} gives Lemma~\ref{lem:conj}. The residual action
and that lemma give Proposition~\ref{prop:iw-basis}. These steps
do not use any finite-place interpolation.
\item The finite-place family in Sections~\ref{sec:gm-transport}
and~\ref{sec:form} supplies the other ingredient of
Proposition~\ref{prop:transfer}. Its application in
Sections~\ref{sec:weights} and~\ref{sec:number-fields} proves
Theorem~\ref{thm:nf-global}. Section~\ref{sec:extra} is optional.
\item For Theorem~\ref{thm:av}, replace the rational hyperplane
by the powers of a proper subcone of a space of frames. The
upper bound in \eqref{eq:av-strict} is strictly smaller than the
residual lower bound \eqref{eq:av-Dk}. The analytic verification
and the conclusion appear in Section~\ref{sec:avest}.
\end{itemize}
\clearpage
\pgrp{I.\quad Elliptic curves and division points}

\section{The marked extension and the regulator}\label{sec:height}

Here and through Section~\ref{sec:extra} let $E/\Q$ have good
ordinary reduction at $p$. We give the proof over $\Q$ first.
The same calculation of the height will be used for the conjugate
curves in the general case.

\begin{proposition}[The rational case]\label{thm:main}
For any $r\ge1$ independent points modulo torsion in $E(\Q)$,
their cyclotomic height matrix has nonzero determinant.
\end{proposition}
The proof ends in Section~\ref{sec:weights}. We use the sign
$\mathcal H=-h_{\rm CG}$ in this part. This determines the signs
of the two terms in \eqref{eq:overview}.

\subsection{Normalization of the height}
Use a global
minimal Weierstrass equation, with long coordinates $x_E,y_E$.
Write $d(P)>0$ for the denominator of $x_E(P)$ taken to the power
$1/2$. Set
\[
 X=x_E+(a_1^2+4a_2)/12,\quad Y=2y_E+a_1x_E+a_3,\quad
 \omega=dX/Y,\quad\eta=-X\omega.
\]
Then $Y^2=4X^3-g_2X-g_3$. The denominators $d(P)$ always refer to
the minimal equation. Use the local additive coordinate $z=\int_O^P
\omega$. The formal functions $X=\wp(z)$, $Y=\wp'(z)$, $\zeta$ and
$\sigma$ have the usual normalizations
\[
 \zeta'=-\wp,\quad \zeta=z^{-1}+O(z^3),\quad
 \sigma'/\sigma=\zeta,\quad \sigma=z+O(z^5).
\]
At a finite place they are used only on small enough disks or as
formal series. Let $c$ be defined by the requirement that
$[\eta+c\omega]$ span the unit-root line. Put
\[
                  \sigma_c(z)=\sigma(z)\exp_p(cz^2/2).
\]
Replace all the $P_i$ by a common multiple so that $P_i,P_i+P_j$
reduce to the identity components at bad primes and are sufficiently
deep at $p$. This operation preserves the assertion and all the
points just listed are nonzero. Set $q_i=z(P_i)$ and
\begin{equation}
 Q_c(P)=\log_p\bigl(\sigma_c(z(P))/d(P)\bigr),\qquad
 \mathcal H_{ij}=Q_c(P_i+P_j)-Q_c(P_i)-Q_c(P_j).
 \label{eq:height-def}
\end{equation}
We record why this convention also works on a small disk at $2$ and $3$.
The class dual to $\omega$ in the convention of
\cite[Theorem 4.1]{BB} is represented by $(-X+c)\omega$, by the
principal part and the specified complement. Its odd primitive is
$\zeta(z)+cz$. Their local self-pairing has derivative
$-2(\zeta(z)+cz)\,dz$ and vanishing tangential constant, hence is
$-2\log_p\sigma_c(z)$. The contribution away from $p$ is
$2\log_p d(P)$ by the first equality in \cite[Corollary 4.3]{BB}.
In this convention $h_{\rm CG}(P,P)=-2Q_c(P)$, and consequently
$\mathcal H_{ij}=-h_{\rm CG}(P_i,P_j)$.
For the good ordinary comparison with the norm-adapted height,
use \cite[Corollary~4.3]{BB} and \cite[1.11.6]{MT}, also recalled
in \cite[pp.~5--6]{IW}. For the comparison with Nekov\'a\v r's
construction see \cite[Theorem~1.1]{Bes} and
\cite[\S\S6.10--6.11, 8.1]{Nek}.
This calculation uses only small-disk convergence. In particular
it does not require a coefficient integrality assertion for
$\sigma_c$ at $2$.

\subsection{A point in a semiabelian variety}
Let $s=r(r+1)/2$. Use the extension $G$ of $E^r$ by $\Gm^s$ whose
$ij$-th class, for $i\le j$, is the pullback to factor $i$ of the
degree-zero class labelled by $P_j$. The sign convention is fixed
by the coordinate below. Take the fibre product with $(E^\natural)^r$,
where $E^\natural$ is the universal vector extension of $E$.
Its additive uniformizing coordinates are $U=(z,t)$ with affine
coordinate $b=t-\zeta(z)$ off $O$. A direct construction of this
extension and its integral chart is given in
Section~\ref{sec:gm-transport}. Set $s(q)=-2X(q)/Y(q)$, using the
letter $s$ with an argument for a rational parameter. Write
\[
 \mathcal F(z,q)=\frac{\sigma(z+q)}{\sigma(z)\sigma(q)},\qquad
 H(U;q)=s(q)\mathcal F(z,q)\exp(-tq).
\]
In the torus chart we take $y_{ij}=\exp(\gamma_{ij})H(U_i;q_j)$.
At infinity choose complex logarithms of the fixed points in this
formula. At $p$ use the formal interpretation in Section~\ref{sec:form}.
Use the identification $P\mapsto\mathcal O([P]-[O])$ with
$\operatorname{Pic}^0(E)$. The coordinate on the vectors is a
meromorphic section of the dual bundle of divisor $[-P_j]-[O]$.
The class of the line carrying the vectors is therefore $P_j$.
Reversing the polarization convention reverses all Kummer pairing
signs at once.
The addition law and its rationality are checked in
\eqref{form:cocycle}.

Take the point $\mathcal R$ over $(P_i)$ specified by the algebraic
coordinates
\begin{equation}\label{eq:mark}
 b_i=-1/s(q_i),\qquad
 y_{ij}=s(q_j)\frac{d(P_i+P_j)}{d(P_i)d(P_j)} .
\end{equation}
Thus $t_i=\zeta(q_i)-1/s(q_i)$ is small as $q_i$ tends to zero.
Its additive torus coordinates for the analytic splitting are
\begin{align}
 g_{ij}
 &=\log_p\left(\frac{y_{ij}}{H((q_i,t_i);q_j)}\right)\notag\\
 &=\log_p\left(\frac{d(P_i+P_j)\sigma(q_i)\sigma(q_j)}
       {d(P_i)d(P_j)\sigma(q_i+q_j)}\right)+t_i q_j.
 \label{eq:gamma}
\end{align}
The arguments of the logarithms are units, since for our points
$v_p(d(P))=v_p(z(P))=v_p(\sigma(z(P)))$.
To see the group interpretation without exponentiating a large
value of $\zeta(q_j)q_i$, take the local section with coordinate
$H(U;q_j)$. In a uniform small bidisk its moving zeros and poles
are those of $(z+q_j)/z$. Removing them in the line bundle leaves
an analytic unit, and the cocycle \eqref{form:cocycle} makes this
a group section. Its quotient with the point in \eqref{eq:mark}
is a unit in the torus. A fixed multiple $n_0$ kills its torsion
factor and puts the point in all required exponential domains.
Use $\mathcal P=[n_0]\mathcal R$ for division. The extension
classes continue to be labelled by the original $P_j$.

Substitution gives the identity on which the proof depends,
\begin{equation}\label{eq:key}
 \boxed{\quad\mathcal H_{ij}=-g_{ij}+(t_i+cq_i)q_j
                      \qquad(1\le i\le j\le r).\quad}
\end{equation}
For the lower triangle we use symmetry. Constructing an independent
torus coordinate also for $j<i$ would introduce redundant periods.

\subsection{The two grids}
Write $\varepsilon=0$ in the CM case and $\varepsilon=1$ otherwise.
Add $\varepsilon$ pure copies of $E^\natural$ with zero marking.
Use $H$ for the resulting algebraic group when no arguments follow
the letter, and put
\[
 M=[\Z\xrightarrow{\,1\mapsto\mathcal P\,} G\times E^\varepsilon],
 \qquad d=1+2r+s+2\varepsilon .
\]
Projection along the vector groups in this notation is understood.
Fix a number field $F$ defining these data, the geometric endomorphisms,
the auxiliary CM curve $E_0$ and its endomorphisms, and containing
$\sqrt{-1}$. Choose a complex embedding $\sigma_0$ and a place $v_0$
over $p$. We allow a fixed enlargement of $F$. For $N$ prime to $p$
our grid consists of
\[
           x=a/N,\quad 0\le a<N,\qquad [N]\mathcal Y=[a]\mathcal P .
\]
Addition across $x=1$ subtracts $\mathcal P$. The labels are $V/NV$
for a marked integral lattice $V=\Z^d$.
Its first coordinate is $a$. At infinity the other columns of the
period matrix are the elliptic period pairs and the torus periods.
The first column uses $x=1$ and one logarithm of $\mathcal P$.
Throughout we choose the zero logarithm on all unmarked summands
in this column and the same integral cycles on repeated copies.
This describes the same $M[N]$ as the algebraic construction, since
the prescribed division equation has a unique lift across each
vector kernel. To see the linearity of a change of labels directly, choose
$Y_1$ with $[N]Y_1=\mathcal P$ and an additive parametrization
$s_N$ of the torsion subgroup of the group with the vector lift.
The map to the grid is
\[
 (a,T)\longmapsto [(a,aY_1+s_N(T))].
\]
The change $a\mapsto a+N$ adds exactly $\mathcal P$ to the
second entry, which is the defining equivalence. Changing
$Y_1$ adds a linear function of $a$ with values in the torsion.
This proves that the two descriptions at $v_0$ and at infinity differ
by an invertible linear map over $\Z/N\Z$. It need not be fixed as
$N$ varies.

The original tangent direction, in the algebraic frame of
Section~\ref{sec:complex-ell}, is
\[
        e=(1,0,\ldots,0\,;\,e_t\text{ if present}),\qquad
        e_t=(0,1)^{\mathrm{tr}} .
\]
Here the zero entries include the torus. For a positive degree $k$
write $h_{\dR}=e$ on $V$ in de Rham coordinates, and use $e^{\otimes k}$
on $V^{\otimes k}$. We distinguish the two uses whenever an operator
acts on the tensor power.

\section{From division grids to an obstruction for tensors}\label{sec:transfer}

The main argument uses one result from arithmetic tensor geometry,
stated below as Theorem~\ref{inp:planar}. We give the trace,
construction and compression arguments for our grids. Section
numbers in \cite{LGK} refer to the December 11 edition.
We work with a fixed dimension $d$ and a fixed tensor degree
$k\ge2$. Binary logarithms are used for estimates. Write
\[
\begin{gathered}
 V=\Z^d,\quad \mathbf L=V^{\otimes k},\quad b=d^k,\quad
 W_0=\Sym^k V_\Q\subset\mathbf L_\Q,\quad N=m^k,\\
 X_{\rm sc}=\log m,\quad U=\lceil X_{\rm sc}^{10k}\rceil,\quad
 R=2^{(\log X_{\rm sc})^2},\quad a_{\rm sc}=(100bk)^{-1},\\
 D>1,\quad \frac{\log D}{\log R}\to+\infty,\quad \frac{\log D}{\log m}\to0,\\
 P=mD^{2a_{\rm sc}},\qquad t_{\rm pow}=U^{100}.
\end{gathered}
\]
Thus $D$ grows faster than every fixed power of $R$.
In particular for every fixed $c>0$,
\begin{equation}\label{eq:ord-scales}
 U^c=o(R),\qquad R^c=o(D),\qquad
 mR^c=o(P),\qquad PR^c=m^{1+o(1)}.
\end{equation}
The sign of the first limit in the definition of $D$ is essential.
We shall apply these estimates both at a stopping level and at the
final sequence of division levels.

Symmetric powers are realized as invariant tensors. A homogeneous
polynomial of degree $k$ is thus a linear form on $W_0$. A rank
fraction is called negligible if it is $o(U^{-C})$ for every
fixed $C$. Let $S\subset\mathbf L/N\mathbf L$ have index $m$.
For a rational subspace $W\subset\mathbf L_\Q$ let $W_N$ be the
reduction of $W\cap\mathbf L$ and write
$d_W(S)=[\mathbf L/N\mathbf L:S+W_N]$. For $W\ne0$ define
\[
 B(W)=\min_{\mathcal B}\ \max_{v\in\mathcal B}\|v\|_\infty ,
\]
where $\mathcal B$ runs over the $\Z$-bases of the saturated lattice
$W\cap\mathbf L$. The norm is taken in the fixed tensor basis.
The space $W$ may vary with the level. The notation $B(W)=D^{o(1)}$
means $\log B(W)=o(\log D)$ along the sequence under consideration.

\subsection{The obstruction for algebraic tensors}
A matrix product with $n$ binary choices has a matrix $T(z)$ for each
word $z$ of $n$ bits. The input and output indices each have the
form $(y,i)$, with a word $y$ of length $n$ and $1\le i\le d_0$.
Set $T_{\rm id}(z)_{(y',i'),(y,i)}=\mathbf 1_{y'=z=y}\mathbf 1_{i'=i}$.
The Frobenius norm includes all the slices. Here $n\ge1$, $d_0\ge2$ and
$n+\log d_0\le U/2$.

By a chain we mean a matrix product with two endpoint maps and
one endomorphism for each station and each choice of its bit.
We recall the meaning of a compressed model, following
\cite[Definition 4.1]{LGK}. In a common state space with indices of
sizes $A_0,I_0,H_0$, each of the two actions at each station is a
sum of a map
\[
 e_a\otimes e_i\otimes v\longmapsto
                e_a\otimes e_i\otimes L(a)v
\]
and a map of negligible normalized rank. The matrices $L(a)$ may
depend on the station and the bit. Endpoint maps are unrestricted.
All these component maps have log norms at most $m^{O(1)}$ in the
chosen coordinates. One requires
\[
 \log(A_0 I_0 H_0)\le n+\log d_0+U^{-\omega(1)},\qquad
 \frac{n-\log A_0-2\log H_0}{\log U}\longrightarrow+\infty .
\]
Here $U^{-\omega(1)}$ denotes an unspecified negligible error.
All bounds on ranks, norms, dimensions and the growth in the
second inequality are uniform for every family of chains considered
at the given scale.

\subsection{The external tensor theorem}\label{sec:obs-external}

The qualitative obstruction in \cite{Robust} uses exact restrictions
of wire products and an absolute error in the entrywise $\ell^1$ norm.
The quantitative estimate in \cite[Theorem~1.1]{ATG} instead uses
spectral functionals and a relative Frobenius error. We give both
routes to Lemma~\ref{lem:tp-finite} in Appendix~\ref{sec:planarcheck}.

Place the indices of a finite complex array at finitely many sites
in the Euclidean plane, grouping all indices at a given site.
Each index ranges over a finite nonempty set.
A wire of size $d$ between two sites is the tensor
$\sum_{i=1}^d e_i\otimes e_i$ there. Its cost is distance times
$\log d$. A restriction applies a linear map separately at each
site, allowing contractions of colocated indices. The cost of a
product of wires is the sum of their costs. Auxiliary sites are
allowed. Say that $\operatorname{TP}(Z,a)$ holds if, for every
$\varepsilon>0$ and all sufficiently large integers $r$,
$Z^{\otimes r}$ is a sum of at most $2^{\varepsilon r}$ exact
restrictions, each from a product of wires of cost at most
$(a+\varepsilon)r$. Different summands may use different systems
of wires. There is no size bound on the coefficients of the linear
maps in a restriction.

In a target $Y$ we also permit an index copied to three sites,
$\sum_{i=1}^d e_i\otimes e_i\otimes e_i$, with nominal cost
equal to the semiperimeter of the triangle times $\log d$.
Sites may coincide. Costs add under finite products of pairs and
triples, and we allow sitewise reindexing. Denote the resulting
nominal cost by $w$. We use $\|\cdot\|_1$ for the entrywise
sum of absolute values.

\begin{theorem}[OpenAI, {\cite{Robust}}]\label{inp:planar}
Fix such a target $Y$ of nominal cost $w$ and choose integers
$u,v\ge0$, real $g>0$, $h\ge0$ with $uh<vg$. Then for all sufficiently
large integers $r$ there are no arrays $Z_r,A_r$ of the format of
$Y^{\otimes r}$ satisfying all three conditions
\begin{align*}
 &\operatorname{TP}(Z_r,(w-g)r),\qquad
                    \operatorname{TP}(A_r,(w+h)r),\\
 & Z_r\in 2^{-ur}\Z,\qquad A_r\in 2^{vr}\Z
                                      \quad\text{entrywise},\\
 &\|Y^{\otimes r}-Z_r-A_r\|_1\le2^{-r}.
\end{align*}
\end{theorem}

\paragraph{Source identification.}
The Lean theorem \texttt{RobustPrice.assembled} belongs to the namespace
\texttt{OAI.NumberTheory.\allowbreak Transcendence.\allowbreak Tensor}.
We use the \texttt{obstruction} field of \texttt{RobustPrice}.
The predicate \texttt{IsTarget} describes the products above,
and \texttt{TP} uses \texttt{ShortSupply} with a separate wire
product for each summand. In the notation of the source our
$(r,Z_r,A_r)$ are $(n,Z,D)$. All parameters of the target and
the four numbers $u,v,g,h$ are fixed before $r$ tends to infinity.
The precise declarations are listed in \cite{Robust}.

\begin{lemma}[The finite-scale consequence]\label{lem:tp-finite}
Let $t=t_{\rm pow}$, $q=\lceil mD^{a_{\rm sc}/2}\rceil$ and
$Y=T_{\rm id}^{\otimes t}$.
For all sufficiently large $m$ in a sequence as above, there is no
decomposition $Y=A+Z+E$ such that
\begin{enumerate}
\item $A$ is entrywise in $2^q\Z$, $Z$ is entrywise in $2^{-m}\Z$
and $\|E\|_1\le2^{-U^{350}}$,
\item $Z$ is a sum of at most $2^{O(U)}$ scalar multiples of
$t$-th powers of compressed models. In these models the entries
may be varied arbitrarily subject to the block identities and
the bounds on correction ranks, with no further norm restriction.
\end{enumerate}
\end{lemma}

We prove this consequence in Section~\ref{sec:planarcheck}.
The proof uses the placement and repeated-block argument of
\cite[Section 5]{LGK}. Crucially, the extra power $r$ in
Theorem~\ref{inp:planar} tends to infinity for a \emph{fixed}
sufficiently large $m$. No uniform threshold in the theorem
from the Lean source is needed.

\subsection{Trace and rounding in division fields}
\label{sec:obs-trace}

We use a totally imaginary field $K=K_N$ with
$[K:\Q]+\operatorname{rd}(K)\le m^{O(1)}$. The joint size in
Section~\ref{sec:crt} controls the largest archimedean log
absolute value and the logarithm of the normalized norm
$\nu(\mathfrak a)=(\mathrm N\mathfrak a)^{1/[K:\Q]}$ of the
integral denominator ideal $\mathfrak a$. We include the proof
of the trace step because division fields in this paper are more
general than the radical fields of \cite{LGK}.

\begin{proposition}[Trace obstruction, after {\cite[Propositions 4.2 and 4.3]{LGK}}]
\label{inp:obs}
Let $K$ range over a sequence of fields as above.
Suppose the entries of $T$ over $K$ have joint logarithmic size
$mR^{O(1)}$ in the sense of Section~\ref{sec:crt}, and
\[
 \|\sigma_0 T-T_{\rm id}\|_{\fs}/\|T_{\rm id}\|_{\fs}
                                      \le 2^{-U^{400}}.
\]
Either of the following further requirements precludes a sequence
as $m\to\infty$.
\begin{enumerate}
\item At complex places different from the distinguished place
of total weight at least $D^{-a_{\rm sc}}$, the tensor is within
absolute Frobenius error $2^{-P}$ of compressed models.
\item At places $v\mid p$ of total weight at least $D^{-a_{\rm sc}}$,
one has an entrywise approximation
\[
 \left\|T^{\otimes t_{\rm pow}}-\sum_j c_{vj}
                   T_{vj}^{\otimes t_{\rm pow}}\right\|_v\le2^{-P}
\]
with $c_{vj}\in K_v$ arbitrary, at most $2^{O(U)}$ terms for each $v$,
and $T_{vj}$ over $K$ of joint size $PR^{O(1)}$. Each $T_{vj}$ at
every complex embedding admits a compressed model with absolute
Frobenius error $2^{-PR^{C_*}}$ for every fixed $C_*>0$.
\end{enumerate}
\end{proposition}

The estimates on families of samples are uniform in all places,
embeddings and nodes being used.

\begin{proof}[Proof of Proposition~\ref{inp:obs} from Theorem~\ref{inp:planar}]
We adapt the trace and rounding argument of \cite[Section 6]{LGK}.
Keep $t,q,Y$ as in Lemma~\ref{lem:tp-finite}. We have
\[
       U^{O(1)}mR^{O(1)}=o(q),\qquad q=o(D^{-a_{\rm sc}}P).
\]
Write $H=1+\max_\sigma\|\sigma(T)\|_{\fs}$. Then
$t\log H+t\log\nu(\mathfrak a)\le mR^{O(1)}$, including the
contribution from the number of entries. At the distinguished place use the much smaller bound
$\|\sigma_0(T)\|_{\fs}\le 2^{O(U)}$ from the initial approximation.
For $\varepsilon=2^{-U^{400}}$ one has
\[
 \big\|\operatorname{Re}((\sigma_0 T)^{\otimes t})-Y\big\|_{\fs}
    \le ((1+\varepsilon)^t-1)\|Y\|_{\fs}
    \le2^{-U^{390}} .
\]
The real part is taken after the power. This estimate uses
$\log\|Y\|_{\fs}=O(U^{101})$. We do not use $H^t$ on this error.

We first construct $A\in 2^q\Z$ entrywise and a real tensor $Z'$
such that $\|Y-A-Z'\|_{\fs}\le2^{-U^{380}}$. The latter tensor
$Z'$ is to be a sum of $\le 2^{O(U)}$ scalar multiples of powers of
compressed models, paired by complex conjugation, with the scalar
log moduli bounded by $m^{O(1)}$. For the trace multiplier $\xi$
the archimedean targets are $1/2$ at the distinguished complex
place and zero elsewhere, with one embedding per place. The
factor $1/2$ accounts for the conjugate embedding in the trace.

In case (1) take $\xi\in2^q\mathfrak a^t$, with approximation
radii $2^{-q}$ except for $2^{P/3}$ at the selected places.
The log of the weighted product of radii is at least
$D^{-a_{\rm sc}}P/3-q$. By Lemma~\ref{lem:crt-cover} the required
lower bound is $q+t\log\nu(\mathfrak a)+O(\log m)$, so the
approximation exists. Use
\[
 A=\Tr_{K/\Q}(\xi T^{\otimes t}),\qquad
 Z'=-\sum_{\sigma\text{ selected}}\sigma(\xi)\,
                                Z_\sigma^{\otimes t}.
\]
The sum includes complex conjugates. For one embedding in each pair
choose a model, then use its complex conjugate for the other.
The symbol $Z_\sigma$ denotes the
approximating model. The absolute error relative to the real part
above is at most
$[K:\Q](2^{-q}H^t+2^{-2P/3}tH^{t-1})$ by telescoping.
This is at most $2^{-q/2}$ for large $m$, since $t\log H=o(q)$ and $q=o(P)$.

In case (2) take radius $2^{-q}$ at every complex place.
Enlarge the ideal $2^q\mathfrak a^t$ at each selected $v\mid p$
by multiplying it locally by $p^{-\lfloor P/(3\log p)\rfloor}$.
This saves at least $D^{-a_{\rm sc}}(P/3-\log p)$ in the log
normalized norm, enough for Lemma~\ref{lem:crt-cover}.
The new multiplier has $|\xi|_v\le2^{P/3}$ at these places.
For each sample use its own denominator ideal $\mathfrak a_{vj}$
and set $\mathfrak b_{vj}=2^q\mathfrak a_{vj}^t$. Choose
$\lambda_{vj}\in K$ congruent to $\xi c_{vj}$ modulo
$\mathfrak b_{vj}$ at $v$ and to zero modulo $\mathfrak b_{vj}$
at every other finite place. These prescriptions define one
coset of $\mathfrak b_{vj}$, by clearing a temporary local
denominator, applying the Chinese remainder theorem and then
dividing back. Apply Lemma~\ref{lem:crt-cover} to this coset.
With zero targets and equal radii we may require
$\log^+|\sigma(\lambda_{vj})|\le PR^{O(1)}$ uniformly, since
$\log\nu(\mathfrak b_{vj})\le q+tPR^{O(1)}$.
No bound on the local coefficients enters.

Now take
\[
 A=\Tr_{K/\Q}\left(\xi T^{\otimes t}
                   -\sum_{v,j}\lambda_{vj}T_{vj}^{\otimes t}\right).
\]
Before the trace the entries belong to $2^q\mathcal O_K$.
This follows immediately at the other finite places. At a
selected place reduce modulo $2^q\mathcal O_{K_v}$. The remaining
error has absolute value at most $2^{-2P/3}$, sufficient also
at $p=2$. Choose models $Z_{\sigma vj}$ of $\sigma T_{vj}$
and put
\[
                Z'=\sum_{\sigma,v,j}\sigma(\lambda_{vj})
                                      Z_{\sigma vj}^{\otimes t}.
\]
Again use conjugate models in pairs, which is possible since
the data being approximated are algebraic.
There are at most $[K:\Q]^2 2^{O(U)}=2^{O(U)}$ summands.
By telescoping again, the cost of these replacements is at most
$2^{-PR^{C_*}+PR^{O(1)}}$, where the $O(1)$ depends only on the
sample sizes and the bounds for the lifts. We choose $C_*$ after
fixing those bounds. The remaining error is at most
$[K:\Q]2^{-q}H^t$ in addition to the error at the distinguished place.
Together the two replacement errors are at most $2^{-q/3}$ for large
$m$, on increasing $C_*$ if necessary. This proves the asserted
bound for $A,Z'$ since $q$ dominates every power of $U$.

It remains to impose the dyadic denominator on $Z'$. Regard its
entries as integer polynomials in all model parameters, the outside
scalars and the two factors of each rank correction. Use the same
parameters on each of the identical blocks and on all copies in
a power. Take the first factor of a correction to have orthonormal
columns for the initial numerical choice. The log absolute values
of the parameters are $m^{O(1)}$, the degrees are at most
$d'=1+t(2+2n)$, and the log coefficient sums are $U^{O(1)}$
by counting the matrix indices. Round conjugate parameters in
pairs to $s'=2^U$ binary fractional places. The total Frobenius
error is at most $2^{-s'+m^{O(1)}}$. Replace the radix by a common
indeterminate $X$ in all signed finite binary expansions. The new
array is a Laurent polynomial $\sum_{|j|\le s'd'}Z_j X^j$ with
integer coefficients by conjugation. Its coefficient norms are
$\le 2^{U^{O(1)}}$ because each parameter has digit sum at most
$4s'+2$. Evaluating at two and discarding the terms with $j<-m$
costs at most $2^{-m+U^{O(1)}}$, hence gives a dyadic tensor $Z$
with $\|Y-A-Z\|_1\le 2^{-U^{350}}$. Indeed passing from Frobenius
norm to entrywise sum costs only $O(U^{101})$ bits and $m$ dominates
every fixed power of $U$.

The operation on the Laurent polynomial is one linear functional
common to every entry. It is a linear combination of $2s'd'+1$
evaluations at nonzero complex numbers by interpolation.
Every evaluation preserves all model dimensions, block repetitions
and rank factorizations. We obtain a sum with only $2^{O(U)}$
terms, in contradiction with Lemma~\ref{lem:tp-finite}.
\end{proof}

\subsection{Character matrices and the two estimates for the operators}
We describe exactly the parts of \cite[\S\S7--9]{LGK} used here.
Let $C$ be an invertible complex matrix on $V_\C$ with both norms
bounded by $m^{O(1)}$ and $\tau=2\pi\mathrm i$. Let $H_{\dR}$
be a tensor on $\mathbf L_\C$ of norm at most $m^{O(1)}$.
Use
\[
       h=(\tau C^{-1})^{\otimes k}H_{\dR}.
\]
Initially $C=C_{\rm alg}$ and $H_{\dR}=e^{\otimes k}$.
The interpolation algebra is $\C^S[u]/(u^m)$, with columns
\begin{equation}\label{eq:characters}
 [f](\lambda,u)=\exp(\tau f(\lambda)/N)\exp(u f(h)),
                  \qquad f\in[0,N)^b\cap\Z^b .
\end{equation}
The term \emph{conditioned} will mean that these columns form a
basis with both change-of-basis log norms $O(m\log m)$, which
suffices for the estimates in \cite{LGK}.

The auxiliary registers in Section 7 of that paper are jets of total
degree $<J=\lceil mR^{40}\rceil$ at each point of $V/NV$. Put
$L_1=\lceil X_{\rm sc}^3\rceil$ and $J'=\lceil mR^{20}\rceil$.
There are $k$ groups of $L_1$ jets. A selection takes at most one
jet per group. Each of the $L_1^k$ full selections has one copy of
\eqref{eq:characters}. Each proper selection $c$ uses all of
$V^{\otimes |c|}/N$ and independent variables in $V_\C^{\otimes|c|}$,
truncated at combined degree $<J'$ for all proper selections.

For use in checking algebraicity we recall the two factors of
$\Theta_\pm$ of that construction. The Fourier factor multiplies by
$\exp(\pm\tau\sum_c r_c(\lambda_c)/N)$, where $r_c$ is the tensor
product of the selected jet frequencies. The other factor is
$\exp(\pm\sum_c u_c(\partial))$. Here $u_c(\partial)$ contracts
one derivative in each selected jet against the auxiliary variables
for a proper selection, and against $u H_{\dR}$ for a full selection.
It is multiplication by the empty selection variable for the empty
selection. One differentiates the truncated representatives.
No entry of $C$ occurs in either matrix. The jet characters are
\[
        \exp\big(\tau r(\theta+C^{-1}\xi)\big)\pmod{(\xi)^J},
 \qquad r=q+Ni,\quad q\in[0,N)^d\cap\Z^d,\quad i\ge0,\quad |i|_1<J .
\]
In this basis the formal derivative multiplier in a full selection
is exactly $r_c(h)$. The error due to differentiating truncated
representatives has normalized rank at most $R^{-18}$ by
\cite[Lemmas 7.1 and 7.2]{LGK}. Those lemmas allow a general
$C,H_{\dR}$ in their analytic assertions. The algebraic height bound
for $\Theta_\pm$ used here follows directly from the formulas.
If $H_{\dR}$ is evaluated from a fixed polynomial over $F$ at integers
of size $m^{O(1)}$, its common denominator is fixed and its conjugate
sizes are polynomial. The exponential truncates before
$J'+L_1^k m$, and at each residue $q$ all character lifts $q+Ni$ span
the Fourier character at $q$ tensored with the entire jet space.
Once all finite selection labels $\lambda_c$ are fixed,
the finite factor is scalar on each such joint block, so commutes
with the differential operator and has denominator dividing
$N^{dkL_1}$. If $c$ clears the entries of $H_{\dR}$, a common
denominator for both couplings is
$N^{dkL_1}c^{T_\partial}T_\partial!$, $T_\partial=J'+L_1^k m$.
Thus the joint logarithmic size and the local log norms above $p$
are $mR^{O(1)}$, including at $p=2$.

If a conjugation acts on $\mu_N$ by $\kappa$ and the grid labels
are changed by $g\in\GL_d(\Z/N\Z)$, the finite frequency becomes
$\kappa r\circ g^{-1}$. Consequently the correct change of selection
labels is
\begin{equation}\label{eq:relabel}
          \lambda_c\longmapsto \kappa^{1-|c|}g^{\otimes |c|}\lambda_c.
\end{equation}
On full selections the scalar unit preserves every subgroup.
Thus $S$ is changed to $g^{\otimes k}S$.

\begin{proposition}[Construction and compression, after {\cite[Sections 7--9]{LGK}}]
\label{inp:operators}
Keep the state and the couplings just specified. A chain means
a product $A_{\rm out}A_{n,z_n}\cdots A_{1,z_1} A_{\rm in}$
with each station a sum of at most $3R$ scalar multiples of
bounded-length words in the couplings and single-jet shifts,
plus a correction of negligible normalized rank. The construction
in (1) uses the dimensions specified in its proof. Use those
same dimensions in (2).
\begin{enumerate}
\item With a conditioned matrix \eqref{eq:characters}, algebraic
$\Theta_\pm$ over $K_N$ of joint size $mR^{O(1)}$ and approximants to the character shifts of steps of
sup norm $\le m$, a sharpening of \cite[Lemma 8.1]{LGK} produces
a tensor $T$ satisfying the initial size and approximation
conditions of Proposition~\ref{inp:obs}. The shift approximation at the
distinguished embedding may have an error of operator norm
$\le2^{-mR^{T_*}}$ for any sufficiently large fixed $T_*$, in
addition to an error of normalized rank $O(R^{-30})$. All shift
operators are defined over $K_N$ and must have joint logarithmic
size $mR^{O(1)}$. In the finite-place application we require the
same logarithmic bound separately at each place above $v_0$.
\item Suppose a rational subspace $W\subset\mathbf L_\Q$ satisfies
\begin{equation}\label{eq:gap}
 \begin{gathered}
       w=\dim W>0,\qquad B(W)=D^{o(1)},\\
       \dist(h,W_\C)\le 2^{-m^4},\qquad d_W(S)\ge D .
 \end{gathered}
\end{equation}
In a chain of this format, assume each shift operator admits
the frequency localization of Lemma~\ref{lem:complex-localization} at every fixed
precision exponent, using the same matrix $C$ that defines $h$
and the same boxes for every occurrence on a given
jet register, up to an additional $O(R^{-30})$ fraction of
the rank. The endpoints, coefficients, corrections and shift
operators have log norms at most $PR^{O(1)}$ in the original bases.
These bounds on the complete operators are uniform in the family
and independent of the final precision demanded of the compressed
models. The frequency boxes and the bounds for the separated
parts may depend on this final precision.
Then the chain has compressed models to the precisions of
Proposition~\ref{inp:obs}(2), by the argument of \cite[Theorem 9.1]{LGK}.
\end{enumerate}
\end{proposition}

\begin{proof}
We give the derivation in some detail to isolate the hypotheses on
the shifts. The argument follows \cite[Sections 7--9]{LGK}. Write
$\mathscr D$ for the dimension of the common state. The jet factors
and the proper selections together have dimension $H_0$, with
\begin{equation}\label{eq:opcost}
 \mathscr D=N^{bL_1^k}H_0,\qquad
 \log H_0=O_k(L_1^{k-1}X_{\rm sc}).
\end{equation}
Indeed the proper selections contribute a total of
$p_0=(1+dL_1)^k-(dL_1)^k$ scalar variables, including the empty
selection. More precisely
\[
 H_0=\left(N^d\binom{J-1+d}{d}\right)^{kL_1}
      N^{p_0}\binom{J'-1+p_0}{p_0}.
\]
Bounding the proper indices separately gives the stated estimate.

\paragraph{Jet basis and errors from differentiation.}
For a grid variable $\theta$ the character jet of frequency $r$
is $\chi_r=\exp(\tau r(\theta+C^{-1}\xi))$ truncated below $J$.
Group the frequencies $r=q+Ni$ by their residue $q$. After finite
Fourier transform in the labels, divide out the common exponential
for each $q$ and set $Y_\alpha=\exp((\tau NC^{-1}\xi)_\alpha)-1$.
The remaining columns $(1+Y)^i$ give a basis by the triangular
binomial change. Both changes of basis have log norm $O(J\log m)$
per jet factor by the truncated exponential, logarithm and binomial
inversion formulas. In the variables $t=\tau NC^{-1}\xi$
the order-$J$ exponential and logarithm series have coefficient
sums $O(1+\log J)$. A product of fewer than $J$ of these costs
$(C'(1+\log J))^J$ in coefficient sum. Truncate by total degree
before the linear substitution between $t$ and $\xi$, which
then costs only $m^{O(J)}$. A shift by $v$, $\|v\|_\infty\le m$, agrees
with the shift inside $Ni+[0,N)^d$ on all but an $O_d(m/N)$
fraction of columns.

On the corresponding product of jet columns the ideal coupling
is multiplication in the interpolation factors by
\[
 \exp\!\left(\pm\frac{\tau}{N}\sum_c r_c(\lambda_c)\right)
 \exp\!\left(\pm\sum_c r_c(\eta_c)\right),
 \qquad
 \eta_c=\begin{cases}
       u_c h & c\text{ full},\\
       (\tau C^{-1})^{\otimes|c|}u_c & c\text{ proper}.
       \end{cases}
\]
For a full selection $u_c$ here means its scalar Taylor variable.
The derivative exponential in $\Theta_\pm$ realizes this formula
exactly before jet truncation. The only possible difference comes
from terms of jet degree at least $J$ brought down by at most
$T_\partial=J'+L_1^k m$ derivatives per jet. Its image lies in
the common last $T_\partial$ layers of at least one jet, so its
normalized rank is at most $kL_1d T_\partial/J\le R^{-18}$.
The bound uses
$1-\binom{J-T-1+d}{d}/\binom{J-1+d}{d}\le dT/J$.
The two operators have log norm $mR^{O(1)}$ in either basis
by the same degree bounds and the polynomial size of each frequency.

\paragraph{From mixed differences to a chain over $K_N$.}
Given a full selection, shift its frequencies by prescribed $v_i$
on a subset of its $k$ factors, use the ideal coupling with sign
$(-1)^{k-\#\text{subset}}$ and undo the shifts. Multiply the
resulting words over all subsets. Multilinearity in the $r_i$
cancels every other selection and leaves multiplication by
$[v_1\otimes\cdots\otimes v_k]$ in this one. Crossing a jet cube
costs normalized rank $O_k(m/N)$. For a coordinate covector
$\omega$ of $\mathbf L$ we obtain $[u\omega]$ for any
$|u|<N$ in a word of length bounded in terms of $k$.
For each base-$m$ digit of $|u|$ in place $a$ use one signed
digit, $a$ copies of the multiplier $m$ and $k-1-a$ copies
of $1$ in the corresponding coordinate covectors. The product
over digits adds the frequencies. Comparing this last translation
on the columns $[f]$ with cyclic translation in the cube costs
a further $|u|/N$ fraction of the rank.

Take the Fourier transform in the labels of the conditioned basis
$[f]$ on each full selection, so these cyclic operations are
diagonal with entries $\exp(\tau u\theta_i)$ for
$\theta_i\in[0,1)\cap N^{-1}\Z$. Set
\[
 n_1=\lfloor\log(N/R^{20})\rfloor,\quad
 n=b L_1^k n_1,\qquad d_0=H_0\lfloor N/2^{n_1}\rfloor^{bL_1^k}.
\]
Keep $\lfloor N/2^{n_1}\rfloor$ values from each interval of the
dyadic partition of length $2^{-n_1}$ in every coordinate.
The endpoint maps insert and extract these coordinates of the
basis. Thus the word records their initial bits and the remaining
indices form the data index. The log size difference
$\log\mathscr D-n-\log d_0$ is $O(bL_1^k R^{-20})$, and
$n+\log d_0\le U/2$ for large $m$ by \eqref{eq:opcost}.

For each bit $a$ convolve the indicator of either half interval
on the circle with the normalized kernel
\[
 K_b(t)=\frac{\cos^{2b}(\pi t)}
                   {\int_0^1\cos^{2b}(\pi u)\,\dd u},
                 \qquad b=\lfloor R/2\rfloor
\]
where $b$ in this display is local. Evaluate the resulting test
at $2^{a-1}\theta_i$. Its Fourier coefficients have modulus at
most one and the frequencies before dilation are bounded by
$\lfloor R/2\rfloor$. Thus fewer than $3R$ cyclic terms suffice
with $|u|\le N/R^{19}$. The normalizing integral is
$\gg R^{-1/2}$ by integration near zero. For
$\dist(t,\Z)\ge R^{-1/3}$ the numerator is
$\le\exp(-cR^{1/3})$ by the quadratic bound on the cosine.
The error in the test is therefore $\le 2^{-c'R^{1/3}}$ off the
$R^{-1/3}$ neighborhoods of the jumps.

We strengthen the test at this point compared with one using
only average error. On the \emph{entire} Fourier basis, at each
station replace the values in these neighborhoods by the exact
bit indicators. The rank of this change divided by $\mathscr D$
is $O(R^{-1/3}+R^{-20})$. Indeed each inverse image has
$O(2^{n_1})$ intervals and the full one-coordinate grid has
discrepancy at most $1/N$ per interval. These diagonal changes
are combined with the other rank corrections below. No words
or whole dyadic intervals are lost. After the change, the tests
for the two symbols are nonnegative and sum to one, and the
error is uniformly $\le2^{-c'R^{1/3}}$. For each retained input
the output has unchanged endpoint label, and the entries in the
words form a probability vector whose mass at the correct word
is at least $1-n2^{-c'R^{1/3}}$. Hence the whole intended array
has absolute $\ell^1$ error $\le 2^{n}d_0\,2n2^{-c'R^{1/3}}$.
This is $o(2^{-U^{400}})$ since $R$ dominates every fixed power
of $U$.

It remains to encode those tests using actual shifts. At
$\sigma_0$ first replace every shift by its part after discarding
the given low-rank error and replace every coupling by its ideal
version. Rank telescoping pays for these changes. Before choosing
$T_*$ bound the log norms of the exact shifts, ideal couplings,
intended endpoints and intended tests by $mR^{C_1}$. This is
possible by conditioning and the basis estimates. The remaining
shift errors now telescope in norm, through bounded-length words,
at cost at most $2^{-mR^{T_*}+O_k(mR^{C_1})}$ per station.
The discarded matrices may have substantially larger norm and
are kept out of this telescoping estimate. Together with the
cube crossings we pay normalized rank at most
\[
 O_k\big(R(R^{-30}+R^{-18}+m/N+R^{-19})+R^{-1/3}\big)\le R^{-1/4}.
\]
Round a factorization of the negative of this aggregate rank error,
as in Lemma~\ref{lem:crt-lift}, and round the Fourier coefficients
and both endpoint maps to Gaussian dyadics. The rank bound is
preserved at all embeddings. Take $T_*>C_1+3$, then take the
rounding precision $mR^{C_2}$ with $C_2$ large enough to absorb
the log norms of the discarded terms, their factors and the
actual word products, all $mR^{O(1)}$. At $\sigma_0$ the resulting
station is within $2^{-mR^{T_*}+O_k(mR^{C_1})}$ of the intended
test. Using the intended norms to telescope in the chain costs
only $O(U mR^{C_1}+U)$ bits, including the Frobenius loss.
This Frobenius error is $o(2^{-U^{400}})$, as required in (1).

The denominator ideals and archimedean bounds for all constituent
matrices give the joint size by multiplication. There are only
$O_k(UR)$ occurrences, and a path expansion in the matrix indices
costs $O_k(U^2)$ bits in each entry. The same bound $mR^{O(1)}$
for the local log norms holds above $v_0$ provided it holds for
the initial shifts and the algebraic couplings, since the remaining
data are dyadics of this size. This proves (1).

\paragraph{Reduction to short translations.}
For (2) we telescope first in norm and only then in rank.
For every complete shift $L$ use the common frequency boxes
of Lemma~\ref{lem:complex-localization} and write
\[
  \widehat L=L+\epsilon_L=B_L+E_L,\qquad
                \|\epsilon_L\|\le 2^{-PR^{C_3}} .
\]
Here $B_L$ preserves the boxes and $E_L$ includes both the
localization rank error and any additional low-rank terms.
Use $\widehat L$ as a whole for the norm estimate. Its norm
is at most $\|L\|+1$, independently of how its two pieces depend
on $C_3$. Likewise, writing $B_\pm(h)$ for the ideal coupling, use
$\widehat\Theta_\pm=\Theta_\pm+B_\pm(h')-B_\pm(h)$
for any $h'\in W_\C$ at distance $\le 2^{-m^3}$ from $h$. The exponential has fewer than
$T_\partial$ powers and polynomially bounded linear coefficients.
Differentiating with respect to $h$ gives a Lipschitz constant
$2^{mR^{O(1)}}$ in the original basis even including the jet basis
changes. The cost is thus at most $2^{-m^2}$ in norm. The total
cost, with localization precision $2^{-PR^{C_3}}$, is bounded by
\[
          (2^{-m^2}+2^{-PR^{C_3}})2^{PR^{O(1)}} .
\]
The implicit exponent is independent of $C_3$ because complete
operators, with their corrections, are used here. Choose $C_3$
sufficiently large for the desired accuracy. All later basis
changes are exact, with the endpoints changed as well.
Now replace $\widehat L$ by $B_L$ and $\widehat\Theta_\pm$
by $B_\pm(h')$, carrying the differences as station corrections.
Rank telescoping uses no estimate on the separate norms.

In one product of jet boxes write $r_j=\rho_j+\Delta_j$ with
$\rho_j$ the integral corner. For both finite variables and
Taylor arguments use the triangular transformation
\[
 \eta_q'=\sum_{c\supseteq q}\rho_{c\setminus q}
                    \mathbin{\lrcorner}\eta_c,\qquad
          \sum_c r_c(\eta_c)=\sum_q\Delta_q(\eta'_q).
\]
The notation contracts the missing tensor slots with the corner
frequencies. Full selections are unchanged. Proper finite labels
run over their whole modules, so the finite transformation is
a permutation. The proper Taylor variables change affinely over
the ring of the full Taylor variables. The inverse is obtained by replacing every corner by its negative,
by the binomial cancellation for subsets of a given selection.
Both substitutions preserve the representatives of proper degree $<J'$.
In comparing multiplication before and after this substitution,
a discarded monomial of degree $\ge J'$ can reappear only in the
last $L_1^k m$ proper layers. Every unit of degree lost uses a full
Taylor variable. More explicitly, if $S_0$ denotes substitution,
$\Pi_0$ the truncation and $M_0$ multiplication before truncation,
then on truncated representatives
\[
 S_0\Pi_0M_0S_0^{-1}=\Pi_0 S_0M_0 S_0^{-1}
                   -\Pi_0 S_0(1-\Pi_0)M_0 S_0^{-1}.
\]
The pre-truncation substitution is well defined since the ideal
of the full Taylor variables has power $L_1^k(m-1)+1$ equal to zero.
The number of proper variables is $O_k(L_1^{k-1})$,
so the same layer count as above costs
$O_k(L_1^{2k-1}m/J')\le R^{-18}$ in normalized rank.
Both changes have log norm $mR^{O(1)}$ by triangularity with at
most $k+1$ levels and polynomially bounded coefficients.
The change is constant on the whole product of boxes, so it
commutes with each localized shift on a jet factor. The resulting
translations on each full selection have frequency
$f=\pm\Delta_c$, bounded by
$(PR^{O(1)})^k\le ND^{2a_{\rm sc}k+o(1)}$.

\paragraph{The common repeated blocks.}
Put $T_W=S\cap W_N$ and $d'=d_W(S)$. Choose a basis attaining
$B(W)$ and use its reduction for coordinates on $W_N$. On a coset
$\lambda_0+T_W$ use vectors
\[
 E_\nu(\lambda,u)=
      \exp(\tau\nu(\lambda)/N)\exp(u\nu(h')),\qquad
                  \lambda\in T_W,\quad \nu\in\Z^w .
\]
The short translation acts by $\nu\mapsto\nu+\bar f$ times
$\exp(\tau f(\lambda_0)/N)$, where $\bar f$ is the restriction
to the chosen basis of $W$. The scalar is independent of $\nu$.
The dimension of the coset space is $m|T_W|=d'N^w$.
Use $d'$ disjoint cubes of frequencies of side $N$ translated
by multiples of $N$. They give exactly $m$ frequencies above
each character of $T_W$, since every character extends to $W_N$
with exactly $N^w/|T_W|$ choices per cube. Arrange them into
boxes of side $q'N$,
$q'=\lfloor D^{1/(2w)}\rfloor$, leaving at most one incomplete.
There are $J_0=\lceil d'/(q')^w\rceil$ boxes, and the frequencies
can be chosen of polynomial size.

Choose $h'$ by perturbing the projection of $h$ by at most
$2^{-2m^3}$ independently in each real lattice coordinate.
Uniform random perturbations separate all distinct node values
$\nu(h')$ by at least $2^{-m^4}$ for some choice, since the
probability of a failure for each distinct pair is
$O(2^{2m^3-m^4})$ and the set of pairs has polynomial size.
The basis bound ensures $\|h'-h\|\le 2^{-m^3}$, and inversion
on a nonzero integral minor shows that its lattice coordinates
are polynomially bounded. Use the same perturbation and box
arrangement on every coset and product of jet boxes. Fourier
transformation on $T_W$ leaves Vandermonde blocks on these
nodes. Both basis changes have log norms $m^{O(1)}$ by Lagrange
interpolation. This less precise estimate is sufficient because
there is no further approximation in norm.

Pad the last box by zeros, extending the actual operators and the
endpoints by zero on the added coordinates. Approximate each
translation by its cyclic version in every box, keeping its
coset scalar. Restriction to the chosen basis gives
\[
 \|\bar f\|_\infty\le b B(W)\|f\|_\infty
                 \le ND^{2a_{\rm sc}k+o(1)}.
\]
Thus the normalized rank paid for crossing the boundary or using
the last box is
\[
 O\big(D^{2a_{\rm sc}k+o(1)}/q'+(q')^w/d'\big)
                         \le D^{-1/(3w)}.
\]
Here $2a_{\rm sc}k=1/(50b)\le1/(50w)$. Extend the main jet
multipliers by the identity on the padded interpolation factor.
The padding ratio over all full selections is at most
$(1+D^{-1/2})^{L_1^k}$. The extra rank fraction is therefore
negligible, also for an empty word whose zero extension is a
projection. Fourier transform within each box. The eigenvalues
of the cyclic translations now depend on the coset and its mode
but are identical for all box numbers. All main actions consequently
have the required repeated blocks with
\[
 A_0=(|S/T_W|(q'N)^w)^{L_1^k},\qquad
 I_0=J_0^{L_1^k}
\]
and auxiliary size $H_0$ of \eqref{eq:opcost}. Rank errors remain
negligible after summing over $L_1^k$ selections and $O_k(R)$
letters per station. Endpoint and full matrix log norms are
$m^{O(1)}$ by the basis bounds. Main parts have that bound by
localization, the proper Taylor exponentials and the unitary
cyclic shifts, hence so do their differences from the full
matrices. Finally
\[
 \log I_0\ge\tfrac12 L_1^k\log D,\qquad
 \log d_0+\log H_0
      =O_k(L_1^{k-1}X_{\rm sc}+L_1^k\log R)=o(\log I_0).
\]
Together with the log size difference before padding and the
padding ratio, these are the two dimension inequalities.
This proves (2).
\end{proof}

\subsection{Two consequences for the elliptic grid}
The two statements below have different logical roles.
Lemma~\ref{lem:conj} constructs a contradiction with the complex
part of Proposition~\ref{inp:obs} using only the original grid.
It will be used in Section~\ref{sec:iw-conditioning} to construct
the subgroups required in the second statement. Only
Proposition~\ref{prop:transfer} uses the polynomial family of local
samples.

The character approximation and simultaneous height bounds needed
in what follows are proved in the next two sections. We isolate
the implications here to make the order of dependence explicit.

\ifdim\dimexpr\pagegoal-\pagetotal\relax<14\baselineskip\newpage\fi
\begin{lemma}[Conjugation criterion]\label{lem:conj}
Let $m\to\infty$ with $N=m^k$ and $p\nmid N$, using the scales
at the start of Section~\ref{sec:transfer}. Take the original
grid over $K_N$ of Lemma~\ref{lem:crt-field}, with
$h=(\tau C_{\rm alg}^{-1})^{\otimes k}e^{\otimes k}$. At each level let
$S\subset\mathbf L/N\mathbf L$ have index $m$ and suppose that
$(S,h)$ is conditioned on the original grid. Choose one nonzero
rational subspace $W=W(m)\subset\mathbf L_\Q$, common to all
embeddings at that level, such that
\[
       \log B(W)=o(\log D),\qquad \dist(h,W_\C)\le 2^{-m^4}.
\]
For an embedding $\sigma:K_N\hookrightarrow\C$ agreeing with
$\sigma_0$ on $F$, let $g_\sigma$ be the action of
$\sigma_0^{-1}\sigma\in\Gal(K_N/F)$ on the grid. Put
\[
 \Sigma_m=\left\{\sigma:K_N\hookrightarrow\C\ \middle|\
 \begin{array}{l}
 \sigma|_F=\sigma_0|_F,\quad \sigma\ne\sigma_0,\\
 d_W(g_\sigma^{\otimes k}S)\ge D
 \end{array}\right\}.
\]
Then $|\Sigma_m|/[K_N:\Q]<D^{-a_{\rm sc}}$ for all sufficiently
large $m$ in the sequence.
\end{lemma}
\begin{proof}
Pass to a subsequence on which
$|\Sigma_m|/[K_N:\Q]\ge D^{-a_{\rm sc}}$.
Lemma~\ref{lem:complex-moves} and
Proposition~\ref{prop:crt-repair} give the shift estimates for
the construction. By choosing the tube and block exponents large
enough we can take the exceptional fraction to be $O(R^{-30})$.
Apply Proposition~\ref{inp:operators}(1) to construct $T$.

The field $K_N$ is Galois over $F$ by Lemma~\ref{lem:crt-field}.
For $\sigma\in\Sigma_m$, conjugation over $F$ permutes the
algebraic grid. After relabeling, the original multipliers on
the retained blocks are evaluated on the same complex
uniformization with the same $C_{\rm alg}$. The algebraic
rank corrections retain their ranks under conjugation.
Equation~\eqref{eq:relabel} replaces $S$ by $g_\sigma^{\otimes k}S$.
All four conditions in \eqref{eq:gap} now hold. In particular,
the same basis of $W\cap\mathbf L$ gives
$\|\bar f\|_\infty\le b B(W)\|f\|_\infty$ for every such embedding.
Thus the box estimate is uniform on $\Sigma_m$.
Lemma~\ref{lem:complex-localization} and
Proposition~\ref{inp:operators}(2) give compressed models with
absolute Frobenius error at most $2^{-P}$.

Since $\sqrt{-1}\in F$, no two members of $\Sigma_m$ represent
the same complex place, and none represents the distinguished
place. Their total place weight is $2|\Sigma_m|/[K_N:\Q]$,
which is at least $D^{-a_{\rm sc}}$. This contradicts
Proposition~\ref{inp:obs}(1).
\end{proof}

\begin{proposition}[Finite-place criterion]\label{prop:transfer}
Choose the conditioned pair $(S,h)$ of
Proposition~\ref{prop:iw-basis} using Lemma~\ref{lem:conj}.
Let $\Gamma$, $\Gamma_p$ and $M_{\sigma,j}$ be as in
Section~\ref{sec:form}. There cannot be a fixed polynomial tensor
$H_{\dR}(\Gamma)\in\mathbf L\otimes F[\Gamma]$ satisfying both
of the following requirements.
\begin{enumerate}
\item $H_{\dR}(\Gamma_p)=e^{\otimes k}$.
\item At each complex embedding $\sigma$, for the integer samples
$j$ of Corollary~\ref{form:family}, the tensor
\[
       (\tau M_{\sigma,j}^{-1})^{\otimes k}
                        \sigma\big(H_{\dR}(j)\big)
\]
belongs to the complexification of a rational subspace of dimension
strictly between $0$ and $\dim W_0$. The subspaces may be chosen
from any fixed finite list.
\end{enumerate}
\end{proposition}

\begin{proof}
Use the same $T$ as in the conjugation criterion.
At each $v\mid v_0$ keep the finite Fourier factors, endpoints,
scalar coefficients and station corrections in the original basis.
In every differentiated full selection use $H_{\dR}(\Gamma)$.
Replace each shift by the polynomial operator of
Corollary~\ref{form:family}, including its fixed local correction.
Write $\mathcal T_v(\Gamma)$ for the tensor so obtained. By Corollary~\ref{form:family}, the low-rank correction is
a single constant matrix for this $v$. The polynomial part at
$\Gamma_p$ has error $\le2^{-30P}$ and the lifting error is
$\le2^{-40P}$. The first condition makes the full differentiated
couplings exact there. We obtain
\[
 \left\|\mathcal T_v(\Gamma_p)^{\otimes t_{\rm pow}}-
                      T^{\otimes t_{\rm pow}}\right\|_v\le 2^{-P}.
\]
Indeed the shift errors are at most $2^{-30P}$, all other local
log norms at the true value are $mR^{O(1)}$, and the number of
factors in a product, including the tensor power, is $O_k(U^{101})$.
Thus the bit loss is $o(P)$.

The entries after taking the tensor power have degree
$PR^{O(1)}=m^{1+o(1)}$ in a fixed number of variables. Interpolation
\emph{after} taking that power, on the Cartesian set of
Corollary~\ref{form:family}, yields exactly
\[
 \mathcal T_v(\Gamma_p)^{\otimes t_{\rm pow}}
                  =\sum_j c_{vj}\,\mathcal T_v(j)^{\otimes t_{\rm pow}}
\]
with $m^{O(1)}$ terms. There is no loss from a norm of a Lagrange
coefficient. At each integer sample the joint size of the tensor
is $PR^{O(1)}$ by the bounds for $\Theta_\pm$, the shifts and
the retained factors. Equation~\eqref{eq:relabel} accounts for
every change of finite labels. Proposition~\ref{prop:iw-basis}
gives $d_W(S')\ge D$ for every relabeled subgroup and every
subspace in the second requirement. The list is finite and fixed,
so $B(W)$ is uniformly bounded. The distance in \eqref{eq:gap}
is zero. Proposition~\ref{inp:operators}(2) applies by the
exact jet assertion of Proposition~\ref{form:main}.
Finally the places above $v_0$ have total weight
$[F_{v_0}:\Q_p]/[F:\Q]>0$. This contradicts
Proposition~\ref{inp:obs}(2).
\end{proof}

\subsection{A dimension cutoff for the finite-place argument}
\label{sec:transfer-cutoff}

We record the version of Proposition~\ref{prop:transfer} used when
the complex direction has additional equations. Fix \(d,k\), with
\(k\ge2\), before choosing the levels. Keep the full lattice
\(\mathbf L=V^{\otimes k}\), the integer \(b=d^k\), and the scales at
the start of Section~\ref{sec:transfer}, including \(a_{\rm sc}=1/(100bk)\).
Only the dimension threshold in the index test will change.

\begin{proposition}\label{prop:transfer-cutoff}
Let \(2\le b_*\le b\) be fixed. Use the scales
\eqref{eq:ord-scales}, in particular $D>1$ with
$\log D/\log R\to+\infty$. Suppose that along an unbounded
sequence with \(p\nmid N\) one has conditioned character matrices
for \(S,h\), and that
\[
        d_W(S')\ge D
    \qquad\text{if}\qquad 0<\dim W<b_*
\]
for all rational \(W\subset\mathbf L_\Q\) and every automorphic
image \(S'\) of \(S\). Assume the field bounds for
Proposition~\ref{inp:obs}, and the shift estimates of
Proposition~\ref{inp:operators}(1) with local log norms \(mR^{O(1)}\)
at places over a fixed \(v_0\mid p\).
At each such place suppose the shifts have polynomial substitutes
in a common fixed number of parameters \(\Gamma\), of degree
\(PR^{O(1)}\), with coefficients in \(K_N\), as follows.
\begin{enumerate}
\item At \(\Gamma_p\in F_{v_0}^{\,\dim\Gamma}\) they approximate
the original shifts entrywise to \(2^{-30P}\).
\item At integer nodes \(j\) of size \(m^{O(1)}\) off a fixed
algebraic hypersurface, they have joint size \(PR^{O(1)}\).
At each complex embedding, after a common linear relabeling, they
have the localization in Proposition~\ref{inp:operators}(2) for the same
matrix \(M_{\sigma,j}\) with both norms \(m^{O(1)}\).
Each main multiplier acts on its own jet register and by the
identity on the other registers. Additional corrections of normalized
rank \(O(R^{-30})\) and log norm \(PR^{O(1)}\) are allowed.
\end{enumerate}
Then a polynomial tensor \(H_{\dR}(\Gamma)\) as in
Proposition~\ref{prop:transfer} cannot exist with the upper
dimension bound \(\dim W_0\) there replaced by \(b_*\). It suffices
that the second requirement on \(H_{\dR}\) hold at the permitted
nodes, with a finite list of rational subspaces.
\end{proposition}

\begin{proof}
The construction uses the full cube of frequencies, even if the
rational span required to contain \(h\) is smaller than
\(\Sym^k V_\Q\). Conditioning is used at the distinguished embedding
only. For compression the rational subspace $W$ comes from the fixed
finite list in the hypothesis. Its saturated lattice therefore
has a basis of uniformly bounded size, so $B(W)=D^{o(1)}$.
The other conditions in \eqref{eq:gap} follow from the exact
containment and the index test. The dimension $w$ enters the
box length through $q=\lfloor D^{1/(2w)}\rfloor$.
The boundary and padding fractions
per full selection are bounded by
\[
 O\bigl(D^{2a_{\rm sc}k+o(1)}/q+q^w/d_W(S')\bigr)
     \le D^{-1/(3w)}
\]
for large levels, since \(2a_{\rm sc}k=1/(50b)\le1/(50w)\).
Multiplication by \(L_1^k\) and by the \(O_k(R)\) letter occurrences
per station preserves negligibility. The common frequency boxes
ensure that the recentering acts identically before and after
each main jet multiplier. All added rank errors are carried
separately through the basis changes. The inactive size still has
logarithm at least \(\tfrac12 L_1^k\log D\), while the logarithms
of \(d_0\) and the auxiliary dimension sum to
\(O(L_1^{k-1}\log m+L_1^k\log R)\). Thus the two dimension tests
of Proposition~\ref{inp:obs} are unchanged.

A simultaneous right correction of a matrix polynomial is particularly
useful here. In a block of \(l\) rows with jet dimension \(q_0\), use
the same \(U,V\) of Lemma~\ref{lem:crt-block} on every coefficient.
This requires its height bound jointly on each row of the complete
coefficient array and its exceptional row sets at each place
simultaneously for all coefficients. Apply the lemma to the direct
sum over the coefficients within each row.
The total difference at any evaluation factors as
\[
       \mathcal M(\Gamma)(U\otimes I_{q_0})(V\otimes I_{q_0}),
\]
so its rank is at most \(cq_0\), independently of the number of
coefficients. At the receiving place the correction can be cancelled
at the true value to the required precision by a single constant
low-rank lift. The bound \(PR^{O(1)}\) for the separate pieces need
not be \(o(P)\). It is their sum at \(\Gamma_p\) that has log norm
\(mR^{O(1)}\), by the first approximation assumption and the
ultrametric inequality. This is the bound used in telescoping the
tensor power. At \(p=2\) the trace restoration in
\cite[\S6]{LGK} requires \(2P/3\ge q_{\rm tr}\) with
\(q_{\rm tr}=\lceil mD^{a_{\rm sc}/2}\rceil\), which follows
from the same scales.

Finally, let \(D_1=m^{O(1)}\) bound the degree after taking the tensor
power. For the excluded hypersurface \(G=0\), choose a fixed
integer tuple \(a\) with \(G(a)\ne0\). Use the nodes
\(a+t j\), \(j\in\{0,\ldots,D_1\}^{\dim\Gamma}\).
Each tuple rules out at most \(\deg G\) choices of the positive
integer \(t\). A single \(t=m^{O(1)}\) therefore suffices, and
the nodes still form a Cartesian grid. Interpolation after taking
the tensor power now proves the assertion by the proof of
Proposition~\ref{prop:transfer}. The nodes and samples are fixed
before choosing the accuracy exponent of the complex models.
\end{proof}

\paragraph{Projecting onto the exceptional space.}
Suppose \(\tau M_{\sigma,j}^{-1}=D_\sigma\sigma(K_j)\) and
\(\delta(\Gamma)K_\Gamma^{-1}\) is polynomial with
\(\delta(\Gamma_p)=1\). Let \(P_0\) be a fixed algebraic projector
on the central tensor space, defined over a fixed enlargement of
\(F\), with
\[
 P_0\big((K_{\Gamma_p}e)^{\otimes k}\big)=(K_{\Gamma_p}e)^{\otimes k}.
\]
If the image of \(D_\sigma^{\otimes k}\sigma(P_0)\) lies in one of
the allowed rational spaces after complexification, use
\[
 H_{\dR}(\Gamma)=
    (\delta(\Gamma)K_\Gamma^{-1})^{\otimes k}
                           P_0\big((K_\Gamma e)^{\otimes k}\big).
\]
For polynomial \(K_\Gamma\) this has the two forbidden properties,
by cancellation on the invertible locus. A nonzero value
\(\delta(\Gamma_p)\ne1\) can also be accommodated by multiplying
the polynomial by a new scalar variable with true value
\(\delta(\Gamma_p)^{-k}\). This last parameter need not occur in
the shifts.

\section{Elliptic character jets and localization}
\label{sec:complex-ell}

We prove two analytic estimates needed for the construction in
\cite[\S\S 7 and 9]{LGK}. All constants may depend on the fixed curves,
points, bases and displayed accuracy exponents. The estimates are uniform
in the frequencies and in a fixed finite set of archimedean models.
Write $e(u)=\exp(2\pi\mathrm i u)$.
The labels are $\theta\in[0,1)^d\cap N^{-1}\Z^d$, with
$\theta_0=x=a/N$ and $d=1+2r+s+2\varepsilon$, where
$s=r(r+1)/2$ and $\varepsilon\in\{0,1\}$. We use the scales of
\cite{LGK}, in particular $N=m^k$, $k\ge2$, $J=\lceil mR^{40}\rceil$,
and the precision $P$ satisfying
$P=m^{1+o(1)}$, $P\ge m$. We also use $\log m=R^{o(1)}$.

\subsection{The coordinate change}

Write $U_i=(z_i,t_i)$ for the coordinates of the universal vector
extension, with period pairs $(\omega,\eta(\omega))$, where
$\zeta(z+\omega)=\zeta(z)+\eta(\omega)$. An extra factor $U_*$, when
present, has its own such coordinates and has no attached torus.
In analytic coordinates the period parametrization is
\[
 (x,(U_i)_i,(\gamma_{ij})_{i\le j},U_*)=C\theta .
\]
The last factor is omitted if $\varepsilon=0$. This convention uses
the analytic frame for $C$. The invariant algebraic frame gives a
matrix $C_{\rm alg}$. For $P_j$ represented by $q_j$ write
\[
 \begin{split}
 X_i&=\wp(z_i),\qquad Y_i=\wp'(z_i),\qquad b_i=t_i-\zeta(z_i),\\
 F(z,q)&=\frac{\sigma(z+q)}{\sigma(z)\sigma(q)},\qquad
 y_{ij}=e^{\gamma_{ij}}s(q_j)F(z_i,q_j)e^{-t_i q_j}.
 \end{split}
\]
Here $s(q_j)$ denotes the fixed nonzero value of the chosen local
rational parameter. The exponential with superscript denotes the
ordinary exponential. The quasi-periods of $F$ cancel those of
$e^{-t_i q_j}$. This is the rational chart given by the polar section
of the Poincar\'e bundle, with divisor $[-P_j]-[0]$ on the base
in the $z_i$ variable. One may use the reciprocal chart with the
opposite torus convention. The invariant forms in the toric directions are
\[
 \alpha_{ij}=d\gamma_{ij}+\zeta(q_j)\,dz_i-q_j\,dt_i,\qquad
 d\log y_{ij}=\alpha_{ij}
      +\frac{Y_i-Y(P_j)}{2(X_i-X(P_j))}\,dz_i .
\]
Indeed the last identity is the zeta addition formula. Together with
$dz_i,dt_i=db_i-X_i\,dz_i$ and $dx$, these are an algebraic frame.
Any fixed algebraic change of this frame is harmless. In particular
the jet variable $\xi$ in algebraic coordinates changes the analytic
argument by $C C_{\rm alg}^{-1}\xi$.

Let $\mathcal A$ denote the algebra generated in this chart by
\[
 x,\quad X_i,\ Y_i,\ b_i,\quad
 (X_i-X(P_j))^{-1},\quad y_{ij}^{\pm1}\quad(i\le j),
 \qquad X_*,Y_*,b_* .
\]
The last triple is optional. An inverse counted as a generator has
degree one. All elliptic poles of this chart lie over $0,\pm P_j$
on the corresponding factor. For a split toric factor take $y=e^\gamma$
and omit its marked point. For an expression in these generators the
coefficient bound $H$ means that one positive integer of logarithm
$\le H$ clears the algebraic coefficients and their absolute values
at every embedding are $\le 2^H$. This is a bound on the expression
before evaluation at division points.

\begin{lemma}[Algebraic approximants to the characters]
\label{lem:complex-moves}
For fixed $B,T>0$ and every integral row $v$ with
$\|v\|_\infty\le m$ there is a polynomial $f_v$ in $\mathcal A$
with degree and coefficient bound $mR^{O(1)}$. Outside a common
exceptional set of at most $R^{-B}N^d$ labels, multiplication by its
jet of total degree $<J$ differs from multiplication by
\[
             e\big(v(\theta+C_{\rm alg}^{-1}\xi)\big)
                     \pmod{(\xi)^J}
\]
by at most $2^{-mR^T}$ in operator norm in the monomial basis at the
chosen complex embedding. The algebraic jet coefficients themselves
are polynomials of degree and coefficient bound $mR^{O(1)}$ in the
same generators, with one denominator for all $v$ and all orders.
At each fixed conjugate model the analytic function $f_v(C\theta)$
is bounded by $2^{mR^{O(1)}}$ on a complex neighborhood of width
$R^{-O(1)}$ away from tubes around the chart poles. The tubes may be
taken to have total grid fraction $\le R^{-B}$ in that model.
\end{lemma}

\begin{proof}
Let $\rho=R^{-B-10}$. On each elliptic factor exclude points within
$8\rho$ of the indicated finite set of poles, in the flat metric.
For each $x$ the projected grid is a translate of the full
$N$-torsion grid with equal multiplicities. The proportion in any
such disc is $O((\rho+1/N)^2)$ by covering it with fundamental
parallelograms of the grid. This also applies after relabeling the
grid at a conjugate embedding. On the complement, all points within
distance $c\rho$ in the complex $\theta$ coordinates stay at least
$4\rho$ from the poles for a fixed $c>0$. There, the generators have
absolute values $\rho^{-O(1)}$, since the lifted coordinates range
in a bounded set and the zeros and poles in the elliptic variables
have fixed orders.

The functional $2\pi\mathrm i\,vC^{-1}$ on analytic coordinates has
coefficients $A_0,A_i,B_i,h_{ij}$ in the order $x,z_i,t_i,\gamma_{ij}$,
with the optional pair included in the $i$-indices. All have size
$O(m)$ and $h_{ij}\in\Z$, by the independent periods
$2\pi\mathrm i$ of the torus. Put $B_i'=B_i+\sum_{j\ge i}h_{ij}q_j$
with the empty sum allowed. Direct substitution gives
\[
\begin{aligned}
 e(v\theta)&=\exp(A_0x)\prod_{i\le j} y_{ij}^{h_{ij}}
          \prod_i\bigl(\exp(B_i'b_i)\,L_i(z_i)\bigr),\\
 L_i(z)&=\exp(A_i z+B_i'\zeta(z))
      \prod_{j\ge i}\bigl(s(q_j)F(z,q_j)\bigr)^{-h_{ij}} .
\end{aligned}
\]
Split toric factors are extracted on their own and contribute no
$q_j$. The function $L_i$ is doubly periodic. Indeed each period
pair acts trivially on the character at fixed $\gamma$ and $x$,
and preserves the extracted factors. On the curve it is holomorphic
outside a finite set $S_i$ contained in $\{0,-P_j:j\ge i\}$, where
we include $0$. At distance at least $\rho$ from this set
$\log^+|L_i|\ll m/\rho$ by the simple poles of $\zeta$ and the
orders of the sigma factors.

We detail the approximation of $L=L_i$. Let $c_{u,-j}$ be the
Laurent coefficient of $(z-u)^{-j}$ at a point $u\in S_i$, using
fixed lifts. For $\rho$ small the circles of radius $\rho$ are
disjoint, so
\[
 |c_{u,-j}|\le 2^{O(m/\rho)}\rho^j,\qquad
                       \sum_{u\in S_i} c_{u,-1}=0 .
\]
For $j\ge2$ set
\[
 B_{u,j}(z)=\frac{(-1)^{j-2}}{(j-1)!}\wp^{(j-2)}(z-u),\qquad
 A_u(z)=\zeta(z-u)-\zeta(z)+\zeta(u)\quad (u\ne0).
\]
Their principal parts are respectively $(z-u)^{-j}$ and the
simple poles of residues $1,-1$ at $u,0$. Hence
\[
 L(z)=c+\sum_{u\ne0} c_{u,-1}A_u(z)
                +\sum_{u\in S_i}\sum_{j\ge2}c_{u,-j}B_{u,j}(z).
\]
To justify the identity, the Laurent series converges at every
positive inner radius small enough. In the inner sum one can thus
use any smaller circle for the coefficient bound. Cauchy estimates
on $\wp$ give normal convergence off $S_i$. Near each pole the same
argument applied to $\wp(w)-w^{-2}$ gives a holomorphic remainder
after removing the indicated principal parts. The resulting
pole-free difference is constant by compactness. Evaluation at one
fixed ordinary point bounds $|c|$ by $2^{O(m/\rho)}$. At distance
$\ge4\rho$ from $S_i$, Cauchy's estimate on discs of radius
$2\rho$ bounds $|B_{u,j}|$ by $O((2\rho)^{-j})$. Truncating after
$j=L_0$ thus costs at most $2^{O(m/\rho)-L_0}$ in absolute error.

The addition formulas express $A_u$ and $\wp(z-u)$ using $X,Y$
and $(X-X(u))^{-1}$ for $u\ne0$. Repeated differentiation is
algebraic in the chart. In the normalization
$Y^2=4X^3-g_2 X-g_3$ the derivatives of $X,Y$ are
$Y,6X^2-g_2/2$, and the derivative of $(X-X(u))^{-1}$ is
$-Y(X-X(u))^{-2}$. Thus $B_{u,j}$ has degree $O(j)$ and
coefficient bound $O(j\log(2j))$ using a common denominator
dividing $c_0^{O(L_0)}L_0!$ for $j\le L_0$ with a fixed integer
$c_0$. Indeed each differentiation raises degree by a bounded
amount and multiplies the coefficient sum by at most a constant
times the current degree plus one.

Expand the other exponentials in the factorization through degree
$L_0$ as well. Their arguments have size $O(m/\rho)$, so their
tails for $L_0\gg m/\rho$ are bounded by $2^{O(m/\rho)-L_0}$, for
example by Cauchy's estimate on the circle of radius two in an
auxiliary scalar multiplying the argument. Take
$L_0=\lceil mR^{C_0}\rceil$ with $C_0$ large enough that
\[
       m/\rho + mR^T + J\log(m/\rho)=o(L_0).
\]
The fixed product and the extracted powers of the $y_{ij}$ cost
$O(m/\rho)$ bits. Expand in the chart generators and round the
complex coefficients to Gaussian dyadics with common denominator
$2^{\lceil 1+L_0(\log(2m))^2\rceil}$.
Indeed the logarithm of the sum of the monomial moduli on the
retained neighborhood is $O(L_0\log(1/\rho)+\log L_0)$, and
the unrounded coefficient log sizes are $O(L_0\log(2L_0)+m/\rho)$.
This gives the claimed degree and common coefficient bound. The
uniform error there is $\le 2^{-L_0/2}$ for large $m$.
The Cauchy estimate for the $\xi$ variables costs
$O(J\log(1/\rho)+\log J)$ bits including the polynomial dimension
of a jet block, proving the operator estimate.

For the algebraic jets, the invariant derivations have fixed
polynomial expressions on the generators by the displayed
differential identities, including $d\log y_{ij}$. Their iterates
of order $<J$ increase degree by $O(J)$ and coefficient log size
by $O(J\log(2L_0+2J))$. A further common denominator
$c_1^{O(J)}J!$ suffices for the iterates divided by multi-factorials.
The neighborhood bound in any conjugate model follows from the
coefficient and generator bounds, with new constants from a fixed
finite list.
\end{proof}

\subsection{Localization in every label coordinate}

The following variant of the localization argument in
\cite[\S 9]{LGK} also applies to a function on the central fiber
after Taylor transport. The matrix controlling the increment in
the labels may now vary independently of the function.

\begin{lemma}[Localization with polar tubes]
\label{lem:complex-localization}
Let $G(\theta)$ range over functions holomorphic on a complex tube
of radius $c\rho$ about the good part of the real unit cube,
bounded there by $2^H$, $H=PR^{O(1)}$. Here $\rho=R^{-b}$ for a
fixed $b>0$. Suppose the omitted set, enlarged by $4\rho$ in the
real cube and including the boundary strip, has grid fraction at
most $R^{-b_0}$, for some fixed $b_0>10$. Use a common invertible
matrix $M$ with $\|M\|+\|M^{-1}\|\le m^{O(1)}$. On good blocks the
multiplier acts by the degree $<J$ jet of $G(\theta+M^{-1}\xi)$.
On omitted blocks allow arbitrary block entries of log norm
$PR^{O(1)}$. For each fixed $C_2>0$, a change of at most
$2^{-PR^{C_2}}$ in operator norm in the original basis makes the
multiplier block diagonal in common frequency boxes of side at
most $PR^{O(1)}$, up to a correction of normalized rank at most
$R^{-8}$. Both parts have log norm $PR^{O(1)}$ in the character
jet basis for $M$. The exponent $8$ can be increased by enlarging
$b_0$ and the box margins.
\end{lemma}

\begin{proof}
Take $Q=\lceil PR^{C_3}\rceil$ with $C_3$ fixed so large that
$H+PR^{C_2}+J\log m=o(Q)$. Work in the sup metric. Convolve the
indicator of the region at distance $>2\rho$ from the omitted
set and the cube boundary with $Q$ smooth probability kernels,
each a rescaling of a fixed smooth compactly supported probability
density to a cube of radius $\rho/(2Q)$. The $L^1$ norm of each
first derivative is $O(Q/\rho)$. The cutoff is one
on a neighborhood of points at distance $>3\rho$, has support
at distance $>\rho$, and has each partial derivative of order
$j\le Q$ bounded by $(c_2 Q/\rho)^j$. This follows by putting
each derivative on a separate kernel. Multiply $G$ by the cutoff
and extend periodically, obtaining a smooth function $G_0$.
Cauchy's estimate and the product rule bound its derivatives of
order $j\le Q$ by $2^H(c_3 Q/\rho)^j$. Integrating by parts in a
coordinate of largest frequency gives, for $u\in\Z^d\setminus\{0\}$,
\[
       |\widehat G_0(u)|\le
             2^H\bigl(c_4 Q/(\rho\|u\|_\infty)\bigr)^Q.
\]
Keep $\|u\|_\infty\le L_{\rm cut}=\lceil c_5 Q/\rho\rceil$ for a large
fixed $c_5$. A shell $2^j L_{\rm cut}<\|u\|_\infty\le 2^{j+1}L_{\rm cut}$
has $O_d((2^j L_{\rm cut})^d)$ terms. In the jet of
$e(u(\theta+M^{-1}\xi))$ a coefficient costs at most
$(c_6(1+\|M^{-1}\|)2^j L_{\rm cut})^J$ in modulus. Thus the log error
from that shell is at most
\[
       H+O((J+d)\log m)+Q\log(c_4/c_5)-j(Q-J-d).
\]
Taking $c_5$ large bounds the whole tail by $2^{-Q}$ per
coefficient. The real derivatives of $G_0$ where the cutoff
equals one compute the holomorphic jet of $G$ there. Replace
the multiplier only on these interior grid blocks. This has the
claimed tiny norm cost. Using the Fourier polynomial on all
blocks would in addition cost rank fraction at most $R^{-b_0}$.
On the full grid this Fourier multiplier has log norm at most
$H+O((J+d)\log m)$ by summing at most $(2L_{\rm cut}+1)^d$
modes with coefficients bounded by $2^H$, each having jet norm
$m^{O(J)}$. This controls the omitted-block correction by subtraction.

For clarity, the character jets have frequencies $u_0+N\ell$,
where $u_0\in[0,N)^d\cap\Z^d$, $\ell\in\Z_{\ge0}^d$ and
$|\ell|_1<J$. The basis and its inverse have log norm
$O(J\log m)$ by Fourier inversion in $u_0$ and the truncated
coordinate changes $Z_i=\exp(2\pi\mathrm i N(M^{-1}\xi)_i)-1$
and their logarithmic inverses. The remaining polynomials
$\prod_i(1+Z_i)^{\ell_i}$ use ordinary binomial inversion.
Consequently all operators just used have log norm $PR^{O(1)}$
in this basis. In each frequency cube of side $N$ partition
every coordinate into intervals of lengths between $L_{\rm cut} R^{20}$
and $3L_{\rm cut} R^{20}$. This is possible as $L_{\rm cut}R^{20}=m^{1+o(1)}=o(N)$.
A column farther than $L_{\rm cut}$ from all faces of its box stays
inside the box under every retained Fourier shift. Deleting the
off-box entries therefore costs rank fraction $O_d(R^{-20})$,
independent of the number of shifts. The retained block diagonal
part has norm bounded by that of the whole Fourier multiplier.
Adding back the exceptional blocks proves the assertion.
\end{proof}

For the chart above the enlarged exceptional set consists of a
boundary strip of fraction $O(\rho+1/N)$ and finitely many tubes
of fraction $O((\rho+1/N)^2)$. The exponent $b$ is free.
Thus the same argument works for any polynomials on the chart of
degree and coefficient bound $PR^{O(1)}$, with the indicated
increment matrix. In the rest of the compression proof of
\cite[\S 9]{LGK} only the size of the boxes and the norm and rank
bounds enter. The product of $k$ recentered frequency displacements
still has size at most $(PR^{O(1)})^k$.

\section{Division fields and simultaneous height control}\label{sec:crt}

This section deals with the denominators of the jet multipliers.
The difficulty is that a different division point can have a large pole
at each finite place. We group the points into small blocks. In each
block a bounded number of rows account for all the large poles at
any one place. The exceptional rows may vary with the place. A single
algebraic matrix of small rank will correct them simultaneously.

\subsection{Fields and approximation}

Use the following notation locally in this section.
Write $\delta=0$ or $1$ according as the extra pure copy of $E$ is
absent or present, $b_0=r+\delta$, $s=r(r+1)/2$, and $B=E^{b_0}$.
The multiplicative extension $G$ of $E^r$ has classes
$e_iP_j$, $1\le i\le j\le r$. Put
\[
 H=\big(G\times_{E^r}(E^\natural)^r\big)
          \times(E^\natural)^\delta,
 \qquad
 0\longrightarrow \Ga^{b_0}\times\Gm^s
 \longrightarrow H\xrightarrow{\pi}B\longrightarrow0 .
\]
Write $\mathcal R$ for the original marked point, with its fixed
lift to $H(F)$ and zero component on the pure factor. The point
defining $M=[\Z\to G\times E^\delta]$ is the projection of
$\mathcal P=[n_0]\mathcal R$. Enlarge the fixed number field $F$ once to include all the
data, $\sqrt{-1}$, and a model of the canonical lift $E_0$ if used.
The grid consists of
\[
 0\le a<N,\qquad [N]\mathcal Y=[a]\mathcal P .
\]
Projection identifies it with representatives of $M[N]$ since $[N]$
is invertible on the additive kernel. Extra independent root of unity
labels, if used, have no effect on the argument.

For a number field $K$ let $d=[K:\Q]$, let
$w_v=[K_v:\Q_{v|\Q}]/d$, and put
$\operatorname{rd}(K)=|\operatorname{disc} K|^{1/d}$.
We use ordinary absolute values at infinity, $|\ell|_v=\ell^{-1}$ at
$v\mid\ell$, and binary logarithms. For a tuple $A$, let
\[
 L_v(A)=\log\max(1,\max_{a'\in A}|a'|_v),\;
 h(A)=\sum_v w_v L_v(A),\;
 \operatorname{size}(A)=\max_{v\mid\infty}L_v(A)+
                   \sum_{v\nmid\infty}w_v L_v(A).
\]
The tuple may consist of all the entries of several matrices. The last
quantity controls the joint logarithmic height of \cite[Section 4]{LGK}.

\begin{lemma}[Division field]\label{lem:crt-field}
For $K=K_N=F(M[N],E_0[N],\mu_N)$ one has
$d+\operatorname{rd}(K)\le N^{O(1)}$ for $N\ge2$.
All grid points above are defined over $K$.
\end{lemma}

\begin{proof}
The module $M[N]$ is free over $\Z/N\Z$ of rank
$d_M=1+2b_0+s$. Its filtration has graded pieces from the lattice,
the abelian variety and the torus. Thus $K/F$ is Galois of degree
$n\le N^{d_M^2+5}$. The unique lift with the prescribed $N$-multiple
is defined over the field of the projected point.
Outside a fixed finite set $S$ of rational primes the data extend to
semiabelian schemes with integral marked points and $E_0$ has good
reduction. At primes outside $S$ not dividing $N$, multiplication
by $N$ on those schemes is finite \'etale. Pulling back along the
marked sections shows that $K/F$ is unramified there.

At a place of $K$ above $w$ of $F$ with ramification index
$e$, the different exponent is at most
$e-1+e\operatorname{ord}_{w}(e)$.
Indeed, after removing the unramified part, use the derivative of the
Eisenstein polynomial of a uniformizer. The nonzero terms evaluated
at the uniformizer have distinct valuations modulo $e$, so the
valuation is bounded by that of the leading term. Since $e\mid n$,
taking norms and using the discriminant tower formula gives
\[
 \operatorname{rd}(K)\le \operatorname{rd}(F)\,n
             \prod_{\ell\in S\ {\rm or}\ \ell\mid N}\ell .
\]
This is polynomial in $N$.
\end{proof}

\begin{lemma}[Approximation in a coset]\label{lem:crt-cover}
At each place of $K$ prescribe a closed ball of radius $\rho_v>0$, with
$\rho_v$ in the value group at finite places and with ball
$\mathcal O_{K_v}$ at almost all finite places. A simultaneous point
in $K$ exists if
\[
          \sum_v w_v\log\rho_v\ge\log(d\operatorname{rd}(K)).
\]
\end{lemma}

\begin{proof}
This is the covering lemma of \cite[Lemma 16.3]{ATG}.
For clarity, the finite conditions give a coset of a fractional
ideal $I$ by the Chinese remainder theorem, with
$(\mathrm NI)^{1/d}=\prod_{v\nmid\infty}\rho_v^{-w_v}$.
In the Minkowski embedding with the complex coordinates scaled by
$\sqrt2$, divide each infinite coordinate by $\rho_v$.
The dual lattice is the conjugate image of
$I^{-1}\operatorname{Diff}_K^{-1}$ scaled by $\rho_v$, where
$\operatorname{Diff}_K$ is the different. The norm of a nonzero element of
this ideal has absolute value at least
$(\mathrm NI\,|\operatorname{disc} K|)^{-1}$.
The arithmetic--geometric mean inequality gives the dual minimum
at least $\sqrt d\,\prod_v\rho_v^{w_v}/\operatorname{rd}(K)$.
The Euclidean transference inequality of
\href{https://doi.org/10.1007/BF01445125}{Banaszczyk, \emph{New
bounds in some transference theorems in the geometry of numbers}},
(2.2), also used in \cite[Lemma 16.3]{ATG}, bounds the covering radius by $d$ divided by twice this minimum.
It is at most one. Undoing the scaling proves the assertion.
\end{proof}

In particular the coset approximation in the trace argument of
\cite[Section 6]{LGK} applies to $K_N$. For a coset of $I$ the required
product of the infinite radii is at most
$d\operatorname{rd}(K)(\mathrm NI)^{1/d}$. Its logarithmic overhead
over the ideal term is $O(\log N)$.

\subsection{Uniform bounds on one row}

Write $x_i=\pi_i(\mathcal Y)$, and let $\mathcal D_i$ be the set of
possible poles on the $i$th factor, contained in
$\{O,\pm P_1,\ldots,\pm P_r\}$ and equal to $\{O\}$ on the extra
pure factor. We take $O\in\mathcal D_i$ on every factor.
On the inverse image of $\prod_i(E\setminus\mathcal D_i)$ use a
fixed finite set of algebra generators $f$ containing the coordinates
$X,Y,b=t-\zeta(z)$, the chosen multiplicative coordinates
$y_{ij}^{\pm1}$, and $(X-X(P_j))^{-1}$ on the factors where they occur.
Here $b$ denotes the algebraic affine coordinate in the indicated
uniformization. Only the fixed polar divisors matter below.
The open set is affine, since the base is affine and the group
extension is an affine morphism. A row exactly on a deleted divisor
is assigned the zero multiplier from the outset.

\begin{lemma}[Local bounds and absolute height]\label{lem:crt-height}
For the rows off the divisors,
\[
 h\big(a/N,(f(\mathcal Y))_f\big)\ll 1+\log N
\]
uniformly in $a$ and the choice of division point. Moreover, in a set
of rows having the same $a$ and pairwise distinct projections to
\emph{each} elliptic factor, at any place $v$ at most
$c=\sum_i|\mathcal D_i|$ rows need be omitted to have
\[
 L_v\big(a/N,(f(\mathcal Y))_f\big)\le C_v+
 \begin{cases}
 C\log N& v\mid\infty,\\
 C\log |N|_v^{-1}& v\nmid\infty .
 \end{cases}
\]
The nonnegative $C_v$ come from a fixed finite set of places of $F$
and $C$ is independent of the field of definition of the rows.
\end{lemma}

\begin{proof}
Choose algebraic local sections of $H\to B$ over a finite Zariski
open cover. They exist because the kernel is a product of split
additive and multiplicative groups. Use compact subdomains at
infinity and affinoid subdomains at the finite places, subordinate
to this cover and still covering $B$. At almost all places use the
inverse images of opens on the integral model under reduction.
For three such sections $s_1,s_2,s_3$ the differences
\[
        s_1(x)+s_2(y)-s_3(x+y)
\]
on the corresponding domains have bounded additive coordinates and
bounded multiplicative coordinates and inverses. Indeed they are
regular on the indicated open, and are integral with unit
multiplicative coordinates outside a fixed finite set. These bounds
hold over completed algebraic closures as well. Write the affine
coordinates relative to the section at $x$ as $(u,t')$. Enlarge
the local constants to include the coordinates of $\mathcal P$ and
the identity.

In repeated addition, the error in the additive coordinate at
infinity grows at most linearly with the number of additions.
At a finite place the ultrametric inequality bounds it by the
maximum of the single errors. The errors in the logarithms of the
absolute values of the multiplicative coordinates grow at most
linearly at every place. Comparing $[N]\mathcal Y$ with
$[a]\mathcal P$ and using $0\le a<N$ gives
\[
 \log^+\|u\|_v\le C_v+\log^+|N|_v^{-1},\qquad
 \big|\log|t'_j|_v\big|\le C_v ,
\]
with $C_v=0$ outside a fixed finite set, enlarged as needed.
We use $\log^+x=\log\max(1,x)$.

For a fixed Weierstrass model put
$\lambda_v(x)=\tfrac12\log^+|X(x)|_v$ away from $O$.
Clearing the fixed poles in the above local trivializations bounds
$L_v((f(\mathcal Y))_f)$ by
\[
 C_v+C\left(\log^+|N|_v^{-1}
            +\sum_i\sum_{D'\in\mathcal D_i}
                     \lambda_v(x_i-D')\right).
\]
Indeed each generator is polynomial in the additive variables and
Laurent polynomial in the multiplicative variables locally on the
base, and a fixed multiple of the indicated divisor clears its
coefficient poles. The local equations of $O$ give $\lambda_v$
up to bounded errors, zero at good integral places.
The sum of the local $\lambda_v$ with weights $w_v$ equals the
canonical height up to $O(1)$. Since
$\widehat h(x_i)=(a/N)^2\widehat h(\pi_i(\mathcal P))$, the height
of $x_i-D'$ is bounded independently of $N$ and $a$.
Also $h(a/N)\le\log N$. This proves the first assertion.

At infinity distinct $N$-torsion translates are separated in the
flat metric by at least a fixed multiple of $1/N$. At finite
places use the local integral long Weierstrass model with
coordinates $x_v,y_v$ and the parameter $T=-x_v/y_v$ at the origin. Its formal multiplication series has the
form $NT+O(T^2)$ with integral coefficients. In the open ball
$|T|_v<|N|_v$ the linear term strictly dominates at nonzero points.
The ball is a subgroup and contains no nonzero $N$-torsion point.
The difference between any two distinct projections in one factor
is such a torsion point. Thus at most one projection can be in
the corresponding small ball about each $D'$. Changes of integral
model affect the bounds only at finitely many places. This proves
the local assertion.
\end{proof}

Here is the version for jets. Suppose the multiplier is a polynomial
of degree $B_1$ in the above generators and $a/N$, with joint
coefficient size $H_1$. Take all jets of order less than $J$ along
the exponential coordinates and the additive grid coordinate.
Write $D_i$ for the matrix of multiplication on one jet space.
Then each row block satisfies
\begin{equation}\label{eq:crt-row}
 h(D_i)\le H_2,\qquad
 H_2=O\big(H_1+(B_1+J+1)\log(2+N+B_1+J)\big).
\end{equation}
There are also bounds $L_v(D_i)\le b_v$ on all the nonexceptional
rows of Lemma~\ref{lem:crt-height}, where the $b_v$ are independent
of the block and
$\max_{v\mid\infty}b_v+\sum_{v\nmid\infty}w_v b_v\le H_2$
after increasing the constant.
To see this, each fixed invariant derivation sends every generator
to a fixed polynomial in the generators. Repeated derivation of a
polynomial raises its degree by a bounded amount per step. Each
step multiplies the coefficient $\ell^1$ bound at infinity by at
most $C(1+B_1+J)$ and introduces only a fixed integer denominator.
The divided derivatives introduce a further common denominator
dividing $J!$. Applying Lemma~\ref{lem:crt-height} to these
polynomials gives both bounds. Matrix entries of multiplication
in the truncated monomial basis are coefficients of these jets or
zero.

\subsection{Simultaneous correction of exceptional rows}

\begin{lemma}[Block correction]\label{lem:crt-block}
Suppose that $\mathcal M=\operatorname{diag}(D_1,\ldots,D_l)$, with square
blocks of common dimension $q_0$, satisfies \eqref{eq:crt-row}.
At every place suppose all but at most $c$ of the blocks have
$L_v(D_i)\le b_v$ with the joint bound above. Then there is a
matrix $A$ over $K$ with
\[
 \operatorname{rank}(A-\mathcal M)\le c q_0,\qquad
 \operatorname{size}(A)\ll_c l(H_2+\log(2l))+
                         \log(d\operatorname{rd}(K)).
\]
The same bound holds jointly for the corrected matrices from any
number of such blocks of length at most $l$, with common bounds
$H_2,b_v$.
\end{lemma}

\begin{proof}
Use $U_{ih}=i^h$ for $1\le i\le l$, $0\le h<c$. At a place $v$,
choose a $c\times l$ matrix $V_v$ such that the exceptional rows of
$UV_v$ are the corresponding rows of the identity. Use Lagrange
interpolation on those indices, with zero columns for unselected
indices. The entries are rational with a common denominator
dividing $(l!)^c$ and archimedean magnitudes at most $(2l)^{O(c)}$,
uniformly in the selected set.

Put $M_v=\max_i 2^{L_v(D_i)}$. Take an integer $B_2$ just above
$lH_2+\log(d\operatorname{rd}(K))$. Approximate every entry of
$V_v$ simultaneously at all places by one entry of a matrix
$V$ over $K$, within radii
\[
        M_v^{-1}\quad(v\mid\infty),\qquad
        |2^{B_2}|_v^{-1}M_v^{-1}\quad(v\nmid\infty).
\]
Indeed $\sum_v w_v\log M_v\le lH_2$, so
Lemma~\ref{lem:crt-cover} applies. The same $B_2$ works in every
block. For the matrix $A$ defined below, at each $v\mid p$ we get
\[
  L_v(A)\le\max\{\mathbf 1_{p=2} B_2,\ b_v+c\,\ord_p(l!)\log p\}.
\]
This assertion uses the local bound $b_v$ itself. No multiplication
by $[K:\Q]$ is involved. Define
\[
        A_{ij}=D_i\left(\mathbf 1_{i=j}-(UV)_{ij}\right).
\]
The difference from $\mathcal M$ factors through $c$ copies of the jet
space. Locally the contribution from $D_i U(V_v-V)$ has norm
bounded by $(2l)^{O(c)}$ at infinity and by $|2^{B_2}|_v^{-1}$
at a finite place. The remaining term vanishes in the exceptional
rows. On all other rows it is bounded by
$2^{b_v}(2l)^{O(c)}$ at infinity and by
$2^{b_v}|(l!)^c|_v^{-1}$ at a finite place. These common bounds
prove the assertion, including its simultaneous form.
\end{proof}

\begin{lemma}[Lifting a local correction]\label{lem:crt-lift}
Let a matrix $E_v$ over $K_v$ have rank at most $q_1$ and
$L_v(E_v)\le H_3$. At an infinite place or a place above the fixed
prime $p$, it can be approximated entrywise within $2^{-L_1}$ by a
matrix over $K$ of rank at most $q_1$ and size
\[
 O_p\big(H_3+L_1+\log(2+q_1)+\log(d\operatorname{rd}(K))\big).
\]
Here $L_1\ge1$. At an infinite place the entries may be taken in
$\Z[\sqrt{-1},1/2]$. The bound is joint over matrices with the
same parameters at the same place.
\end{lemma}

\begin{proof}
For positive rank factor $E_v=BC$ using columns through a maximal
absolute determinant minor of order equal to the rank. Cramer's
rule gives $\max|C_{ij}|_v\le1$, and $B$ consists of columns of
$E_v$. Approximate the two factors to
$2^{-L_1-H_3-\lceil\log(2+q_1)\rceil-4}$, then multiply.
At infinity use dyadic rounding of the real and imaginary parts.
At $v\mid p$, multiply the factors by a common power $p^e$ of
logarithm $H_3+O_p(1)$ making them integral. Lift each scaled entry
modulo $p^u\mathcal O_{K_v}$, where $u$ is large enough for the
desired precision after division by $p^e$ and
$u\log p=O_p(H_3+L_1+\log(2+q_1))$. Impose integrality at the
other finite places and use balls about zero of radius
$d\operatorname{rd}(K)p^u$ at infinity. Lemma~\ref{lem:crt-cover}
gives the lifts, all with the same denominator after rescaling.
The rank-zero case uses zero.
\end{proof}

\begin{proposition}[Grid multipliers]\label{prop:crt-repair}
Let $N=m^k$, $p\nmid N$, and suppose $H_2\le mR^{O(1)}$.
Assume the input coefficients have local logarithmic bound
$mR^{O(1)}$ above $p$, as holds for coefficients in the fixed
field with the stated size bound.
Fix $A_0>0$. There is a grid operator over $K_N$ of joint size
$mR^{O(1)}$ with the following properties.
\begin{enumerate}
\item At an infinite place it agrees with the analytic jets on the
complement of the tubes of radius $R^{-A_0}$ about the indicated
poles, up to a matrix of normalized rank $O(R^{-A_0})$. Here the
reference operator is extended by zero inside the tubes.
\item At any chosen place above $p$ of good reduction where the
marked points reduce to the origin, it agrees, up to a matrix of
normalized rank $O(R^{-A_0})$, with the jets on rows for which every
elliptic projection has nonzero reduction, extended by zero on the
other rows.
\end{enumerate}
The differences in these assertions have local logarithmic entry
bounds $mR^{O(1)}$. At the distinguished complex embedding one may
also remove the rank correction up to operator norm
$2^{-mR^{C_*}}$, for any fixed $C_*>0$, while retaining the second
assertion and the joint height bound.
\end{proposition}

\begin{proof}
Put $l_0=\lceil R^{A_0+2}\rceil$. Use the same coefficient bounds and pole sets for the entire
finite family of shifts. The integer $B_2$ in
Lemma~\ref{lem:crt-block} may always be chosen using the maximum
block length $2l_0$ and a common one-row bound $H_2$.
The interpolation matrices $V$ can be chosen separately.
Indeed the two denominators seen by the local estimate are
$2^{B_2}$ and $((2l_0)!)^c$ in addition to the bounds $b_v$.
None occurs once per shift in the common denominator.

At each fixed $a$ the grid is a torsor for $H[N]$. Take in $H[N]$
an element whose projection has order $N$ on each elliptic
factor. Such a lift exists since multiplication by $N$ is surjective
on the affine kernel over the algebraic closure. Divide the orbits
of this element, each of length $N$, into blocks of lengths between
$l_0$ and $2l_0$. This is possible for large
$m$. The projections in every block are distinct in every factor.
Apply Lemma~\ref{lem:crt-block} and take the direct sum. The
normalized rank cost is at most $c/l_0$, with the required joint
size by Lemma~\ref{lem:crt-field}. All statements hold after tensoring
with identity operators on the other registers.

At infinity a disk of radius $\epsilon$ in one elliptic factor
contains a proportion $O((\epsilon+1/N)^2)$ of any translate of
the full $N$-torsion grid, by lattice counting. At the specified
finite place reduction is injective on $E[N]$, so at most a
proportion $1/N^2$ projects to the origin in each factor. The
fibres of the projections of $H[N]$ have equal cardinalities.
A union bound proves the two rank estimates. On the retained rows
the local coordinate estimates in Lemma~\ref{lem:crt-height} apply
with pole losses $O(1+\log R)$ at infinity and $O(1)$ at the
specified finite place. The size of the corrected operator controls
its norm there. For $v\mid p$ use also the explicit common local
bounds in the proof of Lemma~\ref{lem:crt-block}, since a weighted
finite height bound alone would not suffice at a single place.

Finally approximate the negative of the complex rank correction by
Lemma~\ref{lem:crt-lift}, increasing the entry precision by the
logarithm of the matrix dimensions. The dyadic matrix added in
this step has the same rank bound at every place and local
logarithmic size $mR^{O(1)}$ also at $p=2$.
At a selected finite place the remaining local rank correction can
in turn be lifted with precision $2^{-P R^{C_*}}$ and joint size
$P R^{O(1)}$ by Lemma~\ref{lem:crt-lift}. This lift can be kept
fixed in every interpolation sample at that place. Its rank stays
small under every complex embedding.
\end{proof}

\section{The division action and the complex interpolation basis}
\label{sec:iw-conditioning}

This section supplies the arithmetic input for the argument of
\cite[\S10]{LGK}.  We use its notation for the scales.  The only
analytic input needed here is stated explicitly below, so that its
verification for the chosen grid can be checked separately.

\subsection{The residual action}

Let \(P_1,\ldots,P_r\in E(\Q)\) be independent modulo torsion, let
\(P=(P_1,\ldots,P_r)\), and put \(A=E^r\) and \(s=r(r+1)/2\).
Identify $E$ with $\mathrm{Pic}^0(E)$ by $P\mapsto\mathcal O([P]-[O])$ in each coordinate.  Let
\(G\) be the extension of \(A\) by \(\Gm^s\) with classes
\[
 Q_{ij}=e_iP_j\in A^\vee,\qquad 1\le i\le j\le r,
\]
where \(e_i\) is the inclusion in the \(i\)-th factor.  Fix a positive
integer \(n_0\) and a point \(\mathcal R\in G(F)\) above \(P\),
where the fixed number field \(F\) contains
\(\sqrt{-1}\) and defines all geometric endomorphisms of \(E\).  Write
\(\mathcal P=[n_0]\mathcal R\) and \(M_1=[\Z\to G]\), with
\(1\mapsto\mathcal P\).  In the non-CM case we use
\(M=M_1\oplus[0\to E]\), so the marked point on the additional
elliptic factor is the origin.  In the CM case set \(M=M_1\).
The multiple \(n_0\) changes the marked point alone.  The extension
classes \(Q_{ij}\) still involve the original \(P_j\).

Let \(V=\Z^d\) be the marked Betti lattice of \(M\), with the lattice
quotient first.  Its reduction modulo \(N\) identifies with \(M[N]\).
Equivalently, a point above \(a\bmod N\) is represented by a solution
of \([N]\mathcal Y=[a]\mathcal P\), with the change \(a\mapsto a+N\) accompanied by
\(\mathcal Y\mapsto\mathcal Y+\mathcal P\).  The additional factor, when present, contributes
an independent point of \(E[N]\).  Put
\[
 K_N=F(M[N],E_0[N],\mu_N).
\]
Only the image of \(\Gal(K_N/F)\) on \(M[\ell]\), for each prime
\(\ell\mid N\) separately, will be used.  This image is the full
image of the absolute Galois group of \(F\), by the compatibility of
the division realizations and restriction in a finite Galois extension.
In particular auxiliary torsion fields in \(K_N\) do not change it.

\begin{lemma}\label{lem:iw-residual}
For every sufficiently large prime \(\ell\), put \(D_\ell=E[\ell]\)
and \(\Gamma_\ell=\Gal(F(E[\ell])/F)\).
The image \(U_\ell\) of
\(\Gal(\overline{\Q}/F(E[\ell]))\) on \(M_1[\ell]\) is an
\(\ell\)-group.  In coordinates adapted to the weight filtration its
elements act by
\[
 (x,v,z)\longmapsto (x,v+n_0xu,z+B_u v+xt),
 \qquad
 (x,v,z)\in\F_\ell\oplus D_\ell^r\oplus\mu_\ell^s .
\]
Here \(u\) is the simultaneous Kummer vector of the original \(P_i\).
All \(u\in D_\ell^r\) and \(t\in\mu_\ell^s\) occur independently.
Writing \(\mu_\ell\) additively and choosing the sign of the Weil
pairing consistently, one has
\[
 (B_u v)_{ij}=\langle v_i,u_j\rangle_\ell \qquad (i\le j).
\]
In particular \(U_\ell\) acts transitively on \(x=1\) in
\(M_1[\ell]\).  Its action on the additional \(D_\ell\) is trivial.
\end{lemma}

\begin{proof}
Write \(\mathcal O=\End_{\overline{\Q}}(E)\).
For large \(\ell\), the image \(\Gamma_\ell\) equals
\(\GL_2(\F_\ell)\) in the non-CM case and
\((\mathcal O/\ell\mathcal O)^\times\) in the CM case, where in
the latter case \(D_\ell\) is free of rank one over the reduced
quadratic algebra \(\mathcal O/\ell\mathcal O\).
These are the open image theorems for elliptic curves
(see Lombardo--Tronto, \emph{Explicit Kummer theory for elliptic
curves}, Theorems 3.1 and 3.3 and Definition 3.2 in \cite{LT}).
In both cases \(H^1(\Gamma_\ell,D_\ell)=0\).
Indeed, for a cocycle \(c\) and a central scalar \(a\ne1\),
commutativity of \(a\) and \(g\) gives
\((a-1)c(g)=(g-1)c(a)\).

The \(P_i\) are independent over \(\mathcal O\) modulo torsion.
In the CM case write a relation with coefficients in an integral
basis \(1,\omega\) of \(\mathcal O\) and subtract its complex
conjugate.  Since \(P_i\) are rational and \(\omega-\bar\omega\)
is an isogeny, independence over \(\Z\) first kills the coefficients
of \(\omega\), then the remaining coefficients.  By finite generation
of \(E(F)\), the map
\[
 (\mathcal O/\ell\mathcal O)^r\longrightarrow E(F)/\ell E(F),
 \qquad (a_i)\longmapsto\sum_i a_iP_i
\]
is therefore injective for all sufficiently large \(\ell\).
Indeed the image lattice modulo torsion has finite index in its
saturation.

On \(\Gal(\overline{\Q}/F(E[\ell]))\) the simultaneous Kummer
cocycles of the \(P_i\) give a homomorphism to \(D_\ell^r\) with
\(\Gamma_\ell\)-stable image.  If this image is proper, some
nonzero row \((a_i)\in(\mathcal O/\ell\mathcal O)^r\) annihilates
it.  In the non-CM case this follows from simplicity of the natural
module and its scalar endomorphism ring.  In the CM case the units
span the quadratic algebra for \(\ell>2\), so the assertion follows
by linear algebra over a field or on the two factors of
\(\F_\ell\times\F_\ell\).  Inflation--restriction and the vanishing
of \(H^1\) just proved show that \(\sum_i a_iP_i\) is divisible by
\(\ell\) in \(E(F)\), a contradiction.  This proves surjectivity
of \(u\).  The marked point projects to \(n_0P\), so its Kummer
block is \(n_0u\), which still runs over \(D_\ell^r\) for
\(\ell\nmid n_0\).

For clarity, the middle-to-bottom block is determined independently
of the chosen lift \(\mathcal R\).  Push out \(G\) by the \(ij\)-th torus
character.  The Cartier dual of the resulting semiabelian variety
viewed as a 1-motive is \([\Z\xrightarrow{Q_{ij}}A^\vee]\).
The duality on \(\ell\)-torsion is the inverse transpose twisted
by \(\mu_\ell\) (Jossen, \emph{On the second Tate--Shafarevich
group of a 1-motive}, Proposition 1.13 in \cite{Jos}).  On the subgroup under
consideration the twist is trivial, and the Kummer class of
\(Q_{ij}\) is \(e_i u_j\).  This gives the displayed formula for
\(B_u\), up to one common sign depending on the duality convention.
The remaining block \(t\) records the lift of the marked point.

The image is unitriangular, hence an \(\ell\)-group.  The commutator
of two elements with Kummer vectors \(u,v\) is central, with bottom
left block \(n_0(B_uv-B_vu)\), up to the order of the commutator.  For
\(i<j\) take \(u\) supported at \(j\) and \(v\) supported at \(i\).
Only the \(ij\)-coordinate survives, with value
\(n_0\langle v_i,u_j\rangle_\ell\).  For \(i=j\) take both vectors
supported at \(i\), obtaining \(2n_0\langle v_i,u_i\rangle_\ell\).
These values fill the individual central lines by perfection of
the pairing and \(\ell\nmid 2n_0\).  Thus the full center of translations
is available, proving the assertion for \(t\) and transitivity.
\end{proof}

\subsection{Cyclicity and the extra elliptic factor}

Let \(k\ge2\) be fixed, \(b=d^k\), \(\mathbf L=V^{\otimes k}\)
and \(W_0=\Sym^k V_\Q\subset\mathbf L_\Q\), using symmetric
invariants.  For \(\ell>k\) its saturated lattice reduces to the
usual symmetric power over \(\F_\ell\).  Put
\[
 w_\infty=\tau C_{\rm alg}^{-1}h_{\dR},\quad h=w_\infty^{\otimes k},
 \qquad \tau=2\pi\sqrt{-1}.
\]
Here \(h_{\dR}\) is \((1,0)\) on \(M_1\) and has the additional
component \(e_t=(0,1)\) in the non-CM case.  The first coordinate
of \(w_\infty\) is \(\tau\), and its extra component \(w_H\), when
present, is nonzero by invertibility of the comparison on that
summand.  These are the only properties of \(C_{\rm alg}\) used in the
following argument.

\begin{lemma}\label{lem:iw-moving}
Let \(W\subsetneq W_0\) be a rational subspace whose saturated
lattice has a basis of sup norm at most \(B\ge 1\).
If \(h\) lies sufficiently close to \(W_\C\), with a fixed
threshold depending only on \(h\) and the chosen coordinates,
then for all but \(O(1+\log B)\) primes \(\ell\) the reduction
\(W_\ell\) is moved by some element of the Galois image on
\((V/\ell V)^{\otimes k}\).
\end{lemma}

\begin{proof}
First let \(L_\ell=M_1[\ell]\).  For \(0\le n\le k<\ell\),
the \(U_\ell\)-module \(\Sym^n L_\ell\) is cyclic on
\(e_0^{\otimes n}\), where \(e_0=(1,0,0)\).  Indeed the orbit
consists of the pure powers of all \((1,v,z)\) by
Lemma~\ref{lem:iw-residual}.  A linear functional annihilating
them gives a homogeneous polynomial of degree \(n\) vanishing on
that affine chart.  Interpolation over \(\F_\ell\) in each variable
gives the zero polynomial, hence the zero functional.  The
coinvariants under \(U_\ell\) consequently have dimension at most
one, and projection onto the pure first coordinate shows that
the dimension is exactly one.

In the non-CM case write \(H_\ell=D_\ell\) for the extra summand.
The coinvariant quotient of the full symmetric power is then
\[
  \bigl(\Sym^k(L_\ell\oplus H_\ell)\bigr)_{U_\ell}
     \simeq \bigoplus_{j=0}^k \Sym^j H_\ell .
\]
The \(j\)-th projection \(\pi_j\) takes the first coordinate in
\(k-j\) tensor slots and the extra component in the remaining
\(j\) slots.  This description uses the invariant tensor convention,
so on pure powers it has value \(x^{k-j}w_H^{\otimes j}\).
In the CM case only \(j=0\) occurs.  Each projection is defined
integrally in the fixed marking and is equivariant because the
first quotient is trivial and the extra summand is a direct factor.

In the non-CM case \(\Sym^j H_\ell\) are pairwise nonisomorphic
simple \(\Gamma_\ell\)-modules when \(\ell>k+1\).  Indeed the
diagonal torus has distinct weights on the monomials of fixed
degree \(j\).  From any monomial, the two elementary unipotent
subgroups and projection to weights give all monomials, since
the required binomial coefficients are nonzero modulo \(\ell\).
The dimensions distinguish the different degrees.

For each relevant \(j\) the projection \(\pi_j(h)\) is nonzero.
Thus for \(W_\C\) close enough to \(h\) each \(\pi_j\) is nonzero
on \(W\).  For each \(j\) choose one nonzero integer coordinate of
the image of a lattice basis element.  Their product is nonzero
and has size \(O_k((1+B)^{k+1})\), with the marking fixed.
Outside the stated number of primes, \(W_\ell\) therefore projects
nontrivially to every simple summand of the coinvariants.  If it
were Galois stable, its image there would be the entire quotient,
by multiplicity one.  The augmentation ideal of
\(\F_\ell[U_\ell]\) is nilpotent because \(U_\ell\) is an
\(\ell\)-group.  Applying Nakayama's lemma to the quotient by
\(W_\ell\) would now give \(W_\ell=\Sym^k(V/\ell V)\).  This
contradicts preservation of the dimension of a saturated lattice
under reduction.
\end{proof}

\subsection{The stopping argument}

We spell out how the two preceding lemmas enter \cite[\S10]{LGK}.
For \(N=m^k\), let \(S\subset\mathbf L/N\mathbf L\) have index
\(m\).  For a rational subspace \(W\) write \(W_N\) for the image
of \(W\cap\mathbf L\) modulo \(N\) and put
\[
 d_W(S)=[\mathbf L/N\mathbf L:S+W_N].
\]
The character matrix has columns indexed by integral frequencies
\(f\in[0,N)^b\) and rows indexed by
\(\lambda\in S,\ 0\le i<m\), with entries
\[
 \exp\bigl(2\pi\sqrt{-1}\, f(\lambda)/N\bigr)\frac{f(h)^i}{i!}.
\]
We call it conditioned if it is invertible and the logarithms
of its norm and inverse norm are \(O(m\log m)\).

\paragraph{What complex compression supplies.}
The input is the analogue of the conjugation corollary in
\cite[Sections~3 and~9]{LGK}. Write \(a=1/(100bk)\). At the
scales below, suppose \((S,h)\) is conditioned and choose one
nonzero rational \(W=W(m)\) at each level, independently of the
embedding. If \(B(W)=D^{o(1)}\) and
\(\operatorname{dist}(h,W_\C)\le 2^{-m^4}\), it is impossible
along an unbounded sequence of scales that a fraction at least
\(D^{-a}\) of all embeddings of \(K_N\) into \(\C\) fix \(F\),
differ from \(\sigma_0\), and satisfy
\[
                 d_W(g_\sigma^{\otimes k}S)\ge D.
\]
Here embeddings over \(F\) are identified using \(\sigma_0\), and
\(g_\sigma\) denotes the action on the division grid.  This is exactly Lemma~\ref{lem:conj} on the present grid.
Its proof uses the realization in Lemmas~\ref{lem:complex-moves}
and~\ref{lem:complex-localization} and the common size estimates
of Proposition~\ref{prop:crt-repair}.

\begin{proposition}\label{prop:iw-basis}
Put
\[
 \delta=a/100,\qquad \epsilon=(\delta/4)^b/200,\qquad
 y=(\log M)^\epsilon,\quad
 \Lambda=\prod_{\substack{y\le\ell\le2y\\\ell\ {\rm prime}}}\ell,
 \qquad D=y^{\lceil y^{a/4}\rceil}.
\]
For every sufficiently large target \(M\), there are
\(m\in[M,2M]\) prime to \(p\) and \(S\) of index \(m\) as above
such that the matrix is conditioned.  For every image \(S'\)
of \(S\) under an automorphism of \(\mathbf L/N\mathbf L\)
and every rational \(W'\subset\mathbf L_\Q\) with
\(0<\dim W'<\dim W_0\), one has
\[
 d_{W'}(S')\ge \Lambda^{\dim W_0-\dim W'}\ge D .
\]
\end{proposition}

\begin{proof}
Use base two logarithms.  As in \cite[\S10]{LGK}, start with
\(M_j=M^{100^{-j}}\), \(y_j=(\log M)^{\epsilon(4/\delta)^j}\).
Define \(W_{j+1}\) by intersecting \(W_0\) with the kernels of
all integral forms \(f\) of norm at most \(2^{y_j^2}\) satisfying
\(|f(h)|<2^{-M_j^{1/10}}\).  These spaces decrease.  For
\(1\le j\le b\), solving on a nonsingular minor of the preceding
equations gives
\[
 \operatorname{dist}(h,(W_j)_\C)
 \le 2^{O_b(y_{j-1}^2)-M_{j-1}^{1/10}}\le 2^{-M_j^5}.
\]
Clearing the same minor gives integral spanning vectors of sup norm
at most \(B=2^{O_b(y_{j-1}^2)}\). To bound \(B(W_j)\), put
\(w=\dim W_j\) and form a matrix \(A\) from \(w\) independent
such columns. Project onto \(w\) rows with nonsingular minor
\(A_0\). This identifies \(W_j\cap\mathbf L\) with a sublattice
of \(\Z^w\) containing \(A_0\Z^w\), of index at most
\(|\det A_0|\) in \(\Z^w\). A Hermite normal form basis of the
projected lattice has entries bounded by its index. Lifting by
\(AA_0^{-1}\), whose entries are bounded by \(w!B^w/|\det A_0|\)
by Cramer's rule, gives
\[
 B(W_j)\le w\,w!B^w\le 2^{y_j^\delta}
\]
for large \(M\), since \(y_j^\delta=y_{j-1}^4\).
For \(j=0\) the distance is zero and \(B(W_0)=1\), using
the sums of the distinct tensor basis vectors in each permutation orbit.
As \(h\ne0\), all these spaces are nonzero.  Choose the first
\(j<b\) with \(W_j=W_{j+1}\) and write
\(W=W_j,\ w=\dim W,\ m_*=M_j,\ y=y_j\) temporarily.  Then
\[
 \|f\|_\infty\le2^{y^2},\quad f|_W\ne0
 \quad\Longrightarrow\quad |f(h)|\ge2^{-m_*^{1/10}}.
\]
In this proof \(\Lambda,D\) are formed at the temporary \(y\).
In particular $\log D\asymp y^{a/4}\log y$ and
$\log R=O((\log\log M)^2)$ there. For fixed $j$ their ratio tends
to positive infinity. This is uniform over $0\le j<b$, since $b$
is fixed.
In particular \(\log\Lambda\asymp y\),
\(y^\delta=o(\log D)\), and
\((\log\log m_*)^2=o(\log D)=o(\log m_*)\).
These scales satisfy the requirements on \(U,R,D\) of
\cite[\S3]{LGK}.

Let \(e\) be the coordinate form extracting the pure first
coordinate.  Thus \(e(h)=\tau^k\ne0\).
Choose a prime \(q\) with \(m=q\Lambda^w\in[m_*,2m_*]\).
At each prime \(\ell\mid\Lambda\) choose a complement
\(C_\ell\) of \(W_\ell\) in \(\mathbf L/\ell\mathbf L\).
Define \(S\) by the requirements
\[
 v\bmod\ell\in C_\ell\quad(\ell\mid\Lambda),\qquad
 e(v)\equiv0\pmod q.
\]
Its index is \(m\) by the Chinese remainder theorem.  All primes
used are different from \(p\) for sufficiently large \(M\).

We verify that \(q\) can be chosen before the complements.
A unitary Fourier transform on \(S\) gives Vandermonde blocks of
size \(m\) with nodes \(f(h)\), one block for each restriction
of the frequency to \(S\).  For two distinct frequencies in
a block one has
\[
 f-f'=\frac N\Lambda\left(\frac{j'}q e+f_0\right),
 \quad |j'|<q\Lambda,\qquad
 (f_0)_e=0,\quad \|f_0\|_\infty<\Lambda,\quad f_0\text{ integral}.
\]
Indeed, the lifts of \(S\) contain \(\Lambda\) times every
coordinate vector except the distinguished one, and \(q\Lambda\)
times that one.  Divide the node difference by
\((N/\Lambda)\tau^k\).  For each \(f_0\) at most one eligible
prime can give
\[
 \left|j'/q+f_0(h)/\tau^k\right|<2^{-m_*^{1/5}}
\]
with \(j'/q\) nonintegral, by separation of fractions with
distinct prime denominators.  There are \(m_*^{o(1)}\) possible
\(f_0\) and \(m_*^{1-o(1)}\) eligible primes by the prime number
theorem.  For \(j'/q\) integral, a violation forces
\(u=(j'/q)e+f_0\) to vanish on \(W\) by the stopping inequality.
It also vanishes on \(C_\ell\) modulo each \(\ell\mid\Lambda\),
since \(u(v)/\Lambda\) is integral on the lifts of \(S\).
Consequently \(\Lambda\) divides \(u\), impossible for a nonzero
integral row of norm \(<\Lambda\).  The constant factor \(\tau^k\)
is harmless in both estimates.  In particular no extra torus
coordinate is needed to separate the nodes.

For fixed \(f,f_0\), successive choices of \(j'\) give differences
separated by at least \(|\tau|^k N/(q\Lambda)\).  Thus at most
\(m_*^{o(1)}\) nodes in a block lie within \(m^{-3}\) of a given
node.  The sum of the positive logarithms of inverse distances
to the other nodes is \(O(m\log m)+m_*^{1/5+o(1)}\).
The nodes are polynomially bounded in \(m\), hence the Lagrange
numerators have coefficient sums at most \(2^{O(m\log m)}\).
The row factorials and Fourier normalizations preserve this
logarithmic bound, proving conditioning uniformly in the
complements.

Suppose now that \(W\subsetneq W_0\).  Lemma~\ref{lem:iw-moving}
applies outside \(O(1+y^\delta)\) primes in \([y,2y]\).
At each remaining prime at least half of \(\Gal(K_N/F)\)
moves \(W_\ell\), since its stabilizer is proper.  By averaging,
a positive fraction of the automorphisms move \(W_\ell\) at
least at one quarter of the primes of the interval.  This uses
no independence between division fields.

Fix such an automorphism \(\sigma\) and choose the complements
independently and uniformly.  Whenever
\(\sigma W_\ell\ne W_\ell\), the probability that
\(\sigma C_\ell\cap W_\ell\ne0\) is at least \(1/\ell\).
Indeed projection to \(\sigma W_\ell\) along a random complement
restricts, modulo \(I=W_\ell\cap\sigma W_\ell\), to a uniform
linear map \(W_\ell/I\to\sigma W_\ell/I\).  Its source and target
have equal positive dimension, and it is singular with probability
at least \(1/\ell\).  A vector in the kernel modulo \(I\) can be
corrected by an element of \(I\) to give an actual kernel vector.
Each success gives a nonzero quotient modulo \(\ell\), hence
\(\ell\mid d_W(g_\sigma^{\otimes k}S)\).
Partition the moved primes evenly into
\(t=\lceil y^{a/4}\rceil\) groups.  Each group contains
\(\gg y/(t\log y)\) primes.  The probability of at least one
success in each group is at least
\[
 \bigl(1-\exp(-c/(t\log y))\bigr)^t
 \ \ge\ (c'/(t\log y))^t\ \ge\ D^{-a/2}
\]
for fixed positive \(c,c'\) and large \(y\).
These successes imply \(d_W(g_\sigma^{\otimes k}S)\ge D\).
Averaging last over complements produces one choice meeting
this inequality for a fraction \(\gg D^{-a/2}\) of the
automorphisms.  They differ from the identity.  Among all
embeddings the fraction is still at least \(D^{-a}\), as \(F\)
is fixed. The space \(W=W_j\) was chosen before the complements
and the automorphisms. Since
\(\log B(W)\le y^\delta=o(\log D)\) and
\(\operatorname{dist}(h,W_\C)\le 2^{-m_*^5}\le 2^{-m^4}\),
this contradicts Lemma~\ref{lem:conj}.

Thus the first equality occurs at \(j=0\) for every sufficiently
large \(M\).  With \(W=W_0\) and the original \(y\), the reduction
of \(S'\) at every \(\ell\mid\Lambda\) has codimension
\(\dim W_0\).  The reduction of \(W'_N\) can account for at
most \(\dim W'\) dimensions there.  Hence each
\(\ell^{\dim W_0-\dim W'}\) divides \(d_{W'}(S')\), giving the
claim upon multiplication.
\end{proof}

\section{Transport from the canonical lift}\label{sec:gm-transport}

We give a Taylor construction on the universal vector extension. Its
arithmetic input consists of evaluations at prime-to-\(p\) torsion points.
An independent change of tangent coordinates will allow us to retain
exact complex jets after truncating the deformation.

\subsection{The deformation and its two tangent coordinates}

Fix a number field with a place above \(p\) and write \(K\) for its
completion, with \(|p|_p=p^{-1}\). We allow a fixed finite enlargement.
Let \(E\) have good ordinary reduction and let \(E_0\) be the canonical
lift of the same special fibre. We choose algebraic integral Weierstrass
equations at this place inducing the same equation on the special fibre.
Indeed the canonical lift has CM, so its \(j\)-invariant is algebraic.
One can start with any algebraic model having that invariant and
approximate a change to a good local equation by an algebraic change
of coordinates, retaining the reduction. We fix the identification of
the reductions. Choose a nonzero algebraic \(u_*\) of positive valuation
dividing the differences of the corresponding coefficients in
\(\mathcal O_K\). Interpolate each Weierstrass coefficient by
\[
 a_i(u)=a_i(0)+u\,\frac{a_i(E)-a_i(0)}{u_*},
 \qquad i=1,2,3,4,6 .
\]
The resulting family \(E_u\) is smooth over \(\mathcal O_K[[u]]\)
and \(E_{u_*}=E\). In characteristic zero we use the coordinates
\[
 X=x+\frac{a_1^2+4a_2}{12},\qquad Y=2y+a_1x+a_3,\qquad
 Y^2=4X^3-A X-B_0 ,
\]
where \(A=c_4/12\) and \(B_0=c_6/216\) are functions of \(u\).
In this section \(B_0\) denotes this coefficient, including when
\(u\ne 0\). All integral arguments use the original Weierstrass family.

Use the ordered differentials \(\omega=dX/Y,\ \eta=-X\,dX/Y\).
Write \(\Omega_u\) for the two-by-two period matrix with these rows
and with oriented cycles as columns. The universal vector extension
\(E_u^\natural\) has complex uniformization
\[
 U=(z,t)^\mathrm{tr}\pmod{\Omega_u\Z^2},\qquad
 (X,Y,b)=\bigl(\wp_u(z),\wp'_u(z),t-\zeta_u(z)\bigr)
\]
over the complement of the origin \(O\) in \(E_u\). In particular
\[
 \partial_z=Y\partial_X+(6X^2-A/2)\partial_Y+X\partial_b,
 \qquad \partial_t=\partial_b .
\]
For a function \(f\) on the affine chart and a point \(T\) there, let
\[
 \mathcal{J}_{T,J} f(\xi)=
  \sum_{i+j<J}\frac{(\partial_z^i\partial_t^j f)(T)}{i!\,j!}
             \xi_1^i\xi_2^j .
\]
The base curve used in the jet is determined by \(T\).

\subsection{An algebraic horizontal derivation}

Primes in this subsection indicate \(u\)-derivatives. Set
\[
 \Delta=A^3-27B_0^2,\;
 \alpha=\frac{-A^2 A'+18B_0 B_0'}{4\Delta},\quad
 \beta=\frac{-6A B_0'+9A'B_0}{2\Delta},\quad
 M=\begin{pmatrix}\alpha&\beta\\-A\beta/12&-\alpha\end{pmatrix}.
\]
Let \(L(u)\) solve \(L'=ML,\ L(0)=1\), so that \(\det L(u)=1\).
The following derivation on the affine chart has no poles there
on a smooth characteristic-zero fibre. It is given by
\begin{align}
 \mathcal{D}u&=1,&
 \mathcal{D}X&=\beta Y b-2\beta X^2-2\alpha X+A\beta/3,\notag\\
 \mathcal{D}Y&=\beta(6X^2-A/2)b-(3\alpha+3\beta X)Y,&
 \mathcal{D}b&=(\beta X-\alpha)b-\beta Y/2 .
 \label{eq:gm-derivation}
\end{align}
To verify it, take derivatives at fixed \(X\) and put
\[
 f=(2\beta X^2+2\alpha X-A\beta/3)/Y,\qquad
 g=-Xf+\beta Y/2.
\]
Differentiating the Weierstrass equation gives
\[
 \partial_u\binom{\omega}{\eta}
     =M\binom{\omega}{\eta}+\binom{df}{dg}.
\]
Thus \(\Omega'_u=M\Omega_u\). The same formula for the primitives
\(z,\zeta_u(z)\) has last column \((f,g)^\mathrm{tr}\) without a constant,
by oddness in the local parameter \(X^{-1/2}\) at \(O\).
Along \(U'=MU\) one obtains \(X'=Y(\beta b-f)\) and
\(b'=(\beta X-\alpha)b-g-Xf\). These give
\eqref{eq:gm-derivation}, including the expression for \(Y'\) by
differentiation of the cubic. In particular the terms with a
denominator \(Y\) cancel, also at the two-torsion points.
Locally over the complex base, horizontal transport is therefore
\(U\mapsto L(u)U\). It preserves the labels of the periods.
The resulting Taylor identities are defined over the coefficient
field, since \(\mathcal{D}\) and \(M\) are.

\subsection{Evaluation on the residue disk}

For \(p\nmid N\) let \(T\) be a nonzero \(N\)-torsion point of
\(E_0^\natural\). Denote its unique deformation of order dividing
\(N\) by \(T(u)\), and write \(T_*=T(u_*)\).
For a polynomial \(F(X,Y,b)\) with constant coefficients put
\[
 \mathcal{T}_H F=\sum_{n=0}^H \frac{u_*^n}{n!}
                     (\mathcal{D}^n F)|_{u=0}.
\]
Here \(F\) is a chosen polynomial representative. Its coefficients
are held fixed, even when they were computed using the invariants of
\(E_{u_*}\). The same construction applies coefficientwise to
additional formal variables. For a two-by-two matrix \(B\), our sample is
\begin{equation}\label{eq:gm-sample}
 \mathcal{J}_{T,J}(\mathcal{T}_H F)(B\xi).
\end{equation}

\begin{proposition}\label{prop:gm-transport}
The matrix \(L=L(u_*)\) exists over \(K\).
If \(\lambda_0\) is the row of a generator of the unit-root line on
\(E_0\) in the ordered cohomology basis \((\omega,\eta)\), the row
\(\lambda_0L^{-1}\) generates the unit-root line on \(E\).
For any fixed real \(\rho\) with \(|u_*|_p<\rho<1\) and
\(d=\deg F\), the coefficient sup norm satisfies
\begin{equation}\label{eq:gm-error}
 \left\|\mathcal{J}_{T_*,J}F(\xi)
   -\mathcal{J}_{T,J}(\mathcal{T}_H F)(L^{-1}\xi)\right\|_p
 \le \|F\|_p\,p^{C_\rho(d+J+1)} (|u_*|_p/\rho)^{H+1}
\end{equation}
for a constant independent of \(N,T,H,d,J\).
Both assertions hold at every ordinary prime, including \(2\) and \(3\).
\end{proposition}

\begin{proof}
After extension of the residue field to an algebraic closure, use the
Serre--Tate frame for the universal ordinary deformation and pull it
back to our disk. By Katz's Main Theorem 4.3.1 and the splitting in
\(\S4.2\) of \emph{Serre--Tate local moduli}
(Lecture Notes in Math.\ 868, 1981, pp.\ 138--202) \cite{Kat},
the ordered basis \(\omega_\mathrm{ST},\nu_\mathrm{ST}\) satisfies
\[
 \nabla\omega_\mathrm{ST}=\nu_\mathrm{ST}\otimes d\log q,\qquad
 \nabla\nu_\mathrm{ST}=0,
\]
where \(\nu_\mathrm{ST}\) spans the unit-root summand and \(q\) is the
Serre--Tate parameter with \(q(0)=1\). In this frame the solution
matrix on period columns has diagonal entries \(1\) and upper-right
entry \(\log q\), with lower-left entry \(0\). Since \(q-1\) is in
\(u\mathcal O[[u]]\) over the enlarged coefficient ring, its logarithm
converges on \(|u|_p<1\). Its coefficient of degree \(n\ge1\)
has norm at most \(n\). The two changes between this frame and
\((\omega,\eta)\) have bounded power-series coefficients.
In fact for \(s=-x/y\) the expansions
\(x=s^{-2}-a_1s^{-1}+O(1)\) and
\(\omega=(1+a_1s+O(s^2))\,ds\) give
\(-x\omega=d(1/s)+O(1)\,ds\). The two regular representatives on the
affine chart and near \(O\), obtained by subtracting \(d(1/s)\)
on the second chart, define an integral de Rham class. Its image
in \(H^1(\mathcal O)\) pairs with \(\omega\) to a unit, so this
class and \(\omega\) are an integral basis. The shift from \(x\)
to \(X\) adds a bounded multiple of \(\omega\). Concretely, if the
column \((\omega,\eta)^{\mathrm{tr}}\) equals \(G(u)\) times
the Serre--Tate column, then
\[
 L(u)=G(u)\begin{pmatrix}1&\log q(u)\\0&1\end{pmatrix}G(0)^{-1}.
\]
Consequently \(L(u)\) and \(L(u)^{-1}\) have coefficients of norm
\(O(n+1)\), and the differential equation gives descent to \(K\).
The row of a horizontal class satisfies \(\lambda'=-\lambda M\).
It follows that \(\lambda_0L(u)^{-1}\) represents a constant
multiple of \(\nu_{\mathrm{ST}}\) throughout the disk.
The \'etale quotient of the ordinary $p$-divisible group gives
the unit-root subcrystal of the contravariant Dieudonn\'e crystal.
After trivializing its \'etale Tate module it is the fixed summand
in Katz's frame. By crystalline base change it gives the slope-zero
line on each good lift. This does not require a Frobenius lift
fixing the parameter $u_*$.

We next describe the integral chart used for torsion. We keep
\(s=-x/y\) at \(O\), so \(z=s+O(s^2)\).
The transition from the affine chart to a chart over a neighbourhood
of \(O\) for the additive coordinate is addition of \(1/s\).
Indeed \(b+1/s=t-\zeta_u(z)+1/s\) is regular there. Put
\(c(u)=(1/s-\zeta_u(z))|_{s=0}\), the coefficient of \(s^2\)
in \(z(s)\). Expanding \(\omega=(1+a_1 s+O(s^2))\,ds\) gives
\(c(u)=a_1(u)/2\). Use \(b-c(u)\) on the affine chart
and \(b+1/s-c(u)\) near \(O\) to put the identity at zero.
For integrality, observe that the class of \(1/s\) generates
\(H^1(E_u,\mathcal O)\), by its residue pairing with \(\omega\).
This rigidified additive torsor has an integral extension law.
Indeed on the square the pullback of its class under addition is
the sum of the pullbacks from the factors, by the degree-one
K\"unneth decomposition and restriction to the axes.
The resulting torsor isomorphism is unique upon normalization at
\((O,O)\), since global functions on the square come from the base.
The same uniqueness on the cube proves associativity, and the
generic fibre gives the stated uniformization.

Multiplication by \(N\) is invertible on the additive kernel.
Thus \(E_u^\natural[N]\) maps isomorphically to the finite \'etale
group \(E_u[N]\). Hensel lifting over the power-series base, after
an unramified extension, gives \(T(u)\). Its projection avoids \(O\)
even on the special fibre. The coordinates \(X,Y,b\) of \(T(u)\)
have power-series coefficients bounded by a fixed constant, using
the integral chart just described. In residue characteristics \(2,3\)
the short coordinates are used as rational functions with bounded
denominators on this chart. No smooth special fibre in the short
coordinates is required. The formal horizontal deformation
at \(T\) is the same section by uniqueness, since the complex
calculation carries period fractions to period fractions.
For the full, untruncated pullback the jet identity is
\[
 \sum_{n\ge0}\frac{u^n}{n!}\,
       \mathcal{J}_{T,J}\bigl((\mathcal{D}^nF)|_{u=0}\bigr)(\xi)
     = \mathcal{J}_{T(u),J}F\bigl(L(u)\xi\bigr).
\]
This follows formally from the complex identity for \(U\mapsto L(u)U\).

To estimate the coefficients on the right one needs a uniform
bound for the powers of \(L(u)\). The preceding linear bound on
individual coefficients alone would give a loss depending on both
\(J\) and the truncation index. Fix a real radius
\(|u_*|_p<\rho<1\). On this disk the two matrices \(L(u)^{\pm1}\)
are bounded. The invariant derivations have polynomial coefficients
of bounded norm there, increase degree by at most one per application,
and the jet factorials cost at most \(p^{J/(p-1)}\).
Thus the right side has Gauss norm at radius \(\rho\) at most
\(\|F\|_p p^{C_\rho(d+J+1)}\).
Evaluating the tail and making the fixed substitution
\(\xi\mapsto L^{-1}\xi\) proves \eqref{eq:gm-error}.
\end{proof}

For a fixed number of elliptic factors one uses a single deformation
variable \(u\), the sum of the vertical parts in
\eqref{eq:gm-derivation}, and a single \(\partial_u\).
Indeed the product jets at the moving torsion sections have the same
identity by the Leibniz rule. The proof bounds the Gauss norm of each
monomial by \(p^{C_\rho(d+J+1)}\) using its total degree \(d\)
and total jet order \(<J\). The ultrametric inequality then proves
\eqref{eq:gm-error} for the product. The truncation can thus be made
in the single variable \(u\) before substituting any of the independent
jet increments. At the receiving place further linear substitutions
with bounded matrix entries cost at most \(p^{O(J)}\).

\subsection{Sizes and complex localization}

Write \(s_0=d+H+J+2\). The degree in \(X,Y,b\) of
\(\mathcal{T}_H F\) is at most \(d+2H\). For all monomials \(F\)
of degree at most \(d\), the polynomials
\[
 \mathcal{J}_{\,\cdot\,,J}(\mathcal{T}_H F)(B\xi)
\]
in \(X,Y,b,\xi\) and the four entries of \(B\) have a common
ordinary denominator and coefficient sums at each complex embedding
whose logarithms are \(O(s_0\log s_0)\).
Indeed \(\mathcal{D}\) acts on the polynomial ring in
\(u,X,Y,b,\Delta^{-1}\), by adjoining a variable for \(\Delta^{-1}\)
with derivative \(-\Delta'\Delta^{-2}\). In that presentation the
number of degrees added in each step is bounded. Each derivative
multiplies the coefficient sum by at most a constant times the current
degree and introduces at most a fixed denominator. The same holds
for the invariant derivatives. Evaluation at \(u=0\) introduces
powers of a fixed denominator to exponent \(O(s_0)\), as does
multiplication by powers of \(u_*\). Finally \(H!J!\) clears the
Taylor and jet factorials. This proves the simultaneous bound.

We record why the nonzero \(E_0^\natural[N]\) coordinates themselves
have joint logarithmic height \(O(\log(2N))\) in the sense of
\cite[\S4]{LGK}. In a complex uniformization choose the representative
\((z,t)=\Omega_0 v\), \(v\in[0,1)^2\cap N^{-1}\Z^2\).
The distance of \(z\) to the period lattice is at least \(c/N\),
for a fixed \(c>0\). Thus \(X,Y,b\) are \(O(N^2),O(N^3),O(N)\),
respectively, uniformly over the finitely many conjugate models.

At finite places use good integral models, allowing a fixed local
extension at the finitely many bad places. This is possible since
\(E_0\) has CM and thus potentially good reduction everywhere.
With valuation normalized by \(v(\ell)=1\) above the prime \(\ell\),
the local parameter of a nonzero torsion point reducing to \(O\)
has valuation at most \(1/(\ell-1)\), by injectivity of the formal
logarithm on the smaller disk. Such reduction requires \(\ell\mid N\).
Lift the projected point to an integral point of the additive torsor
in one of the two charts above. Its \(N\)-fold multiple has integral
additive coordinate in the identity fibre. The unique correction to
make the lift \(N\)-torsion therefore has valuation at least \(-v(N)\).
Passing back to the affine chart costs at most one pole \(1/s\).
In particular a fixed power of \(N\) clears the moving denominators.
Changes from local good equations cost fixed factors at the exceptional
places. Indeed the two \(X\)-coordinates differ by a scaling and a
constant, the two \(Y\)-coordinates by a scaling, and the affine
additive coordinates by a scaling and a constant, as follows from
their transition functions with a simple pole at \(O\).
This gives a single integer \(c_0 N^{c_1}\) clearing all coordinates,
with \(c_0,c_1\) fixed. Including torsion evaluations in the preceding
coefficient bound consequently costs only \(O(s_0\log(2N))\).
The value at the zero label can be excluded separately. These labels
occupy \(1/N^2\) of a full two-dimensional torsion grid.

At a complex embedding the sample \eqref{eq:gm-sample} is exactly the
jet of the periodic meromorphic function
\[
 v\longmapsto (\mathcal{T}_H F)(\Omega_0 v)
 \quad\text{at the increment}\quad \Omega_0^{-1}B\xi .
\]
Here evaluation at \(\Omega_0 v\) uses the uniformization above.
The period matrix in this formula belongs to the conjugate base
curve. Identifying its homology basis can reindex the torsion
labels by an element of \(\GL_2(\Z/N\Z)\).
Outside a neighbourhood of radius \(\delta\) of \(0\) on
\(\mathbb R^2/\Z^2\), the function extends to complex polydisks
of radius \(c\delta\). For \(0<\delta<1/4\) the logarithm of its
supremum there, with negative values replaced by zero, is bounded by
\[
 \log^+\|F\|_{\mathrm{coeff},1}
       +O\bigl(s_0\log(s_0/\delta)\bigr).
\]
Indeed the only poles are over \(O\), of orders at most \(2,3,1\)
on the three generators, and the real map given by the first row
of \(\Omega_0\) is invertible onto \(\C\).
An omitted neighbourhood costs \(O((\delta+N^{-1})^2)\) of the grid.

For the scales of \cite[\S\S3,7,9,11]{LGK} take \(N=m^k\).
If \(d,J\) and the logarithmic bounds on the inputs are
\(P R^{O(1)}\), the same order of \(H\) suffices for any prescribed
precision \(2^{-P R^{C'}}\) in \eqref{eq:gm-error}, with \(C'\) fixed.
For \(\delta=R^{-C''}\) the resulting logarithmic bounds are still
\(P R^{O(1)}\), including substitutions of \(B\) of common logarithmic
height \(O(\log m)\). In particular the analytic increment for every
complex sample is exact even when its matrix \(B\) varies independently
of the Taylor coefficients. The equality \(B=L^{-1}\) is used only
at the receiving \(p\)-adic value.

\section{Finite-place samples of the Poincar\'e jets}
\label{sec:form}

We use the frame and chart $\mathcal A$ of
Lemma~\ref{lem:complex-moves}.  We explain both the torsion labels and
the order of Taylor expansion.  The latter matters because compression
uses an exact jet identity at each complex sample.  In this section
$\mathcal R$ denotes the marked lift before multiplication by $n_0$.
The grid uses $[n_0]\mathcal R$.  One can take $n_0=1$ if the lift
already lies in the required neighborhood. Throughout this section
$*$ denotes an optional pure elliptic factor. With several pure
factors the formulas carrying $*$ are repeated separately in each,
using the same tangent change on all copies.

\subsection{A splitting over the formal neighborhood of the second argument}

Use $X=\wp(z)$, $Y=\wp'(z)$, $\zeta'=-X$, $\sigma'/\sigma=\zeta$,
with $\sigma'(0)=1$.  No choice of the unit-root splitting is built
into these formulas.  Put $s(q)=-2X(q)/Y(q)$. For $U=(z,t)$ and
$b=t-\zeta(z)$ write
\begin{equation}\label{form:h}
 H(U;q)=s(q)\frac{\sigma(z+q)}{\sigma(z)\sigma(q)}e^{-tq}
  =\frac{s(q)}{\sigma(q)}
    \exp\left(-bq+\sum_{n\ge2}
           \zeta^{(n-1)}(z)\frac{q^n}{n!}\right).
\end{equation}
The second expression makes sense on the affine chart of
$E^\natural$ over the field of definition of the Weierstrass equation.
Its constant coefficient is one. Each coefficient is a polynomial
in $X,Y,b$. The identity follows by expanding the logarithm at a point
with base different from the origin. It also gives a formula at
prime-to-$p$ torsion without taking an elliptic logarithm of the
torsion point.

For a fixed $q$ the algebraic fiber coordinate is $y=e^\gamma H(U;q)$.
We record how the resulting group law works.  The multiplicative
factor for adding points above $U,V$ is
\begin{equation}\label{form:cocycle}
 c(U,V;q)=\frac{H(U+V;q)}{H(U;q)H(V;q)}.
\end{equation}
It depends only on the two base points and the marked point.
Indeed the sigma quotient after cancellation is
\[
 \frac{\sigma(z+v+q)\sigma(z)\sigma(v)\sigma(q)}
 {s(q)\sigma(z+v)\sigma(z+q)\sigma(v+q)},\qquad V=(v,t').
\]
For generic $v,q$ we have
\[
 (s(q)c(U,V;q))^{-1}=\zeta(z)+\zeta(v)+\zeta(q)-\zeta(z+v+q).
\] As elliptic functions
of $z$ the two sides have the same simple poles, residues $1,-1$
at $0,-v-q$, and the same zero at $-v$. Two applications of the
zeta addition formula therefore prove rationality over the coefficient
field.  The cocycle identity follows by cancellation. Near the origin
the coordinate $s(z)y/s(q)$ removes the pole in $z$ and takes the
value $e^\gamma$ at $U=0$.  This is the rigidification used below.

Fix a place $v_0$ above $p$, and take the $P_j$ sufficiently deep in
the formal group, with logarithms $q_j$. All radii below are allowed
to depend on the fixed model at $v_0$. With good reduction, nonzero
prime-to-$p$ torsion on the base stays off the origin after reduction.
The coordinates $X,Y,b$ of the unique lifts of such torsion to
$E^\natural$ are uniformly bounded at $v_0$. To see this, use the
universal vector extension of the good integral model. Multiplication
by $N$ is invertible on its vector kernel if $p\nmid N$, so the
torsion lifts are integral. On the inverse image of the affine
Weierstrass chart one only needs a fixed power of $p$ to clear the
denominators of the three coordinate functions. The same bound holds
on a fixed small neighborhood under invariant translation. Thus
\eqref{form:h} and its inverse converge on that neighborhood for
all sufficiently small $q$. This can also be seen by differentiating
$X,Y,b$ with the two invariant derivatives
\[
 \partial_z(X,Y,b)=(Y,6X^2-g_2/2,X),\qquad
 \partial_t(X,Y,b)=(0,0,1).
\]
An iterate of order $n$ has denominators at $v_0$ bounded by
$p^{O(n+1)}$, including the divided-power factorial.  The scalar
series $s(q)/\sigma(q)$ has positive radius and constant term one.
Indeed the invariant parameter and its inverse series converge on a
small disc by the formal logarithm and exponential.  Integrating
$-X(q)+q^{-2}$ twice and exponentiating gives $\sigma(q)/q$ there.
Decreasing the radius absorbs the denominators of integration and
exponentiation. These arguments also work in residue characteristic
two or three after the fixed change from a good model to short form.

\begin{lemma}[Local labels]\label{form:labels}
Let $T$ be a point of $E^\natural[N]$ with nonzero projection to $E$,
where $p\nmid N$. In the chart above it the point with coordinate
$H(T;q)$ is $N$-torsion, and the other $N$-torsion lifts have
coordinates $\rho H(T;q)$ with $\rho\in\mu_N$. Together with the
rigidification above zero these choices with $\rho=1$ give a group
section on $N$-torsion.  For a small tangent vector $w=(z',t')$
and a small $g'$, adding the local point with coordinates
$(w,g')$ to this lift gives the fiber coordinate
\[
                   \rho\exp(g')H(T+\exp_{E^\natural}w;q).
\]
\end{lemma}

\begin{proof}
We give the formal argument to justify that the choices of roots
respect addition. In a complex uniformization $H(U;q)$ is unchanged
by replacing $(z,t)$ by $(z+\omega,t+\eta(\omega))$. Consequently
$U\mapsto (U,H(U;q))$ defines a holomorphic group section by
\eqref{form:cocycle}, using the regular fiber chart at the poles or
zeros. It has value one in the rigidification at $U=0$.
For fixed $T,T'$ of order dividing $N$ the resulting addition
identities are identities of Laurent series in $q$ over the number
field of the torsion points.  Indeed for each nonzero argument the
coefficients of \eqref{form:h} are algebraic, the group law is
algebraic, and at zero one uses the rigidified value one. This last
case can equivalently be computed by multiplying by $s(z)/s(q)$
before taking $z\to0$. The same argument applies after translating
a nonzero $T$ by formal variables $w$. Near the origin itself, write
$\sigma(z)=z\sigma_1(z)$ with $\sigma_1(0)=1$. The formula for $H$
there becomes
\[
 \frac{s(q)}q\frac{z+q}{z}
 \frac{\sigma_1(z+q)}{\sigma_1(z)\sigma_1(q)}e^{-tq}.
\]
The two moving divisors are explicit in this formula. After removing
them the remaining factor is analytic and invertible on a fixed
small bidisc. Thus the formal identities specialize at $v_0$ on
the indicated neighborhoods, including by continuation in the
regular chart at the identity. This proves the section and the
translation formula. At a sum $T+(-T)=0$, with $T\ne0$, one
can also check the specialization directly. The product
$H(T;q)H(-T;q)=s(q)^2(X(q)-X(T))$ by the addition formula.
In the rigidified output chart the cocycle tends to the reciprocal
of this unit. This includes the case of a nonzero point of order two.
The kernel on $N$-torsion is $\mu_N$.
\end{proof}

Let $l_i=(q_i,t_i)$ and $g_{ij}$ be the analytic coordinates of
$\mathcal R$. The pair $l_i$ refers to a lift to $E^\natural$.
Take the lifts near zero and use $n_0$ so that $n_0 l_i,n_0g_{ij}$
are in the small exponential domains. If necessary the domain for
the first variable at the identity is made smaller than $|q_j|_p$.
More explicitly, start with $g_{ij}=\log_p(y_{ij}/H(U_i;q_j))$ on
the marked point. The quotient in \eqref{eq:gamma} is a unit.
Take $n_0$ to kill all residue-field unit factors
and then to make these units sufficiently close to one.  The
quotient on the multiple is then $\exp(n_0g_{ij})$. Indeed the
quotient is multiplicative by \eqref{form:cocycle}, including
across a change of fiber chart, by the two-variable formula with
the factor $(z+q)/z$ removed. At every
place $v$ of $K_N$ above $v_0$, the grid over $x=a/N$ has labels
\[
 (a,(T_i)_i,(\rho_{ij})_{i\le j},T_*),\qquad
 T_i,T_*\in E^\natural[N],\quad \rho_{ij}\in\mu_N.
\]
For the basic grid the optional factor $T_*$ is omitted in the CM case. On the subset
with all $T_i,T_*$ nonzero the actual coordinates are
\begin{equation}\label{form:grid}
 V_i=T_i+\exp_{E^\natural}(n_0 x l_i),\quad V_*=T_*,
 \qquad y_{ij}=\rho_{ij}\exp(n_0xg_{ij}) H(V_i;q_j).
\end{equation}
Indeed applying the local exponential to $N^{-1}$ times the
logarithm of $[n_0]\mathcal R$ gives one choice of division point,
and Lemma~\ref{form:labels} gives all its
torsion translates, one factor at a time.  For a fixed embedding into the local algebraic closure,
the division point furnished by the local exponential is one
of the solutions already included in $K_N$. The same is true
of the labelled torsion lifts by Lemma~\ref{form:labels}.
No algebraicity of the separate factors in the analytic product
is required. Indeed the division points are algebraic since the multiplication map on the semiabelian quotient is
finite and the unique vector lifts are obtained by division by $N$
in the vector kernel. Adding labels is linear, with the carry in $a$ absorbed by
$[n_0]\mathcal R$. In particular this change of labels is an
invertible linear map modulo $N$, including the labels above zero.
With $b_0$ elliptic factors the omitted fraction is at most $b_0/N^2$.

\subsection{The polynomial samples}

Write $E_0$ for the central curve in
Proposition~\ref{prop:gm-transport}.  When $E$ already has CM we can
use $E_0=E$ and identity transport. Write $S_i,S_*$ for the
$N$-torsion labels on $E_0^\natural$ corresponding to $T_i,T_*$ by
the prime-to-$p$ torsion identification. It is linear modulo $N$.
Let $L$ carry invariant increments on $E_0^\natural$ to those on
$E^\natural$ in our chosen frames.  We use independent parameters
\[
 \Gamma=((q_i,t_i)_i,(g_{ij})_{i\le j},(\chi_j)_j,B),
 \qquad
 \chi_j=\zeta(q_j),\quad B=L^{-1}\quad\text{at the true value }\Gamma_p .
\]
The two occurrences of each $q_i$, in $l_i$ and as a marked point,
use the same parameter. The $\chi_j$ are treated independently even
though their true values depend on $q_j$.  In particular no Taylor
series of a zeta function at its pole is evaluated at an integer sample.

Fix a polynomial expression $f\in\mathcal A$ over $F$ with degree and
coefficient bound $D_f=mR^{O(1)}$.  Let $X_0$ be an independent
scalar, $V=(V_i,V_*)$ independent points of $E^\natural$ on the
affine chart and $Z=(Z_{ij})$ independent invertible scalars.  Form
the following expression in formal variables.
\begin{align}
 W_i&=V_i+\exp_{E^\natural}(n_0 X_0 l_i),\qquad W_*=V_*,\notag\\
 \Phi(X_0,V,Z)&=
 f\left(X_0,W,
  \bigl(Z_{ij}\exp(n_0 X_0g_{ij})H(W_i;q_j)\bigr)_{i\le j}\right).
 \label{form:expand}
\end{align}
For the inverse generators in $f$ use
\[
 (X(W_i)-X(P_j))^{-1}
       =-c_j\sum_{a\ge0} c_j^a X(W_i)^a,\qquad c_j=X(P_j)^{-1}.
\]
Here one initially treats the $c_j$ as small auxiliary variables.
After truncation they are replaced by their fixed algebraic values.
Take total degree $<A$ in $l_i,g_{ij},c_j$ in \eqref{form:expand},
leaving $X_0,V,Z$ untouched, and denote the result by $\Phi_A$.
We use $A=\lceil C P\rceil$ with $C$ a sufficiently large fixed
constant.  The $c_j$ are small since the original points are deep.

Apply the horizontal Taylor operator of \eqref{eq:gm-sample} on
all the elliptic factors of $\Phi_A$ with one deformation parameter.
Only the coordinate functions of $V$ undergo transport. Scalar
coefficients, including coefficients depending on the original
marked points, are held fixed.  The result is written as
\begin{equation}\label{form:transport}
 \Psi(X_0,S,Z;\Gamma)=\mathcal T_H\Phi_A
     =\sum_{n=0}^H\frac{u_*^n}{n!}
               (\mathcal D^n\Phi_A)\big|_{u=0},
 \qquad H=PR^{O(1)}.
\end{equation}
In this formula $H$ as an integer denotes a truncation order.
The variables $S$ now range over the central curve. In the constant
case use just $\Psi=\Phi_A$. The operators on distinct factors
commute when acting by invariant translation, and the horizontal
derivation uses the sum of the fiber vector fields and a single
derivative in the base.

In the algebraic frame write $\xi=(\xi_0,(\xi_i)_i,
(\xi_{ij})_{i\le j},\xi_*)$, with
$\xi_i=(\xi_{z_i},\xi_{t_i})$, and put
\begin{equation}\label{form:inc}
 \begin{split}
 w_i&=B(\xi_i-n_0 l_i\xi_0),\qquad w_*=B\xi_*,\\
 v_{ij}&=\xi_{ij}-\chi_j\xi_{z_i}+q_j\xi_{t_i}
                                -n_0 g_{ij}\xi_0 .
 \end{split}
\end{equation}
The polynomial jet assigned to the label is
\begin{equation}\label{form:sample}
 \mathcal M_v(\Gamma)=
 \left[\Psi\left(x+\xi_0,
   (S_i+\exp_{E_0^\natural} w_i)_i,
   (\rho_{ij}\exp v_{ij})_{i\le j};\Gamma\right)\right]_{\deg\xi<J}.
\end{equation}
The index $i$ in the middle argument includes the optional factor.
Only the final jet order is truncated in this step. In particular
the occurrences of $l_i,g_{ij}$ inside \eqref{form:inc} are retained
to every order allowed by the jet.

\begin{proposition}[Compatibility at both places]\label{form:main}
On the retained blocks the following assertions hold.
\begin{enumerate}
\item The entries of \eqref{form:sample} are polynomials over $K_N$
in a fixed number of variables of degree $PR^{O(1)}$. For integer
values $j$ of the variables of size $m^{O(1)}$ all samples together
have a common ordinary denominator and absolute values at every
complex embedding whose positive logarithms are $PR^{O(1)}$.
\item At $\Gamma_p$ the entrywise error from the original
algebraic jet of $f$ is $\le 2^{-30P}$ at $v$. The constant $30$
may be made arbitrarily large by the choices of $A,H$.
\item At every complex embedding and every such $j$ with
$\det B_j\ne0$, the sample is the exact jet of a single function
on the relabeled grid, with increment given by
\begin{equation}\label{form:matrix}
 M_{\sigma,j}^{-1}\xi=
 \left(\xi_0,(\Omega_{0,\sigma}^{-1}w_i)_i,
     (v_{ij}/\tau)_{i\le j},\Omega_{0,\sigma}^{-1}w_*\right),
 \qquad \tau=2\pi\mathrm i .
\end{equation}
Here $w_i,v_{ij}$ denote \eqref{form:inc} at the sample, and
$\Omega_{0,\sigma}$ is the central period matrix of the conjugate
curve in the chosen frame. The hypotheses of
Lemma~\ref{lem:complex-localization} hold with arbitrarily small
fixed inverse powers of $R$ as excluded fractions.
\end{enumerate}
\end{proposition}

\begin{proof}
We begin with the degrees and denominators. In each positive
degree $n$ in the small variables of \eqref{form:expand}, the
series of every generator has polynomial coefficients of degree
$O(n+1)$ in $X_0,X,Y,b$ and the Laurent coordinates $Z$.
The degree bound follows from the displayed invariant derivatives
and \eqref{form:h}.  In particular expanding a negative power of
$H$ uses the inverse of a series with constant term one.
For the coefficients of all the generators in degree $n$ one
common denominator divides
\[
                       c^{n+1}(c'n)!
\]
for fixed positive integers $c,c'$, with logarithmic absolute values
$O((n+1)\log(n+2))$ at every complex embedding. We give details for
the scalar series in \eqref{form:h}.  The parameter $s$ and the
regular functions $s^2X,s^3Y$ at zero have series in the invariant
variable with coefficients given by iterates of the invariant
derivation divided by $n!$. Choose a fixed affine neighborhood of
zero where the three functions are regular. Write the derivation
on a finite set of generators of its coordinate ring as polynomials.
Iteration increases degree by a bounded amount, coefficient sums
by at most a constant times the current degree plus one at each
step, and fixed denominators to at most a linear power. Evaluation
at the origin has the same type of bound. Dividing $s(q)$ by $q$
shifts the coefficients by one, and $(n+1)!$ divides $(2n)!$
for $n\ge1$. Taking reciprocals of units with constant term one
preserves the stated type of denominator by the multinomial formula.
This gives $q^2 X(q)$, and two integrations of $-X(q)+q^{-2}$
followed by exponentiation give $\sigma(q)/q$. Integration or
exponentiation only requires increasing $c'$ by a fixed constant.
Indeed for a partition of degree $n$ into positive degrees $n_i$,
the product of the $(c'n_i)!$ divides $(c'n)!$ and the extra
exponential factorial divides $n!$. At complex places the same
coefficient-sum estimates follow by multiplying the bounds in
each partition, since the number of ordered partitions is at most
exponential. The other factors in \eqref{form:h} use the polynomial
derivations displayed above.

It follows that after truncating and taking products for $f$ the
degree is $O(A+D_f)$ and a denominator of the form
$c^{O(A+D_f)}(c'A)!$ times the coefficient denominator of $f$
suffices. The log coefficient sums are
$O((A+D_f)\log(2+A+D_f))$.  Substitution of the $c_j$ costs only
$O(A)$ additional bits. Apply the size bounds after
Proposition~\ref{prop:gm-transport} to \eqref{form:transport} and
to the final jets. For a product of factors the same estimates
hold with the sum of their degrees, by the Leibniz rule. The
exponentials in the toric increments are jets of monomials
$Z^{\nu}$ and cost at most $O(J\log(2+A+D_f+J))$ bits.
The substitution \eqref{form:inc} adds at most $2J$ to the parameter
degree. Evaluation of $x$ costs $O((A+D_f+J)\log N)$ bits, and
$\rho_{ij}$ are roots of unity. On $E_0^\natural[N]$ away from
zero the common integer denominator $c_0N^{c_1}$ and archimedean
bounds proved after Proposition~\ref{prop:gm-transport} apply.
Consequently the joint logarithmic bound for all integer samples
is $O((A+H+D_f+J+1)\log m)$, of the required order. These estimates
do not involve a product of denominators over the labels.

Next consider the receiving place. In \eqref{form:expand} we can
vary $X_0$ over the unit disc, $V_i$ in a uniform small neighborhood
of nonzero $T_i$, and $Z_{ij}$ near $\rho_{ij}$. On these domains
the series for the generators have bounded Gauss norms on a fixed
polydisc in the small variables strictly larger than the true
values. For the inverse generators this follows from $|c_j X|_p<1$.
For \eqref{form:h} it follows from the uniform bounds above. One
may equivalently use $n_0 l_i,n_0g_{ij}$ as the variables for the
translation and exponential, keeping $q_j$ small separately in
\eqref{form:h}. Identifying the repeated variables preserves the
total-degree truncation. Choose a fixed radius for $\xi$ so small
that the true increments in \eqref{form:inc} stay in these domains.
This is possible even though $\chi_j$ may be large at $v_0$.
Truncating \eqref{form:expand} thus costs at most
\[
                     2^{-c_2 A+O(D_f+J+1)}
\]
in each jet coefficient, with $c_2>0$.  Here the cost of the
coefficient denominator of $f$ is included in $O(D_f)$, and
extracting a jet of order $<J$ on a fixed disc costs $O(J)$ bits.
Choose $C$ large using $D_f+J=o(P)$. For the second truncation use
\eqref{eq:gm-error} on the product of the elliptic factors. In that
proof the product of the analytic bounds at the same fixed radius
costs at most $p^{O(A+D_f+J+1)}$ including the coefficient norms
at $v_0$. For this last bound the factorial-denominator argument
uses $v_p(n!)\le n/(p-1)$, and the fixed substitutions have degree
$O(A+D_f+J)$.  Thus a sufficiently large $H=PR^{O(1)}$ gives the
required precision. Neither truncation depends on $N$ through the
torsion labels.

To identify the limit, horizontal transport converts the increment
$w_i$ at $S_i$ into $\xi_i-n_0 l_i\xi_0$ at $T_i$. The translation
in \eqref{form:expand} then gives
\[
  \xi_i-n_0l_i\xi_0+n_0(x+\xi_0)l_i=\xi_i+n_0 x l_i .
\]
In the torus we have
\[
 v_{ij}+n_0(x+\xi_0)g_{ij}
 =\xi_{ij}-\zeta(q_j)\xi_{z_i}+q_j\xi_{t_i}+n_0 xg_{ij}.
\]
These are precisely the analytic increments for the algebraic
frame $d\gamma_{ij}+\zeta(q_j)\,dz_i-q_j\,dt_i$ at
\eqref{form:grid}. This proves the asserted estimate for the
original jet. In particular one does not need convergence of a
complex Taylor series at the integer sample.

Finally let $\sigma$ be an arbitrary complex embedding and put
$\Omega=\Omega_{0,\sigma}$. Label $\sigma S_i$ by
$\theta_i\in N^{-1}\Z^2/\Z^2$ using $\Omega$, and label
$\sigma\rho_{ij}$ by $\theta_{ij}$ using $\exp(\tau\theta_{ij})$.
This is an invertible linear relabeling modulo $N$. The common
function whose jets occur is
\[
 (x,\theta)\longmapsto
  (\sigma\Psi)\left(x,(\Omega\theta_i)_i,
          (\exp(\tau\theta_{ij}))_{i\le j};j\right).
\]
All optional pairs are included. The jet identity with
\eqref{form:matrix} is exact by \eqref{form:sample}, since all
earlier truncations were made on the function before inserting
the increments. Both the matrix and its inverse have norm
$m^{O(1)}$ by the triangular formulas and the nonzero integral
determinant of $B_j$. The only elliptic poles are above zero.
Away from tubes of radius $R^{-b_0}$ about these loci, the
polynomial bound on $X,Y,b$, the coefficient bounds above and the
degree bound give log sup norm $PR^{O(1)}$ on complex neighborhoods
of width $R^{-O(1)}$. Enlarging the tubes by a fixed factor costs
$O((R^{-b_0}+N^{-1})^2)$ of the grid on each elliptic factor.
Removing the cube boundary costs $O(R^{-b_0}+N^{-1})$.
The exponent $b_0$ can be arbitrarily large. This proves the final
assertion.
\end{proof}

\begin{corollary}[A common family in the original basis]\label{form:family}
For each $v\mid v_0$ the grid operator of
Proposition~\ref{prop:crt-repair} admits a polynomial approximation
over $K_N$ with the bounds in Proposition~\ref{form:main}, where at
each complex embedding an additive correction of normalized rank
$O(R^{-A_0})$ is allowed for an arbitrarily large fixed $A_0$.
The increment matrix is unaffected. One can interpolate a tensor
power of a product of these operators using only invertible $B$
at integer samples of polynomial size whenever the degree of the
tensor power is $m^{O(1)}$.
\end{corollary}

\begin{proof}
Extend \eqref{form:sample} by zero on the omitted blocks, precisely
those where some elliptic projection reduces to the origin.
This application uses two approximations of different matrices.
Any dyadic correction made at the original complex embedding has
already been included in the operator over $K_N$. Keep that operator
fixed. At the chosen $v$ apply Lemma~\ref{lem:crt-lift} to the
difference of the repaired
operator and the original local jet extended by zero, with precision
$2^{-40P}$. Add the lifted matrix to every sample at this place
without varying it in $\Gamma$. Its rank bound survives every
embedding, and this construction retains a joint logarithmic
height bound $PR^{O(1)}$. In particular there is no need to
approximate the coefficients of an interpolation formula.
If $D_1$ bounds the coordinate degrees after products and tensor
powers, use the integer nodes $0,\ldots,D_1$ for each parameter
except the two diagonal entries of $B$. For each of those use
$2(D_1+1),\ldots,2(D_1+1)+D_1$. Every resulting matrix is
invertible. Interpolation on this Cartesian product is exact
for polynomials of the stipulated degrees, including evaluation
at the possibly nonintegral tuple $\Gamma_p$. The number of
variables is fixed, so there are only $m^{O(1)}$ samples.

For clarity, the rows omitted at $v$ may be scattered after a complex
relabeling. At that complex embedding take as the reference matrix
the \emph{full} meromorphic jet on the complement of the complex
tubes, including the formerly omitted rows there, and zero on the
tubes. The difference from the zero-extended polynomial sample is
supported on the union of the two exceptional row sets apart from
the fixed low-rank correction. Its norm is bounded by the sum of the
two matrix norms. Only the complex tubes and the cube boundary are
thickened in the localization lemma. No thickening of the omitted
finite-place rows is needed.
\end{proof}

\section{The two CM weights and the rational hyperplane}
\label{sec:weights}

\subsection{The CM frame}
Take $E_0=E$ and $L=1$ if $E$ has CM. Otherwise use the canonical
lift and the transport $L$ of Proposition~\ref{prop:gm-transport}.
Write $B_p=L^{-1}$, with determinant one. On $E_0$ the unit-root
line is generated by $\eta_0+c_0\omega_0$ for an algebraic $c_0$.
Indeed the CM action preserves the Hodge and the unit-root lines.
It has distinct characters on the two lines, since the Hodge line
and its quotient have the two different CM types. For the unit-root
line one uses the endomorphism action on crystalline cohomology,
after a finite residue extension if necessary. The two eigenspaces
of the algebraic de Rham action are defined over a number field.
An ordinary slope-zero line is complementary to the Hodge line.
The Hodge line has index one and cannot be a slope-zero subobject
by weak admissibility. In the CM case this also follows from the
slopes of the two characters. Define
\begin{equation}
 R_0=\bmat{1&0\\c_0&1},\qquad
       (c,1)=\frac{(c_0,1) B_p}{(c_0,1) B_p e_t}.
 \label{eq:unitrow}
\end{equation}
The denominator is nonzero by the same complementarity on $E$.
Only algebraic $c_0$ enters a change of variables prior to
specialization. The value $c$ need not be algebraic.

For a parameter $\Gamma$ as in Section~\ref{sec:form}, define the
linear map $K_\Gamma$ in the original tangent coordinates as follows,
using $l_i=(q_i,t_i)^{\mathrm{tr}}$.
\begin{equation}\label{eq:K}
\begin{aligned}
 X_0&=\xi_0,\\
 v_i&=R_0 B(\xi_i-n_0 l_i\xi_0),\\
 Z_{ij}&=\xi_{ij}-\chi_j\xi_{z_i}+q_j\xi_{t_i}-n_0g_{ij}\xi_0,\\
 w&=R_0 B\xi_* \quad\text{when the extra copy is present}.
\end{aligned}
\end{equation}
Here $B$ is the variable of \eqref{form:inc}. The map has entries
in $F[\Gamma]$. The matrix $(\det B)K_\Gamma^{-1}$ also has
polynomial entries. Indeed one first recovers $\xi_0$, then the
elliptic increments using $B^{-1}R_0^{-1}$, then the torus increments
by subtraction. No second inverse is used.

Assign the following two weights to the coordinates of the target.
\[
\begin{array}{c|cccc}
 \text{coordinate}&X_0& Z_{ij}&v_{i,1},w_1&v_{i,2},w_2\\ \hline
 \text{weight}&(1,1)&(0,0)&(1,0)&(0,1)
\end{array}
\]
This convention extends to any number of pure elliptic copies by
the same rule on each pair. A polynomial of weight $(a,b')$
is one in which every monomial has that weight. We will separately
require homogeneity for ordinary total degree. The use of the
weight of $X_0$ is a consequence of the Legendre relation.

\begin{theorem}[Weighted nonvanishing]\label{thm:weighted}
A nonzero polynomial
$f$ over $\Qbar$, homogeneous of positive total degree and of a single
weight, satisfies
\[
                         f(K_{\Gamma_p}e)\ne0.
\]
Here the algebraic coefficients are read in the fixed $p$-adic
embedding. This assertion uses the original choice of pure factors
and direction, or the enlargement justified in
Lemma~\ref{lem:iw-extra} below.
\end{theorem}

\begin{proof}
Take the product over the embeddings of the coefficient field if
necessary. The product is nonzero, retains homogeneity of both kinds
and vanishes if the original polynomial does. Thus we may take
$f\in\Q[X_0,(v_i),(Z_{ij}),w]$. Let $d_f$ be its degree and
$(a,b')$ its weight. Put $k=2d_f$. Denote by $\iota$ the involution
which negates $X_0$, interchanges the two components in every pair,
and keeps all $Z_{ij}$ unchanged. Put
\[
                         f^\#=f\cdot(f\circ\iota).
\]
Choose a rational vector $u$ with $f^\#(u)\ne0$.

\paragraph{A rational form on the frequency space.}
For every restriction $\sigma:F\hookrightarrow\C$, choose cycles on
$E_0^\sigma$ with period matrix $\Omega=\Omega_{0,\sigma}$ satisfying
$\det\Omega=\tau$. This is possible by the Legendre relation and
interchanging the cycles if necessary. Use the same basis in each
copy. The two rows of $\sigma(R_0)\Omega$ are left eigenvectors of
the rational matrix of a nonscalar CM endomorphism on the integral
homology tensored with $\Q$. Normalize each to have first component
one. Neither first component is zero, since a rational eigenline
would give a rational eigenvalue for a nonscalar element of an
imaginary quadratic field. The normalized rows form a matrix
$J_\sigma$ over that quadratic field and are exchanged by the
nontrivial automorphism. There are nonzero complex $\alpha,\beta$
such that
\[
        J_\sigma\,\tau\Omega^{-1}
         =\diag(\alpha,\beta)\,\sigma(R_0),
        \qquad \alpha\beta=\tau\det J_\sigma .
\]
The last identity takes determinants. The pair $\alpha,\beta$
can change with $\sigma$.

Define $D_\sigma$ on the frequency coordinates by multiplying the
first coordinate by $\det J_\sigma$, applying $J_\sigma$ on each
pair and acting identically on all torus coordinates. Its quadratic
conjugate is $\iota D_\sigma$. The polynomial
\[
             \mathcal L_\sigma=f^\#\circ D_\sigma
\]
has rational coefficients, is nonzero, and defines a linear form
on $W_0=\Sym^k V_\Q$. Indeed it is the norm of $f\circ D_\sigma$.
By \eqref{form:matrix} and \eqref{eq:K}, at every integer sample $j$
one has the identity of polynomials in $\xi$
\begin{equation}\label{eq:transfer-weight}
 \mathcal L_\sigma(\tau M_{\sigma,j}^{-1}\xi)
     =(\alpha\beta)^{a+b'}\,
          f^\#\big(\sigma(K_j)\xi\big).
\end{equation}
To check it, the first coordinate on the left after $D_\sigma$
is $\alpha\beta\,\xi_0$, a pair is multiplied on its two rows
by $\alpha,\beta$, and the torus coordinates have no scale.
The conjugate factor has its two weights interchanged. This is the
only cancellation of complex periods used in the argument.
The rational kernels may vary with $\sigma|_F$. They form a fixed
finite list independent of $N$.

\paragraph{A correction before differentiation.}
Suppose $f(K_{\Gamma_p}e)=0$. Use the following tensor on the
de Rham side.
\begin{equation}\label{eq:correction}
 H_{\dR}(\Gamma)=(\det B)^k e^{\otimes k}
    -\frac{f^\#(K_\Gamma e)}{f^\#(u)}
              \left((\det B)K_\Gamma^{-1}u\right)^{\otimes k}.
\end{equation}
It has polynomial entries over $F$, even where $B$ is singular.
At $\Gamma_p$ it is exactly $e^{\otimes k}$ because $\det B_p=1$.
At every selected integer sample, $B$ is invertible, and applying
the linear functional $\mathcal L_\sigma$ to the image of
\eqref{eq:correction} under $(\tau M_{\sigma,j}^{-1})^{\otimes k}$
after conjugation gives zero. Indeed \eqref{eq:transfer-weight}
evaluates the two pure tensors with exactly the same scalar,
and the second argument on the right becomes $(\det B)u$.
This works even if the conjugate factor of the polynomial vanishes
at the true parameter. We divide only by the fixed nonzero rational
number $f^\#(u)$.

The corrected tensor is symmetric and its image lies in
$\ker\mathcal L_\sigma\subset W_0$, which has dimension
$\dim W_0-1>0$. Proposition~\ref{prop:transfer} excludes this
possibility. This proves the assertion.
\end{proof}

\subsection{Application to the regulator}

For two columns write $[v,w]=v_1w_2-v_2w_1$.
For $i\le j$ define the polynomials
\begin{equation}\label{eq:det-pol}
 F_{ij}=
 \begin{cases}
 n_0 X_0 Z_{ij}+v_{i,2}v_{j,1},&E\text{ has CM},\\[2pt]
 n_0 X_0 Z_{ij} w_2+v_{i,2}[v_j,w],&E\text{ has no CM}.
 \end{cases}
\end{equation}
Put $F_{ji}=F_{ij}$ for $j>i$ and let $f=\det(F_{ij})$.
The entries have degree two and weight $(1,1)$ in the first case,
degree three and weight $(1,2)$ in the second. In both cases
the coefficient of $\prod_i Z_{ii}$ in the determinant is nonzero,
namely $(n_0X_0)^r$ or $(n_0X_0w_2)^r$.
Thus this is a nonzero polynomial to which
Theorem~\ref{thm:weighted} applies.

\begin{proof}[Proof of Proposition~\ref{thm:main}]
Evaluate \eqref{eq:K} at $\Gamma_p$ and $e$. Then
\[
       X_0=1,\qquad Z_{ij}=-n_0g_{ij},\qquad
                    v_i=-n_0R_0B_p l_i.
\]
In the CM case $B_p=1$ and $c_0=c$, hence $F_{ij}=n_0^2\mathcal H_{ij}$
by \eqref{eq:key}. In the other case $w=R_0B_p e_t$, and
\[
 [v_j,w]=-n_0 q_j,\qquad
     v_{i,2}=-n_0 w_2(t_i+cq_i),\qquad w_2\ne0 .
\]
Here we used $\det(R_0B_p)=1$ and \eqref{eq:unitrow}.
It follows that $F_{ij}=n_0^2w_2\mathcal H_{ij}$. In particular
\[
 f(K_{\Gamma_p}e)=
 \begin{cases}
 n_0^{2r}\det\mathcal H,&E\text{ has CM},\\
 n_0^{2r}w_2^r\det\mathcal H,&E\text{ has no CM}.
 \end{cases}
\]
Both scalar factors are nonzero. The weighted nonvanishing result
therefore gives the required nonzero determinant.
\end{proof}

\begin{remark}[Why the extra factor occurs]
If $R_0 B_p l=(u,v)^{\mathrm{tr}}$, then the unit-root functional
is read off from $v$. In general $u$ need not be the original
elliptic logarithm. The identity $q=[R_0B_p l,R_0B_p e_t]$
recovers it without assuming that a horizontal transport preserves
the Hodge filtration. Omitting this second vector would lose
a rank-one term in the height.
\end{remark}

\section{Additional pure factors and algebraic independence}
\label{sec:extra}

Proposition~\ref{thm:main} uses at most one pure elliptic factor.
In this section a second choice of pure factors gives additional
algebraic independence. The number field argument in
Section~\ref{sec:number-fields} is independent of this strengthening.

\begin{lemma}[Two Hodge directions]\label{lem:iw-extra}
In the notation of Section~\ref{sec:iw-conditioning}, keep \(M_1\)
and replace the pure summand by two copies of \([0\to E]\) in
the non-CM case and by one copy in the CM case.  The additional
components of \(h_{\dR}\) are respectively
\[
      (e_z,e_t) \quad\text{and}\quad e_z+j e_t,
      \qquad e_z=(1,0),\quad e_t=(0,1).
\]
In the CM case choose an integer \(j\) such that the corresponding
Betti vector has nonzero component on each CM eigenline.
All but at most two integers have this property.
Then Lemma~\ref{lem:iw-moving} and Proposition~\ref{prop:iw-basis}
hold for the enlarged lattice, with the analogous complex
compression input for the latter.
\end{lemma}

\begin{proof}
Write \(H=H_1(E(\C),\Z)\), and let \(H'=H\oplus H\) or \(H'=H\)
according as \(E\) has no CM or has CM.  Use the same marking on
all copies of \(E\).  Project \(V\) onto \(\Z\oplus H'\) by keeping
the first coordinate and all pure summands. Denote the resulting
projection of symmetric powers by \(\pi\).  For all sufficiently
large \(\ell\), reduction of \(\pi\) gives the coinvariant quotient
under \(U_\ell\).  Indeed, in each summand
\[
       \Sym^{k-i}(M_1[\ell])\otimes
                \Sym^i(H'/\ell H'), \qquad 0\le i\le k,
\]
the first factor has one-dimensional coinvariants given by the
first coordinate, and the second is fixed by \(U_\ell\).

Let \((\tau,w')\) denote the projection of \(w_\infty\).
In the non-CM case the two columns of \(w'\) form a basis of
\(H_\C\), since the period matrix on each copy is the same
invertible matrix.  Their orbit under the simultaneous action of
\(\GL_2(\C)\) consists of all ordered bases, a dense open subset
of \(H'_\C\).  In the CM case the two eigenprojections after the
inverse period matrix are nonzero linear functionals on the
two-dimensional de Rham space, with values in the respective
eigenlines. Each can vanish at \(e_z+j e_t\) for at most one \(j\).
For the prescribed choice, the complex points of the CM torus
\((\mathcal O\otimes_\Z\C)^\times\) act transitively on the open
set of vectors having both eigencomponents nonzero.

In either case the group has a Zariski dense set of matrices with
integral entries in the chosen marking.  In the non-CM case take
all integral two-by-two matrices of nonzero determinant.  In the
CM case take the matrices of multiplication by nonzero elements
of \(\mathcal O=\End_{\overline\Q}(E)\).  Density follows by
polynomial interpolation on the corresponding integer lattice.
Consequently one can choose finitely many fixed such matrices
\(\delta_1,\ldots,\delta_t\), with \(t=\dim_\Q\Sym^k(\Q\oplus H'_\Q)\),
so that
\[
 \bigl((1\oplus\delta_i)\,(\tau,w')\bigr)^{\otimes k},
 \qquad 1\le i\le t,
\]
form a basis of \(\Sym^k(\C\oplus H'_\C)\).  Here \(\delta_i\)
acts diagonally on the two copies when present.  Indeed any
annihilating form would give a homogeneous polynomial vanishing
on the entire chart \(x=\tau\), hence identically.  The basis
condition persists for all small perturbations of \(\pi(h)\).

Let \(W\subsetneq W_0\) be as in Lemma~\ref{lem:iw-moving}, with
lattice basis \(b_1,\ldots,b_w\) of size at most \(B\).
By proximity to \(h\), the integral columns
\[
 (1\oplus\delta_i)^{\otimes k}\pi(b_a),
       \qquad 1\le i\le t,\quad 1\le a\le w ,
\]
span the projected space over \(\C\).  A nonzero maximal minor
has absolute value \(O((1+B)^t)\), with constants depending only
on the fixed data.  Outside \(O(1+\log B)\) primes it remains
nonzero and the matrices \(\delta_i\bmod\ell\) are invertible.
Each such matrix belongs to the image on \(H/\ell H\) for
sufficiently large \(\ell\), by the open image statements used in
Lemma~\ref{lem:iw-residual}.  If \(W_\ell\) were Galois stable,
its projection would therefore contain all these columns modulo
\(\ell\), hence would be the full coinvariant quotient.
Nilpotence of the augmentation ideal of \(\F_\ell[U_\ell]\)
again gives a contradiction.  The stopping and separation
arguments now apply with the new \(d\) and \(b=d^k\), since the
first coordinate of \(w_\infty\) remains \(\tau\).
\end{proof}

\begin{corollary}[Mixed logarithms]\label{cor:mixed}
In the notation of Section~\ref{sec:height} the numbers
\[
                   (q_i,t_i)_{1\le i\le r},\qquad
                          (g_{ij})_{i\le j}
\]
are algebraically independent over $\Qbar$. In the non-CM case
one may include $c$ in the list. The upper-triangular entries
of $\mathcal H$ are therefore algebraically independent over
$\Qbar$ as well.
\end{corollary}

\begin{proof}
With the extra copies of Lemma~\ref{lem:iw-extra}, replace the
single optional pair in each grid by the indicated list of pairs.
The argument of Lemma~\ref{lem:complex-moves} uses a separate
elliptic function on each such factor with no torus attached.
In Proposition~\ref{prop:crt-repair} require order $N$ on all
projections. This only increases the fixed bound on the exceptional
rows. In \eqref{form:inc} use $B\xi_*$ on each copy and in
\eqref{eq:K} use $R_0B\xi_*$. The two CM eigenrows and their
multipliers are common to every pair. Thus the proof of
Theorem~\ref{thm:weighted} applies with precisely the changes
in Lemma~\ref{lem:iw-extra}. The dimension $d$ and all scales are
chosen anew.

First suppose there is no CM. Write $w',w$ for the two pure pairs.
At the true parameter they are the columns of $R_0B_p$, whose
determinant is one. Form the following rational functions of the
formal coordinates.
\begin{equation}\label{eq:recover}
 -\frac{[v_i,w]}{n_0[w',w]},\qquad
 -\frac{[w',v_i]}{n_0[w',w]},\qquad
 -\frac{X_0Z_{ij}}{n_0[w',w]},\qquad
 \frac{w'_2}{w_2}.
\end{equation}
At the true parameter they are respectively $q_i,t_i,g_{ij},c$.
In every quotient the numerator and denominator have the same
ordinary degree and the same weight. The rational map with these
components is dominant. Set $X_0=1$, $w=(0,1)^{\rm tr}$ and
$w'=(1,c')^{\rm tr}$ with arbitrary $c'$. The two coordinates
of each $v_i$ then give arbitrary values of the first two
functions, and the $Z_{ij}$ are free. Thus a nonzero polynomial
relation, after substitution and clearing denominators, would
give a nonzero homogeneous polynomial of a single weight, contrary
to Theorem~\ref{thm:weighted}.

If there is CM, $B_p=1$ and a single pure pair takes the value
$w=(1,j+c_0)^{\rm tr}$. Choose $j$ as in Lemma~\ref{lem:iw-extra},
with $j+c_0\ne0$. Recover $q_i,t_i+c_0q_i,g_{ij}$ respectively by
\[
       -\frac{v_{i,1}}{n_0 w_1},\qquad
       -\frac{(j+c_0)v_{i,2}}{n_0 w_2},\qquad
       -\frac{(j+c_0)X_0Z_{ij}}{n_0 w_1w_2}.
\]
Again the map is dominant by fixing the nonzero denominators
and varying the remaining coordinates. Here $c_0$ is algebraic.
This proves the first assertions. Finally \eqref{eq:key} is an
invertible triangular change in the $g_{ij}$ over the field of the
other coordinates. The same independence holds for any rational
basis of the free part because a change of basis acts invertibly
on symmetric matrices.
\end{proof}

\begin{remark}
For $r=1$ one has $g_{11}=-\mathcal H_{11}+t_1q_1+cq_1^2$.
The non-CM formula uses both $v_1$ and $w$ to recover $q_1$.
The stronger argument uses the additional $w'$ only to separate
$t_1$ and $c$. No rank-one nonvanishing theorem is an input.
\end{remark}

\section{Elliptic curves over number fields}\label{sec:number-fields}

This section proves Theorem~\ref{thm:nf-global} over $K$.
The main point is to treat all the embeddings above $p$ in a single
division problem. Separate nonvanishing results for the individual
embeddings would leave open the possibility of cancellation in the
trace.

We use the cyclotomic character whose local components above $p$
are $\log_p\circ N_{K_v/\Q_p}$, with $\log_p(p)=0$. A common nonzero
normalizing factor is immaterial. In this section $K$ always denotes
the global field of the theorem. We take one embedding
$\iota:\Qbar\hookrightarrow\overline{\Q}_p$ and use it to view all
algebraic data at the same receiving place. Write
\[
 \mathcal L=\log_p\bigl(\iota(\Qbar^\times)\bigr),\qquad
 \mathcal V=\overline{\Q}_p/\mathcal L
\]
as additive groups. They are $\Q$-vector spaces, since
$\Qbar^\times$ is divisible. All the local analytic values used
below belong to finite extensions of $\Q_p$. A congruence modulo
$\mathcal L$ is used only in an additive calculation.

\subsection{The quadratic class and its behavior under isogeny}

For a curve $A/\Qbar$ with good ordinary reduction over some
finite extension at the chosen place, take an algebraic Weierstrass
frame and the functions of Section~\ref{sec:height}. Write
$\lambda_A=(-X+c_A)\omega_A$ for the differential representing the
normalized unit-root vector, and $\Sigma_A(z)=\sigma(z)\exp_p(c_Az^2/2)$.
We first work on small enough additive disks. For nonzero algebraic
points there put
\[
        q_A(P)=\log_p\Sigma_A(z(P))\pmod{\mathcal L},
                \qquad q_A(O)=0.
\]

\begin{lemma}\label{lem:nf-isogeny}
This rule extends uniquely to a quadratic map from
$A(\Qbar)\otimes_\Z\Q$ to $\mathcal V$. Its polarization
$B_A(P,Q)=q_A(P+Q)-q_A(P)-q_A(Q)$ is symmetric and $\Q$-bilinear.
For an algebraic isogeny $\phi:A\to A'$ of degree $d_\phi$ one has
\[
 q_{A'}(\phi P)=d_\phi q_A(P),\qquad
 B_{A'}(\phi P,\phi Q)=d_\phi B_A(P,Q).
\]
The map is independent of the chosen algebraic Weierstrass frame.
\end{lemma}

\begin{proof}
Let $\phi^*\omega_{A'}=a\omega_A$. The cup product of
$[\lambda_A]$ with $[\omega_A]$ is a fixed nonzero constant in this
normalization. Pullback respects the unit-root summand by functoriality
of crystalline cohomology after passage to a common good model.
It multiplies the cohomological pairing by $d_\phi$. Hence
$a\phi^*[\lambda_{A'}]=d_\phi[\lambda_A]$. We claim the local identity
\begin{equation}\label{eq:nf-isogeny}
 \Sigma_{A'}(az)^2
   = a^2\Sigma_A(z)^{2d_\phi}
       \prod_{T\in\ker\phi,\ T\ne O}\bigl(X(z)-X(T)\bigr).
\end{equation}
Indeed the product $f$ on the right has divisor
$2\phi^*[O']-2d_\phi[O]$, including the multiplicities at
two-torsion. Write $D=d/dz$ and take the second logarithmic
derivative of the quotient of the two sides, multiplied by $dz$.
The resulting algebraic differential is
\[
     2a\phi^*\lambda_{A'}-2d_\phi\lambda_A-d(Df/f).
\]
It is regular. At a point where $f$ has signed order $b$,
the term $d(Df/f)$ has principal part $-b\,du/u^2$ for the
translated invariant parameter $u$. This cancels the principal
part of the first two terms. Its cohomology class is zero by
the preceding pairing calculation. Injectivity of the Hodge
subspace in de Rham cohomology now kills the differential.
The quotient is an even unit of constant term one. Thus its first
logarithmic derivative, which is constant, vanishes. This proves
\eqref{eq:nf-isogeny}, also over $\Q_2$ on a small disk.

For $\phi=[n]$ the identity gives $q_A(nP)=n^2 q_A(P)$ whenever
computed in a sufficiently small formal subgroup. To see that one
fixed small subgroup works for every $n\in\Z\setminus\{0\}$, use a
torsion-free disk of convergence where $z$ is a parameter.
On it $|nz|_p\le |z|_p$, and both sides of \eqref{eq:nf-isogeny}
are given by convergent series off zero, with identical formal
expansions at zero. No nonzero point there is in the kernel.
Every algebraic point has a positive multiple in this subgroup by
compactness over its finite local field of definition. Define the
value by division by the square of the multiplier. A common multiple
proves independence of the choice and gives zero on torsion. The
same argument gives functoriality for $\phi$ by taking sufficiently
large common multiples, including degree-one changes of frame.

For small points with $P,Q,P+Q,P-Q$ all nonzero the identity
\[
 \frac{\Sigma_A(z+w)\Sigma_A(z-w)}
      {\Sigma_A(z)^2\Sigma_A(w)^2}=X(w)-X(z)
\]
follows from the sigma addition formula. The quadratic exponential
factors cancel. The right side is a nonzero algebraic number, so
taking logarithms gives the parallelogram identity in $\mathcal V$.
The cases with a zero argument follow from evenness and the formula
for doubling. The identity extends to arbitrary points by taking
multiples. In particular
$B_A(P,Q)=(q_A(P+Q)-q_A(P-Q))/2$ is odd in $P$ and satisfies
\[
 B_A(P+T,Q)+B_A(P-T,Q)=2B_A(P,Q).
\]
Interchanging $P,T$ and using oddness gives additivity. Symmetry and
rational extension give the assertions on the tensor product.
\end{proof}

Put $D_A=\End_{\Qbar}(A)\otimes_\Z\Q$. Write $u\mapsto\bar u$
for its Rosati involution. It is the identity on $\Q$ and complex
conjugation on an imaginary quadratic field. For $0\ne u\in D_A$,
polarization of the isogeny formula and $u\bar u=\deg u$ give
\begin{equation}\label{eq:nf-rosati}
                  B_A(uP,Q)=B_A(P,\bar u Q).
\end{equation}
Here degree is extended quadratically to rational endomorphisms.
In the CM case choose $\vartheta\in\End_{\Qbar}(A)$ with
$\vartheta\ne0$ and $\bar\vartheta=-\vartheta$. Thus
$B_A(P,\vartheta Q)$ is alternating as a function of $P,Q$.

\subsection{The trace of the local classes}

Let $\Sigma_K$ be the set of embeddings $\sigma:K\to\Qbar$.
Via $\iota$ these run over the embeddings of all $K_v$, $v\mid p$,
into $\overline{\Q}_p$, once each. In the normalization of
\eqref{eq:height-def}, write $\mathcal H_K$ for the global pairing.

\begin{lemma}\label{lem:nf-height}
For $P,Q\in E(K)$ we have
\begin{equation}\label{eq:nf-trace}
       \mathcal H_K(P,Q)\equiv
       \sum_{\sigma\in\Sigma_K} B_{E^\sigma}(P^\sigma,Q^\sigma)
                         \pmod{\mathcal L}.
\end{equation}
\end{lemma}

\begin{proof}
Use the Coleman--Gross pairing $h_{\rm CG}$ with unit-root
complements. We set $\mathcal H_K=-h_{\rm CG}$, so that
$-h_{\rm CG}(P,P)/2$ is the quadratic height. The good ordinary
comparison with the canonical Mazur--Tate pairing is due to
Coleman, \emph{The universal vectorial bi-extension and $p$-adic
heights}. See also Besser--M\"uller--Srinivasan,
\emph{$p$-adic adelic metrics and Quadratic Chabauty I},
Theorem 6.10 and Remark 6.11 in arXiv:2112.03873.
For the agreement with the norm-adapted Schneider pairing in good
ordinary reduction see Mazur--Tate, \emph{Canonical height pairings
via biextensions}, 1.11.6, as recalled by Iovita--Werner,
arXiv:math/0209362, pp.~5--6 and Theorem 3.6.

Choose an algebraic invariant differential over $K$ and use the
dual tangent vectors at the translated points. Take a common
multiple to enter all the small disks at $p$ and first consider the
self-pairing on the divisor $[P]-[O]$. At a finite place away from
$p$ the local contribution is the intersection number, including
the rational vertical correction, times the unramified character
on a uniformizer. This belongs to $\Q\log_p(\mathrm Nv)$.
The same holds for any adjustment of the tangent vectors there.
Only finitely many places contribute. At $v\mid p$ the logarithm
is followed by $\Tr_{K_v/\Q_p}$. By \cite[Theorem 4.1]{BB}, the
local self-height before trace is $-2\log_p\Sigma_{E,v}(z(P))$
on a small disk, using the normalized tangent as in
Section~\ref{sec:height}. Rescaling an algebraic tangent only
adds an algebraic logarithm. A change to an integral frame can
be made with algebraic coefficients at the given place.
For the treatment of coinciding supports and the tangent terms
see \cite[Definition 2.3 and Propositions 2.4 and 3.4]{BB}.

The trace is the sum over the indicated embeddings. Each carries
the unit-root class to the unit-root class of the conjugate, since
the slope decomposition is preserved by base change and field
isomorphisms. The logarithm normalized by $\log_p p=0$ commutes
with these embeddings. It follows that $-h_{\rm CG}(P,P)/2$ has
class $\sum_\sigma q_{E^\sigma}(P^\sigma)$. Divide by the square
of the multiplier and polarize to get \eqref{eq:nf-trace}.
In particular this calculation needs no global minimal equation
or principal denominator ideal.
\end{proof}

\subsection{A finite list of periods for the trace}

Group the curves $E^\sigma$ by geometric isogeny class $\alpha$.
Choose a representative $A_\alpha$ among them and an isogeny
$\phi_\sigma:E^\sigma\to A_\alpha$ for each member of the class.
Write $d_\sigma=\deg\phi_\sigma$ and $D_\alpha=D_{A_\alpha}$.
Either all these curves have no CM, or there is one class with CM.
Indeed all complex conjugates of a CM elliptic curve have the same
endomorphism algebra and their period lattices, after scaling, are
commensurable inside that quadratic field.

Take independent points $P_1,\dots,P_h\in E(K)$, with $h>0$.
For each $\alpha$ choose algebraic points
$Q_{\alpha1},\ldots,Q_{\alpha r_\alpha}$ that form a $D_\alpha$-basis
of the space spanned by all the $\phi_\sigma(P_i^\sigma)$ in that
class. We may clear denominators and multiply the basis by a common
positive integer to be as deep in the formal groups as required.
Write $A(\sigma)=(a^\sigma_{ai})$ for the coordinate matrix, so that
\[
           \phi_\sigma(P_i^\sigma)=
                    \sum_a a^\sigma_{ai} Q_{\alpha a}
                \quad\text{in } A_\alpha(\Qbar)\otimes\Q .
\]
Within each class use the variables
\[
 \begin{array}{ll}
 X_{\alpha,ab} \quad(a\le b)&
   \text{for } B_{A_\alpha}(Q_{\alpha a},Q_{\alpha b}),\\
 Y_{\alpha,ab} \quad(a<b)&
   \text{for } B_{A_\alpha}(Q_{\alpha a},\vartheta Q_{\alpha b})
                       \quad\text{in the CM case}.
 \end{array}
\]
Complete $X_\alpha$ by symmetry and $Y_\alpha$ by skew-symmetry.
Write $u=u^{(0)}+u^{(1)}\vartheta$ over $\Q$ in the CM case,
using only the first coordinate otherwise. Define the symmetric
matrix of linear forms
\begin{equation}\label{eq:nf-matrix}
 \mathcal B_\sigma(X,Y)_{ij}=
 \sum_{a,b}\left(
 (\overline{a^\sigma_{ai}}a^\sigma_{bj})^{(0)}X_{\alpha,ab}
 +(\overline{a^\sigma_{ai}}a^\sigma_{bj})^{(1)}Y_{\alpha,ab}
 \right).
\end{equation}
The second term is omitted without CM. This expression represents
the polarized class on the images under $\phi_\sigma$, by
\eqref{eq:nf-rosati}.

We specify scalar representatives of these variables, temporarily
suppressing $\alpha$. Let $\beta=1$ for the symmetric entries and
$\beta=\vartheta$ for the additional entries. Denote its eigenvalue
on the invariant differential by $b_\beta$, so that
$z(\beta Q_b)=b_\beta q_b$ with $q_b=z(Q_b)$. Set
$t_a=\zeta(q_a)-1/s(q_a)$ and take a torus coordinate over factor
$a$ with class $\beta Q_b$ in the convention of
Section~\ref{sec:height}. At our marked point choose an algebraic
nonzero value $y_{ab\beta}$ in that chart. Define
\begin{align}
 g_{ab\beta}
 &=\log_p\bigl(y_{ab\beta}/H((q_a,t_a);b_\beta q_b)\bigr),\notag\\
 T_{ab\beta}
 &=-g_{ab\beta}+b_\beta(t_a+c_A q_a)q_b .
 \label{eq:nf-coords}
\end{align}
All required sums $Q_a+\beta Q_b$ are nonzero. The small points
can be chosen far enough inside the disks to include the finitely
many indicated multiples and sums. Multiplying $y_{ab\beta}$ by a
rational power of $p$ makes the quotient in the logarithm a unit,
without changing $g_{ab\beta}$. This is possible since the quotient
lies in a finite extension of $\Q_p$. Now multiply the entire
marked point by a single positive integer $n_0$ as in
Section~\ref{sec:height}. Neither the classes nor the values in
\eqref{eq:nf-coords} are changed by this choice of division grid.

Expanding $H$ gives
\[
 T_{ab\beta}=\log_p\left(
       \frac{s(b_\beta q_b)}{y_{ab\beta}}\,
       \frac{\Sigma_A(q_a+b_\beta q_b)}
            {\Sigma_A(q_a)\Sigma_A(b_\beta q_b)}\right).
\]
The first quotient is algebraic. Thus the entries $T_{ab1}$ and
$T_{ab\vartheta}$ represent the classes assigned to $X$ and $Y$.
In the rest of the proof those letters also denote these particular
representatives, with the lower triangles filled in as specified.
By Lemmas~\ref{lem:nf-isogeny} and~\ref{lem:nf-height},
\begin{equation}\label{eq:nf-sum}
   \big(\mathcal H_K(P_i,P_j)\big)_{ij}
       =\sum_{\sigma\in\Sigma_K}d_\sigma^{-1}
                           \mathcal B_\sigma(X,Y)
                         +\sum_{\nu=1}^u L_\nu C_\nu .
\end{equation}
Here $C_\nu$ are rational symmetric matrices and
$L_\nu=\log_p\alpha_\nu$ are $\Q$-linearly independent logarithms
of algebraic numbers. Indeed take a rational basis of the span of
the finitely many discrepancies in $\mathcal L$. Adjust the
$\alpha_\nu$ by powers of $p$ to be units and take a common power
to put them in the exponential domain, rescaling the $C_\nu$.

For the $L_\nu$ alone, algebraic independence follows from the
logarithm theorem in \cite{LGK}. Indeed their chosen representatives
are in the exponential disk, and their rational independence is
exactly the hypothesis on those logarithms. This by itself does not
rule out a polynomial relation with coefficients involving the
$X_\alpha,Y_\alpha$. The next proposition addresses that additional
requirement. In particular the quotient by $\mathcal L$ used above
is only additive. We will apply the determinant to actual scalars.

The determinant of the right side of \eqref{eq:nf-sum} is a
nonzero polynomial over $\Q$. Set every $X_\alpha$ to the identity,
every $Y_\alpha$ to zero and all $L_\nu$ to zero. Each resulting
matrix $\mathcal B_\sigma$ is positive definite over $\mathbf R$.
In fact for real $x=(x_i)$ its quadratic form is
$\sum_a|\sum_i a^\sigma_{ai}x_i|^2$ under a complex embedding of
$D_\alpha$. The columns of $A(\sigma)$ are independent over $\Q$,
since $\phi_\sigma$ has finite kernel. In rational coordinates
of $D_\alpha$ this is a rational matrix of rank $h$, which keeps its
rank over $\mathbf R$. The positive weights $d_\sigma^{-1}$ preserve
positive definiteness. This argument uses real numbers only to
test the polynomial.

\begin{proposition}[Joint independence needed for the trace]
\label{prop:nf-indep}
The entries $T_{\alpha,ab\beta}$
listed in \eqref{eq:nf-coords}, together with the $L_\nu$, are
algebraically independent over $\Qbar$.
\end{proposition}

We will deduce Theorem~\ref{thm:nf-global} by applying the
proposition to the nonzero polynomial just exhibited. The empty list gives determinant
one. The rest of the section proves the proposition by verifying
the finite-place criterion simultaneously for all the classes.

\subsection{One division problem for all the classes}

For class $\alpha$ put $s_\alpha=r_\alpha(r_\alpha+1)/2$ without
CM and $s_\alpha=r_\alpha^2$ with CM. Let $G_\alpha$ be the indicated
extension of $A_\alpha^{r_\alpha}$ by $\Gm^{s_\alpha}$. Put
$I=\{\alpha:D_\alpha=\Q\}$. Use the single marked lattice
\[
 \left[\Z\longrightarrow
         \Bigl(\prod_\alpha G_\alpha\Bigr)\times\Gm^u\right]
   \ \oplus\ \bigoplus_{\alpha\in I}[0\to A_\alpha]
   \ \oplus\ [0\to\Gm].
\]
The image of $1$ is $[n_0]$ times the combined marked point with
coordinates from \eqref{eq:nf-coords} and $\alpha_1,\ldots,\alpha_u$
on the split factors. The last unmarked torus supplies a coordinate
for homogenizing nonhomogeneous relations. In the proof of the
determinant assertion alone it could be omitted. The Betti rank is
\[
 d=2+u+\sum_\alpha (2r_\alpha+s_\alpha)+2|I|.
\]
The de Rham vector $e$ has first coordinate one, zero on all marked
factors, $e_t=(0,1)^{\rm tr}$ on each extra elliptic factor, and one
on the unmarked torus. Use a fixed number field $F$ containing the
data of this construction, all geometric endomorphisms, the necessary
canonical lifts with their endomorphisms and $\sqrt{-1}$.
Here and below all curves and points are viewed at the single place
induced by $\iota$.

\paragraph{Residual action.}
For large $\ell$ write $H_\alpha=A_\alpha[\ell]$ in this paragraph,
and let $\chi$ denote the cyclotomic character modulo $\ell$.
For several non-CM classes the image on $\bigoplus_\alpha H_\alpha$
is
\[
 \Delta_\ell=\{(g_\alpha)_\alpha\in\prod_\alpha\GL_2(\F_\ell):
                \det g_\alpha=\det g_{\alpha'}\text{ for all }
                  \alpha,\alpha'\}.
\]
Indeed Lombardo, \emph{An explicit open image theorem for products
of elliptic curves}, Theorem 1.1 (arXiv:1501.04600), gives finite
adelic index in the equal-determinant subgroup. A closed subgroup
of finite index is open and contains every full local factor outside
a finite set. For a single class use the image statements of
Lemma~\ref{lem:iw-residual}. In the CM case the determinant is the
norm from the reduced quadratic algebra. It is surjective for large
$\ell$ in both the split and inert cases.

Over $F((A_\alpha[\ell])_\alpha)$ the joint Kummer image on the basis
points and on the split units surjects onto
\[
          \bigoplus_\alpha H_\alpha^{r_\alpha}
                              \ \oplus\ \F_\ell(1)^u .
\]
Here the split units are the algebraic $\alpha_\nu$. To verify the
claim, the common central scalar $2$ acts by $2$ on the elliptic
terms and by $4$ on $\F_\ell(1)$. For $\ell>3$ the central scalar
argument in Lemma~\ref{lem:iw-residual} gives vanishing of the
first cohomology of the residual group on each of these modules.
The natural modules of distinct non-CM factors are distinguished
by their restrictions to $\prod\SL_2(\F_\ell)$. For CM use the
two components of the reduced algebra when it splits and the
one-dimensional module over the quadratic field otherwise.
All the modules here are semisimple. Thus a proper stable image
would yield a nonzero annihilating row in one isotypic part.
Inflation--restriction would give divisibility over $F$ of the
corresponding combination. On the elliptic side this contradicts
saturation for large $\ell$, since the basis points are independent
over the endomorphism algebra. On the split side use finite
generation of the group of units outside a fixed finite set and
multiplicative independence modulo torsion, which follows from the
independence of the $L_\nu$.

The commutator calculation of Lemma~\ref{lem:iw-residual} may be
made in any one class by taking vectors supported there.
For the two CM entries at $a<b$, take a vector $u_b$ in factor
$b$ and a vector $v_a$ in factor $a$. The resulting central
coordinates, up to fixed nonzero signs and the factor $n_0$, are
\[
        \bigl(\langle v_a,u_b\rangle_\ell,
                 \langle v_a,\vartheta u_b\rangle_\ell\bigr).
\]
This follows from the dual Kummer class of $\beta Q_b$.
The action of $\vartheta$ is nonscalar for large $\ell$. Choose
$u_b$ so that $u_b,\vartheta u_b$ are independent and vary $v_a$.
Perfection of the pairing gives the entire plane. For the diagonal
one obtains $2\langle v_a,u_a\rangle_\ell$ up to the same conventions.
These commutators have zero split Kummer coordinates. Consequently
the unipotent kernel $U_\ell$ acts transitively on the chart $x=1$
of the marked part, and fixes the pure summands. The kernel is an
$\ell$-group by the weight filtration.

\paragraph{The common determinant character.}
For fixed $k$ and $\ell>k+1$ the $U_\ell$-coinvariants of
$\Sym^k(V/\ell V)$ are
\begin{equation}\label{eq:nf-coinvariants}
 \bigoplus_{a+\sum_{\alpha\in I}j_\alpha\le k}
   \chi^a\otimes\bigotimes_{\alpha\in I}
                            \Sym^{j_\alpha} H_\alpha .
\end{equation}
Indeed the symmetric powers of the marked part have just the
first-coordinate quotient by transitivity and polynomial
interpolation as in Lemma~\ref{lem:iw-moving}. Over
$\prod_{\alpha\in I}\SL_2(\F_\ell)$ the tensor products in
\eqref{eq:nf-coinvariants} are absolutely simple and distinguished
by the tuple $(j_\alpha)$. For example, for $\ell>2k+1$, diagonal
weights separate the monomials within each factor and the two
elementary unipotents connect any monomial to all the others.
Applying these operations independently proves the product
assertion. The restrictions to each separate factor distinguish
the tuples. For fixed tuple the twists are distinct by Schur's
lemma and surjectivity of the common determinant, since $a\le k$.
When $I$ is empty only these distinct twists occur.
In particular the common Weil character creates no multiplicity
in this quotient.

The projection of $(\tau C_{\rm alg}^{-1}e)^{\otimes k}$ to
every summand is nonzero, as its first coordinate is $\tau$,
its pure torus coordinate is one, and each additional elliptic
component is nonzero. All projections use fixed integral
coordinates. For a rational subspace sufficiently close to this
tensor in the sense of Lemma~\ref{lem:iw-moving}, reduction preserves
nonzero projection to every summand outside $O(1+\log B)$ primes
when its saturated basis has size $\le B$. The same proof by a
product of nonzero coordinates and nilpotence of the augmentation
ideal therefore gives that lemma for the combined lattice.
The stopping argument in Proposition~\ref{prop:iw-basis} now works
unchanged once the complex estimates are in place.

\subsection{Simultaneous complex and finite-place estimates}

We give the changes needed in the hypotheses of
Proposition~\ref{prop:transfer}. The number of factors is fixed
throughout the limit in $m$.

At infinity all labels share $x=a/N$. The factorization of
Lemma~\ref{lem:complex-moves} uses one elliptic function per
elliptic coordinate, with the finite list of poles on that
coordinate enlarged to include $\pm\beta Q_b$. For a fixed $x$
the projected grid is still a translate of the full torsion grid
on each curve. The estimates add over a bounded number of factors.
The split coordinates $Y_\nu$ contribute Laurent monomials and
modify the coefficient of $x$ in the exponential by a fixed linear
form in the frequencies. The unmarked torus contributes an
ordinary character. Thus both complex lemmas apply to the enlarged
grid and its fixed finite list of conjugate models.

In Lemma~\ref{lem:crt-field} adjoin the torsion fields of all the
central curves. The degree remains polynomial in $N$, and the same
proof gives a polynomial root discriminant bound after enlarging
the finite set of primes. The local section argument in
Lemma~\ref{lem:crt-height} applies to the product. In every block
take the translating torsion element to project to order $N$ in
each elliptic coordinate. The only change in the rank estimate
of Lemma~\ref{lem:crt-block} is the new fixed sum of pole counts.
The split coordinates have uniformly bounded local log sizes, zero
outside a fixed finite set, since $Y_\nu^N=\alpha_\nu^{n_0a}$.
The last torus uses roots of unity. This proves the version of
Proposition~\ref{prop:crt-repair} needed for this grid, and hence
Lemma~\ref{lem:conj} and the conditioned-basis assertion above.

At the finite place apply the transport of
Proposition~\ref{prop:gm-transport} separately to each non-CM
class. Write $A_{\alpha,0}$ for the central curve, $B_\alpha$ for
the sample inverse transport matrix and $B_{\alpha,p}$ for its
true value. For a CM class take $A_{\alpha,0}=A_\alpha$ and
$B_\alpha=1$. In all cases $\det B_{\alpha,p}=1$.
For the CM additional entries use the parameter $b_\beta q_b$
in \eqref{form:h} and an independent parameter for
$\zeta(b_\beta q_b)$ in \eqref{form:inc}. The coefficients
$b_\beta$ are fixed algebraic numbers. All the smallness conditions
can be met by the initial common multiplication of the basis
points. For the split coordinates the local formula is
\[
       Y_\nu=\rho_\nu\exp_p(n_0x L_\nu),
         \qquad \rho_\nu\in\mu_N .
\]
Take the $L_\nu$ as independent parameters, truncate the exponential
on the function before taking jets as in \eqref{form:expand}, and
use the toric increment $\xi_\nu-n_0L_\nu\xi_0$. The unmarked torus
uses the increment $\xi_{\rm cst}$. The bounded-radius estimates
for these exponential series follow from $v_p(j!)\le j/(p-1)$.

For completeness, with several central curves one can use a separate
deformation variable for each class, retaining order $\le H$ in
each. On a monomial the transformations on the separate factors
commute. The degrees after all the truncations are bounded by a
constant times the original degree plus the sum of the orders,
and the products of the finitely many factorial denominators have
log size $PR^{O(1)}$. To bound the error, fix for each deformation
variable a radius strictly between the evaluation radius and one.
The product Gauss norm of a monomial with all its jet increments
is bounded by $p^{O(A+D_f+J+1)}$ in the notation of
Proposition~\ref{form:main}. Any omitted term has in one variable
a factor at most $\rho_1^{H+1}$ after evaluation, where $\rho_1<1$
is the maximum of the finitely many ratios of radii. This proves
the same error estimate with a sufficiently large common $H$.
The degree, joint height and operator estimates of
Proposition~\ref{form:main} and Corollary~\ref{form:family} follow.
In particular the central curves need not be geometrically
nonisogenous. The use of independent residual actions was confined
to the original marked grid. One independently chooses the integer
nodes for each $B_\alpha$ as in Corollary~\ref{form:family}.
All simultaneous relabelings are linear modulo $N$ with the same
first coordinate. The number of parameters stays fixed.
These checks give Proposition~\ref{prop:transfer} for the combined
problem.

\subsection{A rational equation for all central curves}

We give the polynomial correction explicitly. This step accounts
for different CM fields at the centers and for possible coincidences
among them. Put
\[
 R_{\alpha,0}=\begin{pmatrix}1&0\\ c_{\alpha,0}&1\end{pmatrix},
 \qquad \ell_{\alpha a}=(q_{\alpha a},t_{\alpha a})^{\rm tr},
\]
where the second row represents the central unit-root class.
Its entries are algebraic by CM. Denote all sample parameters
by $\Gamma$. Use a triangular change $K_\Gamma$ from the algebraic
increment coordinates to split coordinates
\[
      (x,(v_{\alpha a}), (Z_{\alpha,ab\beta}),
             (w_\alpha)_{\alpha\in I}, (Z_\nu), T).
\]
The letter $T$ on its own here denotes the unmarked torus coordinate.
The explicit formulas, suppressing $\alpha$ within a class, are
\begin{align*}
 x&=\xi_0,&
 v_a&=R_0B(\xi_a-n_0\ell_a\xi_0),&
 w&=R_0 B\xi_*,\\
 Z_{ab\beta}
  &=\xi_{ab\beta}-\chi_{b\beta}\xi_{z_a}
                    +b_\beta q_b\xi_{t_a}-n_0g_{ab\beta}\xi_0,\\
 Z_\nu&=\xi_\nu-n_0 L_\nu\xi_0,& T&=\xi_{\rm cst}.
\end{align*}
Here $\chi_{b\beta}$ specializes to $\zeta(b_\beta q_b)$, and $w$
is present only in a non-CM class. The changes have polynomial
entries over $F$, and $D(\Gamma)K_\Gamma^{-1}$ has polynomial
entries for $D(\Gamma)=\prod_{\alpha\in I}\det B_\alpha$.
Indeed one recovers each $\xi_a$ using only $B_\alpha^{-1}$,
and the subsequent recovery of $Z$'s input variables involves
no further inversion. We have $D(\Gamma_p)=1$.

Use subscripts $1,2$ on the two entries of a column and write
$[v,w]=v_1w_2-v_2w_1$. In split coordinates form the rational
expressions
\begin{equation}\label{eq:nf-read}
 \mathcal T_{ab\beta}=\frac{Z_{ab\beta}}{n_0}
   +\frac{b_\beta}{n_0^2 x}
 \begin{cases}
        v_{a,2}[v_b,w]/w_2 & \text{without CM},\\
        v_{a,2}v_{b,1}&\text{with CM},
 \end{cases}
 \qquad \mathcal L_\nu'=-Z_\nu/n_0 .
\end{equation}
At $K_{\Gamma_p}e$ we have $x=T=1$, $v_a=-n_0 R_0 B_p\ell_a$,
and $w=R_0 B_p e_t$ when present. In that case $[v_b,w]=-n_0q_b$,
and
\[
     \frac{v_{a,2}}{w_2}=-n_0(t_a+c_Aq_a).
\]
Indeed the second row of $R_0B_p$ is a unit-root row, and its
second entry is nonzero by complementarity to the Hodge line.
In the CM case $B_p=1$. Thus \eqref{eq:nf-read} gives exactly
$T_{ab\beta}$ and $L_\nu$. The formula uses one additional
elliptic direction per non-CM class, even when there are several
classes.

Suppose now that the independence in Proposition~\ref{prop:nf-indep} fails. Taking the
product over conjugates of the coefficients gives a nonzero
rational relation. Homogenize it to degree $m_0\ge1$ in the
variables of \eqref{eq:nf-read} and $T$, and denote it by $G$.
Thus $G((T_{\alpha,ab\beta}),(L_\nu),1)=0$. A polynomial
vanishing at the true split vector is
\begin{equation}\label{eq:nf-poly}
     f=\left(x\prod_{\alpha\in I}w_{\alpha,2}\right)^{m_0}
                    G\big((\mathcal T_{\alpha,ab\beta}),
                                      (\mathcal L_\nu'),T\big).
\end{equation}
The indicated factors clear all denominators in the coordinates.
Its ordinary degree is $m_0(2+|I|)$. It is nonzero, as one sees
by setting every marked $v_a$ to zero and varying the toric
variables freely.

Fix a complex embedding $\rho$ of $F$. For each class choose a
period matrix $\Omega_\alpha$ of its central curve at $\rho$
with $\det\Omega_\alpha=\tau=2\pi\mathrm i$. Reversing a
cycle gives this convention if necessary. The two rows of
$\rho(R_{\alpha,0})\Omega_\alpha$ are nonzero multiples of
rows $(1,\theta_{\alpha,\rho})$ and
$(1,\overline{\theta_{\alpha,\rho}})$ in the quadratic CM field
$D_{\alpha,0}=\End^0(A_{\alpha,0})$. Indeed a nonreal endomorphism
acts on homology by an integral matrix with two distinct conjugate
eigenvalues. The two de Rham lines are its two eigenlines and the
first component of an eigenrow cannot vanish, since a rational
coordinate line cannot have a nonrational eigenvalue.
Let $J_{\alpha,\rho}$ be the matrix of those normalized rows and
put $\delta_{\alpha,\rho}=\det J_{\alpha,\rho}$. There are
nonzero complex scalars $a_{\alpha,1},a_{\alpha,2}$ with
\begin{equation}\label{eq:nf-J}
   J_{\alpha,\rho}\tau\Omega_\alpha^{-1}
    =\diag(a_{\alpha,1},a_{\alpha,2})\rho(R_{\alpha,0}),
       \qquad a_{\alpha,1}a_{\alpha,2}
                        =\tau\delta_{\alpha,\rho}.
\end{equation}
All these choices are fixed for each $\rho$, independently of the
integer samples. No homology identification between conjugate
curves is assumed.

Let $D_0$ be the compositum of the quadratic fields $D_{\alpha,0}$
and $\Pi=\Gal(D_0/\Q)$. It contains every $b_\beta$, since a CM
class uses the curve itself as center. For $\pi\in\Pi$, define
$S_{\alpha,\pi}$ to be the identity or the interchange of the two
coordinates according as $\pi$ fixes $D_{\alpha,0}$ pointwise or
acts by conjugation. Put $\epsilon_{\alpha,\pi}=\det S_{\alpha,\pi}$.
Then
\[
 \pi(J_{\alpha,\rho})=S_{\alpha,\pi}J_{\alpha,\rho},\qquad
 \pi(\delta_{\alpha,\rho})=\epsilon_{\alpha,\pi}\delta_{\alpha,\rho}.
\]
If two centers have the same CM field the row exchanges are
simultaneous. We always use the actual group $\Pi$.

In the split variables define $f_\pi$ by \eqref{eq:nf-poly} with
the following changes in each class. Write $v'_a=S_{\alpha,\pi}v_a$
and $w'=S_{\alpha,\pi}w$. Replace the clearing factor $w_2$ by $w'_2$
and replace the second term of \eqref{eq:nf-read} by
\[
 \frac{\pi(b_\beta)}{n_0^2x}
 \begin{cases}
          v'_{a,2}[v_b,w]/w'_2 &\text{without CM},\\
          \epsilon_{\alpha,\pi}v'_{a,2}v'_{b,1}&\text{with CM}.
 \end{cases}
\]
The determinant in the first line uses the unexchanged columns.
Set $f^\dagger=\prod_{\pi\in\Pi}f_\pi$. This is a nonzero
polynomial over $F$, as the test $v_a=0$ shows for every factor.
Its degree is $k=m_0(2+|I|)|\Pi|\ge2$. Its identity factor
vanishes at $K_{\Gamma_p}e$.

Here is the corresponding rational Betti polynomial. Start with
\eqref{eq:nf-poly} in Betti variables. In each class replace $v,w$
by $J_{\alpha,\rho}v,J_{\alpha,\rho}w$, replace $b_\beta$ by
$\rho(b_\beta)$, and divide the \emph{second term} of
\eqref{eq:nf-read} by $\delta_{\alpha,\rho}$. Leave $x$ and all
toric variables unchanged. Call this polynomial $P_\rho$.
It has coefficients in $D_0$ and is nonzero by the same test.
Then
\[
                     \mathcal P_\rho=\prod_{\pi\in\Pi}\pi(P_\rho)
\]
is rational and nonzero. There is a nonzero scalar $c_\rho$,
independent of the sample, such that as polynomials in $\xi$,
\begin{equation}\label{eq:nf-factor}
 \mathcal P_\rho(\tau M_{\rho,j}^{-1}\xi)
               =c_\rho\,\rho(f^\dagger)\bigl(\rho(K_j)\xi\bigr).
\end{equation}
Here $M_{\rho,j}$ is the combined increment matrix from
\eqref{form:matrix}. To check the identity one factor at a time,
the first coordinate becomes $\tau x$ and all toric coordinates
become their split values. By \eqref{eq:nf-J}, each pair after
applying $\pi(J_{\alpha,\rho})$ becomes
$S_{\alpha,\pi}\diag(a_{\alpha,1},a_{\alpha,2})$ times its split
column. In a non-CM term the determinant contributes
$\epsilon_{\alpha,\pi}\tau\delta_{\alpha,\rho}$ and the ratio
of second coordinates has no scale. The determinant factor cancels
$\pi(\delta_{\alpha,\rho})\tau$ exactly. In a CM term the product
of the two entries contributes $\tau\delta_{\alpha,\rho}$, leaving
the sign $\epsilon_{\alpha,\pi}$. The coefficient
$\pi(\rho(b_\beta))$ equals $\rho(\pi(b_\beta))$ because the
compositum is abelian. Only the clearing factors remain. The scalar
from the $\pi$-factor is
\[
  \left(\tau\prod_{\alpha\in I}
         \bigl(S_{\alpha,\pi}(a_{\alpha,1},a_{\alpha,2})^{\rm tr}
          \bigr)_2\right)^{m_0}.
\]
Their product gives $c_\rho$. The computation proves a polynomial
identity by clearing denominators on a dense open, so it remains
valid if some exchanged component of $w$ is zero.

Choose $u_0\in\Q^d$ with $f^\dagger(u_0)\ne0$, possible by
polynomial interpolation. Form the symmetric tensor
\begin{equation}\label{eq:nf-correct}
 H_{\dR}(\Gamma)=D(\Gamma)^k e^{\otimes k}
     -\frac{f^\dagger(K_\Gamma e)}{f^\dagger(u_0)}
                  \bigl(D(\Gamma)K_\Gamma^{-1}u_0\bigr)^{\otimes k}.
\end{equation}
This is polynomial over $F$ and specializes to $e^{\otimes k}$ at
$\Gamma_p$. At each complex embedding and each integer sample the
functional corresponding to $\mathcal P_\rho$ kills its image under
$(\tau M_{\rho,j}^{-1})^{\otimes k}$, by \eqref{eq:nf-factor} and
homogeneity. Its kernel in $\Sym^k V_\Q$ is a rational hyperplane
of positive dimension. Only finitely many such hyperplanes are
used, one for each embedding of the fixed field $F$. This contradicts
the combined finite-place criterion and proves
Proposition~\ref{prop:nf-indep}.\hfill$\square$

\begin{proof}[Proof of Theorem~\ref{thm:nf-global}]
Let $\mathscr D_K$ denote the determinant of the matrix on the
right side of \eqref{eq:nf-sum}, treating its entries $X,Y,L$
as formal variables. Its value at $(I,0,0)$ is positive by the
quadratic-form calculation preceding Proposition~\ref{prop:nf-indep}.
In particular it is a nonzero polynomial over $\Q$.
That proposition gives
\[
 \det\bigl(\mathcal H_K(P_i,P_j)\bigr)
    =\mathscr D_K\big((T_{\alpha,ab\beta}),(L_\nu)\big)\ne0 .
\]
This last equality is in $\overline{\Q}_p$, with no quotient by
$\mathcal L$ remaining. In the sign convention of
Lemma~\ref{lem:nf-height} the change to Schneider's height can
only multiply the determinant by a fixed nonzero scalar to the
power $h$, the length of the list. This proves the assertion on every rational span.
Applying it to a basis of $\MW(E/K)$ gives the regulator statement.
\end{proof}

\subsection{A consequence for a finite orbit}
\label{sec:orbit}
The assertion for all independent lists is useful even for the
orbit of a single point. Let $L/K$ be a finite abelian extension
with group $\Delta$, and let $E/K$ satisfy the reduction hypotheses
of Theorem~\ref{thm:nf-global}. Write $h=\hcyc_{E,L}$ and extend
it bilinearly to $\overline{\Q}_p$. For a character
$\chi:\Delta\to\overline{\Q}_p^\times$ set
\[
       e_\chi=\frac1{|\Delta|}\sum_{\gamma\in\Delta}
                           \chi(\gamma)^{-1}\gamma .
\]
\begin{corollary}\label{cor:orbit}
For $P\in E(L)\otimes\Q$ one has
\[
       h(e_\chi P,e_{\chi^{-1}}P)\ne0
                         \quad\Longleftrightarrow\quad e_\chi P\ne0 .
\]
More generally, for $P_1,\ldots,P_s\in E(L)\otimes\Q$ the rank
of $(h(e_\chi P_i,e_{\chi^{-1}}P_j))_{i,j}$ equals the dimension
of the $\overline{\Q}_p$-span of the $e_\chi P_i$.
\end{corollary}
\begin{proof}
Ordinarity and good reduction persist over $L$. The subspace
$V=\sum_i\Q[\Delta]P_i$ is defined over $\Q$. Apply
Theorem~\ref{thm:nf-global} over $L$ to a rational basis after
clearing denominators. The pairing on $V$ remains nondegenerate
after extension to $\overline{\Q}_p$. Galois invariance gives
$e_\chi^\dagger=e_{\chi^{-1}}$, so the two indicated summands
pair perfectly. They are spanned by the respective projected lists
because every group element acts by a scalar on a character
summand. For $s=1$ each has dimension at most one.
\end{proof}
For $\chi^2\ne1$ invariance forces
$h(e_\chi P,e_\chi P)=0$ even when $e_\chi P\ne0$.
This illustrates both the role of the rational structure in
Theorem~\ref{thm:nf-global} and the importance of pairing opposite
characters.

\clearpage
\pgrp{II.\quad Abelian varieties and the monodromy hypothesis}
\section{Ordinary abelian varieties and the Poincar\'e extension}
\label{sec:av}

We prove Theorem~\ref{thm:av} using the same two trace estimates
with a different dimension threshold. For clarity, the only use
of \eqref{eq:MTintro} is to obtain the residual estimate in
Lemma~\ref{lem:av-residual} for an auxiliary abelian variety.
Its reduction to the original variety is proved in
Section~\ref{sec:cdk-mt}. The specialization of Hodge endomorphisms
is proved separately in Proposition~\ref{prop:cdk-transport}.

Write $h_{A,K}$ for the cyclotomic pairing of
Section~\ref{sec:intro}, using the Poincar\'e sign convention
in \eqref{eq:ppav-height}. A global change of sign has no effect
on the determinant question. We first reduce to a single Zariski
dense point and a finite list of independent symmetric classes.
Then we prove a dimension estimate for the associated space of
frames. Finally we give the analytic construction on that grid.

\paragraph{The dimension argument.}
If one adds enough pure factors to record a whole de Rham basis,
there are unavoidable equations on the resulting frame, for example
those imposed by endomorphisms. Hence a requirement that every
proper rational subspace of the symmetric power be moved would be
too strong. We will use two bounds for the same tensor degree $k$.
The Galois action gives a lower bound $D_k$ for the dimensions that
can occur at a stable step of the stopping argument. The cone of
frames cut out by transported Hodge tensors has exactly the Hilbert
function needed for this bound. The condition that the regulator
vanish cuts out a proper closed subset with Hilbert function
$o(D_k)$. This strict inequality is enough for the operator argument.

\subsection{Two splittings of the biextension}\label{sec:av-geometry}

Work for now with a principally polarized variety $(X,\lambda_X)$ of
dimension $g>0$ over $\Qbar$ having good ordinary reduction at a
chosen $p$-adic embedding. Write $\mathscr P_X$ for the Poincar\'e
torsor, and use $\lambda_X$ to identify the two universal vector
extensions. Set
\[
 \mathscr E=\Lie X^\natural=H_{1,\dR}(X),\qquad
 F_{\rm Hod}=\ker(\mathscr E\to\Lie X).
\]
The dual-variety description identifies $\mathscr E$ via $\lambda_X$
with $H^1_{\dR}(X)$, and $F_{\rm Hod}$ with the differentials.
The slope-zero complement in this description is denoted by $U$.
A lift $y^\natural$ of $y\in X^\vee$ determines an invariant
differential $\theta_{y^\natural}$ extending $\dd\log$ on the torus
in the extension of $X$ with class $y$. We use coordinates in which
adding a vertical vector $w$ to the lift adds $w^{\rm tr}\dd z$ to
this differential.

On the pullback of the torsor to $X^\natural\times(X^\vee)^\natural$,
the two partial connections give a connection form $\Theta$
compatible with both additions. Write $\psi(v,w)$ for its mixed
curvature evaluated in the order $(v,0),(0,\lambda_X^\natural w)$.
This is the polarization form, with sign fixed by
$\psi(v,w)=-w(\dd\pi v)$ for vertical $w$ under the above convention.
We use the comparison with the Chern class and the vector extension
in \cite[Theorem 1.1 and Sections 3--4]{Col}. In an algebraic
symplectic frame $(z,t)$ we have
\[
 F_{\rm Hod}=\{z=0\},\qquad
 \psi((z,t),(z',t'))=t^{\rm tr}z'-z^{\rm tr}t'.
\]
Both $F_{\rm Hod}$ and $U$ are Lagrangian. For the latter use the
Frobenius multiplier and the slope-zero condition on $H^1$.
Put $\Pi=\Pi_{F_{\rm Hod},U}$, the projection onto $F_{\rm Hod}$
along $U$.

For $x^\natural$ in the first factor let $G_x^\vee$ be the extension
on the second variable over $x$. Given a logarithm $q$ of $y$, put
\begin{equation}\label{eq:av-section}
 s(x^\natural,q)=
 \exp_{G_x^\vee}\left(
 (\dd\pi,\theta_{x^\natural})^{-1}(q,0)\right).
\end{equation}
Over $\C$ the exponential exists on the entire Lie algebra. At $p$
we use the section for sufficiently small $q$ on the bounded charts
described in Section~\ref{sec:avest}. The section is additive in the
second logarithm. It is also additive in $x^\natural$ by the
biextension identity for the horizontal lifts. Indeed addition in
the first variable carries the two lifts to a lift with the same
projection and with differential zero in the second variable.
They agree at $q=0$, proving the assertion by uniqueness.

Pull back $\Theta$ by this section and use Lie coordinates $l,l'$
for the two lifted variables, with $\lambda_X$ implicit in the
second. The second component vanishes, including on the vertical
directions. The derivative of the first component in the direction
$w$ of the second variable is $-\psi(\dd l,w)$, by the curvature
identity. At $l'=0$ the first component is zero. Hence
\begin{equation}\label{eq:av-horizontal}
                       s^*\Theta=-\psi(\dd l,l').
\end{equation}
This is an identity on logarithm charts. For fixed $q$ the section
on the first variable is defined even when $x^\natural$ has a
nonzero torsion part. In particular on prime-to-$p$ torsion it is
the group section near the rigidification at $q=0$.

Let $Y$ be the evaluation of $\theta_{y^\natural}$ on the logarithm
of a point over $x$. Write that point as a scalar times
$s(x^\natural,q)$ and let $\gamma$ be the logarithm of the scalar.
By \eqref{eq:av-horizontal}, for fixed $y^\natural$ we get
$\gamma=Y+\psi(l,l')$. The unit-root rigidification changes $l'$
by $-\Pi l'$. The corresponding value $T^{\rm loc}$ of the local
logarithm before trace is
\begin{equation}\label{eq:ppav-height}
 \boxed{\quad
 \begin{aligned}
 \gamma&=Y+\psi(l,l'),\\
 T^{\rm loc}&=Y+\psi(l,\Pi l')
               =\gamma-\psi(\Pi l,l').
 \end{aligned}\quad}
\end{equation}
The second equality uses isotropy of both summands. One may compute
on a small subgroup and extend by multiplication in each variable,
using the fixed branch $\log_p p=0$ on scalars. On the two unit-root
lifts the right side of \eqref{eq:av-horizontal} vanishes. Thus the
section there is horizontal in both directions and normalized on
the axes. Transposition gives the same local splitting by uniqueness
on small disks and multiplication. This also verifies the local
symmetry used below.

For a Rosati self-adjoint $\alpha$ and $l'=\alpha l$ we have
$\psi(l,\alpha l)=0$. The derivative $\psi(v,\alpha l)$ with the
second argument held fixed still enters the change of coordinates
for a shift. This distinction will be used in \eqref{eq:av-K}.

\section{Reduction over a number field to one dense point}
\label{sec:avsimple}

Let $(A,\lambda)/K$ be polarized over a number field, with good
ordinary reduction at all $v\mid p$. Let $P_1,\ldots,P_h\in A(K)$
be independent modulo torsion, with $h>0$. We put all conjugates
into one abelian variety, keeping a single receiving place. A
second use of global functoriality will allow us to absorb the
algebraic logarithms into the marked lift.

\subsection{The local class and the global pairing}

Fix $\iota:\Qbar\hookrightarrow\overline{\Q}_p$, use $\log_p p=0$
and put
\[
 \mathcal L_p=\log_p\iota(\Qbar^\times),\qquad
 \mathcal V_p=\overline{\Q}_p/\mathcal L_p .
\]
This is a quotient of $\Q$-vector spaces by divisibility of
$\Qbar^\times$. We use it only additively. For an abelian variety $X/\Qbar$
with potentially good ordinary reduction at $\iota$, let
$\mathscr P_X$ denote its Poincar\'e torsor. Write
$X(\Qbar)_\Q=X(\Qbar)\otimes_\Z\Q$.

\begin{lemma}\label{lem:avsimple-local}
There is a bilinear pairing
\[
 b_X:X(\Qbar)_\Q\times X^\vee(\Qbar)_\Q\longrightarrow\mathcal V_p
\]
given by the local unit-root logarithm of any algebraic point in
the Poincar\'e fiber. Under biduality $b_X(x,y)=b_{X^\vee}(y,x)$.
For any homomorphism $f:X\to X'$ up to isogeny,
\begin{equation}\label{eq:avsimple-func}
                 b_{X'}(fx,y')=b_X(x,f^\vee y').
\end{equation}
\end{lemma}

\begin{proof}
Work over a finite extension $k/\Q_p$ defining the data and giving
good ordinary reduction. For $y\in X^\vee(k)$ the unit-root
splitting lifts $y$ to $(X^\vee)^\natural(k)$. Indeed lift $\log y$
to the unit-root subspace of $H^1_{\dR}(X/k)=\Lie (X^\vee)^\natural$,
exponentiate on a small open subgroup and extend by divisibility
of the vector kernel. More precisely, after lifting $ny$ in that
subgroup, correct any lift of $y$ by the unique vector making its
multiple agree with the prescribed lift. The corresponding
rigidification gives the invariant differential $\theta$ on the
extension $G_y=\mathscr P_X|_{X\times\{y\}}$. There is a unique
homomorphism $G_y(k)\to k$ extending $\log_p$ with derivative
$\theta$. Use the local group logarithm, extend by $k^\times$,
then divide by a finite index using compactness of $X(k)$.
These maps respect the second addition law by additivity of the
rigidifications.

For the construction and its agreement with the ordinary
Mazur--Tate splitting before trace see \cite[Section 1, Proposition
3.2 and the proof of Theorem 3.6]{IW}. For the infinitesimal
calculation of that proposition it suffices to trivialize the
torsor on an open containing the zero section in one variable
over a smaller open of the other variable. This also contains the
first infinitesimal neighborhood of that section. A principal
open as in Section~\ref{sec:avest-charts} suffices.
For a general $(0,y)$ the first derivative may also be computed
on a product of sufficiently small analytic disks inside a
trivializing open. For a principally polarized variety, symmetry
follows from \eqref{eq:av-horizontal} on the two unit-root lifts.
See also \cite[Sections 1.10.3--1.10.5]{MT} for the corresponding
properties of the global heights.

The slope-zero subspace commutes with extension of scalars and
with pullback on crystalline cohomology over common good models.
Thus the rigidifications and logarithms commute with local
field extensions, with isomorphisms of the local data and with
the Poincar\'e identity
$(f\times1)^*\mathscr P_{X'}=(1\times f^\vee)^*\mathscr P_X$.
Two algebraic lifts differ by an algebraic scalar, so give the
same class. To verify symmetry for arbitrary $X$ choose a principally
polarized $Y$ with an isogeny $f:Y\to X$ over $\Qbar$ and write $x=fz$.
Such a $Y$ exists by the isogeny construction recalled below and
has potentially good ordinary reduction by isogeny invariance.
Functoriality already proved, first for $f$ and then for $f^\vee$,
gives
\[
 b_X(x,y)=b_Y(z,f^\vee y)=b_{Y^\vee}(f^\vee y,z)
                                  =b_{X^\vee}(y,x).
\]
This proves the lemma on points, independently of all
fields of definition. Bilinearity permits clearing denominators.
\end{proof}

Use the unnormalized global cyclotomic pairing $h_{X,F}$ between
$X(F)$ and $X^\vee(F)$ for an abelian variety over a number field
$F$ with good ordinary reduction above $p$. Take the sign of
\eqref{eq:ppav-height}. The local characters are
$\log_p\circ N_{F_v/\Q_p}$ above $p$ and
$-(\log_p\mathrm Nv)\ord_v$ away from $p$. The ordinary comparison
with the norm-adapted pairing is \cite[Section 1.11.6]{MT}.
This is the convention also used when $p=2$.
Put $H_{ij}=h_{A,K}(P_i,\lambda P_j)$ and let $\Sigma_K$ denote
the embeddings $K\hookrightarrow\Qbar$. Then
\begin{equation}\label{eq:avsimple-trace}
 [H_{ij}]=\sum_{\sigma\in\Sigma_K}
     b_{A^\sigma}(P_i^\sigma,\lambda^\sigma P_j^\sigma).
\end{equation}
Indeed evaluate the local splittings on a $K$-point of the fiber.
Above $p$ take the traces, which run over the embeddings
$\iota\sigma$. Away from $p$ each contribution lies in
$\Q\log_p(\mathrm Nv)$. To see this, take a multiple in the first
variable reducing to the identity component and compare the lift
with an integral one, on which the unramified splitting vanishes.
Only finitely many terms contribute.

The global pairing satisfies adjunction as in
\eqref{eq:avsimple-func}, symmetry under biduality, and
$h_{X,F'}|_F=[F':F]h_{X,F}$ for finite extensions. At $p$ these
identities follow from the local construction and transitivity
of traces. At a finite $v\nmid p$ the difference of two continuous splittings
with the same character descends to a continuous biadditive map on
the base points. This map vanishes since the local abelian groups
have open pro-$\ell$ subgroups for $\ell$ the residue characteristic.
Apply this uniqueness to pullback and transposition, and to
restriction from $F'_w$ with character multiplied by $[F'_w:F_v]$.
These arguments also give invariance under conjugation of the
number field with all the data.

\subsection{A cyclic subgroup and symmetric homomorphisms}

Set
\[
 B=\prod_{\sigma\in\Sigma_K} A^\sigma,\qquad
 \lambda_B=\prod_\sigma\lambda^\sigma,\qquad
 R_i=(P_i^\sigma)_\sigma,\qquad R=(R_1,\ldots,R_h)\in B^h .
\]
Let $C$ be the identity component of the Zariski closure of
$\Z R$ over $\Qbar$. It is an abelian subvariety. Take $m_1>0$
killing the component group. Then $m_1 R$ generates a Zariski
dense subgroup of $C$ since $[m_1]C=C$. Choose a principally polarized
$(C',\lambda')$ and an isogeny $\pi:C'\to C$ over $\Qbar$, using
\href{https://www.jmilne.org/math/xnotes/AVs.pdf}{Milne,
\emph{Abelian Varieties}}, Corollary~16.10, and an inverse
isogeny after clearing denominators. Let $P$ lift $m_1 R$.
The closure of $\Z P$ maps onto $C$, so has full dimension by
finiteness of $\pi$. Thus $P$ generates a dense subgroup of $C'$.

Let $\phi_i:C'\to B$ be the $i$-th projection through $C\subset B^h$.
Then $\phi_i P=m_1R_i$. We can increase $m_1$ and multiply $P$
accordingly to enter any required formal neighborhood. Over a
common finite Galois field $F/\Q$ defining the data, $C'$ has good
ordinary reduction at every place above $p$. Indeed its rational
Tate module at any other prime is a subrepresentation of that of
$B^h$, so good reduction follows by Serre--Tate, \emph{Good reduction
of abelian varieties}, Theorem~1. In crystalline cohomology it is
a direct summand up to isogeny, hence ordinary.

In $\mathrm{Hom}^0(C',C'^\vee)$ put
\[
 \beta_{ij}=\tfrac12\bigl(\phi_i^\vee\lambda_B\phi_j+
                     \phi_j^\vee\lambda_B\phi_i\bigr),\qquad
 \beta_{ij}=\sum_{a=1}^s c_{ij,a}\beta_a .
\]
Here $\beta_a$ form a rational basis of the span of the $\beta_{ij}$,
chosen to be integral symmetric homomorphisms. If desired they can
all be chosen to be isogenies. The sum $\sum_i\beta_{ii}$ is a
polarization, by pullback through the finite map $C'\to B^h$.
Use it first in the basis and add sufficiently large multiples
of it to the other basis vectors. Put $\alpha_a=(\lambda')^{-1}
\beta_a$, which is Rosati self-adjoint.

We have both identities
\begin{align}
 b_{C'}(P,\beta_{ij}P)&=m_1^2[H_{ij}],\label{eq:avsimple-local}\\
 h_{C',F}(P,\beta_{ij}P)&=m_1^2[F:\Q]H_{ij}.\label{eq:avsimple-global}
\end{align}
For the first use adjunction, symmetry and \eqref{eq:avsimple-trace}.
For the second, the same computation on $B$ gives the sum over
$\sigma$ of $m_1^2[F:\sigma K]H_{ij}$. In particular, for every
$a$ the number
\[
                 T_a=[F:\Q]^{-1}h_{C',F}(P,\beta_aP)
\]
has class $b_{C'}(P,\beta_a P)$, by writing $\beta_a$ as a rational
combination of the $\beta_{ij}$. This last assertion uses the
particular span chosen here. In general a single local class need
not equal the normalized sum of all its conjugates.

\subsection{The marked lift and a nonzero polynomial}

Take the extension of $C'$ by $\Gm^s$ with classes $\beta_aP$.
Choose an algebraic vector lift $P^\natural$ near the origin using
a fixed regular section through zero, and algebraic lifts $\mathcal R_a$
over $P$ in the corresponding torsors. Put $l=\log P^\natural$
and $l'_a=\dd\alpha_a^\natural(l)$. With the notation of
\eqref{eq:ppav-height}, let $Y_a$ be the evaluation on
$\log\mathcal R_a$ of the invariant differential for the
rigidification $\beta_a^\natural P^\natural$. Equivalently evaluate
the homomorphism extending $\log_p$ as in Lemma~\ref{lem:avsimple-local}
with this rigidification. The scalar
\[
       g_a=Y_a+\psi(l,l'_a),\qquad
       T_a^{\rm loc}=g_a-\psi(\Pi_{F_{\rm Hod},U}l,l'_a)
\]
satisfies $[T_a^{\rm loc}]=b_{C'}(P,\beta_aP)$. Here
$F_{\rm Hod}$ is the vector kernel, and $U$ the unit-root complement.
Indeed changing the second rigidification to the unit-root lift
adds $\psi(l,\Pi_{F_{\rm Hod},U}l'_a)$ to $Y_a$. This equals
$\psi((1-\Pi_{F_{\rm Hod},U})l,l'_a)$ by isotropy of both summands.

Consequently $T_a-T_a^{\rm loc}\in\mathcal L_p$. Multiply
$\mathcal R_a$ by an algebraic scalar with this logarithm. If
necessary multiply by a rational power of $p$ to enter a compact
subgroup. Such a power adjusts the valuation relative to an
integral lift on the good model and has logarithm zero. These
choices can be made independently in the $s$ fibers. A fixed
field enlargement does not affect $T_a$ by the degree formula.
After this adjustment $T_a^{\rm loc}=T_a$.
A further common multiple $n_0$
is used for the division grid only, leaving the extension classes
unchanged.

Equivalently one could retain the original lifts and express the
finite list of discrepancies in a rational basis of logarithms of
algebraic numbers. This would introduce marked split torus factors.
The simultaneous adjustment above avoids them.

\begin{proposition}[One-point determinant test]\label{prop:avsimple}
With the adjusted lifts,
\begin{equation}\label{eq:avsimple-determinant}
 H_{ij}=m_1^{-2}\sum_a c_{ij,a}T_a,\qquad
 \mathcal D(Z)=\det\left[\sum_a c_{ij,a}Z_a\right]_{i,j=1}^h
                       \in\Q[Z_1,\ldots,Z_s]\setminus\{0\}.
\end{equation}
In particular $\det H=m_1^{-2h}\mathcal D(T)$.
\end{proposition}

\begin{proof}
The first identity follows from \eqref{eq:avsimple-global}.
For the polynomial test substitute the absolute real N\'eron--Tate
values $Z_a=\langle P,\beta_aP\rangle_{C'}$ with the sign giving
positivity under a polarization. A common change of sign in the real
test leaves nonvanishing unchanged. These pairings satisfy adjunction
by the Poincar\'e pullback identity and functoriality of canonical
heights. Under an ample symmetric line bundle $D$ the pullback of
the Poincar\'e bundle by $1\times\lambda_D$ is
$m^*D\otimes p_1^*D^{-1}\otimes p_2^*D^{-1}$, where $m$ is addition.
Thus the resulting matrix is
\[
       m_1^2\sum_{\sigma\in\Sigma_K}
       \bigl(\langle P_i^\sigma,\lambda^\sigma P_j^\sigma
                              \rangle_{A^\sigma}\bigr)_{ij}.
\]
Every summand is positive definite on the real span by independence
modulo torsion. See \href{https://swc-math.github.io/aws/2024/2024SilvermanNotes.pdf}{J.~H.~Silverman,
\emph{Canonical Heights on Abelian Varieties}}, Theorems 4.8, 5.2
and 5.4(b-3). This proves the polynomial assertion.
\end{proof}

This reduction requires nonvanishing of the homogeneous polynomial
$\mathcal D$ on one marked extension with a dense point. It avoids
any requirement of independence between different completions.
The transfer and residual-image estimates for that extension are
separate questions.

\section{Ordinary specialization by bounded Hodge classes}
\label{sec:cdk}

We prove the specialization assertion used
for the cone of frames. At an ordinary place one can approach the
canonical lift through polarized isogenies of the given variety.
The essential point is integrality of the transported endomorphism
tensors on this sequence. It allows the use of a single finite
space of Hodge classes in the theorem of Cattani, Deligne and Kaplan.
The proof in this section uses neither the Mumford--Tate conjecture
nor the rationality conjecture of Milne.

\subsection{The assertion and the bounded locus}

Fix embeddings of $\Qbar$ into $\C$ and $\C_p$. Let $X/\Qbar$ be
an abelian variety with good ordinary reduction $X_s$ at the
specified place above $p$. Denote the canonical lift by $X_0$.
Use de Rham homology $H_{1,\dR}=(H^1_{\dR})^\vee$ and set
\[
 B^{\rm coh}=\operatorname{sp}_{X_0}^{-1}\operatorname{sp}_X,\qquad
 B^{\rm hom}=((B^{\rm coh})^{-1})^\vee .
\]
Here $\operatorname{sp}$ on $H^1$ identifies de Rham cohomology
with the crystalline cohomology of the common special fibre after
extension to $\C_p$. All identifications include the marking of
that fibre.

\begin{proposition}\label{prop:cdk-transport}
For $a\ge 1$, let $t$ be a rational Hodge endomorphism of
$H_1(X(\C),\Q)^{\otimes a}$. Then $X_0$ has a model over $\Qbar$,
and the endomorphism
\[
       (B^{\rm hom})^{\otimes a}\,t_{\dR}\,
                        ((B^{\rm hom})^{-1})^{\otimes a}
\]
is the de Rham realization of a rational Hodge endomorphism on
$X_0$. It is defined over $\Qbar$ and has rational Hodge realizations
at every complex embedding. The assertion holds for any finite
list and is compatible with tensor products, duality and composition.
\end{proposition}

We use the following consequence of the bounded form of the Hodge
locus theorem. Let $S$ be a smooth complex algebraic variety with an
abelian scheme, let $\mathbb T_\Z$ be a polarized integral variation
of weight zero constructed from its first homology by tensor products
and duals, and write $\mathscr T_{\dR}$ for the corresponding algebraic
bundle. For a polarization $Q$ and a constant $c$, the set of
de Rham realizations of
\[
     (z,u),\qquad z\in S(\C),\quad
     u\in(\mathbb T_\Z)_z\text{ of type }(0,0),\qquad Q(u,u)\le c
\]
is a closed algebraic subset of the total space of $\mathscr T_{\dR}$
with finite fibres over $S$.

Indeed, by
\href{https://arxiv.org/abs/alg-geom/9402009}{Cattani--Deligne--Kaplan,
\emph{On the locus of Hodge classes}}, Theorem~1.1, the space
of these pairs is algebraic and finite over $S$. To check the
assertion about the map to the bundle, take a proper resolution
of each of the finitely many reduced irreducible components.
On the resolution the tautological class gives a global horizontal
analytic section of the pulled back bundle, by the local description
of the space of pairs in that theorem. The pulled back Gauss--Manin
connection is regular singular, as are its duals and tensor products.
The section is a horizontal map from the trivial line, hence algebraic
by full faithfulness in the regular singular Riemann--Hilbert theorem.
See
\href{https://doi.org/10.1007/BFb0061194}{Deligne,
\emph{\'Equations diff\'erentielles \`a points singuliers r\'eguliers}},
Theorems II.5.9 and II.7.9. The resolutions are proper over $S$
and the bundle is separated over $S$, so the images are closed.
Their union has finite fibres since the original space of pairs does.

\subsection{Quotients by the multiplicative part}

We first prove Proposition~\ref{prop:cdk-transport} with a principal
polarization $\lambda$ on $X$ of dimension $g>0$. Choose a full
symplectic level $d_0\ge3$ prime to $p$. We work on the fine Siegel
moduli scheme with this level and a fixed primitive root of unity.
After a finite extension all data are defined over a number field
with completion $L$ at the chosen place, residue field $\F_q$,
$q=p^f$, and maximal unramified subfield $L_0$. Write $\mathscr X$
for the abelian scheme over $\mathcal O_L$. The polarization and
level extend to this scheme. We take the extension large enough that
the absolute Hodge tensor $t$ is defined over the number field,
including Galois invariance of its \'etale realizations. This uses
\cite[Proposition~2.9 and Main Theorem~2.11]{Del}. For the application
to $t$, use the polarization to write the endomorphism tensor as a
K\"unneth summand in $H^{2a}(X^{2a},\Q(a))$. Multiply $t$ by a fixed
positive integer to make it integral on Betti homology. We divide by
this integer at the end.

The canonical lift is algebraic in this setup independently of any
transport assertion. Indeed all endomorphisms of the special fibre
lift to the canonical lift by \cite[Theorem~2.1(4)]{Kat}, applied
on the Artinian quotients with both Serre--Tate parameters equal to
one. The compatible maps algebraize by formal existence. The special
fibre has a commutative semisimple rational endomorphism algebra of
dimension $2g$ as a subalgebra of its endomorphism algebra. To see
this, choose $\ell\ne p$. The rational endomorphisms over $\F_q$
after extension to $\Q_\ell$ form the centralizer of Frobenius by
\href{https://pazuki.perso.math.cnrs.fr/index_fichiers/Tate66.pdf}{Tate,
\emph{Endomorphisms of abelian varieties over finite fields}},
Main Theorem. Frobenius is semisimple, so its centralizer over
$\overline{\Q}_\ell$ contains a matrix with $2g$ distinct eigenvalues.
The same open condition holds on some rational endomorphism by
Zariski density. The algebra it generates has dimension $2g$ by
faithfulness after scalar extension. Thus $X_0$ has CM. Descent
of CM abelian varieties to $\Qbar$, together with full faithfulness
under algebraically closed extension, gives the asserted model,
including its polarization and prime-to-$p$ level. See
\href{https://www.jmilne.org/math/CourseNotes/CM.pdf}{Milne,
\emph{Complex Multiplication}}, Appendix B, \S0.17, for this
assertion over arbitrary algebraically closed extensions in
characteristic zero. Equivalently the corresponding
moduli point is algebraic. Fix the algebraic point with the prescribed
local identification.

For $r\ge1$ let $n_r=q^r$ and take the quotient
\[
  \phi_r:\mathscr X\longrightarrow
  \mathscr X_r=\mathscr X/\mathscr X[n_r]^\circ
\]
by the $n_r$-torsion of the multiplicative part of its ordinary
$p$-divisible group. The subgroup is finite flat of rank $n_r^g$.
Its special fibre is the kernel of the $q^r$-power Frobenius.
We identify the target special fibre with $X_s$ so that the
reduction of $\phi_r$ is $\pi^r$, where $\pi$ is the $q$-power
Frobenius of $X_s/\F_q$. The generic fibre $X_r$, the isogeny and
their additional data are algebraic over $\Qbar$. Indeed the kernel
on the generic fibre is a subgroup of the torsion of the algebraic
variety $X$, and the quotient commutes with base change.

The subgroup is isotropic for the pairing of $n_r\lambda$.
The pairing restricted to it would define a homomorphism from
a group of multiplicative type to its \'etale Cartier dual over
$\mathcal O_L$, which vanishes by connectedness after strictly
henselian base change. Its order makes it maximal isotropic. Thus
there is a principal polarization $\lambda_r$ with
$\phi_r^*\lambda_r=n_r\lambda$, by the characteristic zero
polarization descent criterion
\href{https://www.jmilne.org/math/xnotes/AVs.pdf}{Milne,
\emph{Abelian Varieties}}, Proposition~16.8 and Remark~16.9.
It extends by the N\'eron mapping property, as does its inverse.
The special polarization equals $\lambda_s$, since
$(\pi^r)^*\lambda_s=n_r\lambda_s$ and pullback by an isogeny is
injective on rational homomorphisms. The level transported by
$\phi_r$ is symplectic since $q\equiv1\bmod d_0$, and it reduces
to the original level since that level is defined over $\F_q$.
Let $z_r,z_0$ be the resulting points of the moduli scheme for
$X_r$ and $X_0$ respectively. They lie in a common residue disk.

In fact $z_r\to z_0$ in that disk. Over the completed strict
henselization, use $T_s,T'_s$ for the \'etale Tate modules of
$X_s$ and $X_s^\vee$ and $q_X,q_{X_r}$ for the Serre--Tate pairings.
By \cite[Theorem~2.1(1),(2),(4)]{Kat}, on every Artinian quotient
and hence on the complete ring one has
\[
 q_{X_r}(\pi^r u,v)=q_X(u,(\pi^\vee)^r v),
                 \qquad u\in T_s,\quad v\in T'_s .
\]
On $T_s$ the map $\pi$ is invertible. On $T'_s$ its dual is
$q$ times the inverse of the Frobenius of $X_s^\vee$. Thus the
values on the right are $q^r$-th powers of principal units.
They tend uniformly to one, as is seen by reduction modulo each
fixed power of the maximal ideal, where the group of principal
units has bounded $p$-power exponent. In particular this holds at
$p=2$. The parameters of $X_r$ tend to the canonical parameters.
The polarization lifts uniquely whenever it lifts, and the given
level lifts uniquely by \'etaleness. This proves the convergence
of the marked moduli points.

\subsection{A uniform integral lattice for the endomorphisms}

On homology write
\[
 t_r=(\phi_{r,*})^{\otimes a}\, t\,(\phi_{r,*}^{-1})^{\otimes a}
                         \in\End(H_1(X_r(\C),\Q)^{\otimes a}).
\]
These are Hodge endomorphisms. Their Hodge norms in the variation
$\mathbb T_\Z=\End(H_1^{\otimes a})$ are constant. Indeed the
polarization of $H_1$ is multiplied by $n_r$ under pullback, so
the factors $n_r^a$ and $n_r^{-a}$ cancel on the endomorphisms.
The Hodge metric is preserved there since the isogenies intertwine
the Weil operators. This variation has an integral polarization
coming from the principal polarization and its dual.

We check that every $t_r$ is integral. At primes different from $p$
this follows by Betti--\'etale comparison since the isogeny has
$p$-power degree. At $p$, put $T=T_p X$ for the covariant Tate
module of the geometric generic fibre and let $U\subset T$ be the
Tate module of the multiplicative part. The quotient $T/U$ is free.
Inertia acts on $U$ by the cyclotomic character $\chi$ and on
$T/U$ trivially. These assertions follow from the connected--\'etale
sequence of the ordinary $p$-divisible group, whose connected part
becomes a product of multiplicative groups of $p$-power torsion over
the strict henselian base, as in the proof of
\cite[Theorem~2.1]{Kat}.

Let $\mathcal F^j T^{\otimes a}$ be the sum of the tensor submodules
with $U$ in at least $j$ specified slots, for $0\le j\le a$.
They are saturated, by taking a module splitting of $U\subset T$.
Inertia acts on the $j$-th graded piece by $\chi^j$.
The endomorphism $t_p$ on $T^{\otimes a}$ commutes with inertia
and preserves the filtration. Indeed, over $\Q_p$ the source
$\mathcal F^j$ and the quotient by $\mathcal F^j$ have disjoint
sets of simple inertia constituents, since the image of $\chi$
on inertia is infinite. The composite to that quotient vanishes.
Saturation gives the integral statement.

Under $\phi_{r,*}^{-1}$ the Tate lattice of the target identifies
in $T\otimes\Q_p$ with $T+n_r^{-1}U$. To check this, reduce the
inverse image lattice modulo $T$ and use the identification
$(T\otimes\Q_p)/T=X[p^\infty](\overline L)$. The quotient is
the kernel of $\phi_r$ on this group, namely $n_r^{-1}U/U$.
Consequently the inverse image of the tensor lattice is
\[
      (T+n_r^{-1}U)^{\otimes a}
          =\sum_{j=0}^a n_r^{-j}\mathcal F^j T^{\otimes a}.
\]
This lattice is stable under $t_p$. This proves integrality at $p$
and hence integrality on the Betti lattice. In particular all the
pairs $(z_r,t_{r,\dR})$ lie in a single bounded Hodge locus over
the complex moduli scheme.

\subsection{The limit of the de Rham matrices}

Put $D=H^1_{\rm cris}(X_s/W(\F_q))[1/p]$, with semilinear
Frobenius $\Phi$. Thus $\pi^*=\Phi^f$ on $D$. We use dual
endomorphisms $t^\vee,t_r^\vee$ on the tensor powers of $H^1$ to
track contravariance. Write
\[
   t_s=\operatorname{sp}_X^{\otimes a} t_{\dR}^\vee
                         (\operatorname{sp}_X^{-1})^{\otimes a}.
\]
This matrix is defined on $D^{\otimes a}$ over $L_0$ and
commutes with $\Phi^{\otimes a}$ in the semilinear sense.
Indeed, by
\href{https://archive.mpim-bonn.mpg.de/id/eprint/3859/1/preprint_1992_59.pdf}{Blasius,
\emph{A $p$-adic property of Hodge classes on abelian varieties}},
Theorem~0.3, Definition~5.2 and Theorem~5.3, the class in
$H^{2a}(X^{2a},\Q(a))$ is crystalline and fixed by Frobenius
with its Tate twist. Passing to the K\"unneth summand and using
the polarization identifies the twisted tensor with the
endomorphism tensor. Equivalently $t^\vee$ in \'etale cohomology
is a morphism of crystalline representations over $L$, and
$D_{\rm cris,L}$ gives an endomorphism over $L_0$ commuting with
Frobenius. Blasius identifies its scalar extension with the displayed
de Rham matrix under good reduction comparison. In particular
there is no residual factor $q^a$ in the conjugation action on
endomorphisms.

Use $s_r=\operatorname{sp}_{X_r}$ for $r\ge1$ and
$s_0=\operatorname{sp}_{X_0}$. Their target after scalar extension
is the same $D\otimes_{L_0}\C_p$. Functoriality of specialization
and the marking give
\[
 \operatorname{sp}_X\,\phi_r^*=(\pi^r)^*s_r,\qquad
 t_{r,\dR}^\vee=((\phi_r^*)^{-1})^{\otimes a}
                       t_{\dR}^\vee(\phi_r^*)^{\otimes a}.
\]
It follows from Frobenius invariance that
\[
 s_r^{\otimes a} t_{r,\dR}^\vee(s_r^{-1})^{\otimes a}
   =\bigl(((\pi^r)^*)^{-1}\bigr)^{\otimes a}
       t_s\bigl((\pi^r)^*\bigr)^{\otimes a}=t_s .
\]
In particular any large denominators of the inverse Frobenius
cancel before we take a limit. Define
\[
 \widetilde t_0^\vee=(s_0^{-1})^{\otimes a}t_s s_0^{\otimes a},
 \qquad J_r=s_r^{-1}s_0 .
\]
Then $t_{r,\dR}^\vee=J_r^{\otimes a}\widetilde t_0^\vee
(J_r^{-1})^{\otimes a}$.

In an algebraic frame of the relative de Rham bundle near the
common special point, $J_r\to I$. To see this, work over the
unramified base on a smooth formal chart of the fine moduli scheme
with a local Frobenius lift. Relative first crystalline cohomology
gives a convergent isocrystal. Its realization on this chart is the
relative de Rham bundle with Gauss--Manin connection, compatibly
with evaluation on a lift of the special point. See
\href{https://arxiv.org/abs/1508.06787}{Lazda,
\emph{Incarnations of Berthelot's conjecture}}, Propositions 3.1
and 3.2 and the base change assertion between them, for the constant
coefficient case. In particular the two evaluations are identified
by the convergent Taylor isomorphism on the tube of the diagonal.
At $(z_0,z_r)$ the map from the first fibre to the second is
$J_r$, since both specializations are evaluated at the marked
point $X_s$. This remains true for $\mathcal O_L$-valued points
by base change, including ramified $L$.

One can see the ramified assertion directly on tubes.
In the total space of the smooth family, the tube of $X_s$
is the inverse image of the residue disk of $s$. Its absolute
de Rham cohomology in degree one realizes
$H^1_{\rm cris}(X_s)[1/p]$ after scalar extension, by
\href{https://www.numdam.org/item/GAU_1981-1982__9_3_A3_0.pdf}{Berthelot,
\emph{G\'eom\'etrie rigide et cohomologie des vari\'et\'es
alg\'ebriques de caract\'eristique $p$}}, Sections 1.2, 1.4 and 1.5,
Propositions 1 and 2. Here $X_s$ is proper and smooth. Passing
from absolute classes to relative cohomology gives horizontal
sections since the first differential for the filtration by
base degree is Gauss--Manin. Their restrictions to the two
fibres are the comparison maps by functoriality, also after
extension of the coefficient field.
The isomorphism is analytic
and equals the identity on the diagonal. The asserted limit follows
from $z_r\to z_0$. Dualizing again proves convergence in the total
space of the de Rham bundle to
\[
   \bigl(z_0,\ (B^{\rm hom})^{\otimes a}t_{\dR}
                   ((B^{\rm hom})^{-1})^{\otimes a}\bigr).
\]

\paragraph{Algebraicity of the limit.}
The pairs $(z_r,t_{r,\dR})$ are $\Qbar$-points by absolute Hodge
theory. Take their reduced Zariski closure $Y$ over $\Qbar$ in
the total space of the algebraic bundle. Its complexification is
contained in the bounded closed locus proved above. Indeed Zariski
closure of a set of $\Qbar$-points commutes with scalar extension
to $\C$, as one sees on affine charts by expanding the finitely
many coefficients of a vanishing polynomial in a $\Qbar$-basis
of their span. In particular the fibre of $Y$ at the algebraic
point $z_0$ has dimension zero if nonempty. The $p$-adic limit
belongs to that fibre over $\C_p$ by closedness. Every such point
of a zero-dimensional scheme of finite type over $\Qbar$ comes
from $\Qbar$. At the chosen complex embedding it therefore belongs
to the bounded Hodge locus. This proves the required rational Hodge
assertion. Deligne's theorem gives the assertion at every embedding.
Uniqueness under comparison gives compatibility with the indicated
operations.

For an arbitrary polarization, pass over a finite extension to a
principally polarized variety isogenous to $X$ by Milne,
\emph{Abelian Varieties}, Corollary~16.10. It has good ordinary
reduction there by the good reduction criterion and isogeny
invariance of the Newton polygon. The specialized isogeny lifts
to an isogeny between the canonical lifts by
\cite[Theorem~2.1(4)]{Kat}, applied also to an inverse up to
an integer. Comparison intertwines the two isogenies because
they have the same reduction. Transporting the conclusion back
by the rational isogeny proves Proposition~\ref{prop:cdk-transport}
in general. A weight-zero tensor with Tate twists can likewise be
handled by the polarization and K\"unneth identifications above.
For the frame equations only the stated endomorphisms are needed.

\subsection{Which Mumford--Tate statement is needed}
\label{sec:cdk-mt}

Return to the original $A/K$ of Section~\ref{sec:avsimple}.
Suppose the connected Mumford--Tate conjecture holds for $A$.
It holds for every conjugate $A^\sigma$. Indeed the dimensions
of the connected $\ell$-adic groups agree under conjugation.
On the Hodge side, Deligne's theorem and its application to the
inverse conjugation identify the defining families of de Rham
Hodge tensors by scalar conjugation. Their common stabilizers
therefore have the same dimension. The known inclusion of the
connected $\ell$-adic group in the Mumford--Tate group after
scalar extension now gives equality by dimension. See also
\href{https://arxiv.org/abs/1402.1478}{Lombardo,
\emph{On the $\ell$-adic Galois representations attached to
nonsimple abelian varieties}}, Theorem~2.12.

After passing to a common number field, the product theorem of
\href{https://content.algebraicgeometry.nl/2019-6/2019-6-028.pdf}{Commelin,
\emph{The Mumford--Tate conjecture for products of abelian varieties}},
Theorems 10.3 and 10.5, gives the conjecture for
$(\prod_\sigma A^\sigma)^h$ and its abelian direct factors up to
isogeny. This applies to $C'$ by Poincar\'e reducibility. Finite
field extensions do not change the connected groups. Thus the
hypothesis needed in Lemma~\ref{lem:av-residual} follows from
\eqref{eq:MTintro} for the original $A/K$. The uniform
integral assertion there still uses \cite[Theorem A(i)]{CadM}.

In particular, if every absolutely simple isogeny factor of $A$
is of CM type, is an elliptic curve, or has prime dimension,
the required Mumford--Tate statement follows from the classical
results collected in Lombardo, Theorems 2.14, 2.17 and 2.18,
and the product theorem. This includes all abelian varieties of
dimension at most three. For these cases Theorem~\ref{thm:av} therefore applies directly.

\subsection{A field of endomorphisms of degree equal to the dimension}
\label{sec:gltwo}

We verify \eqref{eq:MTintro} in another class of examples.
The argument uses the two-dimensional eigenspaces of the coefficient
field. To compare their central characters we construct a polarizable
Hodge structure from a square root of a determinant ratio.

\begin{proposition}\label{prop:gltwo}
Let $X$ be an abelian variety of dimension $g>0$ over a number
field $K\subset\C$. Suppose there is a unital embedding of a field
$B$ of degree $g$ over $\Q$ in $\End^0_{\Qbar}(X)$.
Then the connected Mumford--Tate conjecture holds for $X$.
If $X$ has good ordinary reduction at every place above $p$, then
the conclusion of Theorem~\ref{thm:av} holds for $X/K$ with
every polarization over $K$.
\end{proposition}

\begin{proof}
Write $V=H^1(X(\C),\Q)$ and use its comparison with \'etale
cohomology. Fix a prime $\ell$, put $\Omega=\overline{\Q}_\ell$
and work over $\Omega$ with the groups
\[
 M=\mathrm{MT}(V)_\Omega,\qquad
 H=(G_\ell(X)^\circ)_\Omega ,
\]
where $G_\ell(X)$ denotes the Zariski closure of the Galois image.
Duality transfers the conclusion to homology. We use
\begin{equation}\label{eq:gltwo-input}
 H\subset M,\qquad Z(H)^\circ=Z(M)^\circ,\qquad
 \End_H(V_\Omega)=\End_M(V_\Omega).
\end{equation}
Both groups are connected reductive. These facts apply also to
products of abelian varieties over finitely generated subfields of
$\C$. See
\href{https://content.algebraicgeometry.nl/2019-6/2019-6-028.pdf}{Commelin,
\emph{The Mumford--Tate conjecture for products of abelian varieties}},
Remarks~4.10 and~4.14 and Lemma~4.18. The inclusion follows from
absolute Hodge cycles, and the commutant equality uses
\href{https://pazuki.perso.math.cnrs.fr/index_fichiers/Faltings83b.pdf}{Faltings,
\emph{Finiteness theorems for abelian varieties over number fields}},
\S5, Theorems~3 and~4, with the finitely generated version cited
in Remark~4.14. Commutants commute with field extension since they
are given by linear equations. A finitely generated extension of
the base field preserves the connected monodromy group of the
original variety by Remark~4.10(2).

Let $E\subset\Qbar\subset\C$ be the normal closure of $B$ and
fix an embedding $\iota:E\hookrightarrow\Omega$. For purposes
of computing $H$, enlarge $K$ by a finite extension containing
$E$, defining all the endomorphisms and making the Zariski closure
of the Galois image connected. As $V$ has rank two over $B$, we have
\[
 V_\Omega=\bigoplus_{i:B\hookrightarrow E} V_i,\qquad
 V_i=\{v\mid bv=\iota(i(b))v\text{ for all }b\in B\},\qquad
 \dim_\Omega V_i=2 .
\]
Both groups preserve this decomposition. All $V_i$ are irreducible
for $M$, or all are reducible. Indeed the decomposition is defined
over $E$ before scalar extension by $\iota$, and Galois conjugation
permutes the summands transitively while preserving the rational
Mumford--Tate group. One may test absolute irreducibility by the
dimension of the commutant on each summand, by semisimplicity.
If all are reducible, the derived group of $M$ acts trivially on
every summand, so $M$ is a torus and \eqref{eq:gltwo-input} gives
$H=M$. Otherwise each $V_i$ is irreducible for $H$ as well, by
taking the corresponding diagonal block of the commutant equality.

\paragraph{Comparing the simple factors.}
For either group the derived Lie algebra projects onto
$\mathfrak{sl}(V_i)$ for every $i$. Indeed its image is nonzero
by irreducibility, and a proper subalgebra of $\mathfrak{sl}_2$
is solvable. Exactly one simple ideal maps nontrivially to a
given factor, and maps isomorphically onto it. Call $i,j$ linked
for a group if they use the same simple ideal. Equivalently their
two modules are isomorphic on the derived Lie algebra, since
$\mathfrak{sl}_2$ has just one irreducible module of dimension two.
Every simple ideal occurs by faithfulness. The derived dimension
is therefore three times the number of equivalence classes.
Linkage for $M$ implies linkage for $H$ by restriction. To obtain
equality it suffices to prove the converse, by the center equality
and connectedness.

Fix distinct $i,j$ linked for $H$. If their determinants agree as characters
of $H$, their scalar characters on $Z(H)^\circ$ have equal squares
and therefore coincide. Their derived intertwiner then intertwines
$H$ since a connected reductive group is generated by its derived
group and connected center. By \eqref{eq:gltwo-input}, applied to
the off-diagonal block, it also intertwines $M$.
For instance, this suffices if $B$ is fixed pointwise by the
Rosati involution of some polarization. The $V_i$ are then
pairwise orthogonal for the polarization form. On each
two-dimensional summand the determinant equals the common
similitude character.

\paragraph{The Hodge multiplicities.}
In the general case let $c\in\Gal(E/\Q)$ be complex conjugation
for the given inclusion $E\subset\C$. For $b:B\hookrightarrow E$
put $r_b=\dim_\C H^{1,0}(X)_b$. Complex conjugation exchanges
the $(1,0)$ and $(0,1)$ parts, so $r_b\in\{0,1,2\}$ and
$r_{cb}=2-r_b$.
We claim that
\begin{equation}\label{eq:gltwo-weights}
 r_{\tau i}=1\quad\Longleftrightarrow\quad r_{\tau j}=1
                  \qquad(\tau\in\Gal(E/\Q)).
\end{equation}
Indeed $\mathfrak{sl}(V_i)$ and $\mathfrak{sl}(V_j)$ with their
conjugation actions are isomorphic as $H$-modules. A derived
intertwiner induces this isomorphism since the center acts trivially
on both endomorphism spaces.

For each $\tau$ choose an embedding $K\hookrightarrow\Omega$
restricting to $\iota\circ\tau^{-1}$ on $E$, and restrict the
representations to the corresponding decomposition group. The
coefficient embedding $\iota$ stays fixed. In the functorial
Hodge--Tate decomposition of $H^1$, the summand with eigencharacter
$\iota\circ i$ therefore has $r_{\tau i}$ copies of $\C_\ell(-1)$
and $2-r_{\tau i}$ copies of $\C_\ell$. Indeed the eigenspace of
$H^0(X,\Omega^1_{X/K})$ labelled by $\tau i$ has dimension
$r_{\tau i}$ by complex comparison, and its eigencharacter becomes
$\iota\circ\tau^{-1}\circ\tau i=\iota\circ i$ at this embedding.
The same applies to $j$. Here $\C_\ell$ is the completion of
$\Omega$. One can first pass to a finite local extension containing
the matrix entries of the intertwiner and the idempotents, so that
they are fixed in the semilinear comparison. See
\href{https://arxiv.org/pdf/1205.3463}{Scholze,
\emph{$p$-adic Hodge theory for rigid-analytic varieties}},
Corollary~1.8. The trace-zero endomorphisms have weights
$-1,0,1$ when the multiplicity is one and $0,0,0$ otherwise.
Their isomorphism proves \eqref{eq:gltwo-weights}.

\paragraph{A polarizable square root of the determinant ratio.}
Give $E$ the Hodge structure of type $(0,0)$ when used as scalars.
Put $W_i=V\otimes_{B,i}E$, $W_j=V\otimes_{B,j}E$ and
\[
 D=\det_E W_i\otimes_E\operatorname{Hom}_E(\det_E W_j,E).
\]
All three are polarizable rational Hodge structures with $E$-action.
Indeed, tensor products over a number field are direct summands
of the rational tensor products via the separability idempotent.
The field actions are Hodge endomorphisms. Exterior powers and
the subspaces of field-linear homomorphisms likewise come from
rational Hodge substructures of tensor products and duals.

At $\tau:E\hookrightarrow\C$, the multiplicity of type $(1,0)$
in $W_i$ is $r_{\tau i}$, and similarly for $W_j$. By
\eqref{eq:gltwo-weights},
\[
 a_\tau=(r_{\tau i}-r_{\tau j})/2\in\{-1,0,1\},\qquad
 a_{c\tau}=-a_\tau .
\]
The $E$-line $D$ has type $(2a_\tau,-2a_\tau)$ at $\tau$.
Define $L$ on the rational vector space $E$ by assigning type
$(a_\tau,-a_\tau)$ to the complex summand indexed by $\tau$.
The relation at $c\tau$ gives a rational Hodge structure of weight
zero with $E$-action. Choosing an $E$-basis of $D$ identifies
$L\otimes_E L$ with $D$ as $E$-Hodge lines.

We check polarizability of $L$. On the common underlying rational
space $E$, the Hodge homomorphisms of $D$ and $L$ act through
the torus of multiplications by $E^\times$ and satisfy
$h_D(z)=h_L(z^2)$ for $z\in\C^\times$. Since squaring on
$\C^\times$ is onto, they have the same image and the same
Mumford--Tate group $T$, a subtorus of
$\operatorname{Res}_{E/\Q}\mathbf G_m$.
The Weil operator of $D$ is the identity, so a polarization of
$D$ is a positive definite rational symmetric form $Q_0$ preserved
by $T$. The Weil operator $C=h_L(\mathrm i)$ of $L$ lies in
$T(\mathbf R)$ and satisfies $C^2=1$. Thus
\[
                   Q_1(v,w)=Q_0(v,Cw)
\]
is a real symmetric $T$-invariant form with $Q_1(v,Cv)>0$ for
$v\ne0$. The invariant space $(\Sym^2 E^\vee)^T$ is defined
over $\Q$ and commutes with scalar extension. Its rational points
are dense in its real points. For every invariant symmetric form
$Q$, the form $Q(v,Cw)$ is symmetric, and positive definiteness
is open. A sufficiently close rational approximation to $Q_1$
in this invariant space therefore polarizes $L$.

\paragraph{Realizing the twist in first cohomology.}
Put $W'=W_j\otimes_E L$. At each $\tau$ its Hodge multiplicities
equal those of $W_i$. If $r_{\tau j}=1$, the twist is zero.
Otherwise $(W_j)_\tau$ has a single Hodge type, and
the shift by $(a_\tau,-a_\tau)$ gives the required type.
Hence $\det_E W'\simeq\det_E W_i$ as $E$-Hodge lines.
As a direct summand of $W_j\otimes_\Q L$, the Hodge structure
$W'$ is polarizable, and its only types are $(1,0)$ and $(0,1)$.
Fix an isomorphism $W'\simeq H^1(Y(\C),\Q)$ for a complex
abelian variety $Y$ by the dual of
\href{https://www.jmilne.org/math/xnotes/svi2004.pdf}{Milne,
\emph{Introduction to Shimura Varieties}}, Corollary~6.9.
Transfer the $E$-action to $H^1(Y)$ through this isomorphism.

Choose a finitely generated extension of $K$ inside $\C$ defining
$X\times Y$. Denote the two connected groups for this product by
$H'\subset M'$ over $\Omega$. They project onto $H$ and $M$
respectively by invariance under the base extension on the
arithmetic side and the definition of the Mumford--Tate group
on the Hodge side. To see why the twist is available for these
groups, view $W_j$ as a summand of a finite direct sum of copies
of $V$. There is an injection of rational Hodge structures
\[
 L\longrightarrow\operatorname{Hom}_E(W_j,H^1(Y)),\qquad
     t\longmapsto \bigl(w\longmapsto w\otimes t\bigr).
\]
Consequently its image and the $E$-actions are preserved by
$M'$ after scalar extension. Indeed a rational Hodge substructure
in a tensor construction is stable under the Mumford--Tate group,
by its definition. Evaluation realizes $W_j\otimes_E L\simeq H^1(Y)$
equivariantly, and the determinant isomorphism is also a rational
Hodge map. These identifications are therefore $H'$-equivariant
as well. At $\iota$ we obtain the two modules
\[
            V_i,\qquad W'_\iota=V_j\otimes_\Omega L_\iota
            \qquad\text{with equal determinants}.
\]
They occur in the first cohomology of $X$ and $Y$ respectively.
Since $L_\iota$ is one-dimensional, the two modules are isomorphic
on the derived Lie algebra of $H'$ by the assumed linkage.
The determinant argument now gives an $H'$-isomorphism.
Extending this map by zero on the other summands and applying
the commutant equality for the product makes it an $M'$-map.
On the derived Lie algebra of $M'$ the twist again disappears.
Surjectivity onto the derived Lie algebra of $M$ shows that $i,j$
are linked for $M$. This proves the connected Mumford--Tate
assertion for every $\ell$. The height assertion now follows from
Theorem~\ref{thm:av} and Section~\ref{sec:cdk-mt}.
\end{proof}

\section{The marked point with a full frame}\label{sec:avframe}

Use $A=C'$ and $\lambda=\lambda'$ from
Section~\ref{sec:avsimple} for the rest of the argument. Write
$n=2g$ for twice the dimension of this new variety, $s$ for the
number of independent symmetric classes and $a=1,\ldots,s$ for
their indices. Thus $P\in A(F)$ generates a Zariski dense subgroup,
the $\alpha_a$ are independent integral Rosati self-adjoint
endomorphisms, and $Q_a=\lambda\alpha_a P$. Use the extension $G$
of $A$ by $\Gm^s$ classified by $(Q_a)_a$. We can and do take
$P$ and the algebraic lift $P^\natural$ as close as needed to
zero at $v_0\mid p$. Indeed we can multiply $P$ first and then use
an algebraic local section of the vector torsor taking zero to zero.
The resulting change in $m_1$ has already been allowed.

\subsection{The lattice and the Lie frames}

Use the group and 1-motive
\[
 \mathscr H=(G\times_A A^\natural)\times (A^\natural)^n,\qquad
 \mathscr M=[\Z\longrightarrow G\times A^n],\qquad
              1\longmapsto (\calP,0).
\]
Here $\calR$ is the marked lift of Section~\ref{sec:avsimple}, and
$\calP=[n_0]\calR$ with $n_0$ a fixed sufficiently divisible integer.
We use the same symbols for their lifts having vector components
$P^\natural,[n_0]P^\natural$ respectively. The pure factors have
zero marking. This multiple is used after all $Q_a$ have been fixed.
An additional free coordinate $x$ accounts for the source $\Z$.
The algebraic tangent frame on the marked part uses $\theta_{Q_a^\natural}$
with $Q_a^\natural=\lambda^\natural\alpha_a^\natural P^\natural$,
and the chosen coordinates on $\Lie A^\natural$. The last $g$ vectors
of that basis span $F_{\rm Hod}$. Put
\[
     L=1+n+s,\quad M_*=n+s,\quad d=L+n^2,\qquad
     \xi=(x,v,Z,S),\quad e=(1,0,0,I_n).
\]
Here $v$ has $n$ entries, $Z$ has $s$ entries and $S$ is an
$n\times n$ matrix with one column for each pure factor.
In the scales of Section~\ref{sec:transfer} the letter $n$ for
the word length is unrelated to this $n$.

Let $V$ be the integral marked Betti lattice of rank $d$.
Its first $L$ coordinates form the Betti lattice of $[\Z\to G]$,
the last $n^2$ are $n$ independent copies of $H_1(A,\Z)$. Use a common integral Betti
basis on the $n$ pure copies and zero logarithms on their
components of the marking.
Its reduction gives the grid of solutions of $[N]\mathcal Y=[a]\calP$
with $x=a/N$ as in Section~\ref{sec:height}, including $n$ independent
pure torsion points. Let $A_0$ denote the canonical lift of the
marked special fibre. It is principally polarized with endomorphisms
$\alpha_{a0}$ lifting the reductions of $\alpha_a$.
Fix a finite number field $F$ containing $\sqrt{-1}$, defining
all algebraic data, the geometric endomorphisms and the two
sets of coordinates. It may be enlarged by a fixed amount throughout.
Use the field $K_N=F(\mathscr M[N],A_0[N],\mu_N)$.

\subsection{Central coordinates}

For $\Gamma=(l,(g_a)_a,B)$, where for now $B$ is a formal $n\times n$
matrix, put
\begin{equation}\label{eq:av-K}
 K_\Gamma(x,v,Z,S)=
 \bigl(x,\ B(v-n_0lx),\
            (Z_a+\psi(v,\alpha_a l)-n_0g_a x)_a,\ BS\bigr).
\end{equation}
Here and below $\alpha_a$ acts by its differential on the universal
vector extension. At the true value $\Gamma_p$ we take
\[
 l=\log P^\natural,\qquad g_a=Y_a+\psi(l,\alpha_a l),\qquad
 B=B_p:\Lie A^\natural\longrightarrow\Lie A_0^\natural
\]
where $B_p$ is crystalline transport from $A$ to $A_0$ on de Rham
homology. Thus $B_p$ is the contragredient of the cohomological
map in Section~\ref{sec:cdk}. Both Lie frames are symplectic
with the signs above. Functoriality gives
\begin{equation}\label{eq:av-true-B}
 \det B_p=1,\qquad
 B_p\alpha_a=\alpha_{a0}B_p,\qquad
 B_p U=U_0,\qquad B_p^{\rm tr}J B_p=J,
\end{equation}
where $J$ is the matrix of $\psi$, and $U_0$ denotes the unit-root
space on the centre, using the polarized identification with $H^1$.
The image $B_p F_{\rm Hod}$ is allowed to vary. This is the reason
for keeping track of the matrix $S$.

The $Z$-coordinate in \eqref{eq:av-K} first changes from the
algebraic connection to the horizontal scalar of
\eqref{eq:av-horizontal} and then subtracts the moving marking.
For any invertible $B$ the expression $(\det B)K_\Gamma^{-1}$
has polynomial entries. Indeed the inverse recovers
$v$ by $B^{-1}v'+n_0lx$, $S$ by $B^{-1}S'$, and $Z$ by subtracting
the indicated linear expression in $v,x$.

Let $\Omega_\sigma$ be the period matrix of $(A_0^\sigma)^\natural$
with columns indexed by a symplectic Betti basis and rows given
by the algebraic Lie frame. Use the same sign of the Betti pairing
throughout, reversing the sign of the Betti form as well if
the opposite Chern class convention is used.
With $\tau=2\pi\mathrm i$, put
\[
 C_\sigma=\tau\Omega_\sigma^{-1},\qquad
 D_\sigma(x,v,Z,S)=(\tau x,C_\sigma v,Z,C_\sigma S).
\]
The Chern class comparison with the integral polarization gives
$\Omega_\sigma^{\rm tr}J\Omega_\sigma=\tau J$ and therefore
$C_\sigma^{\rm tr}J C_\sigma=\tau J$. Equivalently integrate the
mixed curvature over two period loops in the two variables to
obtain $\tau$ times the integral Chern pairing. For an integer node
$j$ with invertible matrix the central period matrix in the original
tangent variables is defined by
\begin{equation}\label{eq:av-D}
 \tau M_{\sigma,j}^{-1}=D_\sigma\,\sigma(K_j).
\end{equation}
The analytic construction in Section~\ref{sec:avest} realizes this
matrix. At the original complex place, with period matrix
$C_{\rm alg}$ of the marked group, the vector
$w_\infty=\tau C_{\rm alg}^{-1}e$ has first coordinate $\tau$ and
pure block $S_\infty=\tau\Omega_A^{-1}$ invertible, where
$\Omega_A$ is the period matrix of $A^\natural$ at that place.
No other information about its coordinates will be needed.

\section{A dimension bound for the interpolation basis}
\label{sec:avsupport}

Let $H_\Z=H_1(A(\C),\Z)$ at the original complex embedding,
$H=H_\Z\otimes\Q$, $G_*=\mathrm{MT}(H)$, $g_*=\dim G_*$, and
$\mathscr S=H^{\oplus n}$, the space of matrices on which $G_*$
acts on the left. Regard the tensor of a matrix as the tensor of
the list of its columns. Set
\begin{equation}\label{eq:av-Dk}
 b_j=\dim_\C\langle S^{\otimes j}:S\in G_*(\C)\rangle,\qquad
 D_k=\sum_{j=0}^k\binom{M_*+k-j}{M_*}\,b_j,\qquad b_0=1 .
\end{equation}
These are dimensions over characteristic zero. Since $G_*$ contains
the weight scalars, its closure in $\mathscr S$ is an irreducible
affine cone. Restriction of degree-$j$ polynomials shows that $b_j$
is its Hilbert function. The Hilbert polynomial theorem gives
$b_j\asymp (1+j)^{g_*-1}$, hence
\begin{equation}\label{eq:av-growth}
 D_k\asymp k^{M_*+g_*}\qquad (k\to\infty).
\end{equation}
In fact $D_k$ is the Hilbert function of the product of this cone
with $\mathbf A^{1+M_*}$ in total degree. We need a lower bound
of precisely this order in the residual problem.

\subsection{Residual image and the two unipotent steps}

\begin{lemma}\label{lem:av-residual}
Under the Mumford--Tate input of Theorem~\ref{thm:av}, after a fixed
finite extension of $F$ the following statements hold at all
sufficiently large primes $\ell$. Write $H_\ell=A[\ell]$ and let
$\Gamma_\ell$ be the image on it.
\begin{enumerate}
\item The index $[G_*(\F_\ell):\Gamma_\ell]$ is bounded independently
of $\ell$. For any fixed degree $d_1$ and all sufficiently large
$\ell$ in terms of $d_1$, a polynomial of degree $\le d_1$ over
$\overline{\F}_\ell$ vanishing on $\Gamma_\ell$ vanishes on the
algebraic group $(G_*)_{\overline{\F}_\ell}$.
\item The image $U_\ell$ of $\Gal(\Qbar/F(A[\ell]))$ on $V/\ell V$
is an $\ell$-group acting trivially on the pure summands. On the
marked part it consists of all transformations
\[
       (x,v,Z)\longmapsto(x,v+n_0xu,Z+B_u v+xt),
 \qquad (B_u v)_a=\langle v,\alpha_a u\rangle_\ell ,
\]
where $u\in H_\ell$ and $t\in\mu_\ell^s$ are arbitrary.
The Weil pairing is taken with a consistent choice of sign.
\end{enumerate}
\end{lemma}

\begin{proof}
Apply \cite[Theorem A(i)]{CadM} to the connected Mumford--Tate
statement for the auxiliary $A=C'$, using
Section~\ref{sec:cdk-mt}. We use the integral closure of $G_*$ in
$\GL(H_\Z)$, smooth with geometrically connected reductive fibres
away from a finite set of primes. After the standard fixed extension
ensuring containment of the Galois image, bounded index over
$\Z_\ell$ implies bounded index after reduction by smoothness.
This uses no adelic openness assertion. In particular the scalar
subgroup intersects $\Gamma_\ell$ in a subgroup of bounded index.
By the uniform Lang--Weil estimate the number of points of
$\Gamma_\ell$ is $\gg\ell^{g_*}$. A hypersurface of bounded degree
not containing the group intersects it in a variety of dimension
at most $g_*-1$ and bounded degree, with $O_{d_1}(\ell^{g_*-1})$
rational points by the degree bound. One can add the coordinate
$\det^{-1}$ in this argument. All models have bounded complexity
since they are obtained by reduction of fixed equations. This
proves (1), including for polynomials with varying coefficients.

Here are details on the module used for Kummer theory. The rational
associative algebra generated on $H$ by $\Lie G_*$ and the identity
is semisimple. Its modules in $H$ are the subrepresentations of
the connected reductive group in characteristic zero, so its
radical annihilates the faithful completely reducible module.
Its commutant is $\End^0_{\Qbar}(A)$ by the description of
endomorphisms of a complex abelian variety as rational Hodge
endomorphisms up to isogeny. Choose a rational basis of this
algebra consisting of words in a fixed Lie basis. Away from a
finite set it is a basis of an order over a localization of $\Z$,
and the matrix ranks computing the commutant are unchanged after
reduction. The reduced algebra is semisimple for all large $\ell$.
For example the trace pairing of the regular representation has
nonzero determinant in characteristic zero. Its reduction remains
nondegenerate and the radical pairs to zero.

The algebra just described reduces to the span of $\Gamma_\ell$.
Indeed in characteristic zero the linear span of the group equals
the algebra generated by the Lie algebra. For one inclusion
differentiate the group, for the other use the connectedness of
the group and invariance of the algebra under left multiplication
by its Lie algebra. The linear equations for containment of the
group in this algebra spread out away from finitely many primes.
Conversely, any linear form vanishing on $\Gamma_\ell$ vanishes
on the algebraic group by (1), and the span of the latter contains
all products of Lie elements since it is an algebra. Thus
$H_\ell$ is semisimple with commutant
$\End_{\Qbar}(A)\otimes\F_\ell$ for all large $\ell$.

The map $\End_{\Qbar}(A)\to A(F)$ taking $a$ to $aP$ is injective
even modulo torsion, by Zariski density. Its reduction modulo $\ell$
is injective for large $\ell$ by finite generation of $A(F)$ and
saturation. The Kummer image for $P$ over $F(A[\ell])$ is a
$\Gamma_\ell$-submodule of $H_\ell$. If proper, a nonzero element
of the commutant annihilates it, by semisimplicity. For a central
scalar $c\ne1$ in $\Gamma_\ell$ we have
$H^1(\Gamma_\ell,H_\ell)=0$ by the cocycle calculation in
Lemma~\ref{lem:iw-residual}. Inflation--restriction would therefore
make the corresponding algebraic multiple of $P$ divisible by
$\ell$ over $F$, a contradiction. The Kummer image is all of
$H_\ell$.

Cartier duality for the $a$-th extension gives the displayed block
$B_u$ as in Lemma~\ref{lem:iw-residual}, since the class is
$\lambda\alpha_aP$. The commutators give central vectors with
coordinates
\[
                 2n_0\langle v,\alpha_a u\rangle_\ell,
\]
up to a common sign, by self-adjointness. Their span is $\mu_\ell^s$.
Indeed a linear dependence would make the corresponding linear
combination of the $\alpha_a$ zero on $H_\ell$ by the perfect
Weil pairing. The $\alpha_a$ remain independent there for large
$\ell$, as is seen from a nonzero minor of their Betti matrices.
The central translations thus allow arbitrary $t$ for each $u$.
The group is unitriangular, proving (2).
\end{proof}

\subsection{How much of the symmetric power must be present}

For a fixed $k$ let $w_\infty$ be as at the end of
Section~\ref{sec:avframe} and $h_\infty=w_\infty^{\otimes k}$.
Write $V_\Q=L_\Q\oplus\mathscr S$, where $L_\Q$ is now the
marked summand of dimension $1+M_*$. The integer $L$ of the
previous section denotes its dimension. Define the map
\[
  \pi=(\pi_0,\ldots,\pi_k):
       \Sym^k V_\Q\longrightarrow\bigoplus_{j=0}^k\Sym^j\mathscr S,
 \qquad
  \pi_j((x,v,Z,S)^{\otimes k})=x^{k-j} S^{\otimes j}.
\]
Equivalently we evaluate the first quotient on $k-j$ specified
slots and project the remaining slots to the pure factors.
These maps are integral in the symmetric invariant convention.

\begin{lemma}[Moving below a dimension threshold]\label{lem:av-move}
There is $\eta_k>0$ independent of $W$ such that if
$W\subset\Sym^k V_\Q$, $\dim W<D_k$,
$\dist(h_\infty,W_\C)<\eta_k$ and $W$ has a saturated basis of
sup norm $\le B_1$, then the reduction $W_\ell$ is moved by
some Galois element for all but $O_k(1+\log B_1)$ primes.
\end{lemma}

\begin{proof}
Over $\C$ the $G_*$-orbit of $\pi_j(h_\infty)$ spans a space of
dimension $b_j$. Indeed
$\pi_j(h_\infty)=\tau^{k-j} S_\infty^{\otimes j}$ and right
multiplication by the invertible $S_\infty$ is a linear
automorphism on matrices. Since the group is connected, the span
is also generated by words in the induced rational Lie operators
applied to this vector. Choose $b_j$ such words with independent
values. Independence persists on a fixed neighborhood of
$h_\infty$, simultaneously for $0\le j\le k$. Choose $\eta_k$
accordingly.

Apply the chosen words to $\pi_j$ of all vectors of the stated
basis of $W$. The matrix of the outputs has a nonzero minor of
size $b_j$ since the span contains the outputs on a vector of
$W_\C$ in that neighborhood. Clear the fixed denominators. The
product over $j$ of one such nonzero integral minor has absolute
value $\le (2+B_1)^{O_k(1)}$. Discard the primes dividing this
product, the bounded set of bad reduction primes, and $\ell\le k$.
This costs $O_k(1+\log B_1)$ primes.

Suppose now that $W_\ell$ is stable. Its image under $\pi$ is
$\Gamma_\ell$-stable since the first quotient is trivial and the
pure summands are direct summands. Equations for preservation of
a subspace of the indicated direct sum have bounded degree in the
entries of an element of $G_*$. Lemma~\ref{lem:av-residual}(1)
therefore implies stability under the algebraic group and its Lie
operators. The scalar torus acts by the distinct characters $c^j$.
Consequently the image splits as the direct sum of the images of
$\pi_j$, each of dimension at least $b_j$ by the surviving minors.
This step uses fixed $k$ before $\ell$ varies.

For each $j$ choose a linear quotient $q_j$ of the pure symmetric
power onto $\F_\ell^{b_j}$ surjective on $\pi_j(W_\ell)$.
It need only be $U_\ell$-equivariant, which is automatic.
Under the decomposition of the symmetric power apply
$\mathrm{id}\otimes q_j$ to obtain the $U_\ell$-module
\[
 \mathscr Q=\bigoplus_{j=0}^k
       \Sym^{k-j} L_\ell\otimes\F_\ell^{b_j}.
\]
Here $L_\ell$ is the marked summand. Transitivity on $x=1$ in
Lemma~\ref{lem:av-residual}(2) and interpolation in the remaining
coordinates give a one-dimensional space of coinvariants on each
$\Sym^{k-j}L_\ell$, exactly as in Lemma~\ref{lem:iw-moving}.
The map on coinvariants onto $\mathscr Q_{U_\ell}$ is given by
the $q_j\pi_j$, so the image of $W_\ell$ surjects onto these
coinvariants. The augmentation ideal of the finite $\ell$-group
is nilpotent. Hence $W_\ell\to\mathscr Q$ is surjective, by
applying Nakayama to its cokernel. Its target has dimension
$D_k$, contradicting $\dim W_\ell=\dim W<D_k$.
\end{proof}

\begin{proposition}\label{prop:av-basis}
Suppose the conjugation criterion of Lemma~\ref{lem:conj} holds
on this grid. For each fixed $k\ge2$ there is a sequence of levels
$m\to\infty$, $p\nmid m$, and subgroups $S$ of index $m$ such
that \eqref{eq:characters} is conditioned for $h_\infty$.
At each level take $D=y_j^{\lceil y_j^{a/4}\rceil}$ for the
stopping index $j$ of Proposition~\ref{prop:iw-basis}, with
$a=a_{\rm sc}$. Then
\[
       d_{W'}(S')\ge D
       \quad\text{whenever}\quad 0<\dim W'<D_k
\]
for every rational $W'\subset\mathbf L_\Q$ and every image $S'$
of $S$ under any automorphism of $\mathbf L/N\mathbf L$.
\end{proposition}

\begin{proof}
Run the proof of Proposition~\ref{prop:iw-basis} through the
first equality $W_j=W_{j+1}$, starting from the \emph{whole}
$\Sym^k V_\Q$. The first coordinate of $h_\infty$ remains
$\tau^k$, so the conditioning argument through the choice of
$q$ is unchanged. If $\dim W_j<D_k$, use
Lemma~\ref{lem:av-move} in the averaging over complements there.
The number of exceptional primes is $O_k(1+y_j^\delta)$.
The space $W_j$ is common to all embeddings at this level and
$\log B(W_j)\le y_j^\delta=o(\log D)$. Together with the distance
bound at the stopping step, this gives the same contradiction to
Lemma~\ref{lem:conj}. Thus the dimension $w$ at the first equality
is at least $D_k$. Retain this level,
$m=q\Lambda^w$ with $\Lambda,D$ formed using $y_j$.
For every $\ell\mid\Lambda$ the image of $S'$ has codimension
$w$ after reduction modulo $\ell$. Hence
$d_{W'}(S')\ge\Lambda^{w-\dim W'}\ge D$.
The initial target tends to infinity and $j<b=d^k$ is bounded.
The selected levels tend to infinity and satisfy all scale
inequalities of Section~\ref{sec:transfer}. No conclusion about
the equality occurring at $j=0$ is needed.
\end{proof}

\section{The frame cone and the equation of the regulator}
\label{sec:avcone}

In this section we fix the algebraic equations before selecting
$k$, and select $k$ before any division levels. This order keeps
the number of Galois conjugates in the dimension estimate bounded.

\subsection{Transport of the defining equations}

By the Hodge tensor description of the Mumford--Tate group
\cite[Section 3, Propositions 3.4 and 3.6]{Del} and the Noetherian
property, a finite list of rational Hodge tensors cuts out $G_*$
as their common stabilizer in $\GL(H)$. We may take the tensors
to be
\[
           t_i\in\End(H^{\otimes a_i}),\qquad 1\le i\le r_0 .
\]
Indeed in the tensor algebra on $H$ and $H^\vee$ scalar invariance
forces equal numbers of primal and dual factors. Equivalently one
can remove Tate factors using the polarization and its inverse,
including the projector onto the polarization line. This description
also works with the full group, including the weight scalars.

Let $t_{i,\dR}$ denote their algebraic de Rham realizations, and
$t_{i0,\dR}$ their transports at $v_0$ by $B_p$. By
Proposition~\ref{prop:cdk-transport}
these latter matrices are algebraic
with rational Betti realizations at all complex embeddings. Consider
the reduced Zariski closure $\mathcal Y$ in matrix space of the locus
\begin{equation}\label{eq:av-torsor}
 S\in\GL_n,\qquad
 S^{\otimes a_i}t_{i,\dR}=t_{i0,\dR}S^{\otimes a_i}
                            \quad (1\le i\le r_0).
\end{equation}
The closure is taken from the invertible locus to avoid extraneous
components at singular matrices. The locus is nonempty because
$B_p$ is a solution. Since it is defined over $\Qbar$, it has
a $\Qbar$-point as well. It is a coset of the source stabilizer,
which becomes conjugate to $G_*$ over $\C$ by comparison. Thus
$\mathcal Y$ is an irreducible cone of dimension $g_*$, and
\[
        \mathcal X=\mathbf A^{1+M_*}_{x,v,Z}\times\mathcal Y_S,
       \qquad \delta_*=\dim\mathcal X=1+M_*+g_* .
\]
For every embedding $\sigma$ the cone $C_\sigma\sigma(\mathcal Y)$
is defined over $\Qbar$. In \eqref{eq:av-torsor} the source
matrices become $\sigma(t_{i,\dR})$, and the target matrices
are conjugated by $C_\sigma^{\otimes a_i}$. The latter operation
is ordinary Betti comparison because the powers of $\tau$ cancel.
The new targets are therefore rational. There is no claim that
the whole frame torsor be defined over $\Q$ in the chosen frames.

We will also need algebraicity of $U_0$ and of
$C_\sigma\sigma(U_0)$. Choose a finite field $\F_q$ over which the
special fibre and its polarization are defined. Its $q$-power
Frobenius lifts to an algebraic endomorphism $\pi_0$ of $A_0$.
On $H^1_{\dR}(A_0)$ the unit-root space is the sum of the generalized
eigenspaces of $\pi_0^*$ for the eigenvalues of valuation zero
at the fixed embedding. This follows by comparison with the
$q$-Frobenius on crystalline cohomology. Their eigenvalues are
algebraic. In the polarized description on $\Lie A_0^\natural$ use
the adjoint endomorphism, since the action of an endomorphism on
this Lie algebra corresponds to pullback by its dual on the dual
variety. Equivalently, for the covariant action of $\pi_0$ the
corresponding eigenvalues are $q$ divided by the unit eigenvalues.
Consequently $U_0$ is algebraic, and its comparison after every
embedding is a sum of whole generalized eigenspaces of a rational
Betti endomorphism with the selected algebraic eigenvalues conjugated.
In particular it is defined over $\Qbar$. Similarly
$C_\sigma\sigma(\alpha_{a0})C_\sigma^{-1}$ is rational. The branch
of valuation selecting the eigenvalues is used only once, at $v_0$.

\subsection{Clearing the projection denominator}

Choose an algebraic matrix $Q_U$ with columns a basis of $U_0$.
Let $F_S$ be the last $g$ columns of the variable matrix $S$, and put
\[
 L_S=[\,Q_U,\ F_S\,],\qquad d(S)=\det L_S,\qquad
 R(S)=F_S[\,0,\ I_g\,]\operatorname{adj}(L_S).
\]
Both $d(S)$ and the entries of $R(S)$ are homogeneous of degree $g$
in $S$. Where $d(S)\ne0$, $R(S)/d(S)$ projects onto the column
space of $F_S$ along $U_0$. At $B_p$ this is $B_p\Pi B_p^{-1}$
by \eqref{eq:av-true-B}, and $d(B_p)\ne0$. Define
\begin{equation}\label{eq:av-B}
       \mathcal B_a(x,v,Z,S)
         =n_0 x Z_a d(S)+\psi\bigl(R(S)v,\alpha_{a0}v\bigr).
\end{equation}
These are homogeneous polynomials of degree $g+2$. Direct evaluation
at $u_p=K_{\Gamma_p}e=(1,-n_0 B_p l,(-n_0g_a)_a,B_p)$ gives
\begin{equation}\label{eq:av-B-eval}
 \begin{aligned}
 \mathcal B_a(u_p)
 &= -n_0^2 d(B_p)\bigl(g_a-\psi(\Pi l,\alpha_a l)\bigr)\\
 &= -n_0^2 d(B_p)T_a .
 \end{aligned}
\end{equation}
In particular the two terms of \eqref{eq:av-B} have compatible
Tate weights. It is important here that $x$ receives the factor
$\tau$ and $Z_a$ receives the factor one.

Let $\mathcal D$ be the nonzero homogeneous determinant of
Proposition~\ref{prop:avsimple}. Define the reduced closed cone
\[
            \mathcal Z=\mathcal X\cap
               \{\mathcal D(\mathcal B_1,\ldots,\mathcal B_s)=0\}.
\]
It is proper in $\mathcal X$. Indeed fix any frame with $d(S)\ne0$
and set $x=1$, $v=0$. The $\mathcal B_a$ are then the free variables
$Z_a$ times the same nonzero number. Thus
$\dim\mathcal Z\le\delta_*-1$. Each $D_\sigma\sigma(\mathcal Z)$
is defined over $\Qbar$. For a direct check, in the transformed
coordinates use an algebraic basis of $C_\sigma\sigma(U_0)$.
Relative to $C_\sigma\sigma(Q_U)$ this changes the determinant by
a fixed nonzero scalar. Thus for some $\kappa_\sigma\ne0$ the
transformed polynomials $d',R'$ satisfy
\[
 \begin{aligned}
 d'(C_\sigma S)&=\kappa_\sigma\,\sigma(d)(S),\\
 R'(C_\sigma S)&=\kappa_\sigma C_\sigma
                         \sigma(R)(S)C_\sigma^{-1}.
 \end{aligned}
\]
The first formula includes the factor $\det C_\sigma$ in
$\kappa_\sigma$. The second holds first on the invertible chart
for $L_S$, then identically. Since the multiplier of the alternating
form under $C_\sigma$ is $\tau$, each new $\mathcal B_a$ at
$D_\sigma(x,v,Z,S)$ equals $\tau\kappa_\sigma$ times the
corresponding conjugate polynomial. Homogeneity of $\mathcal D$
removes this common factor. Together with \eqref{eq:av-torsor}
this proves the asserted algebraicity.

\subsection{Passing from the cone to a rational space}

Take the union $\mathcal Z_{\rm rat}$ of all the transformed
cones just obtained and all their algebraic conjugates over $\Q$.
There are only finitely many, before any choice of $k$. Indeed
use a fixed number field for all algebraic data through the
construction of $\mathcal Z$ and a single Betti marking for each
of its finitely many complex embeddings. Extending the field
later does not change these markings. Each transformed cone has
equations over a finite extension of $\Q$, so the union descends
to $\Q$ and has dimension at most $\delta_*-1$.

For a reduced cone $Y$ write $L_k(Y)$ for the annihilator in the
symmetric tensors of its degree-$k$ ideal. After extension to an
algebraic closure this is the span of all $k$-th powers of its
points. In particular
\begin{equation}\label{eq:av-strict}
  \dim W_{\rm bad}=\dim L_k(\mathcal Z_{\rm rat})
     =O(k^{\delta_*-2})
     <D_k\asymp k^{\delta_*-1}
\end{equation}
for all large $k$, by the Hilbert polynomial theorem and
\eqref{eq:av-growth}. Here $W_{\rm bad}$ denotes the rational space
$L_k(\mathcal Z_{\rm rat})$ in $\mathbf L_\Q$. It contains a
nonzero vector since the cone contains the line with $v=Z=S=0$.
One can also obtain the bound one component at a time by taking
the difference of the degree-$k$ and degree-$(k-h(g+2))$ Hilbert
functions on $\mathcal X$ using the nonzero divisor
$\mathcal D(\mathcal B)$. This avoids any smoothness requirement
on the boundary of the frame cone.

\begin{proposition}[The determinant implication]\label{prop:av-assemble}
Assume \eqref{eq:MTintro} and the shift estimates of
Proposition~\ref{prop:avest}. Then the matrix in
Proposition~\ref{prop:avsimple} has nonzero determinant.
\end{proposition}
\begin{proof}
Choose $k\ge2$ large enough for \eqref{eq:av-strict}.
Over $\Qbar$ choose a projector $P_{\mathcal Z}$ onto $L_k(\mathcal Z)$,
on the central symmetric tensor space. We can enlarge $F$ once
to include the entries of this projector. In \eqref{eq:av-D} keep
the chosen markings at every extension of each embedding.
The following polynomial tensor will be used
\begin{equation}\label{eq:av-poly-tensor}
 H_{\dR}(\Gamma)=
    \bigl((\det B)K_\Gamma^{-1}\bigr)^{\otimes k}
            P_{\mathcal Z}\bigl((K_\Gamma e)^{\otimes k}\bigr).
\end{equation}
Assume for contradiction that $\det H=0$ in
\eqref{eq:avsimple-determinant}. Equation~\eqref{eq:av-B-eval}
gives $u_p\in\mathcal Z(\C_p)$, so its $k$-th power is fixed by
$P_{\mathcal Z}$. As $\det B_p=1$, we obtain
$H_{\dR}(\Gamma_p)=e^{\otimes k}$.

At every complex embedding and every integer node $j$ with
$\det B_j\ne0$, \eqref{eq:av-D} gives
\[
 (\tau M_{\sigma,j}^{-1})^{\otimes k}
             \sigma\bigl(H_{\dR}(j)\bigr)
   \in L_k(D_\sigma\sigma(\mathcal Z))_\C
   \subset (W_{\rm bad})_\C .
\]
Here the two occurrences of $K_j$ cancel outside the projector.
In particular the sampled frame is not required to belong to
$\mathcal Y$. By Proposition~\ref{prop:avest} the shifts realize
the conjugation criterion and the two approximation requirements
of Proposition~\ref{prop:transfer-cutoff}.
Proposition~\ref{prop:av-basis} supplies its conditioned sequence
with $b_*=D_k$. Equation~\eqref{eq:av-strict} makes the last
display impossible by Proposition~\ref{prop:transfer-cutoff}.
This contradiction proves the proposition.
\end{proof}

\begin{remark}\label{rem:av-strong}
The same argument applies to a nonzero homogeneous polynomial in
$T_1,\ldots,T_s$ with algebraic coefficients, using its conjugates.
For these particular self-adjoint classes it also excludes
inhomogeneous relations. In symplectic coordinates choose any
$1\le j\le g$ and set
$\mu(S)=\psi(Se_{g+j},Se_j)$. Then $\mu(B_p)=1$ and
$\mu(C_\sigma S)=\tau\mu(S)$. Homogenize by replacing each $T_a$
by $-\mathcal B_a/(n_0^2\mu(S)d(S))$ and clearing the common
denominator. All terms have the same degree and the same factor
under $D_\sigma$. The restriction $x=1,v=0$ at a frame with
$\mu(S)d(S)\ne0$ again tests nonvanishing. Thus the argument also gives algebraic independence of the $T_a$
under the same inputs. The assertion concerns a basis of the
span of the $\beta_{ij}$. It allows linear relations among
individual entries of the original height matrix.
\end{remark}

\section{The unit-root projection and the marked logarithms}
\label{sec:avperiods}

Keep the auxiliary principally polarized $A=C'$ and the algebraic
frames of Section~\ref{sec:avframe}. For a matrix or vector $V$,
write $\Qbar(V)$ for the subfield of $\C_p$ generated over $\Qbar$
by its entries. Put $E=\Lie A^\natural$ and $E_0=\Lie A_0^\natural$.
Let $G_{\dR}\subset\GL(E)$ be the common stabilizer of the
$t_{i,\dR}$ in \eqref{eq:av-torsor}. Choose an algebraic point
$S_*$ of the invertible locus $\mathcal Y^\times$ there. Then
\[
 \mathcal Y^\times=S_*G_{\dR},\qquad
 G_{\rm tar}=S_*G_{\dR}S_*^{-1}\subset\GL(E_0),\qquad
 \mathcal O=G_{\dR}\cdot(S_*^{-1}U_0)\subset\operatorname{Gr}(g,E).
\]
These groups and the orbit are defined over $\Qbar$ and independent
of the choice of $S_*$. The group $G_{\rm tar}$ stabilizes the
transported source tensors. The canonical lift may have additional
Hodge tensors, so its own Mumford--Tate group can be smaller.

\begin{proposition}\label{prop:avperiods}
Under the hypotheses of Theorem~\ref{thm:av}, the projection $\Pi$
onto $F_{\rm Hod}$ along $U$ satisfies
\[
 \operatorname{trdeg}_{\Qbar}\Qbar(\Pi)
   =\dim\mathcal O
   =\dim(G_{\rm tar}\cdot U_0)
   =g_*-\dim\operatorname{Stab}_{G_{\rm tar}}(U_0).
\]
The $n+s$ entries of $l=\log P^\natural$ and $(g_a)_{a=1}^s$
are jointly algebraically independent over $\Qbar(\Pi)$.
The same holds with $(T_a)_a$ in place of $(g_a)_a$.
\end{proposition}

\begin{proof}
For a complement $W$ of $F_{\rm Hod}$ in $E$ let $\Pi_W$ be the
projection onto $F_{\rm Hod}$ along $W$. In the coordinates $(z,t)$
of Section~\ref{sec:av-geometry}, $W$ is the graph of a matrix $D$
and $\Pi_W(z,t)=(0,t-Dz)$. Thus this change of coordinates on the
open chart of complements is algebraic with algebraic inverse.
Set
\[
 \mathcal I=\overline{\{\Pi_W\mid W\in\mathcal O,\ W\oplus F_{\rm Hod}=E\}}
                  \ \subset\End(E),
\]
with Zariski closure over $\Qbar$. The chart meets $\mathcal O$,
since $B_p^{-1}U_0=U$ by \eqref{eq:av-true-B}. Hence $\mathcal I$
is irreducible of dimension $\dim\mathcal O$.

We show that $(\Pi,l,(g_a)_a)$ is generic over $\Qbar$ in
$\mathcal I\times\mathbf A^{n+s}$. Fix $1\le j\le g$ and put
$\mu(S)=\psi(Se_{g+j},Se_j)$. On the open subset of $\mathcal X$
where $x\det(S)d(S)\mu(S)\ne0$ consider the map
\begin{equation}\label{eq:avperiods-map}
 (x,v,Z,S)\longmapsto
 \left(S^{-1}\frac{R(S)}{d(S)}S,\,
       -\frac{S^{-1}v}{n_0},\,
       -\frac{xZ}{n_0\mu(S)}\right).
\end{equation}
The first component is $\Pi_{S^{-1}U_0}$. As $S$ runs over
$\mathcal Y^\times$, $S^{-1}U_0$ runs over $\mathcal O$.
The open restriction preserves density since it contains
$u_p=(1,-n_0B_p l,(-n_0g_a)_a,B_p)$ and $\mathcal X$ is
irreducible. With $x=1$ and any allowed $S$, the variables $v,Z$
give arbitrary values of the last two components. Thus the map is
dominant onto the stated product. At $u_p$ it gives exactly the
asserted tuple since $\mu(B_p)=1$.

Suppose a polynomial over $\Qbar$ with nonzero restriction to the
product vanishes on this tuple. The reduced closure of its
zero set after substitution of \eqref{eq:avperiods-map} is a proper
closed subset $\mathcal Z'$ of $\mathcal X$ containing $u_p$.
It is a cone since all three components have degree zero under
simultaneous scaling. For every complex embedding $\sigma$,
$D_\sigma\sigma(\mathcal Z')$ is defined over $\Qbar$. Indeed,
in the transformed coordinates
\[
 (x',v',Z',S')=(\tau x,C_\sigma v,Z,C_\sigma S)
\]
the first component is projection onto $\sigma(F_{\rm Hod})$
along $(S')^{-1}C_\sigma\sigma(U_0)$. Both fixed subspaces
$\sigma(F_{\rm Hod})$ and $C_\sigma\sigma(U_0)$ are algebraic
by Section~\ref{sec:avcone}. The other two formulas are unchanged
because $(S')^{-1}v'=S^{-1}v$ and $\mu(S')=\tau\mu(S)$.
Thus the transformed open conditions and the substituted equation
with conjugated coefficients are algebraic on
$D_\sigma\sigma(\mathcal X)$. Taking the reduced closure proves
the claim.

Apply the argument of \eqref{eq:av-strict}--\eqref{eq:av-poly-tensor}
to $\mathcal Z'$. Its transformed cones and their algebraic conjugates
form a finite union defined over $\Q$, fixed before choosing $k$.
Its degree-$k$ span has positive dimension since $\mathcal Z'$
contains a nonzero point, and has dimension $O(k^{\delta_*-2})<D_k$
for large $k$. The projector onto $L_k(\mathcal Z')$ fixes
$u_p^{\otimes k}$. Substituting this projector into
\eqref{eq:av-poly-tensor} contradicts
Proposition~\ref{prop:transfer-cutoff} by
Propositions~\ref{prop:av-basis} and~\ref{prop:avest}.

This proves genericity. Its first component gives the claimed
transcendence degree by the orbit dimension formula, and the full
tuple has transcendence degree $\dim\mathcal O+n+s$. Finally
$T_a=g_a-\psi(\Pi l,\alpha_a l)$ is an invertible triangular
change of the last $s$ coordinates over $\Qbar(\Pi)$.
\end{proof}

For example, if $G_{\dR}$ is the full group of symplectic
similitudes, $\mathcal O$ is the Lagrangian Grassmannian.
The graph matrix $D$ of $U$ is symmetric, and its $g(g+1)/2$
upper triangular entries, the entries of $l$ and the $T_a$
are then jointly algebraically independent over $\Qbar$.

\section{Analytic estimates on a marked abelian variety}
\label{sec:avest}

We verify the shift estimates of Section~\ref{sec:transfer} for
one marked point and a full frame of pure factors. All assertions
in this section are independent of the size of a monodromy group.
The tensor degree $k\ge2$ is fixed. Keep the scales, jet order $J$
and norms of Sections~\ref{sec:transfer} and~\ref{sec:crt}, writing
$P_{\rm sc}=mD^{2a_{\rm sc}}$ for the precision to distinguish it
from the marked point $P$. We use
\[
 N=m^k,\quad p\nmid m,\quad \log m=R^{o(1)},\qquad
 mR^c=o(P_{\rm sc})\ \text{for every fixed }c,\qquad
 P_{\rm sc}R^c=m^{1+o(1)}.
\]
The argument works for every level satisfying
\eqref{eq:ord-scales}, including the levels selected in
Proposition~\ref{prop:av-basis}.

We use the notation of Section~\ref{sec:avframe}. In particular
$A$ is principally polarized of dimension $g$, the marked point
$P$ generates a dense subgroup, and $Q_a=\lambda\alpha_aP$ for
the $s$ integral self-adjoint endomorphisms. Let $l=\log P^\natural$
and $l'_a=\alpha_a l$. Write $q_a$ for its projection to $\Lie A^\vee$
under the polarization. At the receiving place take $P$ deep enough
for all $q_a$ to be in the common disk specified below. The lift
on $G$ lies in a compact subgroup. We use $[n_0]\calR$ for division
without changing the $Q_a$. As in Section~\ref{sec:avframe} the
$2g$ pure factors have zero marking and $\calR$ includes its vector
lift. The original grid has the description
\[
 x=j_0/N,\quad 0\le j_0<N,\qquad
 [N]\calY=[j_0 n_0]\calR\quad(\calY\in\mathscr H).
\]
The field $K_N=F(\mathscr M[N],A_0[N],\mu_N)$ satisfies
$[K_N:\Q]+\operatorname{rd}(K_N)\le N^{O(1)}$.
Indeed $\mathscr M[N]$ has rank $d=1+2g+s+(2g)^2$, and outside
a fixed set and the divisors of $N$ the torsion and division
schemes are finite \'etale. Thus the proof of
Lemma~\ref{lem:crt-field} applies, including the different estimate.
Lifts through vector kernels are unique for a prescribed $N$-multiple.
The central grid has labels
\[
 (j_0,T,\rho,T_{\rm fr}),\qquad T\in A_0^\natural[N],\quad
       \rho\in\mu_N^s,\quad T_{\rm fr}\in(A_0^\natural[N])^{2g}.
\]
Both grids have $N^d$ labels. Use $\Gamma=(l,(g_a)_a,B)$ with
independent entries and $\Gamma_p$ for the actual tuple in
\eqref{eq:av-K}. In this section $J$ denotes the jet order.

The order of the fixed choices is as follows. First choose the
relative charts near the second-variable zero section and a
uniform disk there. Next take the multiple of $P$ and its vector
lift, thereby fixing the $Q_a$, then finish the polar divisors
on the first variable. Only then choose the integer $n_0$.
These choices precede the asymptotic estimates. In particular
the degree of the approximating polynomials will grow while
their chart generators stay fixed.

\begin{proposition}[Shift estimates for the full frame]\label{prop:avest}
Fix positive constants $A_*$ and $T_*$. For every integral frequency
$r$ with $\|r\|_\infty\le m$ there is a shift operator $L_r$
over $K_N$ in the original jet basis with the following properties.
\begin{enumerate}
\item Its joint logarithmic size is $mR^{O(1)}$, also bounding
the local log norms above $v_0$. At the distinguished complex
embedding it agrees with multiplication by the character jet of
frequency $r$ up to a matrix of norm at most $2^{-mR^{T_*}}$
and a matrix of normalized rank $O(R^{-A_*})$.
At the complex embeddings fixing $F$ it satisfies the localization
of Lemma~\ref{lem:complex-localization} in the original comparison
coordinates, after the corresponding change of labels.
\item For each $v\mid v_0$ there is a polynomial family
$L_{r,v}(\Gamma)$ over $K_N$ of degree and joint log coefficient
size $P_{\rm sc}R^{O(1)}$ with
\[
                   \|L_{r,v}(\Gamma_p)-L_r\|_v
                              \le 2^{-30P_{\rm sc}} .
\]
At every integer sample $j$ of size $m^{O(1)}$ with $B_j$
invertible, the joint log size is $P_{\rm sc}R^{O(1)}$.
At every complex embedding, after a linear relabeling, the sample
satisfies the same localization estimate for the increment
\begin{equation}\label{eq:avest-inc}
        M_{\sigma,j}^{-1}\xi=
               \tau^{-1}D_\sigma\,\sigma(K_j)\xi .
\end{equation}
\end{enumerate}
In both localizations we allow an additional error of normalized
rank $O(R^{-A_*})$ with log norm $P_{\rm sc}R^{O(1)}$.
The estimates are uniform in $r$, the receiving places and the
embeddings. All polynomial size exponents for the nodes are fixed.
\end{proposition}

\subsection{Polar divisors and simultaneous correction}
\label{sec:avest-crt}

We first give a correction valid on either grid for any fixed
system of affine charts whose exceptional base loci are contained
in divisors. It will apply also to the coefficients of a family
before specialization. Fix one effective divisor $D_i$ on each
abelian factor containing the polar locus in that factor. In the
application the divisors extend to proper divisors on the special
fibre at $v_0$. Our convention on rows exactly on a pole is to set
their multiplier to zero.

On an abelian variety of fixed dimension, a fixed subvariety $Z$
of dimension $a$ meets any translate of the $n$-torsion in
$O(n^{2a})$ points. Indeed intersect $Z$ with the pullbacks by
$[n]$ of $a$ general hyperplanes through the specified image point
in a symmetric very ample embedding. The linear system has finite
base locus and the intersection number is $O(n^{2a})$ since
multiplication pulls back the numerical class by $n^2$. This
works in the special fibre for $p\nmid n$ as well.

\begin{lemma}[Common bounds outside a bounded number of rows]
\label{lem:avest-block}
At fixed $j_0$, apart from a fraction $O(R^{-A_*-2})$,
one can partition the labels into blocks of lengths between
$R^{A_*+2}$ and $R^{O(1)}$. For nonnegative local proximity
functions $\lambda_{D_i,v}$ from fixed projective metrics there
are bounds $b_v$ satisfying
\[
 \max_{v\mid\infty} b_v+\sum_{v\nmid\infty} w_v b_v
        \le R^{O(1)},\qquad \max_{v\mid v_0}b_v\le R^{O(1)}.
\]
At any place at most a fixed number of rows of each block
have some proximity larger than $b_v$. The bounds hold
simultaneously at all $j_0$. On the support of a divisor the
corresponding proximity is taken to be infinity.
\end{lemma}

\begin{proof}
Use $L=\lceil R^{2A_*+5}\rceil$ independent, uniform shifts
in the $N$-torsion kernel at fixed $j_0$. Their projections to
any single abelian factor are independent uniform $N$-torsion
points. The probability that in some factor a tuple of $g+1$
distinct shift indices has
\[
                     \bigcap_j(D_i-\pi_i T_j)\ne\varnothing
\]
is $O(L^{g+1}N^{-2})$. Indeed the bad shifts in the product of
$g+1$ copies of that factor lie in the projective image of an
incidence variety of dimension at most
$g+(g+1)(g-1)<g(g+1)$. Apply the preceding torsion count and
a union bound. We may require that the shifts themselves be
distinct as well.

We impose a second condition to control individual places.
At infinity use a defining section of the divisor of norm $\le1$.
The proportion of an arbitrary translated torsion grid where its
norm is $\le 1/N$ is $O(N^{-\delta})$ for a fixed $\delta>0$.
Indeed the sublevel volume is bounded by a positive power of
the threshold, as shown by the elementary sublevel argument in
the proof of Lemma~\ref{lem:avest-complex} below,
and mesh cells have diameter $O(1/N)$. At $v\mid v_0$ use the
condition of reduction into the polar divisor. It has probability
$O(N^{-2})$ by the same torsion count on the special fibre,
since reduction identifies the prime-to-$p$ torsion. These
statements hold for the shifts of any given grid row at any of
the indicated places. For fixed row, factor and place the chance
that $c$ or more of the $L$ shifts are bad is at most
$(C L N^{-\delta'})^c$ with $\delta'=\min(\delta,2)>0$.
There are only $N^{O(1)}$ rows and places to consider, using
the degree of $K_N$. Choose $c$ fixed sufficiently large.
Since $L=N^{o(1)}$, all the requirements hold for a single set of
shifts. At these places the threshold may be taken $O(1+\log N)$.
Use model metrics at $v\mid v_0$.

At the remaining finite places we need only a weighted bound.
Here are details ensuring uniformity over the translations used in
the partition. Fix one factor, write its divisor as $D'$ and
consider $x,t_1,\ldots,t_{g+1}$ on its $(g+2)$-fold product.
Pull $D'$ back under the maps $x+t_j$ to divisors $D_j'$.
Choose a common sufficiently high multidegree bundle $\mathscr L'$
in fixed projective embeddings, so the $\mathscr L'(-D_j')$
are generated by finitely many global sections. Multiply by the
defining sections of $D_j'$. The results lift to multihomogeneous
polynomials $F_{jh}$ by taking the degrees large enough.
At normalized projective coordinates their log norms are at most
\[
                       C_v-\lambda_{D',v}(x+t_j).
\]
The remaining factors are bounded on the proper product with its
projective metrics. The constants can be taken zero outside a
fixed finite set by integral models.

Fix a tuple of $g+1$ of the chosen shifts on this factor.
Make one nonzero projective coordinate of each equal to one.
Their heights are bounded by the comparison with the canonical
height. The equations of the abelian variety in $X$, together
with all $F_{jh}(X,t)$, have no projective common zero. Thus
each projective coordinate raised to a fixed power $e'$ belongs
to their homogeneous ideal. For uniformity of the power, observe that
surjectivity onto the forms of degree $e'$ of the homogeneous
multiplication matrix is open in the tuple, and these increasing
opens cover the quasi-compact complement of the bad incidence
locus. Only finitely many affine coordinate charts are needed here.
Solving on a maximal minor gives certificates of joint height
$O(1)$ per tuple, since the matrix entries have fixed degrees
in bounded-height points. Evaluating the identity for a largest
coordinate of $x$ bounds $\min_j\lambda_{D',v}(x+t_j)$ by the
local log sizes of the representatives and certificates plus
fixed constants. This bound is uniform in $x$, and has weighted
sum $O(1)$ per tuple. Summing over all $O(L^{g+1})$ tuples and
the fixed list of factors gives the required finite-place bound.
At most $g$ indices per factor exceed this threshold.

At a fixed $j_0$, while the unused fraction is at least
$\epsilon=R^{-A_*-2}$, some translate of the chosen set contains
at least $\epsilon L$ unused rows by averaging. Make these rows
a block. At the end discard the last fraction $<\epsilon$.
The preceding bounds apply to all these translates, proving the
lemma.
\end{proof}

\begin{lemma}[Common right correction]\label{lem:avest-common}
Consider diagonal arrays of jet multiplication blocks whose entries
are polynomial expressions of degree and joint log coefficient size
at most $Q R^{O(1)}$ in fixed chart generators and $x$, with
$Q=m$ or $Q=P_{\rm sc}$. We assume the same log size bound for the
coefficients above $v_0$. The expressions may have polynomial
parameters of the same degree, whose coefficients are included in
these bounds. Rows may also be set to zero on any prescribed
sets. There is a right correction $\mathcal C$ over $K_N$,
independent of the polynomial parameters, with
\[
 \frac{\rank(I-\mathcal C)}{\dim(\text{jet register})}
                   =O(R^{-A_*}).
\]
After right multiplication by $\mathcal C$ the coefficient
arrays have joint logarithmic size $Q R^{O(1)}$, including
local bounds above $v_0$.
\end{lemma}

\begin{proof}
On the original grid the abelian quotient is $A^{1+2g}$ and
the affine kernel is a product of split vector groups and tori.
On the central grid use $A_0^{1+2g}$ and the independent torus
labels. We spell out the row estimate in these dimensions.
On a finite affine open cover of the abelian quotient the extension has
algebraic sections. On compact local subdomains of the opens,
the discrepancies of these sections under addition have bounded
vector coordinates and bounded torus coordinates and inverses,
as in Lemma~\ref{lem:crt-height}. The bounds are integral outside
a fixed finite set. Comparing $[N]\calY$ to $[j_0n_0]\calR$ by
successive addition, the vector coordinate in a local trivialization
is bounded by a fixed constant times $\max(1,|N|_v^{-1})$ and
the logs of the absolute values of the torus coordinates are
bounded in both directions. Indeed at infinity the additive error
in $N$ additions is $O(N)$ before division by $N$ and at finite
places it is bounded by the largest single error. This argument
applies with zero marking on the central grid.

On the given affine charts the coordinates are polynomial in the
vector variables and Laurent polynomial in the torus variables.
Clearing a fixed multiple of the base divisors in each of the
local trivializations bounds the local log size of the generators by
\[
 C_v+C\left(\log^+|N|_v^{-1}+
                     \sum_i\lambda_{D_i,v}(\pi_i\calY)\right),
\]
with the analogous central formula. The $C_v$ come from a fixed
finite set of places of $F$. The weighted sum for a single row
is $O(1+\log N)$ because the canonical heights of all projections are
bounded by the division equation, and the height of a fixed
divisor is bounded above by a constant times one plus an ample
height. Also $h(x)\le\log N$. This argument applies off the
base divisors, with the row convention above on them. Thus the
joint height on each row of all the given entries, including all
parameter coefficients, is $Q R^{O(1)}$. At every place the same
bound in the simultaneous sense holds on the nonexceptional rows
of Lemma~\ref{lem:avest-block}. Polynomial evaluation here adds
at most the logarithm of the number of monomials at infinity,
since the number of generators and parameters is fixed.

Apply Lemma~\ref{lem:crt-block} in each chosen block, taking its
local maximum $M_v$ over the coefficient arrays together. Its
proof constructs the desired right factor $(I-UV)$ tensored with
the identity of a single jet block. The estimate for the product
uses that the exceptional indices at a place work for all
coefficients, and that the log sizes of the local maxima have
weighted sum at most the block length times the one-row bound.
Block lengths are $R^{O(1)}$. The common bounds in the proof
of that lemma apply at the receiving places as well, including
the factor $|2^{B_2}|_v^{-1}$ there. For discarded blocks take the
zero right factor. This proves both assertions. In particular
the rank cost at a parameter value is bounded by the rank of
$I-\mathcal C$ itself, regardless of the number of coefficients.
\end{proof}

\subsection{Common affine charts and complex character approximation}
\label{sec:avest-charts}

We detail the choice of fixed polar divisors. It matters that the
algebraic functions used for approximation at infinity can also
be expanded in the formal neighbourhood used for interpolation
at $p$. These bounds require uniform control of the polar divisors as
the accuracy increases.

\paragraph{The common charts.}
Let $R_v$ be the localization of the ring of integers of a fixed
number field at the receiving place. Allow a fixed finite enlargement.
Take an affine smooth base $S/R_v$ with an abelian scheme
$\mathscr A/S$ and two integral sections $s_0,s_1$ of the base
reducing to the same point. The central and given varieties
are the fibres $A_0,A$ at these sections. In the present application
one uses an affine neighbourhood of the common special point on
the fine moduli scheme with prime-to-$p$ level, as in the deformation
argument. We use $\lambda$ to identify $\mathscr A$ with its dual.
Shrink the base about the special point as needed.

Choose a relatively very ample bundle $\mathscr L$ with a section
$h_0$ nonzero at the generic point of the common special fibre.
The open $\mathscr U_0=D_+(h_0)$ is affine. After fixing a basis
of the vector kernel, the restriction of $\mathscr A^\natural$
to $\mathscr U_0$ is a trivial vector torsor by vanishing of
quasi-coherent first cohomology. Write $b$ for the vector of
algebraic affine coordinates there. Take an affine neighbourhood
$V$ of zero in the second variable. A multiplicative coordinate
$Y$ on the Poincar\'e torsor exists on a principal open $D(g)$ of
$\mathscr U_0\times_S V$ containing the generic point of the common
special fibre in the first variable times zero in the second.
Here $g$ with arguments denotes a regular function. Indeed the
torsor is a line bundle with the zero section removed, hence
trivial over an open containing this point. By shrinking
$\mathscr U_0$ to invert $g(\,\cdot\,,0)$ and changing the
trivialization by a unit from the first variable, we may require
\[
                          g(x,0)=1,\qquad Y(x,0)=1 .
\]
The second equality uses the rigidification. The shrinking is
again of the form $D_+(h_0)$ after increasing the bundle power
and renaming its section. To see this, multiply the defining
regular function by a sufficiently high power of the old section
to extend it globally and by one more power to retain the old
complement.

Let $Q_a=\lambda\alpha_aP$ be the marked classes at $s_1$, all reducing
to zero. Put $G_a(x)=g(x,Q_a)$ at $s_1$. They reduce to one.
They extend to regular functions on $\mathscr U_0$ because
$s_1$ is a closed immersion and $\mathscr U_0$ is affine. For
chosen extensions $\widetilde G_a$ take a section
\[
                h=h_0^{m_1}\prod_a\widetilde G_a
\]
of a fixed very ample power, with $m_1$ sufficiently large as
above. On $D_+(h)$ at $s_1$ the coordinates $y_a=Y(x,Q_a)$ are
therefore available. In the full family the restriction with
second argument zero has a neighbourhood $D(g)$ on which $Y$ is
available for expansion in that argument.

The approximation below uses one further nonzero rational
function $\Delta$ on $A$, regular on $D_+(h)$. Multiplying by a
nonzero algebraic scalar we make it integral there with nonzero
reduction as a function on the special fibre. Indeed first clear
denominators over $R_v$ and then divide by a uniformizer while
the function is divisible in the affine coordinate ring. This
stops by the valuation at the generic point of the special fibre.
Lift it to a regular function on the relative open as before. Put
\[
       \mathscr U=D_+(h)\cap D(\Delta),\qquad
       \mathscr D=\mathscr A\setminus\mathscr U .
\]
The indicated complement may be cut out by a section of another
fixed ample power using the same clearing procedure. Its reduction
is a proper divisor. Both $s_0$ and $s_1$ use the same open upon
reduction. Fix algebra generators $f_1,\ldots,f_n$ of this
relative affine chart, adjoining the inverses of $\widetilde G_a$
and $\Delta$. Any fixed finite list of functions regular on the
generic target chart may be included after multiplication by
fixed constants and lifting as above. In characteristic zero the
generators on a marked factor are then the base functions, the
entries of $b$, and the $y_a^{\pm1}$ assigned to that factor.
Pure factors need only the first two kinds.

\begin{lemma}[Higher-dimensional character jets]\label{lem:avest-complex}
With the fixed charts above, the approximation and localization
estimates of Lemmas~\ref{lem:complex-moves} and
\ref{lem:complex-localization} hold on this grid with arbitrarily
small fixed inverse powers of $R$ as exceptional fractions.
The degree and coefficient bounds are for polynomials in the fixed
generators, including the additive variable $j_0/N$. The same
localization estimate holds on the central unmarked charts with
polynomially bounded independent changes of tangent coordinates
whose inverses are polynomially bounded.
\end{lemma}

\begin{proof}
On the first factor the sections \eqref{eq:av-section} for fixed
complex logarithms of the $Q_a$ give a holomorphic group
splitting over $A^\natural(\C)$. The periods are therefore
those of $A^\natural$ and the independent torus periods in
the analytic coordinates. The $2g$ unmarked factors each
carry their own abelian periods. The first column of the
comparison matrix uses $x=1$ and a logarithm of the marked
point. This matrix is invertible by the Betti--de Rham
comparison for $A$, followed by the toric and lattice blocks.
Pass to the algebraic frame by \eqref{eq:av-horizontal}.
The change of frames is fixed. We prove the approximation one
abelian factor at a time. On the complex
Lie algebra the periods project to a lattice basis on $A$,
together with the independent toric periods. A character of the
grid lifted off the lattice is the exponential of a complex
linear form of norm $O(m)$ on this Lie algebra. It is invariant
under the integral periods. This follows from its expression
$e(r\theta)$ with $\|r\|_\infty\le m$ and the fixed invertible
matrix of comparison. Its restriction to the affine kernel
is the exponential of a linear form on the vector group times
a monomial of integer exponents in the torus. The linear form
and all exponents have size $O(m)$.

Separate these factors using the coordinates $b,y_a$ on
$D_+(h)$, and also extract the exponential in the common
additive variable as in Lemma~\ref{lem:complex-moves}. The
remaining function $f$ on $D_+(h)(\C)$ is holomorphic and
single-valued, since the quotient is invariant along all fibres.
Equip the bundle $L$ of $h$ with a fixed smooth positive metric
scaled so that $\|h\|\le1$. There is a fixed $c>0$ such that
\begin{equation}\label{eq:avest-growth}
                 \sup_{\|h\|\ge\eta}\log^+|f|\ll m\eta^{-c}
                   \qquad (0<\eta<1).
\end{equation}
For this bound cover $A(\C)$ by finitely many compact subsets of
algebraic trivializing opens and use their local sections. Each
section has bounded analytic logarithms on a finite refinement,
since the Lie exponential is locally invertible. Evaluating the
character on it thus costs $O(m)$ bits. The differences of the
vector coordinates and the ratios of the multiplicative coordinates
and their inverses in the two trivializations are regular functions
on the intersection with $D_+(h)$. A fixed power of the local
equation of $h$ clears their poles on each of the chosen opens.
The vector exponential costs $O(m\eta^{-c})$ bits and the
multiplicative powers cost $O(m\log(2/\eta))$. This proves
\eqref{eq:avest-growth} without a global analytic logarithm.

\paragraph{Approximation by a section of a power.}
Take $\eta=R^{-b_1}$ with $b_1$ large and fixed. Let $M$ be a
large integer with $M\eta\to\infty$. For a smooth cutoff
$\chi$ equal to zero on $[0,1]$ and one on $[2,\infty)$ set
$u=\chi(\|h\|/\eta)f h^M$, extending by zero. In fixed K\"ahler
and bundle metrics,
\[
 \|\bar\partial u\|_2\ll
       \eta^{-1}(2\eta)^M\exp(Cm\eta^{-c}).
\]
Use the $L^2$ estimate for $\bar\partial$ on the positive line
bundle $L^M$. In this setting one may use the flat K\"ahler
metric on $A$ and wedge with a unit volume form to identify
$(0,1)$-forms with $(g,1)$-forms. The Bochner--Kodaira--Nakano
identity bounds the $\bar\partial$-Laplacian below by $c_1 M$ on
these forms, since the curvature of $L$ is strictly positive.
Applying $\bar\partial^*$ to the inverse Laplacian on
$\bar\partial u$ gives a solution $\bar\partial v=\bar\partial u$
with $\|v\|_2\le(c_1M)^{-1/2}\|\bar\partial u\|_2$.
Thus $S_M=u-v$ is a holomorphic section, algebraic by projectivity.
On $\|h\|\ge4\eta$ the section $v$ is holomorphic on balls of
radius $c_2/M$. The submean inequality in local frames gives
$\|v(x)\|\ll M^g\|v\|_2$ there, since the metric raised to power
$M$ varies by a bounded factor on those balls. In particular
\begin{equation}\label{eq:avest-approx-section}
 \sup_{\|h\|\ge4\eta}|S_M/h^M-f|
      \ll M^g\eta^{-1}2^{-M}\exp(Cm\eta^{-c}).
\end{equation}
The same submean estimate on the whole variety for $S_M$ gives
$\sup\|S_M\|\ll M^g(1+\eta^{-1})\exp(Cm\eta^{-c})$.

\paragraph{A fixed denominator for all these sections.}
Choose algebraic sections $h_1,\ldots,h_g$ of $L$ such that
$h,h_1,\ldots,h_g$ have no common zero. One can successively
cut down the zero locus of $h$ by general hyperplanes. They
give a finite surjective map $\pi:A\to\mathbf P^g$, since
$\pi^*\mathcal O(1)=L$ is ample, so no curve is contracted.
Write $t_i=h_i/h$. The map on the affine chart is finite.
Choose regular functions $b'_1,\ldots,b'_e$ there giving a basis
over the function field of affine $g$-space. These are algebraic
over the fixed number field after enlargement, and $h^a b'_i$
extend to sections for one fixed $a$. Put
\[
 G_{ij}(t)=\Tr_\pi(b'_i b'_j),\qquad
 p_i(t)=\Tr_\pi(b'_i S_M/h^M).
\]
The matrix entries and the $p_i$ are polynomials of degrees
$\le2a$ and $\le M+a$ respectively. Indeed the trace extends
on the finite map over the normal base and the projection
formula applies to the indicated line bundles. The trace form
is nondegenerate over the generic point by separability.
Use $\det G(t)$ for $\Delta$, allowing the fixed rescaling above.
On $D(\det G)$ one has
\[
       S_M/h^M=(\det G)^{-1}
                  \sum_{i,j} b'_i(\operatorname{adj}G)_{ij}p_j(t).
\]
On the compact inverse image of $|t_i|\le1$, $\|h\|$ has a
positive lower bound. The trace on the finite generic fibres
is a sum over the sheets, and the resulting bound extends by
continuity over branch points. The estimate for $\sup\|S_M\|$
and Cauchy's estimate on this polydisk show that the coefficient
log sizes of every $p_j$ are $O(M+m\eta^{-c}+\log(2/\eta))$.
The formula expresses $S_M/h^M$ as a polynomial of degree $O(M)$
in fixed generators with the same order of log coefficient
sizes. Expressing the finitely many $b'_i,t_i$ in the chosen
chart or adjoining lifts costs at most a constant times $M$
additional bits. This fixes the extra divisor once and for all.

\paragraph{Tubes, rounding and jets.}
Use the sections $h$ and a homogeneous clearing of $\Delta$
as well as any fixed pole sections of the base generators.
For each nonzero section $\delta$ on a compact complex abelian
variety, the volume of $\{\|\delta\|\le\eta\}$ is $O(\eta^{c_3})$
for some $c_3>0$. In a local frame at a zero, Weierstrass
preparation writes the section as a unit times a monic polynomial
in one variable of degree $q$. Its small values require that
variable to lie within $O(\eta^{1/q})$ of one of the $q$ roots
at the given transverse coordinates. Integration and a finite
cover give the assertion. The functions $\|\delta\|$ are
Lipschitz. Enlarging a tube by $O(\eta+1/N)$ therefore preserves
the same bound up to constants, since $1/N=o(\eta)$. At each
additive label the projected grid is a translate of the full
$N$-torsion grid. Cover its points by disjoint mesh cells of
diameter $O(1/N)$ and equal volume. This yields the same bound
on the grid fraction, uniformly in the translate and in the
finite list of conjugate models.

Delete the tubes with threshold $8\eta$ and choose $b_1$ to
meet any prescribed exceptional exponent. The generators on
the retained labels are bounded by $\eta^{-O(1)}$ on complex
neighbourhoods of width $c_4\eta$ in the labels. Indeed the
analytic uniformization on a fixed bounded box and its small
complex thickening has compact image, and fixed powers of the
pole sections clear each algebraic function. These neighbourhoods
still have $\|h\|\ge4\eta$ after taking $c_4$ small. Approximate
the vector and additive exponentials by their Taylor polynomials
of degree $M$. Their arguments have size $O(m\eta^{-c'})$ for a
fixed $c'$. The integral toric powers require no approximation.
Taking $M=\lceil mR^{C_5}\rceil$ with $C_5$ sufficiently large
makes
\[
        m\eta^{-c}+m\eta^{-c'}+mR^T+J\log(m/\eta)=o(M)
\]
for the prescribed exponent $T$. By \eqref{eq:avest-approx-section}
and Taylor's estimate the error in the product is then
$\le 2^{-M/2}$ for large $m$. Expand and round the coefficients
to Gaussian dyadics with $\lceil M(\log(2m))^2\rceil$ fractional
bits. The degrees are $O(M)$ and the number of generators is
fixed, so the rounding costs at most
$2^{-M(\log(2m))^2+O(M\log(2/\eta))}$ in absolute error.
The coefficient log sizes are $O(M\log(2m))$ before rounding.
Cauchy's estimate for the jets costs $O(J\log(2/\eta)+\log J)$
bits. Invariant derivations on this fixed affine chart are
polynomial on the generators, giving the same algebraic jet
bounds as in Lemma~\ref{lem:complex-moves}.

At other complex embeddings one only needs a bound on the
functions on retained tubes. Polynomial degree and coefficient
bounds $P_{\rm sc}R^{O(1)}$ give log sup norms $P_{\rm sc}R^{O(1)}$ by the same
fixed-pole estimates. This also applies to the functions on
the central affine chart after the deformation truncation, if
the indicated coefficient bounds hold. Lemma~\ref{lem:complex-localization}
now applies with its arbitrary increment matrix $M$ in place of
the original comparison. Here that matrix is independent of
the integer $M$ used above as the bundle power.
\end{proof}

\paragraph{Separating discarded rows from complex polar tubes.}
We will use the following convention on both grids. For a raw analytic
multiplier at a complex embedding let $D_{\rm safe}$ be the matrix
of its analytic jets on \emph{all} grid rows outside the chosen
complex tubes, extended by zero inside the tubes. This definition
includes the jets on any rows outside the tubes that were discarded
in the partition or at a finite place. Let $D$ be the array after
possible row deletions and let $A'=D\mathcal C$ be its correction.
On the common good rows the restriction to the output rows of
$A'-D_{\rm safe}$ is the corresponding restriction of
$D(\mathcal C-I)$. Thus its normalized rank is at most the rank
fraction of $\mathcal C-I$ plus the fractions of all discarded
rows and tubes. The log norm bound follows by subtracting the two
bounded operators $A'$ and $D_{\rm safe}$. It uses no bound for
$D$ near a pole. Only the complex tubes and the boundary of the
real cube are enlarged in the proof of localization of
$D_{\rm safe}$. The extra discarded rows could be dense in the
cube after relabeling. They enter the rank estimate alone.

For the original grid start with the algebraic approximant $f_r$ in
Lemma~\ref{lem:avest-complex}. Take all its jets in the algebraic
frame, setting the rows on a pole to zero. The invariant derivations
send the fixed generators to polynomials in the generators, so their
iterates through order $J$ cost $O(J)$ in additional degree and
$O(J\log(2+J+\deg f_r))$ in additional log coefficient size,
including the common jet factorial $J!$. Lemma~\ref{lem:avest-common}
with $Q=m$ gives $L_r$. At the distinguished embedding
$D_{\rm safe}$ differs from the required character jet on the
retained rows by the prescribed small norm error. The remaining
rank is absorbed in the allowance of Proposition~\ref{prop:avest}.
At embeddings fixing $F$, conjugation of the original division
points induces the corresponding linear change of labels. The
analytic function for the retained rows is unchanged after that
relabeling. This proves part (1).

\subsection{Horizontal transport between the two fibres}
\label{sec:avest-gm}

Use a prime-to-$p$ full symplectic level at least three on the
moduli chart, transporting the level by the common special fibre.
The two lifts and levels are algebraic after a fixed extension.
Use the smoothness of the fine moduli scheme at that level.
Choose \'etale coordinates $u_i$ at the common special point.
Shrink $S$ about it as needed. Over the completion of $R_v$
choose $u_*$ algebraic of positive valuation dividing all
$u_i(s_1)-u_i(s_0)$ in the local ring. The path
\[
 u_i(s_0)+u\,a_i,\qquad a_i=(u_i(s_1)-u_i(s_0))/u_* ,
\]
lifts uniquely by \'etaleness to the formal chart at the special
point. At $u=u_*$ it gives $s_1$. A constant path also works
if the sections coincide. Work in an algebraic relative frame
of the Lie algebra. It can be chosen integral by local freeness.
Fixed changes of frame at either endpoint change the bounds by
fixed constants per degree.

In characteristic zero let $\mathcal D$ be the horizontal lift of
$\sum_i a_i\partial_{u_i}$ to $\mathscr A^\natural$. This is an
algebraic derivation compatible with the group law, and on its
Lie algebra it induces the Gauss--Manin connection. We use
T.~J.~Fonseca and N.~Matthes,
\href{https://arxiv.org/abs/2201.06402}{\emph{A note on the
Gauss--Manin connection for abelian schemes}}, Theorem~3.4,
Proposition~3.5 and Theorem~3.9. On a product take the horizontal
lift of the single base derivation. Let $L(u)$ be its Lie transport
from the central fibre, $L(0)=I$. In the Serre--Tate frame the
connection has one off-diagonal block $(\dd\log q_{ij})$ and is
otherwise zero by Katz's Main Theorem~4.3.1, used in
Section~\ref{sec:gm-transport}. Passing to the dual frame if
needed does not change the bounds. After extending the residue
field, $q_{ij}-1$ lies in $uR'_v[[u]]$ with $R'_v$ the completed
unramified extension of the integer ring. Each coefficient of
$\log q_{ij}$ of degree $n>0$ has norm at most $n$.
Both changes between integral frames have bounded power-series
coefficients. Thus $L(u)$ and $L(u)^{-1}$ are bounded on every
fixed closed disk of radius $\rho<1$. In an algebraic frame the differential equation recursively
determines the Taylor coefficients over the field of definition. The inverse transport at the
terminal fibre is the matrix $B_p=L(u_*)^{-1}$. This identification
with crystalline transport follows by pulling the convergent
isocrystal Taylor comparison of Section~\ref{sec:cdk} back along
this path. In particular it also applies to ramified endpoints.

The $N$-torsion of the universal extension maps isomorphically
onto that of the abelian scheme since $[N]$ is invertible on the
vector kernel. Let $T(u)$ be the unique deformation of a central
torsion point $T(0)$ after unramified extension. If its special
point lies in $\mathscr U$, the integral affine coordinates of
$T(u)$ lie in $R'_v[[u]]$, as each chart denominator is a unit
at the special point. This section is horizontal. Indeed, by
compatibility with the group law its vertical derivative relative
to the connection is killed by $[N]$, which is invertible on Lie
algebras. The same applies to the tuple of all $1+2g$ torsion
arguments.

For a polynomial expression $F_1$ in the terminal generators
$f_i,b$ on these factors, lift the expression to $\widetilde F_1$
in the relative generators, keeping scalar coefficients fixed.
We use the operator
\[
 \mathcal T_{H_1}F_1=\sum_{n=0}^{H_1}\frac{u_*^n}{n!}
                (\mathcal D^n\widetilde F_1)|_{s_0}.
\]
The choice of expression need not respect relations away from
$s_1$. The untruncated value at $u_*$ does respect them.
For an invariant increment $w$, write $\mathcal J_{T,J}$ for the
jet along addition of the formal exponential of $w$ through total
degree $<J$. In the following identity $L(u)$ acts on all columns.
\begin{equation}\label{eq:avest-transport}
 \sum_{n\ge0}\frac{u^n}{n!}\mathcal J_{T(0),J}
        \big((\mathcal D^n\widetilde F_1)|_{s_0}\big)(w)
     =\mathcal J_{T(u),J}\widetilde F_1(L(u)w).
\end{equation}
Indeed parallel transport is a homomorphism on formal
neighbourhoods with the stated Lie map. Equivalently first expand
the identity on a complex disk, using the descent of the linear
connection through the exponential in the cited comparison, then
use algebraicity of the coefficients.

Let $D_1$ bound the total expression degree of $F_1$, and $M_1$
its maximum coefficient norm at the receiving place. The Gauss norm
of the right side on a disk $|u_*|_p<\rho<1$ is at most
$M_1 p^{O_\rho(D_1+J+1)}$. Each fixed invariant derivation has a
polynomial presentation with bounded coefficients and adds bounded
degree. The divided factorials cost at most $p^{J/(p-1)}$, and
$L(u)$ is bounded on that disk. This proves the analogue of
\eqref{eq:gm-error}. After substituting $w=B_p\xi$ the coefficient
error in the jets is at most
\begin{equation}\label{eq:avest-tail}
             M_1 p^{O_\rho(D_1+J+1)}
                       (|u_*|_p/\rho)^{H_1+1}.
\end{equation}
The estimate is uniform in the retained torsion arguments and their
unramified fields of definition. The same proof permits further
formal parameters in the coefficients, taking the coefficient
norm in those variables as well.

\subsection{The horizontal section and the division labels at \texorpdfstring{$p$}{p}}
\label{sec:avest-section}

Let $X$ denote a variable point of $A^\natural$ above $x_A$.
In the first chart $\mathscr U_0$ write
\[
 \mathcal S(X;q)=Y\bigl(s(X,q)\bigr),\qquad
                        \mathcal S(X;0)=1
\]
for the scalar coordinate of \eqref{eq:av-section}. Here $q$ is a
$g$-tuple in $\Lie A^\vee$. The two uses of $s$, for the number
of classes and for the horizontal section with arguments, are
distinguished by the arguments.

\begin{lemma}[Uniform disk and coefficient bounds]\label{lem:avest-section}
The section in \eqref{eq:av-section} is defined on one small
$q$-disk for every integral $X$, including all prime-to-$p$
torsion points. This radius can be fixed before choosing the
depth of the $Q_a$. The coefficients of $\mathcal S^{\pm1}$
in total degree $n$ are polynomials of degree $O(n+1)$ in fixed
generators of the chart over $\mathscr U_0$. They admit a common
denominator dividing $c^{n+1}n!$ and have log coefficient sums
$O((n+1)\log(n+2))$ at every complex embedding, for a fixed
integer $c>0$.
\end{lemma}

\begin{proof}
Hold $X$ fixed and use the $g$ invariant vector fields in the
second variable with Lie coordinates
$(\dd\pi,\theta_X)^{-1}(e_j,0)$ in the extension $G_{x_A}^\vee$.
These are algebraic over the chart in $X$. Indeed the universal
rigidification provides $\theta_X$ there and its restriction to
the torus kernel is $\dd\log$, so the inverse in the formula
exists on the whole chart. The fields commute. Their divided
powers applied to $Y$ and $Y^{-1}$ and evaluated at the
rigidification are the desired Taylor coefficients. All
differentiations take place on an affine open whose generators
include the inverse of $g(x_A,\cdot)$ and the two torus
coordinates $Y^{\pm1}$. At the rigidification these last three
functions take value one. Evaluation is a fixed polynomial
substitution.

Present the finitely many derivatives of the generators as
polynomials in them. Each iteration adds bounded degree,
multiplies the coefficient sum by at most a constant times the
current degree plus one at infinity, and adds at most a fixed
denominator. A multi-factorial in total degree $n$ divides $n!$.
These bounds give the stated estimates, including after
restriction to the rigidification. The same bounds apply to the
affine coordinates of the second base point obtained by this
exponential, or by ordinary invariant translation.

For the uniform disk, use additionally finitely many such
trivializations around the first-variable special fibre times
zero in the second variable. Their first-variable domains
cover the special fibre. On integral points the algebra
generators have norm at most one, with a fixed factor allowed for
a fixed frame. If the derivatives have coefficient norms bounded
by $p^{C_0}$ in integral generators, choose a radius $p^{-a_0}$
with $a_0>C_0+1/(p-1)$ and shrink it by a fixed factor to allow
the finitely many changes of coordinates. On this disk all
coordinates converge uniformly, since the divided factorials
cost $p^{n/(p-1)}$. The points reduce to their rigidified values,
so denominators that were units remain units. The series agree on
overlaps by their formal construction. The two addition laws in
Section~\ref{sec:av-geometry} hold on this common disk. Indeed the
formal identities at zero specialize there using charts at any
two integral arguments and their sum. In particular
$X\mapsto s(X,q)$ gives a torsion splitting even at a sum reducing
to the origin. This proof uses the universal chart before the
later inversions of $G_a$ and $\Delta$. Those inversions restrict
the retained set and may affect the radius for translations on
the first factor. They impose no further restriction on the
already chosen $q_a$.
\end{proof}

Take all $q_a$ strictly inside this disk, with a fixed positive
margin in valuation. For a fixed place $v\mid v_0$ identify
$T\in A_0^\natural[N]$ with its terminal specialization $T(u_*)$
by lifting the same special point. Use the same convention for
$T_{\rm fr}$. At fixed $x=j_0/N$ put
\begin{equation}\label{eq:avest-true}
 \begin{aligned}
 W&=T(u_*)+\exp_{A^\natural}(n_0 x l),&
 W_*&=T_{\rm fr}(u_*),\\
 y_a&=\rho_a\exp_p(n_0xg_a)\mathcal S(W;q_a)
                           &&(1\le a\le s).
 \end{aligned}
\end{equation}
The scalar formula is used on the retained chart. The torsion
section itself is defined everywhere on the integral torsion.
Indeed, by \eqref{eq:av-horizontal} the invariant coordinate
in an extension with the chosen rigidification is
$\dd\gamma_a-\psi(\dd l,l'_a)$. Thus $g_a$ is the logarithm of
the torus quotient by $s$ on a small subgroup. Take $n_0$
sufficiently divisible to land there, and to put each translation
and exponential in \eqref{eq:avest-true} inside a fixed smaller
disk of convergence. This is possible since the affine vector
part is contracted by powers of $p$ and the compact component of
the marking enters every sufficiently small subgroup after taking
a suitable multiple. The section is additive in the first variable,
so \eqref{eq:avest-true} is obtained by translating the torsion
lift by the chosen division point.

This gives all the lifts because the kernel on division
points in the torus is $\mu_N^s$, the vector kernel has no
$N$-torsion, and specialization on prime-to-$p$ torsion is an
isomorphism. The section on torsion and the specialization maps
are group homomorphisms. Changing the chosen lift over $j_0=1$
adds $j_0$ times a fixed torsion vector over each label $j_0$.
Consequently the relabeling is linear modulo $N$, with the carry
in $j_0$ absorbed by the marking $[n_0]\calR$. All central
torsion labels and roots of unity are defined over $K_N$, though
the permutation identifying them with original rows depends on $v$.

\subsection{Polynomial samples in the original bases}
\label{sec:avest-samples}

We construct the sample for each approximant $f_r$ used in part (1).
We describe the uncorrected jets first. On the original grid
omit rows where the abelian projection of any factor reduces
into $\mathscr D$. These are exactly the rows with the corresponding
omission on the central grid because all translations at the
receiving place reduce to zero. Their fraction is $O(N^{-2})$.
On the other rows all chart coordinates are defined and bounded
at the receiving place. In particular the multiplicative
coordinates are units in the integral trivialization there.

\paragraph{Two truncations before the final jet.}
In the expression for $f_r$ use an independent additive argument
$x'$, first-variable arguments $V,V_*$ and independent invertible
scalars $Z_a$. Substitute
\[
 \begin{aligned}
 W&=V+\exp_{A^\natural}(x' u_1'),\qquad W_*=V_*,\\
 y_a&=Z_a\exp(x' u'_{2,a})\mathcal S(W;q'_a).
 \end{aligned}
\]
Here $(u'_1,u'_{2,a},q'_a)$ are independent small variables.
Evaluate the base and vector generators in the expression at
$W,W_*$ and use the reciprocal expressions for the inverse
torus coordinates. Truncate all the small variables together
through total degree $A_1=\lceil C_1P_{\rm sc}\rceil$. After
truncation put
\[
          u'_1=n_0l,\qquad u'_{2,a}=n_0g_a,\qquad
          q'_a=\dd\pi(\alpha_a l),
\]
with the polarization in $\dd\pi$ understood. Call the resulting
polynomial expression $\Phi_{A_1}$. Only the abelian and vector
generators of $V,V_*$ now need transport. Lift the whole expression
to the relative chart, keeping the coefficients fixed, and put
\[
 \Psi=\mathcal T_{H_1}\Phi_{A_1}
      =\sum_{n=0}^{H_1}\frac{u_*^n}{n!}
             (\mathcal D^n\widetilde\Phi_{A_1})|_{s_0},
                 \qquad H_1=\lceil C_2P_{\rm sc}\rceil .
\]
In \eqref{eq:avest-transport} this is one total truncation of a
product. Separate truncations of the generators followed by
multiplication could incur a degree of order $A_1H_1$.
The constants $C_1,C_2$ will be chosen in that order.

For $\xi=(\xi_0,v',Z',S')$ in the original algebraic frame make
the final substitution in $\Psi$
\begin{equation}\label{eq:avest-jet}
\begin{aligned}
 x'&=x+\xi_0,\\
 V&=T+\exp_{A_0^\natural}\big(B(v'-n_0l\xi_0)\big),\\
 V_*&=T_{\rm fr}+\exp_{A_0^\natural}(BS'),\\
 Z_a&=\rho_a\exp\big(Z'_a+\psi(v',\alpha_a l)-n_0g_a\xi_0\big).
\end{aligned}
\end{equation}
On the extra columns the exponential is taken separately in each
factor. Use terms of total degree $<J$ in $\xi$, retaining
every occurrence of the parameters in this last jet. In particular
we never truncate a substituted tangent change to the order $A_1$.
Let $D_v(\Gamma)$ be multiplication by these polynomial jets on
the retained rows and zero on the omitted rows, in the original
ordering.

\paragraph{Accuracy at the true tuple.}
Let $D_{v,*}$ be the original exact algebraic jet multiplier on
the same retained rows and zero elsewhere. The horizontal
transport in \eqref{eq:avest-transport} takes
$B_p(v'-n_0l\xi_0)$ to $v'-n_0l\xi_0$. Adding the first
translation in the untruncated function gives $v'+n_0xl$.
The toric argument becomes
$Z'_a+\psi(v',\alpha_a l)+n_0xg_a$.
These are exactly the original jet increments by
\eqref{eq:av-horizontal}. No self-adjointness cancellation was
used for $\psi(v',\alpha_a l)$.

Write $D_f=mR^{O(1)}$ for a bound on degree, log coefficient
size and local log coefficient norm of $f_r$. Before substitution
the series of each generator is bounded on a fixed closed polydisk
in the small variables strictly containing the true values. The
second-variable bound is that of Lemma~\ref{lem:avest-section}.
First-variable translations preserve the integral chart on a
fixed disk by the same derivative argument, including the
inverses of $G_a$ and $\Delta$. The horizontal section at the
translated point remains bounded on the second-variable disk
because that point remains integral. This first disk is fixed
before taking $n_0$ sufficiently divisible. We can take $|x'|_p\le1$
and a fixed small radius for all jet variables after the true
tangent substitution. The first truncation thus costs at most
\[
                      2^{-c_1 A_1+O(D_f+J+1)}
\]
per jet coefficient, with $c_1>0$ fixed. Indeed the product of
the generator bounds and the coefficient bound costs $O(D_f+1)$
bits, and extraction on the small jet disk costs $O(J)$ bits.
Choose $C_1$ so this is $\le2^{-50P_{\rm sc}}$, possible since
$D_f+J=o(P_{\rm sc})$.

The expression $\Phi_{A_1}$ has degree $O(A_1+D_f)$ in the
remaining chart generators and log coefficient norm at the
receiving place $O(A_1+D_f+1)$. To see this, differentiating a
coefficient of order $n$ of $\mathcal S$ another $r'$ times in
the first argument gives degree $O(n+r'+1)$. The factorial
denominators divide $(n+r')!$, since $n!r'!$ divides that
factorial. The product rule with total truncation therefore
costs only $O(A_1+D_f+1)$ in degree, and the same in bits at
$p$ by $\ord_p(n!)\le n/(p-1)$. The finitely many fixed
coefficient substitutions cost at most the same amount.
Use \eqref{eq:avest-tail} with these bounds and absorb the
additional jet substitutions in $p^{O(A_1+D_f+J+1)}$.
Choosing $C_2$ large after $C_1$ gives a further error of
at most $2^{-50P_{\rm sc}}$. In particular
\begin{equation}\label{eq:avest-raw}
             \|D_v(\Gamma_p)-D_{v,*}\|_v\le2^{-40P_{\rm sc}} .
\end{equation}
These estimates apply also to multiplication matrices in the
truncated monomial basis, whose entries are zero or jet coefficients.

\paragraph{Polynomial degrees and global size before evaluation.}
The same total-order calculation gives common denominators for
all coefficients in $\Phi_{A_1}$ dividing
$c^{O(A_1+D_f+1)}A_1!$ times the common denominator of $f_r$,
increasing the fixed $c$ if necessary. The multinomial formula
controls the products of the divided factorials. The sum of log
coefficient bounds over the factors of any product is at most
$O((A_1+D_f+1)\log(2+A_1+D_f))$, also covering the number
of terms, by counting ordered decompositions of each degree.
These assertions apply before any specialization of the parameters
and to the absolute values at every complex embedding.

For the horizontal calculation use a fixed affine presentation
including the generators of the base chart. The derivation
$\mathcal D$ is regular on the characteristic-zero chart.
Writing its values on generators once, each iteration adds
bounded degree, uses a fixed denominator and multiplies the
coefficient sum by at most a fixed constant times the current
degree plus one. Evaluation at the central base point costs at
most a fixed factor per degree and $H_1!$ clears all additional
Taylor factorials. For the final jet use the same argument for
invariant derivations and a common factorial $J!$. The increments
in \eqref{eq:avest-jet} add at most $2J$ to the parameter degree.
Substituting $x=j_0/N$ costs a common power of $N$ with exponent
$O(A_1+D_f+J+1)$, and the $\rho_a$ are roots of unity.
Consequently, putting $L_0=A_1+H_1+D_f+J+1$, the degrees are
$O(L_0)$ and the log coefficient sums and log clearing denominators
are $O(L_0\log(2+L_0+N))=P_{\rm sc}R^{O(1)}$.
In particular this is a joint bound for all the expressions
before evaluating the central torsion points. Divisors in these
expressions are confined to the fixed complement of $\mathscr U$.
The number of small parameters remains fixed.

\paragraph{Correction with one constant lift.}
Apply Lemma~\ref{lem:avest-common} with $Q=P_{\rm sc}$ to the
coefficient matrices of $D_v(\Gamma)$, on the central grid.
Undo the finite permutation back to the original row ordering.
Write $\mathcal C_v$ for the common right correction, so
$D_v(\Gamma)\mathcal C_v$ has the stated size bounds. At the
receiving place define
\[
 E_v=(L_r-D_{v,*})+
               D_v(\Gamma_p)(I-\mathcal C_v).
\]
The first term has small rank by the correction on the original grid
and the deletion of $O(N^{-2})$ of the rows. Both terms together
have normalized rank $O(R^{-A_*})$. For the local size,
$D_{v,*}$ has log norm $mR^{O(1)}$ on the retained chart, and
\eqref{eq:avest-raw} bounds $D_v(\Gamma_p)$. The evaluated corrected
array has log norm $P_{\rm sc}R^{O(1)}$ by its local coefficient
bound and its degree, since the parameters at $\Gamma_p$ are
fixed. Subtraction bounds the second term by the same log size.

Lift $E_v$ once to a constant matrix $\widehat E_v$ over $K_N$
by Lemma~\ref{lem:crt-lift} with precision $2^{-40P_{\rm sc}}$.
It has at most the same rank and size $P_{\rm sc}R^{O(1)}$.
Set
\[
              L_{r,v}(\Gamma)=
                       D_v(\Gamma)\mathcal C_v+\widehat E_v .
\]
The identity
\[
 L_r-L_{r,v}(\Gamma_p)
         =D_{v,*}-D_v(\Gamma_p)+E_v-\widehat E_v
\]
proves the required accuracy. In particular the truncation error
is never multiplied by a possibly large right correction.
The common denominator in the lifting argument can use the same
power of $p$ for all the matrices with these bounds. All preceding
bounds for arrays can likewise be taken jointly because the rows
before correction use the same chart polynomials and the same central
grids up to permutations and deletions. The proximity certificates
and the common bounds in the proof of
Lemma~\ref{lem:crt-block} are independent of those permutations.

\paragraph{Complex analysis of a sample.}
Fix a complex embedding $\sigma$. Apply it to the central torsion
labels and use a common period basis on all the copies of $A_0$.
Use $\exp(\tau\theta_a)$ for the labels $\sigma\rho_a$.
These changes are linear modulo $N$. Undoing the earlier row
permutation is part of this change of labels.
For a sample $j$ the complex function on the central grid is
$\sigma(\Psi)$, evaluated at $x$, at abelian logarithm coordinates
$\Omega_\sigma\theta_i$ modulo periods on the $1+2g$ factors,
and at the indicated toric characters, with parameters $j$.
The last substitution \eqref{eq:avest-jet} is exactly its jet
with increment \eqref{eq:avest-inc}, by \eqref{eq:av-K}.
The toric component uses $1/\tau$, the abelian components use
$\Omega_\sigma^{-1}$ and the additive coordinate is unchanged.
The sample matrix $B_j$ and its inverse have polynomial size
since $B_j$ is integral with nonzero determinant and entries
$m^{O(1)}$. The triangular formulas give the same norm bounds
for $M_{\sigma,j}$ and $M_{\sigma,j}^{-1}$.

Use the complete $D_{\rm safe}$ built from this complex function
outside the complex tubes, even on rows omitted at $v$.
Lemma~\ref{lem:avest-complex} supplies its log norm bound
$P_{\rm sc}R^{O(1)}$ and frequency localization. The right
correction, deleted rows, and constant lift together cost only
$O(R^{-A_*})$ in normalized rank by the preceding comparison
with $D_{\rm safe}$. The log norm bound of their combined
difference follows from that of $D_{\rm safe}$ and the joint
size of the actual sample. Namely evaluation at $m^{O(1)}$-sized
integers costs $O(L_0\log m)$ bits in addition to the coefficient
bounds. This completes part (2) and the proof of
Proposition~\ref{prop:avest}.

\paragraph{Interpolation nodes.}
For an integer $D_1$ bounding the degrees in each coordinate
\emph{after} forming the tensor power, use $0,\ldots,D_1$ for
every parameter except the diagonal entries of $B$. For each of
those take
\[
                 2g(D_1+1),\ldots,2g(D_1+1)+D_1 .
\]
All resulting $2g$ by $2g$ matrices are strictly diagonally
dominant and invertible. No further constraint on the sample matrices is used.
Tensor products and products of length
$O_k(U^{101})$ preserve a degree bound
$D_1=P_{\rm sc}R^{O(1)}=m^{1+o(1)}$, including the differential
operators formed from any fixed polynomial tensor in the parameters.
Hence the number of nodes is $m^{O(1)}$. Interpolation at
$\Gamma_p$ is exact over the completion. In particular there
is no integrality condition on the true matrix $B_p$.

\subsection{Conclusion for the original abelian variety}
\begin{proof}[Proof of Theorem~\ref{thm:av}]
Fix an independent list $P_1,\ldots,P_h$ on the original $A/K$
and a $K$-polarization $\lambda$. Section~\ref{sec:avsimple}
constructs $C'$, the dense point $P$, and the classes $\beta_a$.
With the adjusted algebraic lifts its determinant identity is
\[
       \det\big(h_{A,K}(P_i,\lambda P_j)\big)
                       = m_1^{-2h}\mathcal D(T_1,\ldots,T_s).
\]
Here $\mathcal D$ is a nonzero rational polynomial by the real
specialization in Proposition~\ref{prop:avsimple}. The conclusion
at the actual $p$-adic values requires the remaining argument.

By Section~\ref{sec:cdk-mt}, the connected equality for $A$
implies that for $C'$. Fix the frame equations by
Proposition~\ref{prop:cdk-transport} and choose $k$ by
\eqref{eq:av-strict} before choosing any levels. Part~(1) of
Proposition~\ref{prop:avest}, now proved, supplies the complex
conjugation criterion on this grid by the proof of
Lemma~\ref{lem:conj}. Hence Proposition~\ref{prop:av-basis} applies.
Part~(2) supplies the finite-place family at these same levels.
Thus Proposition~\ref{prop:av-assemble} applies with no remaining
analytic hypothesis. It gives $\mathcal D(T_1,\ldots,T_s)\ne0$.
The full-rank assertion follows by the polarization isogeny
as in Section~\ref{sec:intro}.
\end{proof}

\clearpage\appendix\pgrp{Appendices}
\section{The tensor cost bound and the second amplification}
\label{sec:planarcheck}

We prove Lemma~\ref{lem:tp-finite}. The first step follows
\cite[Section 5]{LGK}, using the predicate $\operatorname{TP}$
of \cite{Robust} in place of spectral functionals. The second step
explains why the qualitative statement of Theorem~\ref{inp:planar}
is sufficient. The gap between absolute and relative errors matters
in this argument.

\paragraph{Elementary rules for the cost.}
Write $\mathcal P(T)$ for the infimum of the nonnegative $a$ such
that $\operatorname{TP}(T,a)$ holds. For every array this set is
nonempty. For example, to construct an array with $d$ entries,
share a single index enumerating all entries between the output
sites by copying it along a tree of length $L$. Each site reads
its own index and one site inserts the corresponding scalar.
This gives a supply of cost $L\log d$, including for the zero
array. The infimum itself is allowed, by the $\varepsilon$ in
the definition. Sitewise linear maps cannot increase cost.
Products have cost at most the sum. Moreover
$\mathcal P(T^{\otimes r})=r\mathcal P(T)$. For the nontrivial
inequality, partition a large power into $r$-blocks and supply
the bounded remainder exactly. Regrouping the indices at each
site is a permitted permutation.

If the output sites are joined by a tree of length $L>0$, then
\begin{equation}\label{eq:tp-sum}
 \mathcal P\left(\sum_{j=1}^s T_j\right)
      \le L\log\left(\sum_{j=1}^s 2^{\mathcal P(T_j)/L}\right)
      \le\max_j\mathcal P(T_j)+L\log s .
\end{equation}
To see this, fix the finite sum first. In the $r$-th power group
words by their multiplicities $(r_j)$. For a given tuple take a
single ordering, with supplies for the powers of each $T_j$.
For a prescribed small $\varepsilon$ the product involves at
most $2^{\varepsilon r}$ summands of cost
$\le\sum_j r_j\mathcal P(T_j)+\varepsilon r+O_\varepsilon(1)$.
For the finitely many small exponents before each asymptotic
bound applies use an exact supply. For each summand, add a shared
index of size $\binom{r}{(r_j)}$ along the tree to select the
shuffle of its output slots. Each output site performs its own
permutation conditional on this index. Summing out the index
realizes the whole type. No shared label has to reach auxiliary
sites of the original supplies. Now use
\[
 \binom{r}{(r_j)}\,2^{\sum_j r_j\mathcal P(T_j)/L}
           \le \left(\sum_j 2^{\mathcal P(T_j)/L}\right)^r .
\]
The number of tuples grows polynomially in $r$ for this fixed
sum. This proves \eqref{eq:tp-sum} by decreasing the initial
$\varepsilon$. These rules also justify all later uses of zero
terms, reindexings and scalar multiples.

\paragraph{Placement and repeated blocks.}
Use $\gamma=(\sqrt{1+4U^{-40}}-1)/2$. We give the argument with
the notation local to this section.

Place the endpoints at $(0,0)$ and $(1,0)$. For $\eta=U^{-20}$
put $x_n=(1/2,\eta)$ and put $x_j$ on the segment from the
first endpoint to $x_n$ at abscissa
$1/2-(n-j)U^{-3}/n$ for $1\le j\le n$. Let $x_j'$ denote its
projection to the horizontal axis. The total length via the
stations is $1+2\gamma=\sqrt{1+4\eta^2}$. The copy tensor shares
each bit between both endpoints and its station and shares its
data index between the endpoints. Thus
\[
 w_{\rm id}=(1+\gamma)n+\log d_0+O(\gamma U^{-2}).
\]
Indeed moving the third point from $x_n$ back by a distance
$O(U^{-3})$ shortens the broken path by at most this distance
times $1-\cos(2\arctan(2\eta))=O(\gamma)$. Consequently $Y=T_{\rm id}^{\otimes t}$ has nominal cost
$w=t w_{\rm id}$ in the terminology of Theorem~\ref{inp:planar}.
In particular we have used no equality between this nominal cost
and an optimal wire cost.

\paragraph{A special form of the main action.}
First suppose the main matrix at each step is
$I_c\otimes L_{j,z}$ on a space of dimension $cd$, with
$\log(cd)\le n+\log d_0+U^{-100}$, $n-2\log d\ge1$ and each
correction of rank $\le cd U^{-500}$. Here $d$ denotes a local
dimension only. At step $j$ transport the $c$-index on
$x_{j-1}'x_j'$ of length $a_j$ and the $d$-index on
$x_{j-1}x_j$ of length $l_j$, emitting the bit by a linear map
at $x_j$. The endpoints are included by using the final identity
step and arbitrary endpoint maps. The main contribution is bounded
by $b_j=a_j\log c+l_j\log d$ by the rules above.

Stack both symbol corrections. If their joint rank is zero,
use the main bound alone. Otherwise let $r_j>0$ be their rank,
so $r_j\le2cd U^{-500}$. A rank factorization uses a shared
index of size $r_j$ along $x_{j-1}x_j$. Two extra copies of the $c$-index
with total distance $\le2\eta$ move its incoming and outgoing
coordinates to the projected positions. Thus the cost of
the correction is at most
\[
        l_j\log(2cd U^{-500})+2\eta\log c
                    \le b_j-350l_j\log U ,
\]
since $l_j\ge U^{-4}$, $l_j-a_j\le 2\eta$ and $\log c\le U$.
Use the sum bound before contraction, on the four points of this one step. A connecting tree has length $\le l_j+2\eta\le2l_j$, by adding the two projection segments to the upper step. Hence adding the correction costs at most
$l_j U^{-100}$ above $b_j$. Contractions at equal points are
tensor restrictions, so the cost of the chain is at most
$\log(cd)+2\gamma\log d+O(U^{-100})\le w_{\rm id}-\gamma/2$.

\paragraph{General repeated blocks.}
With $A_0,I_0,H_0$ as in Section~\ref{sec:transfer}, put
\[
 s=\max(1,\lfloor\sqrt{A_0}/U^{300}\rfloor),\quad
 b_0=\lceil A_0/s\rceil,\quad J=b_0+n(s-1).
\]
Index the $A_0$ active values by distinct pairs $(a,b)$ with
$0\le a<s$, $0\le b<b_0$. At time $j$ encode a pair by
$(a,y=b+ja)$. Extend by zero to the whole range $0\le y<J$,
preserving correction ranks. Then $c=s I_0$, $d=J H_0$ obey the
two dimension bounds of the preceding paragraph. In fact $sJ/A_0$
is one if $s=1$ and otherwise at most $1+O(U^{-599})$.
Also $J=O(U^{300}\sqrt{A_0})$ and
$n-\log A_0-2\log H_0$ grows faster than $\log U$.

Keep the padded corrections and endpoints fixed. For a transition
$y\mapsto y'$ at step $j$ use the main auxiliary matrix for
$(y'-y,y-(j-1)(y'-y))$ if this is an assigned pair, otherwise
zero. Keep $a$ and the inactive index fixed and multiply the
matrix by $X^{(y'-y-a)^2}$. At $X=0$ this is the original chain.
For $X\ne0$ use the identity
\[
 (y'-y-a)^2=(y'-y)^2+
              \bigl(-2ay'+ja^2\bigr)-\bigl(-2ay+(j-1)a^2\bigr).
\]
Diagonal changes of coordinates at consecutive times, including
the corresponding changes in the two endpoint maps, remove
the last two terms. The main matrix now has the special form
above and the corrections still have the same ranks. The chain
bound follows for every $X\ne0$. If its polynomial degree before
these coordinate changes is $D'$, interpolate the $r$-th tensor
power at zero from $1+rD'$ nonzero values. After division by $r$
the sum bound costs only $O(\log(1+rD')/r)$, which tends to
zero for fixed dimensions. This proves the same bound at zero.
All estimates survive arbitrary changes of the shared auxiliary
entries and rank factors.

\paragraph{The second amplification.}
Suppose that the decomposition in Lemma~\ref{lem:tp-finite}
exists for arbitrarily large $m$. At the placement just described,
$Y=T_{\rm id}^{\otimes t}$ is a product of pairs and triples
of nominal cost $w=t w_{\rm id}$. All sites lie on a path of
length less than two. The first part of the proof and
\eqref{eq:tp-sum} give
\begin{equation}\label{eq:tp-Z}
 \mathcal P(Z)\le w-\tfrac12 t\gamma+O(U)
                      \le w-3G,\qquad
                 G=t\gamma/10\asymp U^{60}.
\end{equation}
Every array of this format has cost at most
$B_0=2t(3n+2\log d_0)=O(U^{101})$, by the entry-index construction
above. In particular this bound applies to $A$ and $E$.
Also $\|Y-E\|_1\le 2^{O(U^{101})}$.

Fix a sufficiently large $m$ now, and put $\rho=U^{-200}$.
For arbitrary positive $r$ expand
\[
        Y^{\otimes r}=(E+(Y-E))^{\otimes r}.
\]
Discard the terms with at least $\rho r$ copies of $E$.
Their \emph{total} absolute $\ell^1$ norm is at most
\[
        2^r\,2^{O(rU^{101})-\rho r U^{350}}\le2^{-r}.
\]
Only after this estimate expand $Y-E=Z+A$ in the remaining
terms. Thus no error estimate is multiplied by the possibly
large separate norms of $A$ and $Z$.

Collect the terms with at least $\rho r$ copies of $A$ into
$A_r$, and all the other retained terms into $Z_r$. Every entry
of $E=Y-Z-A$ is in $2^{-m}\Z$. Hence
\[
 A_r\in2^{vr}\Z,\qquad Z_r\in2^{-ur}\Z\quad\text{entrywise},
 \qquad v=\lfloor q\rho-m\rfloor,\quad u=m.
\]
Indeed the first collection has at least $q\rho r$ bits of
divisibility before paying at most $mr$ denominator bits.
The integer $v$ is positive for sufficiently large $m$.
By the general array bound $\mathcal P(A_r)\le B_0r$.
In each term of the second collection fewer than $2\rho r$ slots
are occupied by $A$ or $E$, so \eqref{eq:tp-Z} and the sum bound
on at most $3^r$ terms give
\[
 \mathcal P(Z_r)\le r(w-3G+2\rho B_0+2\log 3)
                           \le (w-G)r .
\]
Here $w\ge3G$ for large $m$. Finally
\[
             mB_0<\lfloor q\rho-m\rfloor\,G
\]
since $q/m\ge D^{a_{\rm sc}/2}$ grows faster than every fixed
power of $U$. Theorem~\ref{inp:planar} applies with $g=G$, $h=B_0$
and the indicated $u,v$. It precludes these arrays for all
sufficiently large $r$ at this fixed $m$. This proves
Lemma~\ref{lem:tp-finite}.

\ifdim\dimexpr\pagegoal-\pagetotal\relax<33\baselineskip\newpage\fi
\pdfbookmark[2]{Direct proof from the two-error bound}{two-error-bound}
\begin{remark}[A direct proof from the two-error bound]\label{rem:printed}
There is also a proof of Lemma~\ref{lem:tp-finite} using
\cite[Theorem~1.1]{ATG} in place of Theorem~\ref{inp:planar}.
Let $S$ here denote the set of output sites in the placement above.
Write $\mathcal P_{\rm sp}$ for the supremum of the compatible
spectral functionals in that theorem and $\Delta(S)$ for half the
perimeter of the convex hull. Both $\Delta(S)$ and
$\operatorname{diam}(S)$ are bounded by the length of the path
through the stations and endpoints.

First, $\mathcal P_{\rm sp}(T)\le\mathcal P(T)$ for a nonzero
tensor on $S$. Indeed, suppose $\operatorname{TP}(T,a)$ holds.
For any one of the compatible functionals $H$, estimate each
summand supplying $T^{\otimes r}$ on the union of $S$ with its
own auxiliary sites. Monotonicity under restriction and the
wire formula bound its value by $(a+\varepsilon)r$.
Compatibility allows us to drop the trivial output factors at
the auxiliary sites. Now take the direct sum on $S$ alone
and map it to the sum. Additivity before taking logarithms gives
\[
     rH(T)\le (a+\varepsilon)r+\Delta(S)\varepsilon r .
\]
Let $\varepsilon$ tend to zero and take the supremum over $H$
and the infimum over $a$. In particular, the argument through
\eqref{eq:tp-Z} gives $\mathcal P_{\rm sp}(Z)\le w-3G$.
Here $Z\ne0$ since an entry of $Y$ equal to one cannot be
approximated to error less than one by a multiple of $2^q$.

For the reverse bound, apply \cite[Theorem~1.1]{ATG} to
$Y=Z+A+E$ with $m$ denominator bits and $q$ divisibility bits.
Put
\[
 \alpha=\log_2(1+3\|E\|_{\fs}/\|Y\|_{\fs}),
 \qquad \beta=\frac{m}{m+q}.
\]
Since $\|Y\|_{\fs}\ge1$, we have
\[
  \alpha\le \frac{3}{\ln 2}\|E\|_1
         \le \frac{3}{\ln 2}\,2^{-U^{350}},
  \qquad \beta\le D^{-a_{\rm sc}/2}.
\]
By \eqref{eq:ord-scales}, $(\alpha+\beta)U^{101}=o(1)$.
In particular $\alpha+\beta<1$ for all sufficiently large $m$.
The total number $D_Y$ of entries satisfies
$\log_2 D_Y=t(3n+2\log_2 d_0)=O(U^{101})$.
Since $\mathcal P_{\rm sp}(Y)=w$, the cited inequality gives
\[
 \begin{aligned}
 (1-\alpha-\beta)\bigl(w-\mathcal P_{\rm sp}(Z)\bigr)
 &\le (\alpha+\beta)\operatorname{diam}(S)\log_2 D_Y
                               +\Delta(S)\log_2 3\\
 &=O(1).
 \end{aligned}
\]
This contradicts $G\asymp U^{60}$. Compare
\cite[Lemmas~5.2 and~5.3]{LGK}. This derivation uses only the
first amplification.
\end{remark}

\clearpage
\section{A calculation on quartic twists}\label{sec:examples}
Here we use only the sigma formula in Section~\ref{sec:height}.
The argument gives an exact valuation for the indicated two-dimensional
restrictions. All congruences use the height $\mathcal H$ of
\eqref{eq:height-def}, before division by a cyclotomic logarithm.

\subsection{A first-order formula}\label{sec:check5}

The following check of the normalization uses no tensor input.
Suppose $p\ge5$ is ordinary and let $R\ne O$ reduce to the origin
at $p$ and to the identity component at all bad places. Write
\[
   x_E(R)=a/d^2,\qquad y_E(R)=b/d^3,\qquad
   d=d(R),\qquad s_{\min}=-x_E(R)/y_E(R)=-ad/b .
\]
Here $p\mid d$ and $p\nmid ab$. Then
\begin{equation}\label{eq:fermat}
 \frac{Q_c(R)}p\equiv
   \frac{(-a/b)^{p-1}-1}{p(p-1)}
      +\frac{a_1s_{\min}}{2p}\pmod p .
\end{equation}
Indeed $c$ is integral by the integral ordinary splitting, since
$\omega,\eta$ are an integral basis for $p\ge5$, as in
Section~\ref{sec:gm-transport}. The unit-root summand reduces
isomorphically to $H^1(\mathcal O)$ by ordinarity.
In the parameter $s=s_{\min}$,
$\omega=(1+a_1s+O(s^2))\,\dd s$ and
$-X\omega=\dd(1/s)+\mathcal O_p[[s]]\,\dd s$, where
$\mathcal O_p=\Z_p$. Thus
$\zeta(z(s))=1/s-a_1/2+\sum_{j\ge1}c_j s^j/j$
with $c_j\in\Z_p$. Integrating
$\zeta(z(s))\omega-\dd s/s$ gives
$\log_p(\sigma(z(s))/s)\equiv a_1s/2\bmod p^2$.
For degree $n\ge2$ the valuation of each term is at least
$n-v_p(n)-\lfloor\log(n-1)/\log p\rfloor\ge2$ and tends to infinity.
The log series is in $p\Z_p$ on this disk, so exponentiating
recovers $\sigma(z(s))/s$ by the formal identity.
Also $cz^2/2\in p^2\Z_p$. This proves \eqref{eq:fermat} by applying
the ordinary logarithm series to $(-a/b)^{p-1}$.

For an example take $E:y^2+y=x^3+x^2-2x$ and $p=5$. The
discriminant is $389$, so the only bad fibre is of type $I_1$.
We have $\#E(\F_5)=9$, hence $a_5=-3$.
The generators $P=(0,0)$ and $Q=(1,0)$ of this rank-two curve
are recorded in \href{https://www.wstein.org/Tables/cremona/INDEX.html}{Cremona's data, entry 389a1}.
Set $R=9P$, $S=9Q$. Rational addition gives the following residues.
\[
 \begin{array}{c|rrr|r|r}
       &a\bmod25&b\bmod25&d\bmod25&-a/b\bmod25&Q_c/p\bmod5\\ \hline
 R     &24&18&10&7&0\\
 S     &21& 6&15&9&3\\
 R+S   & 1&24& 5&1&0
 \end{array}
\]
For reproduction, on distinct nonopposite arguments use the secant
slope, and on doubling use $m=(3x^2+2x-2)/(2y+1)$. In both cases
$x'=m^2-1-x_1-x_2$, $y'=-1-y_1-m(x'-x_1)$.
Thus in the convention \eqref{eq:height-def},
\[
 5^{-1}\mathcal H(R,S)\equiv
 \begin{pmatrix}0&2\\2&1\end{pmatrix}\pmod5,\qquad
 5^{-2}\det\mathcal H(R,S)\equiv1\pmod5 ,
\]
where here $\mathcal H(R,S)$ denotes the full matrix in this ordered
pair. This illustrates why inspecting diagonal entries separately is
insufficient. The calculation checks one prime and curve only.

\subsection{Prescribed valuations on two-dimensional subspaces}
\label{sec:two-points}

We give an infinite family for which the same argument calculates
the exact valuation to arbitrary depth. This also gives special
instances of \href{https://arxiv.org/abs/2609.08431}{B.~S.~Banwait,
\emph{Second derivatives of $p$-adic $L$-functions and the
Shafarevich--Tate group of rank-two CM elliptic curves}},
Problem~15.1. No part of the interpolation argument will be used.

\begin{proposition}\label{prop:kfamily}
Let $k$ be a positive even integer, $p\equiv1\bmod 4$ a prime
dividing $k$, and $a=\ord_p k$. Consider the curve and points
\[
 \begin{gathered}
 E_k:y^2=x^3+A x,\qquad A=k^4/4-1,\\
 P=\left(k^{-2},(1-k^4/2)k^{-3}\right),\qquad
 Q=(1,k^2/2).
 \end{gathered}
\]
Write $H_{P,Q}$ for the matrix of the unnormalized pairing
$\mathcal H$ of \eqref{eq:height-def} in this ordered pair. Then
\begin{equation}\label{eq:kfamily}
 H_{P,Q}
 \equiv\begin{pmatrix}0&-k\\-k&0\end{pmatrix}
       \pmod {p^{2a}},\qquad
 \det H_{P,Q}
                   \equiv-k^2\pmod {p^{3a}} .
\end{equation}
In particular the points are independent modulo torsion and the
restriction is nondegenerate, with determinant of valuation $2a$.
For any nonempty finite set of such split primes and prescribed
positive valuations $a_p$, this holds simultaneously on infinitely
many pairwise nonisogenous curves over $\Q$.
\end{proposition}

\begin{proof}
Substitution gives both points. The action $(x,y)\mapsto
(-x,\mathrm i y)$ gives CM by $\Z[\mathrm i]$. The reduction is $y^2=x^3-x$ at
$p$ and is ordinary, since the coefficient of $x^{p-1}$ in
$(x^3-x)^{(p-1)/2}$ is a signed $\binom{(p-1)/2}{(p-1)/4}$
nonzero modulo $p$. Work with $R=2Q$. Duplication and addition give
\[
 x(R)=\frac{(k^4-8)^2}{16k^4},\qquad
 y(R)=-\frac{(k^4-8)(k^8+16k^4-64)}{64k^6}
\]
and $x(P+R)=N(k)^2/D(k)^2$, where
\[
 \begin{aligned}
 N(k)&=2k^5+7k^4+12k^3+16k^2+16k+8,\\
 D(k)&=k(k+2)(k^3+2k^2+4k+4).
 \end{aligned}
\]
Writing $d_0$ for the square root of the denominator in this
possibly nonminimal equation, we have
\[
          d_0(P)=k,\qquad d_0(R)=k^2/2,\qquad
          d_0(P+R)=D(k)/8 .
\]
Indeed $\ord_2(k^4-8)=\ord_2 N(k)=3$ and $16\mid D(k)$.
There is no odd common factor of $N(k),D(k)$, as seen from
$N(0)=8$, $N(-2)=-8$ and the remainder $12k+16$ of $N$ modulo
$k^3+2k^2+4k+4$. The latter cubic takes value $-4/27$ at
$-4/3$, and the remainder is nonzero modulo $3$.

We detail the minimal-model check. The three denominators are
even, so the points reduce to the origin at $2$. At an odd prime
dividing $A$, the reduced numerator of each $x$ is a unit.
For $P$ and $R$ this follows from $k^4\equiv 4$, and for $P+R$
reduce $N(k)$ modulo $k^2+2$ and $k^2-2$. The remainders
are $4$ and $68+48k$ respectively, and $68^2-2\cdot48^2=16$.
Hence the points have nonsingular reduction on this model
at every bad prime. Let $u$ be the largest positive integer with
$u^4\mid A$. The change $x=u^2x',\,y=u^3y'$ gives a minimal
equation, since its discriminant has valuation $6$ at $2$ and
at most $9$ at every odd prime. At primes dividing $u$ all
three reduced numerators are units, so the minimal denominators
are exactly $u d_0$. Also $s'=-x'/y'=u s$ for $s=-x/y$.
In particular $s'/d=s/d_0$ and $u$ is a $p$-adic unit.

When $s'\in p^a\Z_p$ on this minimal short equation, the same
integration as in \eqref{eq:fermat} gives
\[
               Q_c(T)\equiv\log_p(s(T)/d_0(T))\pmod {p^{2a}} .
\]
The linear term vanishes and the degree $n\ge2$ terms have
valuation at least $na-\ord_p n-\lfloor\log(n-1)/\log p\rfloor
\ge2a$. The unit-root term also has valuation at least $2a$.
For all three points $x=(n/d_0)^2$ in lowest terms and
$p^a\mid d_0$. In particular $\ord_p s'=\ord_p d_0\ge a$.
The curve equation gives a useful simplification,
\[
 \left(\frac{s}{d_0}\right)^2
     =n^{-2}(1+A d_0^4/n^4)^{-1},\qquad
 Q_c(T)\equiv-\log_p n\pmod {p^{2a}} .
\]
The three square-root numerators $n$ are $1,(k^4-8)/8,N(k)/8$ respectively.
The last two are congruent to $-1,1+2k$ modulo $p^{2a}$.
Thus the three quadratic values are $0,0,-2k$ at this precision.
Polarization gives $\mathcal H(P,R)\equiv-2k$ and both diagonal
values vanish at this precision. Since $R=2Q$, this proves
\eqref{eq:kfamily}. A rational dependence modulo torsion would
force a zero determinant.

Finally choose $k\equiv p^{a_p}\bmod p^{a_p+1}$ at the prescribed
primes. Given a finite list of previous coefficients, choose an
odd prime $\ell$ outside the list of their prime factors and the
prescribed set for which $2$ is a square modulo $\ell$.
There are infinitely many such primes, for example by taking prime
divisors of $2m^2-1$ with $m$ divisible by any given finite set.
Lift a root of $k^2=2\bmod\ell$ so that $\ord_\ell(k^2-2)=1$.
Then $\ord_\ell A=1$. The Chinese remainder theorem allows these
conditions and evenness simultaneously. The new curve has bad reduction at
$\ell$ since the minimal discriminant there has valuation three.
All earlier curves have good reduction there. Good reduction is
invariant under isogeny over $\Q$, giving the stronger distinction
of rational isogeny classes.
\end{proof}

The determinant concerns the span of the two indicated points.
A conclusion about the full Mordell--Weil space requires a rank
bound. The normalization in \eqref{eq:kfamily} uses $\log_p$
itself. In a height divided by $\log_p(1+p)$ the valuation of
this two-by-two determinant is instead $2a-2$.

\paragraph{An integral consequence when $a=1$.}
In fact $\mathcal H/\log_p(1+p)$ is integral on the entire
Mordell--Weil group for these curves. The reduction has all four
points of order dividing two, so $4\mid\#E_k(\F_p)$ and
$p\nmid\#E_k(\F_p)$ by the Hasse bound $\#E_k(\F_p)<4p$.
It follows also that $E_k(\Q)[p]=0$, since the kernel of reduction
at $p$ has no torsion by the formal logarithm on $p\Z_p$ for
$p\ge5$. As $j=1728$, at every bad prime the reduction is additive, with
component index at most four by Silverman, \emph{The Arithmetic
of Elliptic Curves}, Theorem~VII.6.1. Thus multiplication by
$12\#E_k(\F_p)$ is prime to $p$ and puts every point in the
subgroups used in Section~\ref{sec:check5}. The logarithm of a
$p$-adic unit belongs to $p\Z_p$, which proves integrality by
polarization. When $a=1$, the span of $P,Q$ in
$E_k(\Q)\otimes\Z_p$ is an orthogonal direct summand. Indeed the
normalized matrix is invertible over $\Z_p$, so pairing with
$P,Q$ and applying its inverse gives an integral retraction.
This also proves $p$-saturation.

\paragraph{An exact rank-two case.}
Take $k=10$, $p=5$, so $A=2499=3\cdot 7^2\cdot17$. We show
$\rank E_k(\Q)=2$ by a short two-isogeny descent. Thus the two
points give a basis after tensoring with $\Q_5$, and the determinant
in this basis has valuation two. By the preceding retraction
they give a $\Z_5$-basis after tensoring with $\Z_5$,
and the normalized regulator is a $5$-adic unit.

We recall the elementary descent calculation to make the upper
bound reproducible. For $B=A,-4A$ let $E(B)$ be $y^2=x^3+Bx$.
The squareclass map $\delta_B$ takes $O$ to $1$, $(0,0)$ to
$B$, and all other points to $x$ modulo squares. The homomorphism property follows by intersecting with the
line through two points, using a tangent in the double case. The product of the three abscissas is the square of the
intercept, or the product of the two nonzero abscissas is $B$
if the line passes through $(0,0)$. Vertical lines give inverse
points with equal classes.

The two-isogeny to $E(-4B)$ sends $x$ to $y^2/x^2$ and $y$ to
$y(B-x^2)/x^2$. Using the scaling by $2$ on $E(16B)$ gives the
dual map in the other direction, with composition $[2]$.
The kernel of $\delta_B$ is the dual image. Indeed a square
$x=s^2\ne0$ has a rational preimage with abscissa
$X=2s^2\pm2y/s$ on $E(-4B)$, as
$X^2-4s^2X-4B=0$ and the ordinate can be taken to be $\pm2sX$.
Neither $B$ is a square, so $(0,0)$ is outside this kernel.
Write $\phi:E(A)\to E(-4A)$. Both curves have precisely two
rational points killed by $2$, and the nonzero kernel point of
$\widehat\phi$ is outside $\phi E(A)(\Q)$. Consequently
\[
 \begin{aligned}
 2^{1+\rank E(A)(\Q)}
 &=[E(A)(\Q):2E(A)(\Q)]\\
 &=|\operatorname{im}\delta_A|\,
            |\operatorname{im}\delta_{-4A}|/2 .
 \end{aligned}
\]
Here the first index in the product is taken down to
$\widehat\phi E(-4A)(\Q)$, and the division by two in the
second index accounts for that kernel point.

Each image class has a squarefree signed representative $d\mid B$
and a solution with coprime integers $U,V$ of
\[
                      W^2=dU^4+(B/d)V^4 .
\]
For a nonzero abscissa use $x=d(U/V)^2$ and substitute in the
equation. At a prime outside $B$, a negative valuation of $x$
forces $3\ord x$ even, and a positive one forces $\ord x$ even.
The two special classes use $U=0$ or $V=0$. At an odd prime
$q\parallel B$, the coefficient prime to $q$ must be a square
modulo $q$, since otherwise the right side has valuation one by
primitivity.

For $B=A>0$ only $d=3^i7^j17^l$ need be considered, with exponents
in $\{0,1\}$. The test at $3$ gives $i=l$. If $j=1$, write
$d=7e$, divide by $7$ and reduce modulo $7$. We obtain
$(eU^2)^2\equiv-51V^4$ with $7\nmid e$. Since $-51\equiv5$ is
a nonsquare, this contradicts primitivity. Thus the first image
has size at most two.

For $B=-4A$ write $d=(-1)^s2^t3^i7^j17^l$.
The tests at $3$ and $17$ respectively give
\[
                   s+t+l=0,\qquad i+j+l=0
                        \quad\text{in }\F_2.
\]
At $17$ the residues $-1,2$ are squares and $3,7$ are nonsquares.
These independent conditions give size at most eight for the
second image. The rank is at most two, and the lower bound follows
from \eqref{eq:kfamily}. As an independent check, $(0,0)$ on
$E(A)$ gives class $51$, and $(0,0),(-98,196),(-42,588)$ on
$E(-4A)$ give independent classes $-51,-2,-42$.

\clearpage
\phantomsection
\end{document}